\documentclass{amsart}
\usepackage[left=2cm, right=2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amsfonts, amsthm, amssymb, mathtools,etoolbox}
\usepackage{mathrsfs,booktabs,calc,multicol}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{bodytext}

\usepackage[colorlinks=true, urlcolor=blue, linkcolor=blue, citecolor=blue]{hyperref}
\usepackage{tikz,tikz-cd}
\usepackage{bookmark,cleveref}
\usepackage{xcolor}
\usepackage{array}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{triallemma}{Local trial lemma}
\newtheorem*{countlemma}{Count lemma}

\hypersetup{pdftitle={Generalized Star Height at Most One},
  pdfauthor={Ryuya Hora},pdfsubject={Formal languages and automata},
  pdfkeywords={generalized star height, regular languages, Lean 4},
  bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true}
\bookmarksetup{depth=2}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}

\newcommand{\sourceNote}[1]{%
  \par\smallskip\Needspace{2.8\baselineskip}%
  \begingroup\small\raggedright\noindent#1\par\endgroup}
\newcommand{\leansource}[1]{\nobreak\hspace{.14em}\hyperlink{file#1}{\textsuperscript{\normalfont[#1]}}}
\newcommand{\firstsource}[1]{\hypertarget{origin#1}{}\leansource{#1}}
\newcommand{\fileitem}[2]{\par\noindent\hangindent=2.8em
  \hypertarget{file#1}{}\makebox[2.8em][l]{\hyperlink{origin#1}{[#1]}}\texttt{#2}}
\makeatletter
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-7>rsfs5 <7-8>rsfs7 <8->rsfs10}{}
\makeatother

\usetikzlibrary{calc}
\colorlet{ink}{black}
\colorlet{accent}{black}
\colorlet{warm}{black!72}
\colorlet{subtle}{black!90}
\colorlet{rulegrey}{black!35}

\tikzset{gsh/.style={x=1bp,y=1bp,ink,line cap=round,line join=round,inner sep=0pt,outer sep=0pt},
  smalllabel/.style={font=\scshape\small,text=subtle},
  biglabel/.style={font=\large},
  shadowline/.style={rulegrey,line width=2.4bp}}
\newcommand{\readingarc}[8]{%
  \draw[#1,#8] (#2,#4) .. controls (#2+0.14*#3,#5) and (#2+0.86*#3,#5) .. (#2+#3,#4);
  \node[biglabel,text=#1] at (#2+0.5*#3,#6) {$#7$};}
\newcommand{\readings}{%
\begin{tikzpicture}[gsh]
  \path[use as bounding box] (0,0) rectangle (448,175);
  \foreach \x in {34,110,186,262,338,414}
    \draw[rulegrey,line width=.8bp] (\x,75)--(\x,99);
  \foreach \x/\a in {72/a,148/b,224/a,300/b,376/a}
    \node[font=\fontsize{20.74}{25}\selectfont] at (\x,87) {$\a$};
  \readingarc{accent}{34}{228}{92}{157.33}{154}{aba}{line width=2.2bp}
  \readingarc{accent}{262}{76}{92}{122.67}{128}{b}{line width=2.2bp}
  \readingarc{accent}{338}{76}{92}{122.67}{128}{a}{line width=1.55bp,dash pattern=on 3.5bp off 4.7bp}
  \readingarc{warm}{34}{76}{82}{51.33}{46}{a}{line width=1.55bp,dash pattern=on 3.5bp off 4.7bp}
  \readingarc{warm}{110}{76}{82}{51.33}{46}{b}{line width=2.2bp}
  \readingarc{warm}{186}{228}{82}{16.67}{20}{aba}{line width=2.2bp}
  \foreach \x in {34,414} \fill[ink] (\x,87) circle (3.3bp);
  \foreach \x in {110,186,262,338} \fill[subtle] (\x,87) circle (2.2bp);
\end{tikzpicture}}
\newcommand{\bits}{%
\begin{tikzpicture}[gsh]
  \path[use as bounding box] (0,0) rectangle (446,102);
  \foreach \x/\s in {30/Start,95/Word,180/Output bit,307/Two outputs,400/Decision}
    \node[smalllabel] at (\x,93) {\s};
  \draw[rulegrey] (5,83)--(228,83) (262,83)--(440,83) (245,5)--(245,96) (265,42)--(437,42);
  \node[biglabel,accent] at (30,61) {$0$};
  \node[biglabel,warm] at (30,22) {$e_{q_0}$};
  \node[biglabel] at (181,61) {$u$};
  \node at (181,22) {$u + [w\in L]$};
  \foreach \y/\col in {61/accent,22/warm}
    \draw[->,\col,line width=1.2bp] (53,\y)-- node[above=5bp,ink] {$w$} (137,\y);
  \foreach \y/\a/\b/\s in {71/0/0/Reject,52/1/1/Reject,30/0/1/Accept,11/1/0/Accept}{
    \node[font=\normalfont,accent] at (293,\y) {\a};
    \node[font=\normalfont,warm] at (321,\y) {\b};
    \draw[->,subtle,thick] (340,\y)--(365,\y);
    \node[font=\normalfont\small] at (400,\y) {\s};}
\end{tikzpicture}}
\newcommand{\joining}{%
\begin{tikzpicture}[gsh]
  \path[use as bounding box] (0,0) rectangle (450,172);
  \foreach \y/\s in {142/W_c,95/W_e,27/X}{
    \node[biglabel] at (22,\y) {$\s$};
    \draw[shadowline] (72,\y)--(432,\y);}
  \draw[accent,line width=4bp] (72,142)--(228,142) (72,27)--(228,27);
  \draw[warm,line width=4bp] (300,95)--(361,95) (300,27)--(361,27);
  \draw[warm,line width=2.7bp,dash pattern=on 3bp off 4bp] (361,95)--(432,95) (361,27)--(432,27);
  \draw[subtle,line width=3.3bp,dash pattern=on 2bp off 4bp] (228,27)--(300,27);
  \foreach \x/\y/\a/\col in {228/142/a_c/accent,300/95/b_e/warm,361/95/h_e/warm}{
    \draw[line width=1.3bp] (\x,\y-7)--(\x,\y+7);
    \node[\col] at (\x,\y+16) {$\a$};}
  \foreach \x/\y/\col in {228/142/accent,300/95/warm}{
    \draw[\col,dashed] (\x,\y-9)--(\x,34);
    \draw[line width=1.3bp] (\x,21)--(\x,33);}
  \draw[white,line width=6bp] (140,90)--(140,100);
  \draw[->,accent,line width=1bp] (140,133)--(140,36);
  \draw[->,warm,line width=1bp] (328,86)--(328,36);
  \node[accent] at (150,9) {$W_c[{:}a_c]$};
  \node[subtle] at (264,9) {$z$};
  \node[warm] at (366,9) {$v$};
\end{tikzpicture}}
\newcommand{\markers}{%
\begin{tikzpicture}[gsh]
  \path[use as bounding box] (0,0) rectangle (450,147);
  \draw[shadowline] (12,74)--(438,74);
  \draw[accent,line width=6bp] (197.6,74)--(260.4,74);
  \foreach \x in {72,197.6,260.4,386} \draw[thick] (\x,66)--(\x,82);
  \foreach \x in {194.46,263.54} \draw[subtle,dashed] (\x,42)--(\x,106);
  \node at (72,54) {$x-40g$};
  \node at (386,93) {$x+60g$};
  \node[anchor=east] at (192,88) {$x$};
  \node[anchor=west] at (266,60) {$x+20g$};
  \node[font=\normalfont,accent] at (229,90) {key};
  \foreach \y/\p/\q/\col in {108/72/263.54/accent,40/194.46/386/warm}
    \draw[\col,line width=1.45bp] (\p,\y)--(\q,\y) (\p,\y-4)--(\p,\y+4) (\q,\y-4)--(\q,\y+4);
  \node[font=\normalfont,accent] at (167.77,126) {Forward window \(\,\cdot\,61g\)};
  \node[font=\normalfont,warm] at (290.23,22) {Past window \(\,\cdot\,61g\)};
  \node[subtle,anchor=east] at (189,36) {$x-g$};
  \node[subtle,anchor=west] at (269,111) {$x+21g$};
  \fill[accent] (72,74) circle (3.1bp);
  \fill[warm] (386,74) circle (3.1bp);
\end{tikzpicture}}

\title{Generalized Star Height at Most One}
\author[Ryuya Hora]{Contributed by Ryuya Hora}
\address{ZEN University, Japan}
\email{ryuya\_hora@zen.ac.jp}
\date{December 28, 2026}
\thanks{This work is primarily AI-generated. The contributor reviewed the significance and importance of the main theorem. The full proof has not undergone human review.}

\begin{document}

\begin{abstract}
Every regular language over a finite alphabet has generalized star height at most one, with complement taken in the original free monoid. More precisely, every such language is the intersection of two languages $E_i\cup P U^* B_i$, where all six languages $E_0,E_1,P,U,B_0,B_1$ are finite. We encode an affine computation by factorizations over a common dictionary $U$. Comparing two output bits cancels an input-dependent translation. The minimum height is computable from a finite automaton. Two occurrences of star and two of complement suffice, and at height at most one both counts are necessary for the same binary language. The proof is formalized in Lean 4.
\end{abstract}
\maketitle

\begingroup
\makeatletter
\let\readcontents\@input
\def\@input#1{%
  \setlength{\columnsep}{2em}%
  \setlength{\multicolsep}{2pt}%
  \begin{multicols}{2}\small\raggedcolumns\setlength{\baselineskip}{12.4pt}
    \readcontents{#1}%
  \end{multicols}}
\tableofcontents
\makeatother
\endgroup
\clearpage

\section{Introduction}\label{ch:1}

Does any regular language require one star inside another if we are allowed to take complements? Pin, Straubing and Thérien~\cite{PST} discuss this question. Recent upper bounds are three, due to OpenAI~\cite{OAI}, and two, due to Peng~\cite{Peng}. We prove that the answer is no. Two factorizations of the same word, using the same finite dictionary, suffice.

Let \(\Sigma\) be a finite alphabet. Start with the empty language, the singleton containing the empty word, and the singleton letters. Use binary union and concatenation, unary complement in \(\Sigma^*\), and Kleene star. The height of an expression is the greatest number of stars on a path from its root to a leaf. Write \(h_\Sigma(L)\) for the minimum height of an expression denoting \(L\). Complement costs no height. For example, the language of all words has the expression \(\overline{\varnothing}\) of height zero.

\begin{theorem}\label{thm:1-1}
Every regular language \(L\subseteq\Sigma^*\) has \(h_\Sigma(L)\le 1\). This bound is optimal, already over a one-letter alphabet. The minimum is computable from a finite automaton.
\end{theorem}

There is a more precise answer about the syntax of the expression.

\begin{theorem}\label{thm:1-2}
For every regular \(L\) there are six finite languages \(E_0,E_1,P,U,B_0,B_1\) over \(\Sigma\) such that \[
   L=(E_0\cup P U^* B_0)\ \cap\ (E_1\cup P U^* B_1).                \tag{1.1}\label{eq:1-1}
\] The two sides can be chosen to cover \(\Sigma^*\). One can fix \(P\) and \(U\) for all choices of the accepting subset of a fixed deterministic automaton.
\end{theorem}

Each side in \eqref{eq:1-1} is an ordinary expression of star height at most one. Even allowing a finite union, a single side per term would not suffice. To see the obstruction, put many \(b\)'s far apart in a word over \(\{a,b\}\). In any successful parse using one of finitely many sides, some occurrence of \(b\) will have to lie alone among the \(b\)'s in a dictionary word. That word can be deleted. This contradicts the requirement of an even number of \(b\)'s. Section~\ref{sec:30-2} gives a proof that applies to all ordinary expressions of height one.

To count operators in the original grammar, apply \eqref{eq:1-1} to the complement of \(L\). Then \[
    L=\overline{\,E_0\cup P U^* B_0\,}
          \ \cup\ \overline{\,E_1\cup P U^* B_1\,}.                 \tag{1.2}\label{eq:1-2}
\] Now the two summands are disjoint. There are only two stars and two complements in the whole tree. In particular neither operation is nested inside another occurrence of itself. Repeated subexpressions are counted twice. Throughout the construction the letters in the six languages come from the original alphabet.

These counts are optimal. Over \(\{a,b\}\) take the words whose \(b\)-count is odd if both ends are \(b\) and even otherwise. This language requires at least two stars even with unrestricted complement. At height at most one it requires at least two complements even with unrestricted numbers of stars. Section~\ref{ch:33} proves both lower bounds.

\subsection{The two output bits}\label{sec:1-1}

Here is the reduction on which the proof rests. It explains why one can allow a rather complicated error in a computation, even an error which changes when the input is cut in a different place and the suffix is replaced.

Let \(T:\Sigma^*\to M\) be a morphism to a finite monoid acting on a finite abelian group \(V\) on the right by endomorphisms. A computation starts with \(x\in V\) and gives an answer \(\Phi_x(w)\). We shall construct a single function \(\gamma:\Sigma^*\to V\) and finite languages \(U,E_{xy},P_x,Q_y\) for \(x,y\in V\) with \[
 \begin{aligned}
       \Phi_x(w)&=xT(w)+\gamma(w),\\
       \{w:\Phi_x(w)=y\}&=E_{xy}\cup P_x U^* Q_y.
 \end{aligned}                                                     \tag{1.3}\label{eq:1-3}
\] The second line is the hard part of the proof. It requires a common dictionary \(U\) and also separate dependence of the first and last factors on \(x\) and \(y\).

For a deterministic finite automaton let \(Q\) be the states, \(q_0\) the initial state and \(F\) the accepting states. Take the transition monoid in reading order. Its action on \(V=\mathbb F_2^Q\) sends \(e_q\) to \(e_{qt}\) under \(t\in M\) and extends by linearity. A merger of states adds their coefficients modulo two, so this works for every transition. Consider the function \[
          \ell(v)=\sum_{q\in F}v_q\pmod 2 .
\] Run \eqref{eq:1-3} on the same word starting at \(0\) and at \(e_{q_0}\). Write \(u=\ell(\gamma(w))\). The output bits in Figure~\ref{fig:bits} are \[
                  u,\qquad u+[q_0T(w)\in F]\pmod 2.
\] On a rejecting word just one bit value occurs. On an accepting word \textbf{both} occur. Thus we need two tests, one for each possible value of a bit, with either start allowed in each test.

\begin{figure}[htbp]
\centering
\resizebox{.82\linewidth}{!}{\bits}
\caption{The left panel evaluates the word from two initial vectors. The right panel gives all possible pairs of outputs in that order. Here $e_{q_0}$ is the basis vector at the initial state.}\label{fig:bits}
\end{figure}

For bit \(b\), take the union in \eqref{eq:1-3} over \(x\in\{0,e_{q_0}\}\) and all \(y\) with \(\ell(y)=b\). These choices are independent. The unions of the \(P_x\) and of the \(Q_y\) can therefore be taken separately. This gives exactly the side \(E_b\cup P U^* B_b\) in \eqref{eq:1-1}. The first line of \eqref{eq:1-3} is used only to prove the assertion about the two bits. There is no need for an expression computing \(\gamma\) on its own.

\subsection{Why independent choices are difficult}\label{sec:1-2}

Suppose one has a word \(w\) with an accepting run. It is easy to split the word into short pieces and annotate each piece by the states before and after it. A star over the \emph{unannotated} pieces permits the end of any piece to meet the beginning of any other. No equality of the two annotations at a join can be assumed. A word admitted by one of the two tests in \eqref{eq:1-1} can even have quite different cuts in the other test.

The construction requires two properties of a proposed cut.

\begin{itemize}
\tightlist
\item
  On each genuine input the cut can be chosen with enough freedom to represent the desired calculation. This is the existence part.
\item
  Take the prefix at a cut on one input and append the suffix at a cut on a second input. There may also be an arbitrary string of special dictionary words between them. The new calculation, begun at the first input's start, must give the answer prescribed by the second cut on the received suffix. This is the compatibility part.
\end{itemize}

The received suffix itself need only agree with a witness on a specified initial segment, or agree through the actual end. Consequently both calculations may have to be evaluated again. To spell this out, let a cut record \(c\) store a whole word \(W_c\), a starting value \(x_c\), a sending position \(a_c\) and a receiving position \(b_c\ge a_c\). The special dictionary words are called pads. For every pair \(c,e\), every string \(z\) of pads and every admissible suffix \(v\) for \(e\), the equality to be proved is \[
 \Phi_{x_c}\big(W_c[:a_c]\,zv\big)
   =\Phi_{x_e}\big(W_e[:b_e]\,v\big).                              \tag{1.4}\label{eq:1-4}
\] Here \(W[:i]\) consists of the first \(i\) letters. Figure~\ref{fig:joining} illustrates the join. The proof has no common witness hypothesis across this equality.

\begin{figure}[htbp]
\centering
\resizebox{.82\linewidth}{!}{\joining}
\caption{The word $X$ combines a prefix of $W_c$, arbitrary pads $z$ and a suffix $v$ accepted by the receiving record on $W_e$. After the required observation the suffix may change, subject to the end condition in \S\,29.1.}\label{fig:joining}
\end{figure}

To see how this suffices, take a middle piece between a receive and a send on one witness. Require it to include the observation needed by its receive. For a suffix beginning with this piece, the calculation on the right of \eqref{eq:1-4} is then the calculation on the left of the next such equality. The two prefixes through the end of the piece are literally identical. Propagate from the last piece back to the first. This proves soundness for arbitrary factorizations. For completeness take cuts on the word itself. A bound on the lengths of the pieces suffices for finiteness, even if their auxiliary witnesses have no length bound. Section~\ref{ch:29} gives the exact tests and the spacing argument.

\subsection{Using a disagreement}\label{sec:1-3}

The possibility of adding a translation in \eqref{eq:1-3} is essential in this proof. Let \(g\) be the product of the next interval. If two inconsistent records would require the value \(x_*\) to become \(y_*\), the operation \[
                      X\longmapsto Xg+(y_*-x_*g)                  \tag{1.5}\label{eq:1-5}
\] meets that requirement. It has the desired linear part on every \(X\). No division by \(g\) is involved. In particular, \(g\) may have rank one in the automaton example.

There is a constraint on \eqref{eq:1-5}. On each fixed word the mathematical computation must select its actions without consulting a factorization or the running value \(X\). The verification of a particular cut may test \(X=x_*\). To ensure that the same word never forces incompatible translations, we arrange to read the two demands of a disagreement from the word itself.

The basic arithmetic construction is worth isolating. For a finite set of labels we can find a cyclic group and subsets \(L_i,R_i\) with \[
 L_i+R_i=\mathbb Z/m,\qquad
 (L_i+R_j)\cap(L_s+R_t)=\varnothing
       \quad(i\ne j,\ s\ne t,\ (i,j)\ne(s,t)).                    \tag{1.6}\label{eq:1-6}
\] In fact the distinct off-diagonal sums can be kept a prescribed distance apart. On a genuine word we can split a given total with \emph{any} common label. On an unequal join, the total identifies the ordered pair of labels. An equal join can have exactly the same total as an unequal one. This last point is important. The total does not detect equality. It specifies what the computation must do \textbf{if} there is a disagreement. On an agreement the two tests together must verify the actual calculation, including the possibility of that very action.

Section~\ref{ch:2} derives \eqref{eq:1-6} by the level induction of the Haight--Ruzsa method, then separates tags carrying the same primary data. The strengthened construction supplies signed summands, error margins and auxiliary claims. It permits successive choices of parameters, each preserving the data needed from earlier choices.

\subsection{A small example with two readings}\label{sec:1-4}

The following example shows how the two readings can force a global count. It illustrates the intersection in \eqref{eq:1-1} with distinct initial languages and the same dictionary. Let \(D=\{a^3,b,aba\}\). Then \[
       D^*a\,\cap\,aD^*
       =a(a^3)^*\big(ba(a^3)^*ba(a^3)^*\big)^*.                  \tag{1.7}\label{eq:1-7}
\] For example, \(ababa\) has the two readings \[
             (aba)(b)a,\qquad a(b)(aba).
\] More generally, the right side asks for an even number of \(b\)'s and a number of \(a\)'s congruent to \(1\) modulo \(3\) in every gap, including the initial and final gaps.

\begin{figure}[htbp]
\centering
\resizebox{.6\linewidth}{!}{\readings}
\caption{Two factorizations of \(ababa\) using \(D=\{a^3,b,aba\}\). The solid arcs denote words of \(D\). The dashed arcs supply the external \(a\).}\label{fig:readings}
\end{figure}

To prove the identity, write \(w=a^{n_0}ba^{n_1}\cdots ba^{n_t}\). The case \(t=0\) follows immediately. For each \(b\) in a parse, write \(r=0\) if the piece is \(b\) and \(r=1\) if the piece is \(aba\). The piece uses \(r\) copies of \(a\) on each side of its \(b\). Denote the two readings by columns, with the \(D^*a\) reading first.

At the first \(b\) the column pair of \(r\)'s is congruent to \((n_0,n_0-1)\) modulo \(3\). The only possible pair is \((1,0)\), so \(n_0\equiv 1\). Across an interior gap of size \(n_i\), each \(r\) changes to \(n_i-r\) modulo \(3\). To keep both readings in \(\{0,1\}\) requires \(n_i\equiv1\) and interchanges the two entries. At the last \(b\) the pair must be \((0,1)\) because the first reading reserves a final \(a\). Thus \(n_t\equiv1\) and the number \(t-1\) of interchanges is odd. Conversely, when \(t\) is even and all the congruences hold, these choices use one \(a\) in each gap in each reading, counting the external \(a\) where applicable. The remaining letters in that gap are covered by copies of \(a^3\).

The formal example\firstsource{001} proves \eqref{eq:1-7} and both exact heights independently of the general upper bound. This example needs ordinary height two. It contains the words \(a(ba^{3u+1})^{2v}\) for arbitrarily large \(u,v\) and no words with an odd number of \(b\)'s. The deletion argument of \S\,\ref{sec:30-2} applies. The two languages in \eqref{eq:1-7} need not cover the free monoid. Theorem~\ref{thm:1-2} guarantees a representation with that additional feature for this language as well.

\subsection{Locating a cut without seeing the other side}\label{sec:1-5}

In a typical application of \eqref{eq:1-6} the summands are distances measured from a movable cut. The starting point \(p\) of the measurement is visible on the left. The other reference point is obtained from the right. The whole word has a rule for computing the total at \(p\) without knowing which cut was used. A displacement of the cut increases one summand and decreases the other. This is how we obtain freedom to choose the common label.

There are three difficulties, even when short powers are bounded.

\textbf{Reference points.} Section~\ref{ch:3} selects well-separated positions using blocks of letters. A long stretch with no selected positions has a periodic interior. The length of the block inspected at a position is linear in the required spacing. The bound on the length of a gap before periodicity may be much larger. This distinction will matter when the spacings are themselves chosen after some arithmetic data are fixed. Section~\ref{ch:5} tiles the line by intervals of two consecutive lengths. The tile boundary supplies a reference visible from the right, and an occasional extra letter allows its phase to be reset. The possible errors in the total are within the margins in Section~\ref{ch:2}.

\textbf{The unknown multiplier.} To prescribe a translation one needs the product from the origin to the target. The target can be chosen late and the right side may have several candidate origins. Section~\ref{ch:4} records a tuple of interval products with one bit per entry. Its last product can absorb a further continuation. In verifying a matching tag one can alter the cut among many trials. For a suitable trial, each spurious reconstruction changes the earlier tuple in at most four positions, with a restriction on the location of its first change. A finite table is chosen so that all such alternatives at that trial already perform the prescribed action. For the true reconstruction it suffices to verify the actual action. A separate bound on the possible suffix products is used for differing tags. Keeping this bound independent of the number of trials permits the choice of the table.

\textbf{Intervening actions.} A change can be requested at one position and carried out at a later one. The cut may be inside this interval. Earlier and later requests have to be compared, since a change of history in the meantime could invalidate \eqref{eq:1-5}. An early request predicts a condition on a later request. The later request tests the opposite condition on past data. The two tests cannot both succeed for competing mandatory changes. At a genuine cut only a bounded amount of unresolved information has to cross from left to right.

Section~\ref{ch:6} gives the first complete application of these ideas. For each morphism to a finite monoid it fixes a length \(d\) \emph{before} the exponent \(m\) is given. On words avoiding all factors \(u^m\) with \(1\le |u|\le d\), each fiber of the morphism has generalized height at most one. The dictionary at this stage can depend on \(m\). A union over all \(m\) would be infinite. The rest of the proof constructs one finite dictionary for unrestricted words.

\subsection{Unbounded powers and one dictionary}\label{sec:1-6}

A word \(t^n\) with \(t\) short and \(n\) large poses a different problem. Its interior may have no distinguished positions. A bounded factor cannot simply skip it. One can put \(t^P\) into the dictionary for a large fixed \(P\) and use it as often as necessary. But then that pad can occur at \emph{every} join. Arbitrary numbers of different pads in arbitrary order have to be allowed by \eqref{eq:1-4}.

There are now two ways to obtain a genuine cut.

\begin{itemize}
\tightlist
\item
  A \textbf{high} choice uses a site found by the marker rules and a distance read using the tiles. Its two positions coincide.
\item
  A \textbf{low} choice uses a long interval on a short period. One measures the number of copies from each end. The interval between the chosen positions is a sequence of identical pads, possibly empty.
\end{itemize}

Both types contribute to the same \(U\). On one periodic interval the two counts \(x,y\) and the total \(n\) satisfy \[
                  n=x+y+kP\qquad(k\ge 0).
\] This gives another application of the arithmetic in Section~\ref{ch:2}. At the boundary of a power the measurements need a convention for partial copies. Section~\ref{ch:9} builds the tests, including the cases in which one arm sees very few copies. Section~\ref{ch:10} addresses a possible discrepancy between the two measurements. Even when the tags from the distance measurement agree, the tags from the count can disagree. A further test at the distance origin handles the cases in which this would invalidate the requested action. Sections~\ref{ch:7} and \ref{ch:11} supply actual positions satisfying the simultaneous requirements.

For the computation on a whole word, remove sufficiently many complete turns of runs of copies according to an intrinsic rule. A removed product is absorbed by surviving copies using eventual periodicity of powers in \(M\), or is recorded as an operation of width zero at a gap. Such an operation is called a stamp. The computation has to remember the presence even of an identity stamp, since it can break a periodic stretch. Sections~\ref{ch:12}--\ref{ch:13} verify the relation between the letters in a proposed factorization and this shorter description of the input. Sections~\ref{ch:14}--\ref{ch:17} deal with the end of a stretch on which the usual trials have ceased to find a marker.

\subsection{The order of the corrections}\label{sec:1-7}

Word positions and counts have so far described \emph{possible} changes to a computation. Sections~\ref{ch:18}--\ref{ch:23} define the unique sequence of actual changes on a word. It is useful to keep three notions separate.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A request supplies data for an action, including a possible future position at which to perform it.
\item
  A successful request determines a correction there. The manuscript calls the event of carrying out a correction a payment. It can specify part of the history for subsequent computation.
\item
  A physical cut is a choice in the proof that the calculation can be factored. It need not be a position at which the computation makes a change.
\end{enumerate}

Only the third of these can depend on the initial \(x\). The first two can depend on finite numerical fields read from the word. They can also use information about a future suffix. The result of the ordered calculation has linear part \(T(w)\) because every step consumes the appropriate product. More precisely, for remaining products \(m,m'\) before and after a step with multiplier \(g\), the required identity is \(gm'=m\). At a final step the multiplier is the entire remaining product. Induction on the decreasing measure of the calculation proves the first line of \eqref{eq:1-3}.

For \eqref{eq:1-4}, checking the action at one position is insufficient. A pending request can still change a later result. Sections~\ref{ch:24}--\ref{ch:26} find a position where the relevant parts of the two histories and the numerical values can be compared. They also treat short terminal cases where the comparison has to follow a different course. If all remaining input and all the data used to evaluate it agree, so do the answers. The comparison only needs to work on the suffix admitted by the receiving test.

One potential circularity deserves mention. To equate long powers one needs a period for the transformation of a \emph{whole} finite control, including its pending questions. Yet an instruction on such a power may have to name the control to be used on exit. Section~\ref{ch:27} first represents all the tests through a closing action on a fixed finite alphabet. The state to be loaded after the closing action is a separate field read externally at the restart. This allows the period to be taken before choosing the final count data. The computation of an earlier result is unchanged when the later fields are supplied.

Section~\ref{ch:28} verifies the receiving and sending conditions on powers and the protected stretches needed between them. At a join, either side can independently be high or low. The four combinations use the same calculation. Section~\ref{ch:29} assembles these facts to prove \eqref{eq:1-4}, proves that the required ordinary pieces can be taken with a uniform bound on their lengths, and finishes \eqref{eq:1-3}.

\subsection{Deciding the minimum}\label{sec:1-8}

Over a unary alphabet every height-zero language is finite or cofinite. This follows by induction, since concatenation adds the length sets. In particular \((aa)^*\) requires a star. Theorem~\ref{thm:1-1} thus settles the largest possible height.

To decide which value occurs on a given automaton, let \(m\) be the number of states and \(S\) the set of transformations induced by words. Check \[
 q_0 s t^m u\in F\quad\Longleftrightarrow\quad
 q_0 s t^{m+1} u\in F\qquad(s,t,u\in S).                          \tag{1.8}\label{eq:1-8}
\] The minimum is zero if all the tests pass and one otherwise. Both surrounding contexts matter for a nonminimal automaton. A cycle on states indistinguishable by acceptance need not require a star. Section~\ref{ch:30} proves the criterion and gives a terminating algorithm for producing an expression of minimum height. The algorithm enumerates expressions by size and uses equivalence of finite automata. It makes no efficiency claim.

For the empty alphabet the only word is the empty word. Both languages have height zero and \eqref{eq:1-1} holds with \(P\) empty, \(E_0=\{\epsilon\}\) and \(E_1=L\). The constructions requiring a nonempty alphabet will always be used after this case is removed.

\subsection{Earlier work}\label{sec:1-9}

Schützenberger's theorem~\cite{Sch} gives the decision at height zero. We include the proof by local divisors due to Kufleitner~\cite{Kuf} in Section~\ref{ch:30}. For background on the generalized star-height problem see Pin, Straubing and Thérien~\cite{PST}.

Two recent constructions are particularly relevant. We use the idea of recovering a monoid computation by comparing affine outputs, as in OpenAI~\cite{OAI}. Peng~\cite{Peng} uses a finite prefix code, with an outer star over combinations of height-one expressions. That paper also gives a height-one result for the case in which certain powers recur with bounded gaps. Our task in \eqref{eq:1-4} is to put all the bounded pieces, including the periodic ones, under a \emph{single} dictionary star for each graph. The test at a join must work for pieces of unrelated words, even when the cuts in the two factorizations do not coincide.

The arithmetic in Section~\ref{ch:2} uses the Haight--Ruzsa method as explained by Nathanson~\cite{Nath}. The development also draws on earlier Codex working notes of 15--17 and 25 December 2026 on this problem. We give the arguments here and in the accompanying Lean files.

\subsection*{Guide to the proof}
The construction is long. Its output can be understood using just a deterministic automaton and addition of bits. Its mathematical content is the assertion that \emph{one finite dictionary} suffices to describe every input--output pair of an auxiliary computation. The pieces of a dictionary word carry no labels once the dictionary has been formed.

\subsubsection*{The statement and the reduction}
Read the first two subsections of this introduction and \S\,\ref{sec:29-7} for the reduction from the auxiliary computation to the two expressions. See \S\,\ref{sec:1-4} for a three-word dictionary that can be checked by hand. Figure~\ref{fig:readings} shows its two readings of $ababa$. For the decision procedure and lower bounds go directly to Section~\ref{ch:30}. For related problems see Section~\ref{ch:32}. For the two optimal operator counts read Section~\ref{ch:33} independently of the long construction.

\subsubsection*{The proof of the dictionary assertion}
Begin with Section~\ref{ch:8} and \S\S\,\ref{sec:29-1}--\ref{sec:29-2}. They specify the equality required at an arbitrary join and the role of a witness word. The central issue is that two neighboring factors can come from different witnesses. The verification of their compatibility is in \S\,\ref{sec:29-3}. The proof that enough cuts exist is in \S\,\ref{sec:29-4}. Section~\ref{sec:29-5} applies the equality repeatedly and removes all witness data.

For a first instance of the method, Section~\ref{ch:6} handles bounded exponents of short powers. It uses Sections~\ref{ch:2}--\ref{ch:5} and illustrates the choice of actions before the complication of unbounded repetitions. Sections~\ref{ch:7}--\ref{ch:28} treat unrestricted words. Section~\ref{ch:31} gives the order in which the parameters can be chosen.

\subsubsection*{The formal proof}
The accompanying Lean project fixes the alphabet and gives explicit definitions of the grammar, language operations, height and deterministic acceptance. Its entry point for Theorem~\ref{thm:1-1} is \texttt{GSH/Solution.lean}. For the stronger form in Theorem~\ref{thm:1-2} use \texttt{GSH/PositiveForm/Bits.lean}. The small numbers in brackets link to the \hyperref[index-lean]{index of Lean sources}. For the commands to restore and check the sources see \S\,\ref{sec:1-10}.

The hypotheses in the intermediate construction are discharged in the final theorem. No hypothesis on the automaton beyond finiteness is needed. Even the empty alphabet is included. The verified theorem concerns existence, and the executable search for an optimal expression may be very expensive.

\begin{center}
\begin{minipage}{.84\linewidth}
\centering
\small
\textsc{Notation}\par\smallskip
\begin{tabular}{@{}l@{\qquad}l@{}}
$\epsilon,\ \Sigma^*$ & Empty word and the set of all finite words.\\
$KJ,\ K^*,\ \overline K$ & Concatenation, Kleene star, complement in $\Sigma^*$.\\
$W[i,j)$ & Letters between the gaps $i$ and $j$.\\
$T(w),\ xT(w)$ & Monoid product and its right action on an observer.\\
$[t]_m$ & Remainder in $\{0,\ldots,m-1\}$.\\
\end{tabular}
\end{minipage}
\end{center}

\subsection{Scope of formal verification}\label{sec:1-10}

The formal development is written in Lean 4.24.0 with the standard library. It does not import the earlier star-height developments. The expression grammar and semantics\firstsource{002}, automaton convention\firstsource{003} and definition of regularity\firstsource{004} specify the statement being checked. We give some entry points.

\begin{itemize}
\tightlist
\item
  Solution\firstsource{005} gives the unconditional upper bound, sharpness and the decision theorem.
\item
  Reduction from bounded factors\firstsource{006} isolates the existence and compatibility requirements. The last assembly is in Founding\firstsource{007} and the high-to-high verification\firstsource{008}.
\item
  Binary readout\firstsource{009} and operation counts\firstsource{010} prove Theorem~\ref{thm:1-2} and the bounds for \eqref{eq:1-2}. The width theorem\firstsource{011} proves the obstruction to having one side per term.
\item
  The file \texttt{MainCheck.lean}\firstsource{012} prints the public definitions and the axioms used by the principal conclusions.
\end{itemize}

Unpack the ancillary files in a fresh directory. The first command below restores the project in \texttt{lean/} and checks the file hashes. The next two check Theorems~\ref{thm:1-1} and~\ref{thm:1-2}.
\begin{quote}\small\ttfamily
python3 anc/restore.py\\
python3 anc/check.py theorem\\
python3 anc/check.py binary
\end{quote}
With no argument, \texttt{check.py} runs the full suite including replay. We performed the following checks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A clean build of the main proof started with the Lean toolchain and the source files, without any compiled project files.
\item
  Kernel replay\firstsource{013} starts in a second environment with just \(\mathsf{Init}\) and \(\mathsf{Std}\). The kernel accepted the 54,605 safe declarations of the main proof again, and the script matched their types to the originals. An additional test\firstsource{014} found no dependency of a safe declaration on the 61 compiler helpers omitted by the replay API.
\item
  The independent Rust checker \href{https://github.com/ammkrn/nanoda_lib/tree/7aa17cf6d5aca6a298db935f5a317076db2d1e25}{Nanoda} checks exported proof terms from \href{https://github.com/leanprover/lean4export/tree/f7f95b22c1bff79cfbec7f32c13ced73a1b4fdcd}{lean4export}. One extended run took 32 conclusions as roots, including the simultaneous upper bounds on operator counts, the minimum computation and the example in \S\,\ref{sec:1-4}. It accepted 42,410 declarations. Only propositional extensionality, classical choice and the quotient soundness axiom were permitted.
\item
  An adapted build of \href{https://github.com/digama0/lean4lean}{Lean4Lean} rechecked the 2,793 library modules, which include the synthesis and normal-form supplements. We adapted the \href{https://github.com/digama0/lean4lean/tree/4faf51403bc4cb35cf6666d91fc9c938ae46d3aa}{4.23 code} to Lean 4.24 with a change to the import interface, the upstream \href{https://github.com/digama0/lean4lean/commit/bc9a736be9c318209992e91ef6a218864b817dcf}{universe comparison fix}, increased resource limits and a batch driver.
\item
  In a separate test the statement was transferred to the \href{https://github.com/openai/math/blob/231fff3d84657fd4e36282e32c099d048bbe6b68/lean/OAI/Computability/StarHeight/Model.lean}{OpenAI definition of generalized star height} and Mathlib's definition of regularity. The import was restricted to the module on deterministic automata. The declarations were checked against the original file. The correspondence in both directions was proved at every height, and the upper bound and sharpness in this formulation passed independent type checking by Nanoda.
\end{enumerate}

These counts refer to different parts of the development. Replay concerns the project declarations above a fixed standard library. Export instead follows dependencies of the selected conclusions and includes definitions from the library. Selected logs are in \texttt{anc/checks/}, with local paths shortened. The ancillary scripts describe the separate checks.

A further check on the Mathlib formulation included the common dictionary, the computable minimum, the construction of an optimal expression and the sharp operator counts. With the same three permitted axioms, Nanoda accepted 44,047 declarations in the joint dependency closure of 18 statements. The script \texttt{anc/comparison/extra.py} reproduces this check with the deterministic automata import described above.

The verification claims concern the formal statements. Type checking does not certify the prose, illustrations or informal estimates.

\subsection*{Acknowledgement}
This work was supported by JSPS KAKENHI Grant Number JP26K24500.

\subsection*{Contributions and verification}
Ryuya Hora chose the problem, directed the project and requested submission. He has checked and understood the significance and importance of the main theorem. No human verification of the full proof is claimed.

OpenAI Codex (gpt-6.3-astra) developed the mathematical arguments, prepared the Lean proofs, wrote and revised this manuscript, checked references and carried out the verification described in \S\,\ref{sec:1-10}. GPT-6.2 Sol also contributed to the formalization. The project used earlier AI-generated working notes on this problem, including the analysis of reporting clocks and periodic intervals. The text and proof files are primarily AI-generated.

\section{Independent choices of two integer summands}\label{ch:2}

A cut in a factorization creates a problem of compatibility. Everything allowed immediately to its left can meet everything allowed immediately to its right. We want a disagreement to give well-defined information about \emph{both} sides. We also want enough genuine agreements for each input word, including words on which disagreements could occur.

This section proves an arithmetic lemma for this purpose. The construction builds on the December 15--17 Codex working notes on reporting clocks. All the combinatorial details used here are given below.

\subsection{The conclusion in one dimension}\label{sec:2-1}

Write \([x]_b\) for the remainder in \([0,b)\) and \(\operatorname{dist}_b\) for cyclic distance. Integer intervals always denote their integer points. A tag is a member of a finite set, with specified data. A left test inspects one tag and a left witness only. A right test inspects one tag and a right witness only. Each witness gives an integer summand.

\begin{lemma}[signed reporting]\label{thm:2-1}
Fix finite nonempty sets \(E,D\), and integers \(r\ge1\), \(k\ge0\), \(c\ge1\). There are an integer \(N\), a finite set of tags \(u\) carrying \(e_u\in E\), \(d_u\in D\), a claimed report, and two tests with the following properties.

\begin{itemize}
\tightlist
\item
  Left and right summands satisfy \(0\le a<N\) and \(-N<b<N\), respectively. There is a function \(P\) of \(t\in\mathbb Z/N\), taking values in \(\{\bot\}\cup E^2\).
\item
  On a pair of successful tests using the same tag, \(0\le a+b<N\) and the claimed report is \(P(a+b)\).
\item
  On a pair of successful tests using distinct tags \(u,v\) in this order, \(P(t)=(e_u,e_v)\) whenever \(\operatorname{dist}_N(t,a+b)\le r\). This includes \(e_u=e_v\).
\item
  For every \(t\in[0,N)\) and every \((e,d)\in E\times D\) there are at least \(c\) distinct tags realizing those data with successful witnesses satisfying \(a+b=t\).
\item
  Any two successful left witnesses giving summands at cyclic distance at most \(r\) use the same tag. This holds also on the right.
\end{itemize}

The witnesses have digits. In the preceding existence assertion one may specify up to \(k\) digit positions and require that each corresponding left digit be fixed by the tag. In particular, a right test may then use the actual total digits in those positions on an agreement. The choices of positions need not be included in \(D\).
\end{lemma}

The existence assertion of Lemma~\ref{thm:2-1}, including the selectable digits, is formalized in the accompanying Lean theorem \texttt{GSH.\allowbreak{}signed\_report}. The formal proof uses the uncompressed comparisons and a sufficiently large number of bits. The estimate for the binary codes is checked separately in \texttt{GSH.\allowbreak{}Count.\allowbreak{}codebook}. The optional bounds on the number of layer digits use a compression argument outside that theorem.

There is a strengthened version with many stages. The last clause about digits will be stated more precisely for that version. In particular we can supply data at later stages without enlarging the left displacements of earlier stages.

We use the following size convention. An elementary bound in a parameter \(J\) is a tower of exponentials of fixed height on a polynomial in \(J\), with constants allowed to depend on the initially fixed alphabet and monoid. The height is independent of \(J\). We include a few such estimates for the individual constructions. The estimates via compressed layers are optional. The application in \S\,\ref{sec:10-4} will use only the selectable digits and the ordinary unshifted preliminary report. We impose no growth condition across stages.

\subsection{A cyclic coordinate for different labels}\label{sec:2-2}

For a finite label set \(C\) and integer \(\delta\ge1\) we first construct sets \(L_a,R_a\) in a cyclic group of order \(m\) such that

\[
 L_a+R_a=\mathbb Z/m,\qquad
 \operatorname{dist}_m(L_a+R_b,L_c+R_d)>2\delta
 \quad(a\ne b,\ c\ne d,\ (a,b)\ne(c,d)).
 \tag{2.1}\label{eq:2-1}
\]

Here distance between sets is their least pairwise distance. The order \(m\) has an elementary bound in \(|C|,\delta\). Section~\ref{ch:34} gives an alternative construction with \(m\) polynomial in \(|C|\) and linear in \(2\delta+1\).

We use the level induction of the Haight--Ruzsa method as explained by Nathanson~\cite{Nath}. Here is a direct radix version, for which the size bound and the separation are formalized in the accompanying file \texttt{GSH/\allowbreak{}Cyclic.\allowbreak{}lean}.

At order \(m\) choose integer functions \(f_a\) on \([0,m)\) and take \[
          L_a=\{f_a(x)+x:0\le x<m\},\qquad
          R_a=\{-f_a(x):0\le x<m\}
\] as residue sets. The diagonal is automatically full. A conflict between two distinct ordered off-diagonal pairs \((a,b),(c,d)\) would mean that \[
     (f_a(x)+x+f_d(t))-(f_c(z)+z+f_b(y))
\] has cyclic distance at most \(2\delta\) from zero. Define the level at \((x,y,z,t)\) as the sum of the indicators of \[
                    (a,x)\ne(d,t),\qquad (c,z)\ne(b,y).
\] It is in \([0,2]\) and cannot increase on projection of the arguments to a smaller modulus.

Start with \(m=2\delta+1\) and \(f_a=0\). In one round keep the initial modulus \(m\) fixed for the projected arguments, while enlarging the current modulus \(n\), initially \(m\), by successive radices 100. For every four labels and every four arguments projected modulo \(m\), use one such digit. An extra zero digit per round is harmless. At each step replace the functions by \[
               f'_j(x)=[f_j([x]_n)]_n + n\, g_j(x)
                       \qquad (0\le x<100n).
\] Hence a conflict always projects to one at the preceding order. In particular a new digit need prevent only conflicts of the designated kind that would still have the same level as at the start of the round.

If \(a=c\) take \(g_a(x)=-\lfloor x/n\rfloor\), \(g_d=50\) and zero on the other labels. If \(b=d\) take \(g_a(x)=50-\lfloor x/n\rfloor\), \(g_c(x)=-\lfloor x/n\rfloor\) and zero on the others. In either case the signed difference is within \(4n\) of \(50n\). The two cases cannot both apply to a required comparison.

Otherwise \(\{a,d\}\) is disjoint from \(\{c,b\}\). Use the following rule independently on the two parentheses, with \(D=25\) on the first and \(D=0\) on the second. Describe the first. When the two prescribed label-argument pairs \((a,[x]_m),(d,[t]_m)\) are different, use \[
         g_a(x)=D-\lfloor x/n\rfloor,\qquad g_d(t)=D
\] on the indicated residue classes modulo \(m\). When they are equal, level preservation requires that \(a=d\) and \(x=t\) at the enlarged modulus too. Use \(g_a(x)=D-\lfloor x/(2n)\rfloor\) on this class. In each case the parenthesis after the change lies in \([2Dn,2Dn+4n)\). Unspecified digits can be zero. These rules preclude a conflict since \(2\delta<n\). A repeated pair separated in a later digit has strictly larger level at the end of this round. Thus each conflict at the end of a round projects to one of \textbf{strictly smaller} level at its beginning. Three rounds exclude every conflict. With the extra zero digit one round takes \[
                    m\longmapsto m\,100^{1+|C|^4m^4},
\] which proves the elementary bound for the three rounds. This last count uses all the labels in the same three rounds.

\subsection{Digits whose sum is ordinary on agreements}\label{sec:2-3}

In a digit of radix \(B\) use signed sets \(U_u,V_u\subset(-B,B)\) satisfying

\[
                 U_u+V_u=[0,B)
                 \quad\text{as an integer sumset}.                 \tag{2.2}\label{eq:2-2}
\]

A fixed left value \(s\in[0,B)\) uses right range \([-s,B-s)\), and a fixed right value uses the reversed convention. Such sets are provisional. Further tests can restrict a witness as a whole.

Take \(h\) to be the least multiple of four with \(h>100(\delta+1)\). The special radix \(7h\) has a pair

\[
 U=h\{0,1,3\}+[0,h)-5h/4,\qquad V=h\{0,2,3\}+5h/4.
 \tag{2.3}\label{eq:2-3}
\]

The two unscaled three-point sets sum to \([0,6]\) and their difference misses 2 modulo 7. Thus \eqref{eq:2-2} holds and \(U,V\) have cyclic distance at least \(h/2\).

A layer consists of several digits. Give a class \(C'\) of the concrete tags an internal role. Give each remaining tag either role L, fixing the left to zero throughout the layer, or role R, fixing the right to zero. There is a layer and a set of digit tuples \(H\) with the two properties below. Distances in tuples use the maximum of the digitwise cyclic distances.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A tuple within \(\delta\) of the sum on distinct internal tags is in \(H\).
\item
  A tuple within \(\delta\) of the sum on \(w,z\) is outside \(H\) if at least one is external, \(w\) is internal or L and \(z\) is internal or R.
\end{enumerate}

For each comparison of \(u,v\) in condition 1 with \(w,z\) in condition 2, one digit separates their raw sums by more than \(2\delta\). If \(u\ne z\) and \(v\ne w\), fix both contributing sides of the second pair to zero and those of the first to sum to \(h\). Put the \(h\) on the left of \(u\) unless \(u=w\), in which case put it on the right of \(v\). No tag has both sides fixed. If \(v=w\), use \eqref{eq:2-3} on this common tag, zero left on \(u\) and zero right on the exterior \(z\). The two sums are in \(V,U\). For \(u=z\) use the reversed argument. Keep all prescribed outside roles and use zero left for any unused internal tag. Define \(H\) to be the union of the closed \(\delta\)-neighborhoods in condition 1.

With \(U_*\) concrete tags, \(O(1+\log U_*)\) digits suffice. Indeed, take \(O(1+\log U_*)\) maps of these tags to four colors such that some map separates each subset of at most four tags. Independent uniform maps have this property with positive probability by the union bound, since the probability for a single subset is at least \(4!/4^4\). For each map take the preceding comparison digits on types (color, role), pulled back to the actual tags. The definition of \(H\) still uses the actual internal pairs. A map separating the names in a comparison supplies the required digit.

\subsection{Separating unequal tags even with the same label}\label{sec:2-4}

A full label is a primary \(e\in E\) with an extra index, called a clone. Let \(C\) be the set of full labels. The number of clones per primary will exceed \(10+14k\) and can be increased by any prescribed number. Allow any specified finite set of auxiliary data \(D\), including a copy number when needed. The preliminary construction gives a report with entries in \(C\).

Use the cyclic coordinate \eqref{eq:2-1} as one digit. A tag of full label \(a\) fixes its left value to a claimed \(\ell\in L_a\), and checks on the right that its signed complement belongs modulo \(m\) to \(R_a\). This permits every total digit, choosing \(\ell\) suitably.

Each concrete tag has a binary string of length \(l\). There are \(l\) bit digits with constants \(\lambda_a\) per full label, separated cyclically by more than \(2\delta\) and also that far from zero. A zero bit fixes the left summand to zero. A one bit fixes the right summand to \(\lambda_a\) for the tag's full label \(a\). Take radix \(10(\delta+1)(|C|+1)\) and constants \(10(\delta+1)i\), \(1\le i\le |C|\).

For a tuple \(t\) define

\[
 S(t)=\{a\in C:\#\{j:\operatorname{dist}(t_j,\lambda_a)\le\delta\}
                                      \ge2l/9\}.
\]

At most four labels belong to \(S(t)\). For every \(a,j\) use the layer of \S\,\ref{sec:2-3} with internal tags of full label \(a\), and external roles L and R according as bit \(j\) is zero or one. A label passes if it is in \(S(t)\) and all its \(l\) layer tuples belong to their designated sets. The preliminary report \(P^0(t)\) is \((a,a)\) for a unique passing label, \(\bot\) for two or more, and, if none pass, the pair within \(\delta\) in \eqref{eq:2-1} or \(\bot\) if absent.

The fields of a tag are its full label, auxiliary data, cyclic left claim, proposed \(S\), proposed passing subset of \(S\), one failed layer index per proposed nonpassing member of \(S\), and proposed \(P^0\). It also carries a table of \(|C|\) counts in \([0,l]\). We describe the choice of bits and count tables \textbf{before} building the layers. Make \(2^kl^2(l+1)^{|C|}\) distinct copies per assignment of the fields other than the table. There is a choice with the following two properties.

\begin{itemize}
\tightlist
\item
  Each ordered pair of distinct tags has at least \(2l/9\) bit positions with bits \((0,1)\).
\item
  For each assignment of the fields, each pattern assigning a label or blank to each bit digit, and each set of at most \(k\) bit positions, some copy has zeros at the specified positions and has, for each label \(a\), the count of one bits at positions marked \(a\) in that pattern.
\end{itemize}

Here is an explicit choice. Let \(|D|\le 2^h\) with \(h\) minimal, independently of the radix parameter of \S\,\ref{sec:2-3}. Write \(b=|C|\). Fix \(s\ge b,k\) such that the number \(f\) of field assignments is at most \(2^h(l+1)^s\) for every \(l\ge1\). Such an \(s\) is elementary in \(b,\delta,k\), since only the proposed failure indices vary with \(l\), and the fixed factor can be absorbed by increasing \(s\). Take \[
  m'=2^{64(s+1)}(h+1),\quad l=9\cdot64m',\quad
  M'=2^k(l+1)^b,\quad R'=M'l^2.
\] Choose all bits fairly and all tables uniformly, independently. On an ordered pair of distinct tags assign weight 6 to a \((0,1)\) position and 7 to each other position. The expected product is \((27/4)^l\) and a bad pair has product at least \((7^7 6^2)^{64m'}\). The probability of a bad pair is at most \(2^{-m'}\), since \(65\cdot 27^9\le64\cdot4^9 7^7 6^2\) and \((1+1/64)^{64}\ge2\). A single copy meets a request in the second condition with probability at least \(1/M'\), by first revealing its bits. Here the rule assigning a requested table to a pattern and the revealed bits is fixed in advance. In our application it counts the one bits marked with each label. The estimate works for any single such rule. A request fails on all its copies with probability at most \(2^{-l^2}\), using \((1-1/M')^{M'}\le1/2\).

The two contributions to the union bound are each strictly less than \(1/2\), since \[
   2(fR')^2<2^{m'},\qquad
   2f(b+1)^l(l+1)^k<2^{l^2}.
\] For the first use \(l+1\le 2^{64(s+1)+h+10}\), \(R'\le(l+1)^{2s+2}\) and \[
 1+2\big(h+(64(s+1)+h+10)(3s+2)\big)
      < (64(s+1))^2(h+1)\le m'.
\] For the second use \(l+1\le 2^l,\ b+1\le 2^s\) and \(h+3s+2<l\). Thus \(l\) is linear in \(h+1\) with an elementary coefficient. The counting argument, including these bounds, is formalized in \S\,\ref{sec:2-4}'s accompanying Lean theorem \texttt{GSH.\allowbreak{}Count.\allowbreak{}codebook}.

Discard inconsistent fields and tags whose full label belongs to their proposed \(S\) or occurs in their claimed \(P^0\). Use the digit tests \eqref{eq:2-2}. At one bits the left side knows the total digit on agreement and verifies the table counts. At zero bits the right knows the digit, adds its counts to the table and verifies \(S\). For each member of \(S\), the tag is external. The side opposite the fixed zero checks each asserted layer success for a passing member or the indicated failure for a nonpassing one. The right verifies \(P^0\) from these claims and the cyclic total. All the tests are unilateral.

Consequently on every agreement the report is correct. For any requested data and total tuple prescribe the true fields and an actual cyclic decomposition. At most four clones are excluded by \(S\) and two by the report. For specified digits in layers also avoid their internal full labels. Ask for zeros on the bit digits specified directly and those indexing specified layers. The second bit property gives a copy with the correct count table. Every remaining total digit can be split by \eqref{eq:2-2}, with the required left digits fixed. No field identifying the specified positions was needed.

On unequal tags \(u,v\), at any tuple within \(\delta\) of their digitwise sum, the \((0,1)\) positions put the full label of \(v\) in \(S\). If both full labels are \(a\), all its layers pass and every other label fails at any of these positions. If the labels differ, every label fails at any of these positions, and \eqref{eq:2-1} supplies the correct pair. Thus \(P^0\) always gives the ordered pair of full labels on such tuples.

The logarithm of the product of radices here is at most \(C_4(1+\log(2+|D|))^2\) for an elementary \(C_4\) in the fixed parameters. This uses the compressed layers in \S\,\ref{sec:2-3}, with \(l|C|\) layers, and the bound on the number of tags.

\subsection{Combining the digits}\label{sec:2-5}

For Lemma~\ref{thm:2-1} take \(\delta\ge r+3\). Give each requested datum \(c\) distinct copy numbers as part of the auxiliary data. Above the preliminary digits put a digit of radix 5 with fixed left value 1. The signed lower left value has absolute value less than the weight of that digit, since each radix-\(B\) contribution has magnitude at most \(B-1\) in its own units. With \(N\) the product of radices, this gives \(0\le a<N\) and \(|b|<N\). Agreements have ordinary digit sums and realize every total. For disagreements insert the initial error \(\epsilon\) with \(|\epsilon|\le r\) at the bottom. With incoming carry \(z\), the next carry at radix \(B\) is \[
        \left\lfloor(\alpha+\beta+z)/B\right\rfloor
\] for the actual signed digits \(\alpha,\beta\). Its magnitude is at most \(\max(2,|z|)\), since \(|\alpha|,|\beta|\le B-1\). Thus every digit of the ordinary total modulo \(N\) lies within \(\delta\) cyclically of its raw sum. Project \(P^0\) to the primary labels to obtain \(P\).

Delete tags with an empty side. This loses no agreements. If two left summands on distinct tags were at distance at most \(r\), use a right summand of the first tag. At its agreeing total the full report omits the first tag's full label, whereas the other left summand forces that label as the right entry. The same argument exchanges left and right. This proves the uniqueness assertion and Lemma~\ref{thm:2-1}.

Zero and maximum tests will also be useful. On agreement, a digit is zero exactly when the two summands have their respective minima in \eqref{eq:2-2}, since these minima sum to zero. The same holds for maxima. The tag can carry agreement-only auxiliary bits specifying such tests. To certify that a whole tuple is \emph{not} extremal one may ask in the existence proof for a witnessing digit to have fixed left summand. The right side looks for any such witness. On a disagreement none of these auxiliary assertions are trusted.

\subsection{Supplying different data at different stages}\label{sec:2-6}

Suppose there are \(s\) disjoint nonempty primary sets \(E_i\), all fixed in advance. We give the construction in a product of digits first. A \emph{module} consists of reporting digits for one of the sets, some digits with fixed left values, and certain tests below. At the construction of module \(i\) we know \(D_i\), its auxiliary data set, and any desired number of additional copies. The set \(D_i\) may depend on the preceding construction, including all its geometric constants. Its size need only be known at this step. The list of primary sets stays fixed. Each tag belongs to just one module. We prove the same conclusions as in \S\S\,\ref{sec:2-3}--\ref{sec:2-4}, with the following additional features.

\begin{itemize}
\tightlist
\item
  A tag's left digits in the other modules are all zero. We may also add unused digits with specified fixed left values depending on the tag, with right complements. They play no role in the report.
\item
  If the requested number of realizations is \(c\), it suffices to prescribe it before the first module. It can also be multiplied at one stage by making a new copy field in \(D_i\) there.
\item
  The number of realizations lost to the other modules is bounded before any of the \(D_i\) are known.
\end{itemize}

Here and below the \emph{construction order} is also the priority order, with later modules having priority. The \emph{physical order} of their digits is free.

\subsubsection*{Addresses and claims}

Use full labels with at least \(20+15k\) clones per primary. Choose one common cyclic coordinate as in \eqref{eq:2-1} for their union, with tolerance \(s\delta\). Each module has one digit of this common radix. A tag fixes its left value in its own such digit to a claimed \(\ell\) from the corresponding \(L_a\) and uses the signed complement. At the other such digits it fixes left zero. The right checks that the sum of its right digits in these \(s\) places belongs modulo \(m\) to \(R_a\). For the common report take the sum of the canonical total digits there modulo \(m\) and apply the different-label rule of \eqref{eq:2-1} with tolerance \(s\delta\). This report is known on agreement from the right digits and the claim. It gives the correct full pair on a disagreement of different full labels, even with digitwise errors \(\delta\). For a prescribed total and label we can choose a suitable \(\ell\) by \eqref{eq:2-1}.

Use \(c\) copies of each datum in \(D_i\) and work with any one fixed copy. Put \(K=69s+1\). Each tag has an additional index in \([1,K]\). We call this the copy index in the address construction. In module \(j\), after its concrete tags are known, give each a distinct strictly positive address at a new digit. Include zero as a possible address for an absent value. Take the nonzero ordered differences to be distinct and cyclically separated from one another and from zero by more than \(20(\delta+1)\). For \(m'\) names indexed by \(1,\ldots,m'\) take the addresses \[
 (20(\delta+1)+1)\big((2m'^2+1)i+i^2\big),\qquad 0\le i\le m'.
\] Take the radix larger than four times the largest address plus the separation. Equality of two differences implies equality of the linear differences \(i-j\) since the difference of two squares belongs to \([-m'^2,m'^2]\). For \(i\ne j\) the squares then determine \(i+j\), which recovers both indices. The tag uses its address as a fixed left digit. At module \(j\) also reserve one more digit for each \(i<j\) with an address of the same kind identifying the copy index instead of the entire tag. The latter radices are known from the start.

The external vector for module \(i\) consists of the tag-address digits of modules \(j<i\) and the reserved copy digits for \(i\) of modules \(j>i\). Its domain \(\Lambda_i\) is thus known when constructing \(i\). At \(i\) a tag belonging to \(i\) is called active and its external left vector is zero. Any other tag is passive, with a fixed shift \(q\) supported at one coordinate. Two passive identifiers are different if the tags are of different modules, or different earlier tags, or later tags in one module with different copy indices. The nonzero ordered differences of different identifiers are distinct and separated as before, since a difference supported in two coordinates determines the two addresses with their signs.

In module \(i\) use the preliminary product of \S\,\ref{sec:2-4}. In addition to \(D_i\), the preliminary auxiliary fields are the copy index, the common left claim, a claim for the external vector, and claims for the common and all module reports. These latter reports take values in the already fixed full-label alphabets with \(\bot\). \textbf{Only the preliminary report in this module and the common report are required to omit the tag's full label.} For its own module report this follows from the preliminary omission and the filter to be defined. The other module labels are disjoint.

\subsubsection*{Filtering a preliminary report}

Fix \(i\). For \(\lambda\in\Lambda_i\) and a full label \(a\) of \(i\) put \[
 C_{\lambda,a}=\{v:\ v\text{ active of label }a,\
             \operatorname{dist}(\lambda,\text{external claim of }v)\le\delta\}.
\]

There will be further digits in this module called filter digits. A digit can be designated for several classes \((\lambda,a)\). It must have fixed left zero on all active tags with claim within \(\delta\) of \(\lambda\) and full label different from \(a\). Each digit has variable left on at most 14 full labels. All passive tags use zero left throughout the module's preliminary and filter digits.

Let \(\pi_{\lambda,a}\) project to the designated filter digits. Let \(T_{\lambda,a}\) denote the projection of the union of raw digitwise sums on unequal active tags \(u,w\) with \(w\in C_{\lambda,a}\). The same two tags must work in the whole projection. Let \(Y\) consist of zero and all provisional left vectors of active tags in the filter digits. All sets in these definitions use provisional pairs, before any further restrictions. Write \(\mathcal N_\eta\) for the closed \(\eta\)-neighborhood in the indicated cyclic product.

At a total \(t\) use its actual external vector \(\lambda\). Keep the preliminary report \((b,a)\) as module report \(P_i\) exactly when \[
                  \pi_{\lambda,a}t\in\mathcal N_\delta(T_{\lambda,a}).
                  \tag{2.4}\label{eq:2-4}
\] In all other cases \(P_i=\bot\). The active right verifies its external claim from its external digits. On agreement the preliminary report is known. Its target, if present, differs from the tag's full label. Hence \eqref{eq:2-4} uses only digits with fixed left zero, and the right verifies the exact module report. A passive right knows the total in all the module's preliminary and filter digits on agreement and obtains its external vector by adding the fixed shift to its own external digits. So it too verifies the module report.

We construct the digits for the following two additional properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(v\) active with external claim farther than \(\delta\) from \(\lambda\), the projection of any sum with left zero and right from \(v\) is at distance \(>2\delta\) from \(T_{\lambda,a}\).
\item
  At a fixed filter vector \(z\), there are fewer than 70 pairwise more than \(2\delta\) apart external vectors \(\lambda\) for which some \(a\) satisfies \[
         \pi_{\lambda,a}z\in
         \mathcal N_{2\delta}\big(T_{\lambda,a}-\pi_{\lambda,a}Y\big).
         \tag{2.5}\label{eq:2-5}
  \] As \(0\in Y\), the same bound covers mixtures of tests with and without a subtracted vector.
\end{enumerate}

For property 1 fix an opposing pair \(u,w\) from the definition of \(T_{\lambda,a}\). If \(u\ne v\), the three names are distinct. Use left zero at \(u\), right zero at \(v\), right \(h\) at \(w\), in radix \(7h\) as in \eqref{eq:2-3}. If \(u=v\), use \eqref{eq:2-3} on \(v\) and right zero at \(w\). The sets being compared are then in \(U,V\). In both cases use fixed left zero on all remaining names. These choices satisfy the designation condition.

For property 2 suppose 70 separated vectors have proposed triples \(u_j,w_j,k_j\), where \(u_j\ne w_j\), the target \(w_j\) is in the corresponding class and \(k_j\) supplies the subtracted left vector. We allow an absent \(k_j\) supplying zero. The 70 targets are distinct. Join targets if one occurs in the other's triple as source or subtractor. In every induced subgraph there are at most twice as many edges as vertices. Successively take a vertex of degree at most four and remove it and its neighbors. There are at least 14 independent targets.

Take the least odd \(h'>100(\delta+1)\) and use radix \(B=7h'\) with \[
 X=h'\{0,1,3\},\qquad Y'=h'\{0,2,3\}+[0,h').
\] The sum is the full ordinary digit range, whereas \(Y'-X\) misses a cyclic block of \(h'\) consecutive positions (the block of index 5). Also \(Y'\subseteq Y'-X\). The pair \(X+x,Y'-x\) still has all entries in \((-B,B)\) for \(-3h'\le x\le4h'-1\), a complete residue system. For each selected target use one independently translated pair and give all other tags left zero. In a selected triple the source has left zero. If the subtractor is that target, the possible differences have the hole translated by \(-2x\). Otherwise they have a hole translated by \(-x\), since the subtractor has left zero. Each hole can start anywhere because \(B\) is odd. After allowing error \(2\delta\), each hole still contains \(h'-4\delta\) consecutive positions. Choose 14 translations so these smaller holes cover the digit, possible since \(14(h'-4\delta)\ge7h'\). This digit can be designated for all 14 respective classes since their \(\delta\)-neighborhoods of external claims are disjoint. Thus the triples cannot witness \eqref{eq:2-5} simultaneously.

We include a digit for every required prescription in these two proofs, designating it for all classes where it has the required fixed-zero property. The set of names and the vectors serving as possible external claims are already finite. No bound on their size is needed.

\subsubsection*{Passive rejection}

For a passive right at module \(i\), denote by \(\lambda_0\) the external vector on agreement computed there, \(q\) its own fixed left shift, and \(z\) the filter vector supplied by its right digits. Reject under either of the following conditions.

\begin{itemize}
\tightlist
\item
  For some \(\lambda\) within \(\delta\) of \(\lambda_0-q\), \eqref{eq:2-5} holds for some \(a\).
\item
  For a possible passive shift \(q'\ne q\) and some \(\lambda\) within \(\delta\) of \(\lambda_0+q'-q\), \eqref{eq:2-5} with \(T_{\lambda,a}\) alone holds for some \(a\).
\end{itemize}

At a desired total \(\lambda_0,z\) are fixed. Choose one otherwise valid candidate per copy index. The candidates have distinct \(q\). In either test a rejection uses a \(\lambda\) within \(\delta\) of \(\lambda_0+q'-q\), where \(q'=0\) in the first test. The ordered nonzero differences for distinct candidates are separated by more than \(20(\delta+1)\) even with different choices of \(q'\). Hence 70 rejections, of either kind combined, give 70 vectors farther than \(2\delta\) apart satisfying \eqref{eq:2-5}. This contradicts property 2. At most \(69(s-1)\) candidates are thus excluded in all by the foreign modules. At least one remains for each of the \(c\) copies of the datum. The estimate holds after arbitrary choices of the individual candidates.

\subsubsection*{Verification}

For an agreement prescribe the actual reports, external claim and a valid common complement. The active requirements have been proved realizable for each copy index. Each of \(k\) specified digits excludes at most 14 full labels if it is a filter digit, or costs at most one clone exclusion and a zero bit if it is a layer digit. Bit digits cost one zero bit. The preliminary set \(S\) and the preliminary and common reports cost at most eight further exclusions. Our choice of clones suffices. The passive rejection bound applies after these choices.

Use as final full report the last nonbottom module report, or the common report if they are all bottom. Consider distinct tags. With both active at \(i\) the preliminary report gives the true full pair. Their actual external vector is within \(\delta\) of the right claim because the left vector there is zero. Thus \eqref{eq:2-4} holds. In every later module both tags are passive with distinct identifiers. A nonbottom report there would violate the second passive rejection, since its actual filter vector is within \(\delta\) of the right vector. Therefore the active report wins.

With tags in different modules examine any one module. With active left and passive right, the actual external vector is within \(\delta\) of \(\lambda_0-q\) and the filter vector within \(\delta\) of \(z+Y\). A nonbottom report contradicts the first passive rejection. With passive left and active right the external vector is farther than \(\delta\) from the right claim due to the nonzero shift, and property 1 prevents \eqref{eq:2-4}. With both passive their identifiers differ and the second passive rejection applies. Thus only the common report is used. It is correct since the labels of different modules are disjoint. Agreement still excludes the tag's full label from the final full report. This also proves uniqueness in the presence of all stages by the argument of \S\,\ref{sec:2-5}.

The only requests involving a still unbuilt module concern its reserved copy digit, the fixed report alphabet or the passive tests. None concerns the sizes of its future data.

\subsection{An optional phase chosen at realization}\label{sec:2-7}

We can require a prescribed residue of the active left value in units of the bottom weight of its module, modulo any \(1\le b\le B_*\) fixed only in the existence argument. The bound \(B_*\) is supplied when constructing that module. Insert an unused bottom digit with radix \(A=2(B_*!)\) in this module. Add to the active data a field \(\sigma\in[0,B_*)\) and use fixed left value \(\sigma\) with signed right complement at that digit. A foreign tag may have any prescribed fixed left value in the range of the digit. On an active tag the left value in module units has the form \[
                              \sigma+A a'                         \tag{2.6}\label{eq:2-6}
\] with integer \(a'\). All \(1\le b\le B_*\) divide \(A\). Choose \(\sigma\) to be the desired residue, then apply the construction with that datum for every copy index. The passive exclusions of \S\,\ref{sec:2-6} leave at least \(c\) successes for this prescribed phase. This works also in the preliminary version of \S\,\ref{sec:2-4} without foreign modules.

For any given module its displacements can also lie in ordered disjoint bands, indexed by an extra datum of bounded range. Put an unused high digit with fixed left value \(J+3j\) for band \(j\ge0\) in that module, and fixed zero for other modules. Its weight can first be increased by padding with fixed left zero. Taking \(J\ge2\) or larger as needed places the whole interval of displacements above any prescribed lower bound. The unused bottom digit precedes these band digits.

\subsection{A staged integer order and its projections}\label{sec:2-8}

Here is the physical layout used for local word tests. The notation \(A_h,P_h\) in this section denotes families of tags, disjoint from the report symbol \(P\). Fix \(n\ge1\) and a tolerance \(r\) on integer sums. Use one module \(A\) containing the families \(A_h\) and separate modules \(P_h\), \(1\le h\le n\). Additional modules, placed physically above these, are allowed. The construction order is subject only to \S\,\ref{sec:2-6}. In particular an additional module can be constructed first if its requested data are already specified. Fix the full primary alphabets, copy budgets and \(k\) before constructing the modules.

Below \(A\) start with a radix greater than \(100(n+r+10)\) with zero left. Other unused digits (called guard digits below) can be inserted between this radix and \(A\). In the basic construction these positions are absent. Give \(A\) its high positive bias so its own signed total plus the lower left contribution belongs to \([0,W_A)\). Use \(L_0\), the order through \(A\) after padding, larger than \(100(W_A+n+r+10)\).

For \(i=1,\ldots,n\), after \(L_{i-1}\) is fixed choose \[
                       T_i=k_i L_{i-1}
\] above all current lower bounds, with \(k_i\) divisible by \(B_* !\) for the phase bound \(B_*\) of \(P_i\). This just inserts a digit of radix \(k_i\) with zero left. At weight \(T_i\) put an unused digit with fixed left 1 for \(A_i\) and zero for all other tags, including those of \(P_i\). Put module \(P_i\) next. The displacement of \(A_i\) is \(T_i+\alpha\), \(0\le\alpha<W_A\), and that of \(P_i\) a multiple of \(T_i\) plus a possible guard contribution \(\alpha_0\) of absolute value less than \(W_A\). Keep this latter contribution fixed for the family under consideration in a phase request. For every \(1\le b\le B_*\) the integer left value of a \(P_i\) tag is therefore congruent to \(\alpha_0\) modulo \(b\). A common residue is all that is required of this part of the displacement. Section~\ref{sec:11-3} obtains the required freedom on the physical line using a further remainder.

Use \(W_i\) bounding all displacements of \(A_h,P_h\) for \(h\le i\) and \(L_i\) the order through \(P_i\) after padding to greater than \(100(W_i+n+r+10)\). It is an ordinary multiple of \(T_i\). We can take the \(W_i\) increasing and require that the \(P_i\) displacements lie beyond any prescribed previous observations. A later physical module has displacement in multiples of \(L_n\) plus its contribution in the guard digits. End with arbitrary ordinary padding, with fixed left zero, to total order \(N\). Take \(N\) much larger than all actual left displacements and all margins needed for previous observations. For a late module the top bias can be set after \(L_n\) is known even if its reporting digits were built first.

The \textbf{canonical expansion} of \(t\in[0,N)\) is obtained by division at every stated weight. Its projections through the stages are \[
              v_i(t)=[t]_{L_i},\qquad 0\le i\le n.               \tag{2.7}\label{eq:2-7}
\] We use the same projections for all integers, since each \(L_i\) divides \(N\).

The optional guard positions may use any pairs \eqref{eq:2-2} declared before the dependent modules are constructed. With a fixed left, fixed right, or a value certified as auxiliary data, the opposite side can inspect the total. For arbitrary such pairs, a zero total is equivalent to both summands being minimal. A selectable arbitrary digit in a variable guard is only promised if its left value is included in the data. All late auxiliary tests in a guard must have a separate availability proof. The argument here covers the basic arithmetic, with an arbitrary decomposition of the guard totals prescribed before choosing the active candidate whenever the guard data are included.

\subsubsection*{Carry estimate}

Choose the digit tolerance \(\delta\) in \S\S\,\ref{sec:2-3}--\ref{sec:2-7} at least \(100(n+r+10)\). Then every digit of \([a+b+\epsilon]_N\) with \(|\epsilon|\le r\) is within \(\delta\) of its raw signed sum. This follows directly from \S\,\ref{sec:2-5}. With up to six signed expansions and coefficients \(\pm1\), an incoming error \(e\) produces a carry of magnitude at most \(\max(6,|e|)\), by division by the digit radix. The number of \emph{initial} errors \(\epsilon\) to be tried when reconstructing a word observation is \(2r+1\), independent of the number of digits.

For the separate use in \S\,\ref{sec:10-2}, consider also \textbf{one} prefix of ordinary order \(M\) from which the last value is omitted, so the next weight is \(M-1\). Require a nonmaximal digit somewhere in this prefix on agreement, as detailed in \S\,\ref{sec:10-4}. In a congruence as above with error of magnitude \(\le r\) and \(M>100(r+10)\) write \[
                   x+e=t'+w(M-1),\qquad 0\le t'<M-1
\] at the split. The absolute value of the signed combination \(x\) below the split is at most \(6(M-1)\). Hence \(|w|\le 8\). Compare the upper part with incoming carry \(w\) and the low part at its ordinary order \(M\) with error \(e+w\), since \(x+e+w=t'+wM\). The same digit bound follows. The angular calculation itself uses no omitted values.

The upper reporting padding does not restrict a diagonal. Enforce \(|b|<N\) by an additional right test. This loses no intended agreement since \(b=t-a\). The uniqueness argument of \S\,\ref{sec:2-5} applies to the resulting integers.

\subsubsection*{Common positions as a displacement varies}

On an \(A_h\) or \(P_h\) agreement all nonzero left contributions occur by stage \(h\). The right knows \[
                             v_i(t)-a,\qquad i\ge h,               \tag{2.8}\label{eq:2-8}
\] as its own signed value through that prefix.

As the argument increases by one, each \(v_i\) increases by one or resets to zero. A reset at an upper order forces one at every lower order by divisibility. Successive runs of \(v_i\) have length exactly \(L_i\).

Let \(t\) be fixed and \(\ell\) run over intended left values of one target family at stage \(j\). Its right witnesses give \(b=t-\ell\). For a putative left family at stage \(h\) let \(a\) vary over its stated band. For fixed \(\epsilon\in[-r,r]\) consider \[
                       v_i(t-\ell+a+\epsilon)-a,\quad i\ge h.     \tag{2.9}\label{eq:2-9}
\] For \(i\ge m=\max(j,h)\) the argument ranges over diameter at most \(W_j+W_h<L_m/2\). There is at most one common breakpoint, namely a reset of \(v_m\). On each part \eqref{eq:2-9} has the form \(\theta_i-\ell\), with constants common to that part. In coordinates relative to the \emph{origin} of the intended cuts the positions are constant after adding \(\ell\).

When \(h<j\) and \(h\le i<j\), we have \(L_i\mid T_j\). Thus in computing \(v_i\) replace \(\ell\) by \(\ell_0=\ell-T_j\) for an \(A_j\) target, or by its fixed guard contribution for a \(P_j\) target. The remaining input range has diameter at most \(W_h+2W_A<L_h/2\) with the chosen margins. Splitting at a possible reset of \(v_h\) gives \(\theta'_i-\ell_0\) for \eqref{eq:2-9} on \(h\le i<j\). Thus these positions are again constant relative to the origin in the \(A_j\) case, and constant relative to the \emph{cut} in the \(P_j\) case. This yields at most \(4(2r+1)\) sets of simultaneous formulas. No name for such a set is carried in a tag.

With a late target replace \(\ell\) by its lower guard contribution throughout, using the initial reduction modulo \(L_n\). There are at most two parts for each \(\epsilon\). If this lower contribution varies within a fixed residue class modulo a prescribed \(b\), the relative positions on a part vary by multiples of \(b\). This observation allows later use on a periodic word.

The application in \S\,\ref{sec:4-5} works directly in letters. Its substitutions are \(L_i\mapsto\widehat L_i=DL_i\), \(T_i\mapsto\widehat T_i=DT_i\), \(t\mapsto\xi=Dt+r_p\), and \(a,b\mapsto X=Da+\alpha,\ Y=Db+\beta\). Here \(D\) denotes a physical scale. A fixed offset in a \(P_j\) band is absorbed in the reference point, and the same divisibility calculation applies. The number of simultaneous choices of formulas is then at most \(4|\mathcal E|\), with \(\mathcal E\) the set of physical errors. Even with the additional positions in \S\,\ref{ch:7}, this gives \(4\cdot603\) independently of the scale.

\subsubsection*{Size in repeated applications}

The construction uses only finite choices at each stage. In particular, a stage can include the full spelling of a word whose length bound was chosen before it. There will be no requirement on the rate of growth of these lengths.

\sourceNote{\textbf{Lean references.} Cyclic separation\firstsource{015}, layers\firstsource{016}, binary codes\firstsource{017}, signed reporting\firstsource{018}, passive exclusions\firstsource{019}, staged reporting\firstsource{020} and simultaneous projections\firstsource{021}.}

\section{Marking positions and certifying repeated blocks}\label{ch:3}

The constructions below make local choices on the word. We need two different bounds for such a choice. Its \textbf{window} tells us how many letters a factor must see to verify a mark. Its \textbf{domination distance} tells us how long a gap must be before we can infer periodicity. Only the window must be linear in the prescribed spacing. In particular, Section~\ref{ch:17} can fix its arithmetic before choosing the final spacing.

Positions are cuts, with letter \(w(i)\) between cuts \(i\) and \(i+1\). Write \(w[i,j)\) for the letters between cuts \(i\) and \(j\). We first work on \(w:\mathbb Z\to\Sigma\). A forward rule of width \(R\) at \(x\) uses \(w[x,x+R)\), and a past rule uses \(w[x-R,x)\). On a finite word one may choose any extension when the entire required window is present. Near an end the application must specify the extension or restrict the test to full windows.

\subsection{Markers detecting true periods}\label{sec:3-1}

We use the following form of the Fine--Wilf theorem. Suppose two doubly infinite strings of periods \(p,q>0\) agree on \(p+q-\gcd(p,q)\) successive letters. Then the strings are equal and have period \(\gcd(p,q)\).

To see this, put \(h=\gcd(p,q)\) and assume \(p\le q\). In the first string, equality along \(x\mapsto x+q\) holds at \(p-h\) successive residues modulo \(p\), by comparison with the second string. This permutation has one cycle per residue modulo \(h\). The \(h\) omitted sources remove one edge from each cycle, leaving it connected as an undirected graph. Hence the first string has period \(h\). It now also has period \(q\), and agreement on a full period of the second suffices. A finite interval of length at least \(p\) with period \(p\) determines its doubly infinite \(p\)-periodic extension uniquely.

A useful consequence concerns two distinct cuts \(x<y\) in the closed interval of agreement. If \(x\) and \(y\) have the same phase in both strings, then \(y-x\) is a positive common multiple of \(p\) and \(q\). It is at least \(pq/h\ge p+q-h\), so the extensions are equal.

\begin{lemma}\label{thm:3-1}
Let \(\Sigma\) be finite and nonempty, and let \(g\ge2\). A key is a block of \(20g\) letters. It is \textbf{eligible} if it has no period \(<g\). It is \textbf{preferred} if it is eligible and its first \(20g-1\) letters have a period \(<g\).

There is a selection of eligible key starts, of spacing at least \(g\), containing every preferred start. Every eligible start lies at distance at most \[
                     L_\Sigma(g)=g\,|\Sigma|^{20g}                    \tag{3.1}\label{eq:3-1}
\] from a selected start. It gives a forward rule of width \(61g\) by marking \(f\) when the key at \(f+40g\) is selected. It gives a past rule of the same width by marking \(f\) when the key at \(f-60g\) is selected. Both rules read keys in the original order of the letters.
\end{lemma}

\emph{Proof.} Two eligible starts at distance strictly between \(0\) and \(g\) have different keys, since otherwise their separation would be a period. Two preferred starts cannot be that close. Their periodic prefixes would overlap in more than \(2g\) letters, so their extensions would agree. The later prefix includes the final letter of the earlier key, contradicting eligibility of that key.

Give all preferred keys rank zero. Rank the remaining eligible words distinctly from \(1\) through at most \(|\Sigma|^{20g}\). Select an eligible start if it has strictly smaller rank than every other eligible start at distance \(<g\). There are no ties between such neighbors. The selected starts have the required spacing, and all preferred starts are selected. From an unselected eligible start one can move less than \(g\) to a strictly smaller rank. This descent proves \eqref{eq:3-1}.

As Figure~\ref{fig:markers} shows, at a key start \(x\) it suffices to see \([x-g,x+21g)\). In the forward rule this interval is \([f+39g,f+61g)\), and in the past rule it is \([f-61g,f-39g)\). In particular two translated copies of the relevant window give the same decision.\qed

Write \(L(g)\) for \eqref{eq:3-1} on the alphabet currently in use, including any decoration. One may replace \(|\Sigma|\) by the length of any exhaustive list. In a finite word with tests restricted to full windows, the descent works for eligible starts with margins \(L(g)+100g\) at both ends.

For clarity, suppose \(l\le u\). If there is no forward mark at any integer cut in \[
             [l-L(g)-60g,\ u+L(g)-60g],
\] then \(w[l-20g,u)\) lies on a single periodic string of period \(<g\). Indeed each key ending at a cut in \([l,u]\) must have such a period, by descent. Consecutive keys overlap on \(20g-1\) letters, so their periodic extensions coincide. The analogous assertion for past marks has \(+40g\) in place of \(-60g\). Thus for either rule, trimming \(L(g)+200g\) from each end of an interval with no marks leaves a periodic interior, if any. This looser bound also works when only full windows are tested on a finite word.

On a periodic line the marker sets inherit every period, by locality. If the least period is \(<g\), no key is eligible. Conversely, if no mark occurs, arbitrarily long intervals lie on strings of period \(<g\) by the preceding argument. An interval longer than the period of the line plus \(g\) identifies its extension by Fine--Wilf. Thus the rule selects some cuts precisely when the least period is at least \(g\).

\begin{figure}[htbp]
\centering
\resizebox{.84\linewidth}{!}{\markers}
\caption{To decide whether to select the key beginning at $x$, it suffices to observe $[x-g,x+21g)$. Both windows contain this interval. The forward and past tests mark different cuts using the same key.}\label{fig:markers}
\end{figure}

\subsection{Two ways of using long gaps}\label{sec:3-2}

For the local trials of Section~\ref{ch:4} choose \(R_i>100(L(d_i)+1000d_i)\) after fixing \(d_i\). Trimming \(R_i\) from either end of a sufficiently long interval with no forward marks at spacing \(d_i\) leaves a word of period \(q<d_i\). Conversely a forward mark is impossible wherever its key is contained in such a periodic interval.

A certificate for a collar at a cut \(c\) consists of a nonempty word of length \(q<d_i\), read cyclically starting at \(c\). It prescribes both \([c-\Gamma_i,c)\) and \([c,c+\Gamma_i)\), with \(\Gamma_i>100R_i\). Cuts of the same phase in a periodic interval admit the same certificate whenever both collars fit. This finite data is chosen only after \(d_i\) is fixed. One can check the two halves literally on the two sides of a join. Section~\ref{ch:4} also uses a conditional test on the left. It asks for a conclusion for \textbf{every} completion with the prescribed right collar. At an intended periodic trial the actual suffix supplies that collar, so the conclusion holds for every left prefix passing this test.

At the final spacing \(g\) a different fact matters. Suppose a line follows a string of period \(<g\) throughout \([t+1-20g,t)\) and differs from it at letter \(t\). Then the key starting at \(t+1-20g\) is preferred. Any short period of the whole key would extend the same prefix through the failing letter by Fine--Wilf. Consequently the forward rule marks exactly the required cut \(t+1-60g\), and the past rule marks \(t+1+40g\). This argument costs only the linear window, irrespective of \(L(g)\). It applies to a decorated line too, including a break caused by the first nonempty decoration after a plain periodic interval. The much larger bound \(L(g)\) at the final spacing is reserved for bounding factor lengths.

\sourceNote{\emph{Lean references.} For the overlap, descent and break point see \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Period.\allowbreak{}fine\_wilf}\firstsource{022}, \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Keys.\allowbreak{}Ranks.\allowbreak{}domination}\firstsource{023} and \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Keys.\allowbreak{}Ranks.\allowbreak{}break\_marker}\firstsource{024}. The long-gap and collar arguments are \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Keys.\allowbreak{}Ranks.\allowbreak{}no\_future}\leansource{024} and \texttt{GSH.\allowbreak{}Late.\allowbreak{}inherited}\firstsource{025}.}

\section{Recovering local data at a movable cut}\label{ch:4}

Let \(T:\Sigma^*\to M\) be a morphism to a finite monoid. Let \(V\) be a finite additive abelian group with a right action of \(M\) by endomorphisms. Write \(g[x,y)=T(w[x,y))\) and \(\tau=|M|!\). For \(z\in M\), \(z^a=z^b\) whenever \(a,b\ge\tau\) and \(a\equiv b\bmod\tau\). Among the first \(|M|+1\) powers starting with \(z^0\) there are two equal terms and the resulting period divides \(\tau\).

We describe a computation at an origin \(p\) on a doubly infinite word. It selects an instruction in a finite nonempty alphabet \(\mathcal C\) and a correction to be evaluated at a later point \(m\). A cut between \(p\) and \(m\) will be chosen to verify the computation. The left and right tests at the cut have arithmetic tags from Section~\ref{ch:2}, each carrying a primary label. When their tags differ we want a particular instruction, obtained by combining the two primaries. If the left supplies \(x\in V\) and the right supplies \(y\in V\), the correction

\[
                        y-xg[p,m)                                      \tag{4.1}\label{eq:4-1}
\]

would then deliver the specified value \(y\) from \(x\). Neither arm by itself knows the entire interval. When the tags agree, the actual instruction can differ from the requested one. Here the right test will check every possible reconstruction from an admissible matching left prefix. We shall find cuts where each extra possibility delivers the requested action directly.

We will construct a tuple of \(n+1\) letters in \[
                 \mathcal A=M\times\{0,1\},
 \qquad D_{\mathrm{loc}}=vz,\quad v\in\mathcal A^n,\quad z\in\mathcal A .
\] Let \(\Pi\) take the product of the monoid components. We have \(\Pi(vz)=g[p,m)\). Only the last letter \(z\) uses \(m\). The raw instruction and a function \(\mathcal A\to V\) for its correction use \(v\), a scalar at \(p\), and bounded further tests specified below. This lets the value at an eventual target be evaluated after the local instruction is fixed. We use unrelated letters \(z_i\in\{0,1\}\) below for individual bits.

For a continuation with product \(a\), replace the monoid component of \(z\) by its product on the right with \(a\), retaining the bit. The test of \eqref{eq:4-1} will work for \textbf{all} such continuations. The constructions in this section assume literal agreement of the two tested pieces with the joined word on the observation intervals. Each application must justify that assumption.

Two different estimates make this possible. On \textbf{disagreement} the right must allow many possible origins. Section~\ref{sec:4-5} bounds the number of product suffixes it has to report, independently of \(n\). On \textbf{agreement} the same tag constrains a replay much more tightly. By recording both a mark and a bit indicating which side of the reference it came from, we make at most four entries of the \emph{prefix} \(v\) change, even when the error in the successive mark positions persists. We start with the table that exploits this restriction.

\subsection{A table for the erroneous reconstructions}\label{sec:4-1}

The following finite probabilistic lemma allows a \emph{single} choice of trial to handle every extra tuple tested on that trial. The first place of change can be prescribed much more tightly than the last one.

For \(S\subseteq[1,n]\) let \(k_S(j)\) be the least element at least \(j\), or \(\infty\) if none. For \(v\in\mathcal A^n\) let \(B(v,j,k)\) be the words different from \(v\) whose first difference is at \(j\) or \(j+1\), and whose changes lie in \[
                  \{j,j+1,k+1,k+2\}\cap[1,n].
\] Ignore positions involving \(\infty\).

\begin{lemma}\label{thm:4-1}
Given a finite nonempty \(\mathcal C\) and a constant \(c_0\) there is a sufficiently large \(n\) and a pair of tables \[
\lambda:\mathcal A^n\to\mathcal C,\qquad
b:\mathcal A^n\to V^{\mathcal A}
\] with this property. For every \(v,S,x,y,C\), with \(x,y\in V\) and \(C\in\mathcal C\), and at most \(c_0\) forbidden trial indices, there exists an allowed \(1\le j\le n-4\) such that \[
        \lambda(v')=C,\qquad b(v')(t)=y-x\Pi(v't)
        \quad(v'\in B(v,j,k_S(j)),\ t\in\mathcal A).             \tag{4.2}\label{eq:4-2}
\]
\end{lemma}

\emph{Proof.} We first reduce the number of centers to a polynomial. Give each pair \((i,a)\) of a position and a letter a weight \(w(i,a)\) in \([0,H)\) such that sums of at most eight weights with different supports are distinct. One can take \[
                        H=2(1+n|\mathcal A|)^{16}+1 .
\] Indeed choose the weights independently and uniformly. Among two lists with different supports there is a name present in just one. Conditioning on every other weight, equality specifies at most one value for its weight. There are at most \((1+n|\mathcal A|)^{16}\) ordered pairs of lists of lengths at most eight.

Use the center \(z(v)=\sum_i w(i,v_i)\). For a trial \(j\) and a possible \(k\ge j\), including \(\infty\), form the set \[
 E(j,k)=\{z(v')-z(v):v\in\mathcal A^n,\ v'\in B(v,j,k)\}.
\] It has size at most \(D_0=(1+|\mathcal A|)^8\) since only four letter pairs can contribute. If \(j+1<j'\), no \(E(j,k)\) meets any \(E(j',k')\). Indeed, equating the differences would equate two sums with at most eight terms each. At the first changed position in the earlier trial, the new letter on one side is absent on the other.

Independently color the integer addresses in \([-4H,(n+4)H]\) uniformly with colors \((C,x,y)\in\mathcal C\times V^2\). For the color of \(z(v)\) set \[
                   \lambda(v)=C,\qquad b(v)(t)=y-x\Pi(vt).
\] For a fixed integer center \(z\in[0,nH]\) and desired color write \(G(j,k)\) for the event that \(z+E(j,k)\) has that color throughout. Its probability is at least \(1/M_*\), where \(M_*=(|\mathcal C||V|^2)^{D_0}\). For trial indices spaced by at least two the \textbf{families} of events at the respective trials are independent. The events for different \(k\) at one fixed trial may be dependent.

Put \(n=2(c_0+1)u^2+4\). Split the first \(n-4\) positions into \(c_0+1\) intervals of \(u\) blocks each, of length \(2u\) per block. Call a block with start \(a\) successful if for every \(k\ge a\) up to \(n\) or \(\infty\), some trial in \[
                      a,\ a+2,\ \ldots,\ a+2(u-1)
\] has \(j\le k\) and satisfies \(G(j,k)\). We show that this has probability bounded below by a positive constant independent of \(u\) for \(u\) large.

Choose \(t\) so large that \(2\sum_{r\ge t}2^{-\lfloor r/M_*\rfloor}<1/4\). Take \(u>t\). Use the first trial alone for the first \(2t\) values of \(k\) by requiring all those events \(G(a,k)\). The probability of this simultaneous requirement is at least \(M_*^{-2t}\), by the bound on the union of its address sets. For all remaining \(k\) use only the other trials. For \(k=a+2r\) or \(a+2r+1\) within the block, \(r\ge t\), we have \(r\) independent trials and failure probability at most \[
                      (1-1/M_*)^r\le2^{-\lfloor r/M_*\rfloor}.
\] For all \(k\) beyond the block use all \(u-1\) remaining trials. The total additional failure probability is at most \((n+1)2^{-\lfloor(u-1)/M_*\rfloor}<1/4\) for \(u\) sufficiently large. These two bounds use a union bound. These events are independent of the first trial's requirements. Thus the success probability is at least \(M_*^{-2t}/2\).

Different blocks are independent because their possible first changes are disjoint. The probability of some center, color and interval with no successful block is at most \[
 (nH+1)|\mathcal C||V|^2(c_0+1)(1-M_*^{-2t}/2)^u .
\] This tends to zero since the prefactor is polynomial in \(u\). Fix a successful coloring.

For the given forbidden indices choose a whole interval avoiding them. Take one successful block in it and put \(k=k_S(a)\). Any supplied \(j\) for this \(k\) has \(a\le j\le k\), hence \(k_S(j)=k\). The prescribed color on the whole translated difference set gives \eqref{eq:4-2}.\qed

In particular, to avoid any list of \(c\) exceptions \(v'\ne v\), it suffices to forbid \(2c\) indices, namely their first differences and the immediately preceding indices.

\subsection{Input from the scalar calculation}\label{sec:4-2}

We give the calculation in physical units, one unit per letter. This accommodates both the unit scale in Sections~\ref{ch:5}--\ref{ch:6} and the additional positions in Section~\ref{ch:7}. Put \[
         P_0=DN,\qquad \xi=Dt+r_p,\qquad
         0\le t<N,\quad 0\le r_p<D .
\] Thus \(\xi\) is a scalar at the origin \(p\). The cut \(c\) has displacement \(X=c-p=Da+\alpha\), with \(0\le\alpha<D\). The left knows \(X\). The right has a signed summand \(Y=Db+\beta\). In the unit case \(D=1\) and \(r_p=\alpha=\beta=0\). The left and right tags, with the respective summands, must pass their own arithmetic tests.

\begin{itemize}
\tightlist
\item
  On a matching pair the sum \(X+Y=\xi\) is exact, and the tag determines the report at this scalar. For a fixed right witness the relative caps of \S\,\ref{sec:4-3} from the trial level on are the same for all admissible left summands with that tag.
\item
  For distinct tags one needs the congruence \[
                \xi=[X+Y+e]_{P_0},\qquad e\in\mathcal E .             \tag{4.3}\label{eq:4-3}
  \] The arithmetic must then report the two actual primaries. The unit construction uses \(\mathcal E=[-10,10]\cap\mathbb Z\). Section~\ref{ch:7} uses \(e=Dj+\epsilon\) with \(|j|\le1\), \(|\epsilon|\le100\). Thus \(|\mathcal E|\le603\) independently of \(D\).
\item
  After choosing the primary and allowed auxiliary data for an intended band of cuts, one can realize matching tags with these data at the true scalar. In applications the last condition can include further requirements, such as a phase or several distinct copies.
\end{itemize}

There are \(n\) levels and two ordinary families \(A_h,P_h\) per level. Only \(h\le n-4\) is needed for choosing an \(A_h\) trial. Put \(\widehat T_i=DT_i\) and \(\widehat L_i=DL_i\) for the physical versions of the weights and orders of \S\,\ref{sec:2-8}. We use an initial range \(w_A\ge1\), increasing widths \(w_i\), and \[
     \widehat L_{i-1}\mid\widehat T_i,\qquad
     \widehat T_i\mid\widehat L_i,\qquad
     \widehat L_n\mid P_0 .
\] The bands have the following form. \[
\begin{array}{rl}
 A_h:&\widehat T_h\le X<\widehat T_h+w_A,\\
 P_h:&100\Gamma_h<X-o,\quad X<w_h,\quad \widehat T_h\mid X-o,
       \qquad 0\le o\le\Gamma_h.
\end{array}
\] Here \(o\) is a common offset for the \(P_h\) choices under consideration. In the unit case it is zero. In \S\,\ref{sec:11-3} it includes both the guard contribution and a physical remainder. Use \(o=0\) for \(A_h\). At \(A_h\) different choices of the physical remainder are allowed throughout the band.

We take the optional left guard contribution \(\alpha_0\) of \S\,\ref{sec:2-8} nonnegative. If the guard below the modules has order \(Q\) and a signed left contribution \(a_0\) with \(|a_0|<Q\), put a digit of radix three at weight \(Q\) with fixed left digit one and the corresponding signed right complement. The new left contribution is \(Q+a_0\in[0,3Q)\). This preserves every congruence already prescribed modulo a divisor of \(Q\). The initial width \(w_A\) can cover this enlarged guard in physical units. Thus \(D\alpha_0+\alpha\) lies in \([0,w_A)\) for a late band with guard, as needed for the choice of \(o\).

These are sequential requirements on the constants. Start with \(M'_0=0\) and \(\widehat L_0>100(w_A+10)\). At level \(i\) choose \[
 \rho_i>100(M'_{i-1}+w_A+10),\qquad d_i>1000(\rho_i+1),
 \qquad R_i>100(L(d_i)+1000d_i).
\] Use the forward markers of Lemma~\ref{thm:3-1} at spacing \(d_i\). For a fixed optional phase multiplier \(F\ge1\), equal to 1 in the basic case, take \[
\begin{aligned}
 \widehat T_i &>100(R_i+\tau d_i F+\rho_i+M'_{i-1}+1),\\
 C_i &=\widehat T_i+2(w_A+\rho_i+1),\\
 \Gamma_i &>10^4(C_i+R_i+\rho_i+M'_{i-1}+\tau d_i F+1).
\end{aligned}
\] Require \(q\tau\mid\widehat T_i\) for \(1\le q<d_i\). Section~\ref{sec:2-8} allows all moduli through \(\tau d_i F\). Supply the \(P_i\) data, including the period words of \S\,\ref{sec:3-2}, choose the actual widths and pad the orders. Use a physical threshold \(\widehat B_i\) with \[
\begin{aligned}
  w_i &>100\Gamma_i, &\widehat L_i&>100(w_i+10),\\
  \widehat B_i &>1000(w_i+\widehat L_i+\Gamma_i+R_i+1),
       &M'_i&=\widehat B_i+\widehat L_i+100R_i .
\end{aligned}
\] One may take \(\widehat B_i=DB_i\). At the end require \(P_0>1000(M'_n+\widehat L_n+1)\). In particular there is room for all the earlier observations before the next stage. No bound on the rate of growth with \(i\) is needed.

\subsection{The actual tuple}\label{sec:4-3}

Use coordinates from \(p\). Put \(m_0=r_0=0\) and \(z_0=0\). Here \(m_i\) denotes a local answer, distinct from the endpoint \(m\). At level \(i\) use the reference, cap and comparison threshold \[
 x_i=m_{i-1}+C_i,\qquad
 U_i=\widehat B_i+[\xi]_{\widehat L_i},\qquad
 U_i^*=\lfloor\widehat B_i/2\rfloor+[\xi]_{\widehat L_i}.
\] The \textbf{raw answer} \(m_i\) is the first forward mark at or after \(x_i\), capped at \(U_i\), with ties assigned to the cap. If there is a mark in \([x_i-\rho_i,x_i)\), use that mark for the representative \(r_i\) and set \(z_i=1\). Otherwise use \(r_i=m_i\) and \(z_i=0\). This is equivalent to using a close mark on either side if one exists. The strip of radius \(\rho_i\) contains at most one mark, and a close mark at or after \(x_i\) would already be the raw answer.

We have \(0\le r_i\le m_i\le M'_i\). Also \(r_i>M'_{i-1}\) since \(C_i-\rho_i>M'_{i-1}\). Put \(r_{n+1}=m-p\), \(z_{n+1}=0\) for an endpoint \(m\ge p+M'_n\). Define \[
    (D_{\rm loc})_i
      =\big(g[p+r_{i-1},p+r_i),\ z_{i-1}\mathbin{\oplus}z_i\big),
                           \qquad 1\le i\le n+1 .                      \tag{4.4}\label{eq:4-4}
\] Here \(\oplus\) is addition modulo two. This gives \(\Pi(vz)=g[p,m)\) by concatenation. The first \(n\) entries \(v\) and the flags \([m_i\ge U_i^*]\) use only the first \(M'_n\) letters.

Call \(m_i\) \textbf{small} when \(3m_i<\widehat B_i\) and \textbf{early} when \(m_i<\widehat B_i\). Through a string of early answers one can determine the representatives, bits and entries without the scalar. Indeed the cap is at least \(\widehat B_i\), and one can inspect all the marks before that threshold. The first failure of smallness or earliness is detectable by the same tests. Every small answer has flag zero.

A left tag in either family at level \(h\) carries a prefix of entries through \(h-1\) and the bit \(z_{h-1}\). Require that all previous answers be small and that these data be correct \textbf{for every completion of the left prefix and every scalar}. This is a test on the left alone. On intended trials the earlier observations fit strictly before \(X\), so the test holds by the preceding paragraph. The additional \(P_h\) test will be specified in \S\,\ref{sec:4-7}.

\subsection{Bounds relative to a cut}\label{sec:4-4}

On an ordinary agreement the relative caps \(U_i-X\) for \(i\ge h\) are fixed by the right data. Indeed \[
        [\xi]_{\widehat L_i}-X=D(v_i(t)-a)+r_p-\alpha
\] uses \eqref{eq:2-8} and the matching remainder \(\beta=r_p-\alpha\). The same conclusion applies to \(U_i^*-X\). Only constancy over possible matching left summands will matter.

For the observations on a right arm at \(c\), use the \(30P_0\) letters starting at \(c\). In agreement tests take \(10P_0\le m-c\le24P_0\), allowing \(25P_0\) at unit scale. The endpoint can vary with the cut. All statements below on a chosen trial hold simultaneously for these endpoints. For a later endpoint \(u\) it suffices to compare first at \(c+10P_0\le u\) and then continue the last products by \(g[c+10P_0,u)\). In Section~\ref{ch:17} this extension of the tuple uses the underlying letters. Any stamps on the structural line are accounted for separately in the actual linear action.

Suppose a hypothetical source is at level \(h\). Relative to its cut the first \(A_h\) reference lies in \[
       [C_h-\widehat T_h-w_A,\ C_h-\widehat T_h+M'_{h-1}].
\] For \(P_h\) in a disagreement calculation allow even \(0\le X<w_h\) without any phase or lower bound, and start at level \(h+1\). At every level \(i>h\) the reference lies in \[
                 [C_i-w_h,\ C_i+M'_{i-1}].
\] All these references remain positive after subtracting \(\rho_i\), and the relative cap, between \(\widehat B_i-w_i\) and \(\widehat B_i+\widehat L_i\), is beyond the close strip. Reading past that cap by \(61d_i\) suffices for every search. Thus each such replay is inside the right observation interval. If \(i<j\) it even fits in the first \(\Gamma_j\) letters there. In particular the text for those early levels is identical at cuts of a common phase with a right periodic collar of length \(\Gamma_j\).

\subsection{Rows used on disagreement}\label{sec:4-5}

A right primary has one row for every possible ordinary left family. The row at level \(h\) is a set of possible suffixes of \(v\) at entries \(h+1,\ldots,n\). We allow extra entries in the set but bound its cardinality. The following verification does not assume any cooperation from the left.

Given the right summand \(Y\) and observed text, consider every hypothetical prefix of length \(X\) in the source range of \S\,\ref{sec:4-4}, every \(e\in\mathcal E\), and every scalar congruent to \(X+Y+e\) modulo \(\widehat L_n\). Append the observed right text and run \S\,\ref{sec:4-3} on this word from the hypothetical origin. The relative cap at level \(i\) is \[
             \widehat B_i+[X+Y+e]_{\widehat L_i}-X.                 \tag{4.5}\label{eq:4-5}
\] Require the row to contain the suffix of every such computation. This is finite, since the scalar matters only modulo \(\widehat L_n\) and all observations determining \(v\) fit. For a real disagreement, \eqref{eq:4-3} supplies the true scalar among the possibilities. Thus the row contains the true suffix.

The point requiring proof is that \textbf{one bounded row suffices for a whole band of intended right tests}. Fix the true line, origin and scalar, and let the intended target at level \(j\) range over the band. Write \(\ell\) for this varying displacement. Its summand is \(Y=\xi-\ell\). For \(A_j\) use the entire band. For \(P_j\) fix \(o\) and first suppose \(o=0\). Assume the interval \[
                  [98\Gamma_j,w_j+2\Gamma_j)
\] in coordinates from \(p\) is periodic with period \(q<d_j\). Every permitted \(\ell\) has the same phase. For general \(o\) we require the same periodicity in coordinates from \(p+o\) and use \(\xi-o,\ell-o\) in place of \(\xi,\ell\). This changes neither \(Y\) nor the text at the physical cut. Section~\ref{sec:4-7} will supply the required periodicity, even with this shift.

Fix the source family, at level \(h\). Start comparing its replays at \(s=h\) for \(A_h\) and \(s=h+1\) for \(P_h\). If \(s>n\) the row contains just the empty suffix. Otherwise we bound the information sufficient to determine a suffix.

\textbf{Caps.} Fix \(e\). Use coordinates relative to the cut for \(i<j\) on a \(P_j\) target, and absolute coordinates relative to the intended origin in all other cases. In each coordinate system the text used by the replay is common. For relative coordinates this follows from the collar observation of \S\,\ref{sec:4-4}.

There are at most four simultaneous choices of all the caps in these coordinates. To see this, for \(i\ge\max(h,j)\) write the absolute expression as \[
      \widehat B_i+[\xi+e+d]_{\widehat L_i}-d,\qquad d=X-\ell .
\] The range of \(d\) has diameter less than \(\widehat L_{\max(h,j)}\). Each expression is constant until a reset of its residue, and every such reset occurs at a reset of the smallest modulus, by divisibility. This gives at most two choices. For \(h\le i<j\) on a \(P_j\) target, the relative expression has the displayed form with \(d=X\), since \(\widehat L_i\mid\ell\). On an \(A_j\) target put \(d=X-(\ell-\widehat T_j)\) in that expression and add \(\widehat T_j\) to the result to get the absolute cap. Both new ranges have diameter at most \(w_h+w_A<\widehat L_h\), so two more alternatives suffice for this group of levels. This is the physical version of \eqref{eq:2-9}.

\textbf{States.} At a level the state is the raw answer, representative and bit, with the two positions translated to the chosen coordinates. Apart from level \(j\) of a \(P_j\) target, the reference at any \(i\ge s\) varies over diameter less than \(\rho_i\). Indeed, its preceding answer in source coordinates varies by at most \(M'_{i-1}\). The source shift \(X\) varies by at most \(w_A\) if \(i=h\) and by at most \(M'_{i-1}\) otherwise. In absolute coordinates the additional target shift varies by at most \(w_A\) for \(A_j\) or \(M'_{i-1}\) for \(j<i\).

At level \(j\) of a \(P_j\) target, if \(s\le j\), the translated references are \[
                 \ell+C_j+m_{j-1}-X .
\] Their close strips and the interval between them are inside \([98\Gamma_j,w_j+\Gamma_j]\), by \S\,\ref{sec:4-4} and \(C_j+M'_{j-1}+\rho_j<\Gamma_j\). There are no level-\(j\) marks there, since the keys fit in the periodic interval. All caps are later. Thus a common reference \(99\Gamma_j\) gives the very same answers, representatives and zero bits on the common line. All searches at the original references use the right text. The comparison with \(99\Gamma_j\) uses only the periodicity of the intended target.

For a fixed choice of caps, one bit at the initial level \(s\) determines the entire initial state. Indeed if two references within \(\rho_s\) give distinct raw answers, the first hits a mark strictly before the later reference. This mark is the representative at both references, and the two bits differ. If the raw answers agree, equal bits suffice for equal representatives, by uniqueness of a mark in the enlarged reference band. Thereafter equal states induce equal next references in the same coordinates. The change from relative to absolute coordinates has just been treated by the common reference. Induction now determines every subsequent state.

\textbf{Products.} Between two successive states in the same coordinates the common text determines the product and the bits determine the exclusive-or. Store the entry at \(s\) and the entry at \(j\) separately whenever needed. The former covers a possible unknown product from the left and the latter covers a possible change of coordinates. These two letters suffice along with \(e\), two choices of a residue range and the initial bit. Thus the union of each row has size at most \[
  8|\mathcal E||\mathcal A|^2\ \le\ C_{\rm row},
 \qquad C_{\rm row}=
 \begin{cases}
    1000|\mathcal A|^2 &\text{at unit scale},\\
    5000|\mathcal A|^2 &\text{in Section 7}.
 \end{cases}                                                       \tag{4.6}\label{eq:4-6}
\] The bound is independent of \(n\), \(D\) and every geometric width. An exhaustive list length can replace a cardinality here.

Given a report \(R=(e_L,e_R)\) with an ordinary left primary, take its left prefix through \(h-1\), an arbitrary entry at \(h\), and a suffix in the corresponding row of \(e_R\). The resulting set \(C_R\) of centers has size at most \(|\mathcal A|C_{\rm row}\). An absent report gives the empty set. On an actual disagreement the true \(v\) belongs to this set.

\subsection{\texorpdfstring{Agreement on the \(A_h\) trials}{Agreement on the A\_h trials}}\label{sec:4-6}

At a matching tag fix the right text, the right witness \(Y\) and the endpoint measured from the cut. Take \textbf{every} admissible left prefix passing the left test with this tag. Join it to the right text, use the scalar \(X+Y\), and include the resulting tuple and comparison flags in the right test. The rule is finite and unilateral. It includes the true reading whenever the two sides match on the literal word. We shall show why all extra readings can be handled at one trial.

Suppose all answers on the true line are small. For each \(h\) prescribe the true prefix and prior bit for the intended \(A_h\) band. For a cut at \(\ell\) in that band and a hypothetical matching left at \(X\), translate the hypothetical computation by \(\ell-X\) to the true coordinates. The caps from level \(h\) on agree by \S\,\ref{sec:4-4}. The reference at \(h\) and the true one are in \[
             [C_h-w_A,\ C_h+M'_{h-1}+w_A].
\] The later references at each \(i\) are in the analogous interval at \(i\), since the translated preceding answer has shift of magnitude at most \(w_A\). All their searches and close strips use the true right word. In particular the same reference bands work for \textbf{all} intended trials. They have diameter \(<\rho_i\) and their enlargements by \(\rho_i\) contain at most one mark.

At each level the band produces at most two raw answers. If two paths differ in their raw answers there, they exhaust these two choices. Their representatives agree and their bits differ, as in the state argument in \S\,\ref{sec:4-5}. When this happens at two consecutive levels the entry between them in \eqref{eq:4-4} agrees. The representatives give the same product and the two bit changes cancel.

Choose a set \(S\) before choosing the trial. For \(i<n\) put \(i\in S\) if all raw answers possible in the level-\(i\) band induce the same next raw answer at level \(i+1\), using the common cap and reference \(m_i+C_{i+1}\). Include \(n\) in \(S\). If a replay first gives a different raw answer at \(h\), this difference persists exactly through \(k_S(h)\). At the following step, if present, the raw answers agree, though the representatives and bits can still differ. All later states coincide. If the initial raw answers agree, the later states already coincide from \(h+1\) on.

Consequently only entries \(h,h+1,k_S(h)+1,k_S(h)+2\) can differ. A difference in raw answers at \(h\) forces the bit in entry \(h\) to change, because the prior bit was checked. If these raw answers agree, only entries \(h,h+1\) can differ. For \(h\le n-4\) it follows that either the \(n\)-letter prefix changes to a word in \(B(v,h,k_S(h))\), or the \textbf{entire} tuple and all flags agree. In the latter case the raw answers from \(h\) on coincide in translated coordinates, the thresholds translate with the caps, and all earlier flags are zero. In particular the last letter cannot change on its own.

\subsection{\texorpdfstring{Agreement on the \(P_h\) trials}{Agreement on the P\_h trials}}\label{sec:4-7}

Suppose \(h\) is the first level whose true answer is not small. There are no forward marks of this level from \(x_h\) up to, but excluding, \(\widehat B_h/3\). Since \(x_h<\Gamma_h\) and \(\widehat B_h/3>300(w_h+\Gamma_h)\), \S\,\ref{sec:3-2} supplies a periodic interval covering \[
                  [98\Gamma_h,w_h+3\Gamma_h)
\] with period \(q<d_h\). This gives all the periodicity used in \S\,\ref{sec:4-5} after any offset \(0\le o\le\Gamma_h\).

We use the cut at the \textbf{normalized displacement} \(u=X-o\) for splitting products. This is a multiple of \(\widehat T_h\), hence of \(q\tau\). The true right collars of length \(\Gamma_h\) at all such \(u\) have a common nonempty period certificate of length \(q\). In addition to the certificate the tag carries a record consisting of the bits \(z_0,\ldots,z_h\) and the \(n+1\) products \[
    g[p+\min(r_{i-1},u),\,p+\min(r_i,u)),\qquad 1\le i\le n+1 .
\] Use \(\min(r_{n+1},u)=u\). This last slot allows the final representative itself to precede the cut.

The left checks that the last \(o\) letters of its prefix agree with the first \(o\) letters of the prescribed collar, which is possible since \(o\le\Gamma_h\). On the prefix through \(u\) require the following conditional test. On every completion with the prescribed right collar, for every scalar, \(m_h\ge u\) and the displayed record is correct. This involves only bounded words.

To see that the true left passes, note that the previously checked small entries and all previous states are independent of these completions. The hypotheses determine the text through \(u+\Gamma_h\), so every forward mark before \(u\) relevant to the current reference is determined, including the possible backward mark. There is no mark from \(x_h\) to \(u\) exclusive, and every possible cap is beyond \(u\). Thus the bit at \(h\) and the representative clipped at \(u\) are fixed. All later representatives exceed \(u\) by the growth inequalities.

The same record works throughout the intended band. The earlier representatives are far before \(u\). At \(h\) the representative is either a fixed backward mark near \(x_h\), or the distant true raw answer. The clipped record therefore has at most one product varying with \(u\), from a fixed point before the indicated periodic interval up to \(u\). For any two choices, the two endpoints are at the same phase and differ by a multiple of \(q\tau\). In both products one may split off a common prefix and then take at least \(\tau\) full copies of one period with a common final partial period. The exponents differ by a multiple of \(\tau\), so the products are equal. The certificate and record can thus be supplied before the numerical cut is selected.

Use the same universal right test as in \S\,\ref{sec:4-6}. In an intended placement, any alternative left passing the test has the right collar at its own normalized cut. Indeed its last \(o\) letters are checked and the remaining collar belongs to the common right word. Relative to those normalized cuts the entire following \(30P_0\) letters agree. The relative caps still agree, since each is shifted by the same \(o\). Both raw answers at level \(h\) are at or beyond the normalized cuts. They are the first marks from those cuts, capped at the same relative cap. All later raw answers, representatives and bits therefore agree relative to the normalized cuts. The record supplies the bit and the clipped contribution at \(h\) even when its representative was a backward mark. Splitting each product at the normalized cut now recovers every entry through the last one, and all flags agree. Thus \textbf{all readings give the true tuple and flags} on this intended band.

At unit scale the offset is zero. In \S\,\ref{sec:11-3} the offset will be \(D\alpha_0+\alpha\), with \(\alpha_0\) the fixed guard contribution. The proof permits choosing any available phase and then the common data for that offset. It also permits asking for many copies, or restricting the displacements to an available subband.

\subsection{Setting the instruction}\label{sec:4-8}

A primary contains the family, prefix, rows, numerical claims in \(V\), and the parts of an instruction to be taken from the two sides. Write \(C(e_L,e_R)\in\mathcal C\) for the prescribed combination. At a reported pair \(R=(e_L,e_R)\) with ordinary left, if \(v\in C_R\) use this instruction and the correction function \[
                       z\longmapsto y_{e_R}-x_{e_L}\Pi(vz).           \tag{4.7}\label{eq:4-7}
\] Otherwise use \(\lambda(v),b(v)\) from Lemma~\ref{thm:4-1}. The result depends on the word and the scalar at \(p\) before any physical cut is chosen. Evaluating \eqref{eq:4-7} uses constants of the reported labels. It needs no access to an external input of the computation.

On disagreement, \S\,\ref{sec:4-5} gives the prescribed instruction and \eqref{eq:4-1}. On agreement the right computes the readings above using the common report, and imposes its predicate on \textbf{each} reading. The predicate may accept either an independently verified outcome or the requested direct instruction with \eqref{eq:4-7} for every last letter. The true reading is always included.

For existence, \(P_h\) in \S\,\ref{sec:4-7} already gives exact recovery. If all answers are small, fix the desired \(x,y,C\) common to all \(A\) trials and use the stopping set from \S\,\ref{sec:4-6}. Forbid at most \(2|\mathcal A|C_{\rm row}\) indices by \S\,\ref{sec:4-1} to avoid every different center in the actual prescribed set. At the chosen trial, each reading either equals the true reading or has a different prefix in \(B(v,h,k_S(h))\) outside that set. Every different one receives the direct instruction and satisfies \eqref{eq:4-7} with the desired values by \eqref{eq:4-2}, using its own putative products. All fields specific to the selected trial can be supplied after this choice. We have proved the following.

\begin{triallemma}
Assume the scalar conditions of \S\,\ref{sec:4-2} and literal joins on the stated observation intervals. There are unilateral tests such that a disagreement gives the combined direct instruction and \eqref{eq:4-1}. On agreement the right checks a finite set of readings containing the true one. For the intended placement it suffices to accept the true reading and to allow the requested direct instruction with the indicated correction for any extra reading. The same choice of trial works for all the indicated endpoints and continuations. One may exclude a predetermined bounded number of additional \(A\) indices, or use any available offset or subband at the first nonsmall \(P\) level.
\end{triallemma}

This is a local conclusion. An additional comparison involving both sides still needs a split verification in the application. In particular the right has not been supplied the absolute origin or the left summand on an \(A_h\) agreement.

\subsection{Two extensions for later use}\label{sec:4-9}

\subsubsection*{A left arm beyond all local data}

An additional left role can see the whole first \(M'_n\) letters without knowing the scalar. Give its primary a selector. If all answers are early, the selector asks for equality with the supplied \(n\)-letter prefix. Otherwise let \(i\) be the first answer that is not early. Ask for the supplied prefix through \(i-1\) and the flag \(m_i\ge U_i^*\). In either case the left requires the selector to hold for all completions and scalars. The intended selector works by \S\,\ref{sec:4-3}, since in the second case \(m_i\ge\widehat B_i>U_i^*\).

Allow a bounded list of these additional prescriptions, in a fixed priority order, ahead of the ordinary rule. Their choice must be fixed before testing the individual readings and must be verifiable on a matching right. A successful selector issues its own directive. A failed one falls through to the next test. Exclusion of incompatible higher priorities on a true disagreement is an obligation of the application.

Each selector costs at most two more forbidden \(A\) trials. For a full center this follows from \S\,\ref{sec:4-1}. For a selector ending at \(i\), a replay starting at \(h>i\) has zero flag there by the small-prefix test. For \(h\le i\), let \(l\) be the first difference of the supplied prefix from the true prefix or put \(l=i\) if there is none. A changed replay passing this selector must have \(l=h\) or \(l=h+1\). Indeed its first difference is at \(h\) or \(h+1\) and it agrees with the supplied prefix strictly before \(i\). Exclude those two possibilities. Unchanged replays have the true flags by \S\S\,\ref{sec:4-6}--\ref{sec:4-7}, so all decisions on them remain exact. This also explains the use of \(U_i^*\) with the same varying residue as the cap. It can be compared on every matching replay without knowing the origin.

On \textbf{agreement} an extra left at displacement \(X'\ge M'_n\) can certify its whole tuple through the actual cut, including the flags. Specify a residue of \(\xi\) modulo \(\widehat L_n\) and let the left require the same tuple and flags for every completion and every scalar of this residue. These data are fixed by the prefix and the residue, since \(\widehat L_i\mid\widehat L_n\) for all \(i\). On the right require that every possible matching left arithmetic summand, added to the right summand, have the declared residue. When the arithmetic uses a nominal displacement \(X\) different from \(X'\), use \(X\) in this check and \(X'\) for all products. The true reading then gives the certified tuple and flags, and one extends the last entry by the actual right product.

If the extra cuts vary in a periodic interval \([\ell,r)\) of period \(q\), one certificate serves all the cuts provided their displacements \(X'\) are congruent modulo \(q\tau\) and \[
              X'\ge M'_n+q\tau,\qquad
              \ell+q\tau\le X'\le r-q\tau .
\] Only the endpoint of the last product varies. The argument is the same saturation calculation as in \S\,\ref{sec:4-7}.

There is a useful smaller modulus for the test. Suppose either all answers are small, or the first nonsmall answer is at \(i\), with \(\ell\le w_i\), \(q<d_j\) for \(i\le j\le n\). In these cases the claim of \(\xi\) modulo \(q\tau\) suffices. Through all initial small answers the entries are independent of the scalar. In the second case \(m_i\) stays nonsmall, hence it exceeds \(w_i\). A mark giving this answer would have its key inside the periodic interval by the margins at the cap, which is impossible at spacing \(d_i\). Thus the raw answer is the cap. A backward mark at \(i\) may give the representative, in which case it is fixed. All later searches, including their backward strips, are interior to the repetition. They give the caps with bit zero, and all flags starting at \(i\) are one. By divisibility, moving \(\xi\) within its residue class moves any variable cap by a multiple of \(q\tau\). Every moving endpoint has \(q\tau\) letters of periodic text on either side. Between any two consecutive representatives from level \(i-1\) onward the gap is at least \(q\tau\), even for independent choices of the two scalars. The same is true from \(r_n\) to the cut. Move one endpoint at a time in each product. For a left endpoint use the \(q\tau\) periodic letters immediately after the later of its two positions, and for a right endpoint use those immediately before the earlier position. In both cases the extra full periods have no effect by saturation. This proves the smaller-modulus test. Section~\ref{sec:15-1} applies it when the full order cannot yet be included in the data.

\subsubsection*{A right arm beyond the ordinary bands}

The row bound admits a useful reduction for extra targets. Suppose that for some common line \(f\) and integer \(t_0\), each candidate right text and signed summand \(Y\) admit a \(g\in[0,w_A)\) with text \(f[g,g+30P_0)\) and \[
                   Y\equiv t_0-g\pmod{\widehat L_n}.
\] For an ordinary row with source level \(h\) consider the hypothetical \(A_h\) target with displacement \(\widehat T_h+g\), origin shifted back by \(\widehat T_h\) on \(f\), and scalar \(t_0+\widehat T_h\) reduced modulo \(P_0\). It has the same right text and the same summand modulo \(\widehat L_n\). Formula \eqref{eq:4-5} and the row test therefore give exactly the same possibilities. The bound \eqref{eq:4-6} follows from \S\,\ref{sec:4-5}.

This hypothesis holds for one fixed right text and one fixed summand modulo \(\widehat L_n\). It also holds for a common periodic continuation when all the possible lower contributions \(g\) have one residue modulo the period. Translate the common continuation back by that residue. In particular the stronger congruence modulo \(q\tau\) used elsewhere for products is sufficient here. This argument concerns the rows. The arithmetic of a displaced placement still uses its prescribed nominal summand, while checking the word and splitting products uses the physical cut.

\subsubsection*{Order of the finite parameters}

Before Lemma~\ref{thm:4-1} one needs the instruction alphabet, the numerical claims alphabet, an upper bound for \eqref{eq:4-6}, and bounds on additional selectors and excluded indices. For example, the mixed calculation uses a budget of \(|\mathcal A|C_{\rm row}+3\) centers or prefix selectors, each costing at most two indices. The full primaries with all the rows are formed after choosing \(n\). The scalar construction may then increase its digit tolerance without increasing \(|\mathcal E|\). The period word at stage \(i\) is supplied as auxiliary data of that stage, after \(d_i\) is known. The large alphabets and observation bounds generated in this order never enter the choice of \(n\).

\sourceNote{\emph{Lean references.} The table and stopping argument are \texttt{GSH.\allowbreak{}trial\_table}\firstsource{026} and \texttt{GSH.\allowbreak{}Scan.\allowbreak{}local\_choice}\firstsource{027}. See \texttt{GSH.\allowbreak{}WideRows.\allowbreak{}bounded}\firstsource{028} for the row bound and \texttt{GSH.\allowbreak{}Physical.\allowbreak{}displaceLate}\firstsource{029} for the offset. The two applications are \texttt{GSH.\allowbreak{}Pulse.\allowbreak{}Core.\allowbreak{}usable}\firstsource{030} and \texttt{GSH.\allowbreak{}Pulse.\allowbreak{}supply\_extra}\firstsource{031}, using \texttt{GSH.\allowbreak{}Pulse.\allowbreak{}Interior.\allowbreak{}test\_inner}\firstsource{032} in the periodic case.}

\section{Reading the scalar from one side}\label{ch:5}

The right test has to find a scalar without knowing the distance to the origin. We use a tiling whose phase is determined by letters \textbf{ahead} of the point being queried. A later site can also settle that phase from its strict past. These two facts let the same scalar serve both a right test at a cut and a calculation on the prefix ending at a later site.

\subsection{Tiles}\label{sec:5-1}

Put \(P_0=DN\), \(H=10P_0\). Take \(N>100\) and the padding of \S\,\ref{sec:4-2}. Tile the integer line by consecutive half-open intervals of lengths \(P_0\) and \(P_0+1\). A tile starting at \(l\) has ordinary end \(z=l+P_0\) and actual end \(\theta=z+\kappa\) with \(\kappa\in\{0,1\}\). We will separate the starts of extended tiles by at least \(B=10^7P_0\).

At an origin \(p\) let \(z,\theta_p\) be these ends for the tile containing \(p\). Define \[
\begin{aligned}
 t&=\max(0,\lfloor(z-1-p)/D\rfloor),&
 r_p&=[z-1-p]_D,\\
 \xi&=Dt+r_p=z-1-p+\eta_0D,&s_p&=p+\xi,
 \qquad \eta_0=\mathbf 1_{\{p=z\}} .
\end{aligned}                                                       \tag{5.1}\label{eq:5-1}
\] We have \(0\le \xi<P_0\) and \(p<\theta_p\le p+P_0+1\). The point \(s_p\) is nondecreasing in \(p\). It equals \(z-1\) on the ordinary part of a tile and \(z+D-1\) at its extra position, when present.

Here is the unit-scale test for Section~\ref{ch:6}. Take \(D=1\). The left knows the cut displacement \(a=c-p\) in \([0,N)\), and needs no tile data. The right may query the grid anywhere in \([c-N,c]\), choosing a provisional tile with ends \(z',\theta'\). Both tags carry a mode bit, written \(\eta\) for the right. Require on the right \[
             b=w-1-c,\qquad
             w=\begin{cases}z' &\eta=0,\\
                              \theta' &\eta=1 .
                   \end{cases}                                     \tag{5.2}\label{eq:5-2}
\] In mode one impose the separate zero-sum checks of \S\,\ref{sec:2-5}. Equivalently each side must admit a mate at the same tag giving zero. If these two mates have summands \(a',b'\), then \(a+b'=a'+b=0\). All matching sums are nonnegative, including \(a'+b'\), so \(a+b=0\).

On agreement in mode zero, \(0\le a+b<N\) puts \(p\) in \([z'-N,z')\). In mode one \(a+b=0\) gives \(p=\theta'-1\). Thus in either case the provisional tile is the actual one and \[
                   t=a+b,\qquad s_p=c+b,\qquad\theta_p=\theta'.
                                                                    \tag{5.3}\label{eq:5-3}
\] Conversely choose the tile at \(p\) and mode \(\eta_0\) of \eqref{eq:5-1}. Every matching realization at the scalar \(t\) gives \eqref{eq:5-2}, including the required zero-sum witnesses in mode one. This mode can be requested as a field before choosing the arithmetic realization. For \(D>1\) Section~\ref{ch:7} supplies the corresponding test with signed physical remainders.

The following estimate also controls disagreements. For any two queries \(p,p'\) with \(|p-p'|+P_0<B\), their ordinary ends differ by \(jP_0+\epsilon\) with \(|\epsilon|\le1\). Indeed all the tile starts between and including the two corresponding starts lie in an interval of length at most \(|p-p'|+P_0\). At most one contributes an extra position. For \(D=1\) the true query and any provisional query lie in such a range. Inserting \eqref{eq:5-1} and \eqref{eq:5-2} gives \(t=[a+b+e]_N\) with \(|e|\le 10\). Likewise any two right summands at the same cut are within cyclic distance 10. If uniqueness is needed, this and the separation in \S\,\ref{sec:2-5} identify the right tag at a fixed cut. The left summand is already unique for fixed \(p,c\).

At arbitrary scale the same estimate gives \[
         \operatorname{dist}_{N}\big(t(p')-t(p),(p-p')/D\big)\le5 .
\] Here distance to a real number means distance modulo \(N\). Indeed each \(t\) differs by at most one from \((z-1-p)/D\) and \(|\epsilon|/D\le1\). This estimate will be used only in ranges with the stated separation.

\subsection{Delayed construction of the tiles}\label{sec:5-2}

Choose integers \(h,W\ge10^8\), taking \(W=10^8\) for definiteness. Use a periodic grid of period \[
                        S=hP_0+1
\] with \(h\) tiles per period, only the last one extended. An anchor \(o\) means the first tile of a period begins at \(o\). For any prescribed integer \(T>0\) the period can be arbitrarily large with \(S\equiv1\bmod T\), by taking \(T\mid h\).

Put \(b_{\rm delay}=5H\). Choose a lead \(b_{\rm lead}\) satisfying \[
   P_0(WP_0+1)+B+P_0+b_{\rm delay}\le b_{\rm lead}.
\] Take a finite set \(Z\) of signals with spacing strictly greater than \(b_{\rm lead}\). In the uses below the lead is chosen as \(b_0/3\) rounded down or as a smaller fraction of the signal spacing, always with this much room. Neither requirement depends on \(h\).

Start with the periodic grid at a specified anchor, and process signals \(z_0\) in decreasing order. Let \(u\) be the start of the current tile containing \(z_0-b_{\rm delay}\). Retain the grid at and to the right of \(u\). Put \(l=z_0-b_{\rm lead}\) and use the periodic grid anchored at \(l\) to the left of \(l\). To fill the gap let \(v=[u-l]_{P_0}\). Starting at \(l\) use \(v\) batches of \(W\) tiles, extending only the last tile of each batch. Their total length is \(v(WP_0+1)\), congruent to \(u-l\) modulo \(P_0\). Fill the rest with ordinary tiles. Indeed \[
 u-l\ \ge\ b_{\rm lead}-b_{\rm delay}-P_0\ \ge\
           P_0(WP_0+1)+B.
\] There is room for at least \(B\) letters after the last batch, and the first possible new extension starts at least \((W-1)P_0\ge B\) after \(l\). This preserves separation across both joins.

Three properties of this construction will be useful.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Right visibility.} A signal \(z_0\le x+b_{\rm delay}\) does not change the tile at \(x\), since \(u\le z_0-b_{\rm delay}\). Such signals form the last part of the decreasing processing order. Hence only signals \(z_0>x+b_{\rm delay}\) matter at \(x\). In particular for \(x\ge c-H\) the signal tests can use letters strictly after \(c\), if they are forward tests. The initial anchor must be available or its influence removed by the next property.
\item
  \textbf{Settlement by a prefix.} If \(z_0\) is a signal and \(x<z_0-b_{\rm lead}\), the signals through \(z_0\) determine the final tile at \(x\), independently of the initial anchor and every later signal. Immediately after processing \(z_0\), the entire line strictly before \(z_0-b_{\rm lead}\) is fixed. Each smaller signal \(y\) reads a tile at \(y-b_{\rm delay}<z_0-b_{\rm lead}\), by the spacing. Its update in this part therefore preserves that independence.
\item
  \textbf{Translation without a reset.} For \(j\ge0\), assume there is no signal with \(x+b_{\rm delay}<z_0\le x+jS+b_{\rm lead}\). The tile at \(x+jS\) is the translate by \(jS\) of the tile at \(x\). This holds initially by periodicity. Each update either retains both tiles or puts both points in the same new periodic grid. For simultaneous queries in \([a,b]\) it suffices to exclude signals in \((a+b_{\rm delay},b+jS+b_{\rm lead}]\).
\end{enumerate}

In a finite word one may initialize relative to the right end and form the grid from all specified signals. For Section~\ref{ch:6} we will instead make bounded suffix observations. The first two properties will give identical answers where the observations have to be compared.

\subsection{Past sites with future resets}\label{sec:5-3}

For Section~\ref{ch:6} take \(b_0\ge10^8(10000P_0+1)^3\), \(b_{\rm lead}=\lfloor b_0/3\rfloor\) and \(Z\) the forward markers of Lemma~\ref{thm:3-1} at spacing \(b_0\). Write \(r_b=100b_0\), and put \[
    U=Z+r_b+1,\qquad g_0>1000(r_b+1),\qquad
    R=10^6g_0,\qquad d=10g_0 .
\] Take \(L\) to be the past markers of Lemma~\ref{thm:3-1} at spacing \(d\). We first give the definitions on a line. Membership in \(U\) uses only the strict past because the forward test has width at most \(61b_0\).

Form a set \(B_{\rm site}\subseteq U\), denoted simply by \(B\) in Section~\ref{ch:6}.

\begin{itemize}
\tightlist
\item
  Retain each \(u\in U\) without a preceding \(U\) at distance at most \(2g_0\).
\item
  For each \(l'\in L\) take the first \(u\in U\cap[l',l'+2g_0]\) if there is one. Retain it unless there is a point of the first kind in \([u-2g_0,u)\).
\end{itemize}

Members have spacing at least \(g_0\). Two sites of the first kind are more than \(2g_0\) apart, and two different candidates of the second kind are at least \(8g_0\) apart. For a mixed pair either the first test excludes a nearby predecessor or the second excludes a nearby point of the first kind. The entire test at \(x\) uses only \([x-R,x)\). Indeed one needs \(U\) within \(4g_0\) and \(L\) within \(2g_0\) into the past, with their own windows. On a finite word require \(R\) past letters for a site.

Fix \(m_0\ge1\). We consider words avoiding all factors \[
                       u^{m_0},\qquad 1\le |u|\le d .               \tag{5.4}\label{eq:5-4}
\] A periodic interval of period \(q\le d\) in such a word has length less than \(m_0d\), since otherwise it starts with \(m_0\) copies of a word of length \(q\). Put \[
     \Delta_0=R+L(b_0)+L(d)+m_0d,\qquad M_0=1000(\Delta_0+1),
\] where \(L(\cdot)\) denotes \eqref{eq:3-1}. Every interval \([x,x+M_0)\) in the word contains a signal and a retained site, safely inside both ends. In fact there is a signal in \([x+8\Delta_0,x+12\Delta_0]\) and a past mark in \([x+2\Delta_0,x+6\Delta_0]\). Otherwise the trimming bounds of \S\,\ref{sec:3-1} give a forbidden periodic interval. The signal gives a later point of \(U\). Take the first \(U\) at or after the indicated past mark. If farther than \(2g_0\) from that mark it passes the first test. Otherwise it passes the second or is preceded within \(2g_0\) by a retained site. This gives the assertion, including the bounds on end gaps. When a word contains no site its length is less than \(M_0\). Only \(M_0\) depends on \(m_0\) among the scale choices above.

For precision, take the grid \textbf{at a query base} \(p\) on the finite word by forming the next \(3M_0\) letters, padding on the right by one fixed letter if necessary, and extending the result by that letter. Use the signals with starts in \([p,p+3M_0]\) on this line and the initial anchor \(p\). This rule is local and respects translation.

\begin{itemize}
\tightlist
\item
  For \(p+4M_0\le |w|\) and \(p\le c\le p+H\), the observations based at \(p\) and \(c\) give the same tiles at all \(x\in[c-P_0,c]\). A signal in \([p+M_0,p+2M_0)\) has a complete reading in both observations. It settles the tiles by \S\,\ref{sec:5-2}, and every intervening signal able to affect \(x\) starts after \(c\), by right visibility. All those signal windows also agree. In particular the right arm can use its own observation from \(c\).
\item
  If \(j\) is a retained site and \(p+g_0\le j\), the tile at \(p\) is unchanged on truncating the word at \(j\). This is immediate if the entire \(3M_0\)-letter observation fits. Otherwise \(z_0=j-r_b-1\) is a signal with full reading before \(j\) and \(p<z_0-b_{\rm lead}\). Settlement applies. Local entries of Section~\ref{ch:4} through the endpoint \(\theta_p+2H\) are also unchanged, since \(\theta_p\le p+P_0+1\) and \(g_0>3H\).
\end{itemize}

\sourceNote{\emph{Lean references.} The two scales use \texttt{GSH.\allowbreak{}High.\allowbreak{}scalar\_agree}\firstsource{033} and \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Tiles.\allowbreak{}Valid.\allowbreak{}exact}\firstsource{034}. For the grid see \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Tiles.\allowbreak{}Program.\allowbreak{}reset}\firstsource{035} and \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Tiles.\allowbreak{}Program.\allowbreak{}from\_both}\firstsource{036}. For the sites see \texttt{GSH.\allowbreak{}High.\allowbreak{}Thin.\allowbreak{}interval}\firstsource{037}, \texttt{GSH.\allowbreak{}High.\allowbreak{}Clock.\allowbreak{}visibility}\firstsource{038} and \texttt{GSH.\allowbreak{}High.\allowbreak{}Clock.\allowbreak{}settled}\leansource{038}.}

\section{A bound fixed before the exponent}\label{ch:6}

We first apply the construction where all long enough intervals contain the markers of \S\,\ref{sec:5-3}. The following statement allows arbitrary finite monoids.

\begin{theorem}\label{thm:6-1}
For every finite alphabet \(\Sigma\) and morphism \(T:\Sigma^*\to M\) to a finite monoid there exists \(d\ge1\) with the following property. For \textbf{every} \(m_0\ge1\) and every \(F\subseteq M\) the language \[
 \{w:T(w)\in F,\quad u^{m_0}\text{ is not a factor of }w
                           \text{ for }1\le |u|\le d\}             \tag{6.1}\label{eq:6-1}
\] has generalized star height at most one.
\end{theorem}

This is a first application of the unilateral tests. It illustrates how they can verify a computation across successive \emph{independently chosen} cuts. Sections~\ref{ch:7} onward will use the local trials directly for the general problem. The present theorem also stands on its own. No size estimate on expressions is intended.

A central issue is that a cut may fall inside a jump of the computation. A left factor can determine what has been proposed without knowing which proposal succeeds. We will show that at most one proposal can still matter there. The receiving factor can test its fate. If the two factors make inconsistent claims, the cut arithmetic instead forces a jump with exactly the action requested by the receiver.

\subsection{The computation to simulate}\label{sec:6-1}

The empty alphabet case is immediate, so assume \(\Sigma\) nonempty. Use the finite group \(V\) of Section~\ref{ch:4}. We will in particular use the vector space over \(\mathbb F_2\) with basis \((e_s)_{s\in M}\), and the right action \(e_s t=e_{st}\). For each fixed \(m_0\) we construct finite languages \(E_{xy},P_x,U_0,Q_y\) such that on words satisfying the avoidance in \eqref{eq:6-1}, \[
       w\in E_{xy}\cup P_x U_0^* Q_y
              \quad\Longleftrightarrow\quad y=xT(w)+\gamma(w)
                     \qquad (x,y\in V).                            \tag{6.2}\label{eq:6-2}
\] The function \(\gamma\) is independent of \(x\). Each factor after the first will have an incoming right test. Each factor before the last will have an outgoing left test. There will be no consistency test of their tags across a factor boundary. Soundness has to hold even on a disagreement.

The computation has probes at sites of \(B\), a history at each probe, and a value in \(V\). It usually goes to a default successor. Sometimes a proposal at a probe \(p\) succeeds and jumps to a target \(q\) farther away. On that step it installs a proposed history and adds a correction to the value after multiplication by \(g[p,q)\). Only the latter operation affects the affine value. The decisions to jump use no information about this value.

The controller must have its finite fields specified before the clocks are chosen. Fix \(J=10^6\). Use constants in the ratios \[
              R=Jg_0,\qquad G=10^6 R,\qquad K_0=4G/g_0 .
\] All sites will be spaced at least \(g_0\), much more than \(1000H\). Fix an alphabet \(\mathcal U\) of \(120^2+1\) symbols. A forecast \(W\) is a list of 120 slots, each empty or holding one symbol of \(\mathcal U\). We use membership in its set of recorded symbols. A history \(A\) is a list of 120 forecasts, initially all empty. The fields of one instruction in \(\mathcal C\) are \[
               u\in\mathcal U,\qquad W,\qquad
               \rho=(e,i,k,A'),                                    \tag{6.3}\label{eq:6-3}
\] where \(e\) is a bit interpreted as a choice of \(0\) or \(\lfloor g_0/2\rfloor\), \(100\le i\le109\), \(1\le k\le K_0\), and \(A'\) is a history. We call \(\rho\) the packet. For \S\,\ref{sec:4-8} take \(u\) from the left primary and \(W,\rho\) from the right primary. Here \(X,Y\) denote values in \(V\) from the left and right respectively. We write \(c-p\) for a displacement. The remaining auxiliary data, specified in \S\,\ref{sec:6-5}, will involve histories, a single previous packet with an integer in \([1,109]\), a forecast, bits and a map \(M\to V\). We need no coordinates of magnitude depending on \(g_0\) in these fields.

Use Sections~\ref{ch:2}--\ref{ch:5} at \(D=1\), with only the ordinary trials. After the instruction and auxiliary alphabets are fixed this supplies \(H\). Now take \(b_0,r_b,g_0,R,d\) as in \S\,\ref{sec:5-3}, with \(g_0>1000H\). Use \(B\) for the retained sites there. In particular \(d=10g_0\) is chosen before the exponent. Once \(m_0\) is given use the gap bound \(M_0\) of \S\,\ref{sec:5-3}. All factors of an avoiding word also avoid \eqref{eq:5-4}.

For convenience extend the set of sites past an end \(n_w\) by artificial sites at \(n_w+ag_0\), \(a=1,2,\ldots\). This preserves spacing and from every nonnegative position one finds a site within \(3M_0\). The artificial sites make the successor searches below total. The bounds in \S\,\ref{sec:6-6} will keep them out of every actual step of the main computation. At any site \(p\) use the bounded \(3M_0\)-letter observation of \S\,\ref{sec:5-3}, with time \(\theta_p\) and endpoint \[
                                  h_p=\theta_p+2H .
\] Denote the instruction and correction function of \S\,\ref{sec:4-8} by \((u_p,W_p,\rho_p)\) and \(\beta_p\). If \(v_p z_p\) is the tuple computed with endpoint \(h_p\), for a true continuation to \(q\ge h_p\) let \[
             \gamma_p(q)=\beta_p\big(z_p\cdot g[h_p,q)\big).
             \tag{6.4}\label{eq:6-4}
\] The dot multiplies just the monoid component. Consequently \eqref{eq:4-7} gives \(Y-Xg[p,q)\) on a disagreement, and the table test on a changed tuple works for \emph{every} continuation to \(q\). For any later real site \(j\in B\), the prefix through \(j\) gives a map \[
             b_{p,j}(t)=\beta_p\big(z_p\cdot (g[h_p,j)t)\big),
                        \qquad t\in M .                             \tag{6.5}\label{eq:6-5}
\] This uses \S\,\ref{sec:5-3} and \(j-p\ge g_0>3H\). Thus \(\gamma_p(q)=b_{p,j}(g[j,q))\) for \(q\ge j\). The data at \(p\) are available from a right factor beginning at least \(R\) before \(p\) and extending through \(p+3M_0\), by the past test for \(B\) and the bounded suffix observation. This bound does not enter the controller fields.

\subsection{Distance and the default orbit}\label{sec:6-2}

For each position \(x\) put \[
 \lambda(x)=\mathbf 1\{B\cap[x,x+3R]\ne\varnothing\},\qquad
 \ell(i,j)=\sum_{i\le x<j}\lambda(x)\quad(i\le j).
\] Use an initial fully counted stretch when starting a search at time \(\theta\), putting \[
        d_\theta(j)=\sum_{\theta\le x<j}
                      \mathbf 1\{x<\theta+R+5H\ \text{or}\ \lambda(x)=1\}.
\] The sum is zero if \(j\le\theta\). Write \(d_p^*(j)=d_{\theta_p}(j)\) for an actual site. Three facts explain this modification.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For successive sites \(a<b\) the distance \(\ell(a,b)\) lies in \([g_0,3R+1]\). The last \(\min(b-a,3R)\) positions are counted and no other position needs to be counted except \(a\). For \(p\le\theta\le p+2H\) and \(p\le j\), \(|d_\theta(j)-\ell(p,j)|\le 2R\). The initial stretch changes at most \(R+5H\) summands and the starting position changes at most \(2H\) more. Also \(|d_\theta(j)-d_{\theta'}(j)|\le|\theta-\theta'|\), since increasing the start by one removes at most one and can restore at most that one in the initial stretch.
\item
  For a target \(j\in B\), all \(\lambda(x)\) with \(x<j\) are known from the strict prefix through \(j\). A query reaching across \(j\) already includes that site.
\item
  At a cut \(c\in[p,p+H]\) a right reader can calculate \(d_\theta(j)\) for any supplied \(\theta\in[c-H,c+H]\) and distant site \(j\). Every needed site membership for the sum is at least \(R\) to the right of \(c\), since \(\theta+R+5H\ge c+R\). Candidates for a threshold near \(G\) are also that far away. In particular the reader need not discover the sites immediately following \(p\).
\end{enumerate}

Use the first site \(t\) with \[
                            d_p^*(t)\ge G+e_p                         \tag{6.6}\label{eq:6-6}
\] as \(N(p)\), with \(e_p\) from the actual packet. Here \(N(p)\) denotes a successor, distinct from the clock order \(N\). Its \(\ell\)-step is in \([G-2R,G+7R]\), even for a time anywhere in \([p,p+2H]\). Indeed the threshold is reached after the initial stretch, by unit increments. From the first position reaching it up to the first site at or beyond that position, at most \(3R\) further units can be counted. This is because the interval has no site before its last point. The claimed bounds follow from fact 1 and \(e_p\le g_0/2\).

A right offer at \(c\) uses a provisional start \(c\) itself. Require that the threshold \(G+e\) of the offered packet be at distance strictly greater than \(3H\) from every value \(d_c(t)\), \(t\in B\). Only the first crossing and its predecessor can matter. Thus the same first successor is obtained for every start in \([c-H,c+H]\) by fact 1. A common choice of \(e\) works for all the intended trials of a fixed site \(p\). In the two strips of radius \(5H\) about the thresholds combined there can be at most one value \(d_p^*(t)\), since the whole range has diameter less than \(g_0\), and consecutive distances there increase by at least \(g_0\). Use the other threshold if necessary. This choice is for the offer only. An actual instruction can use either threshold without the clearance condition.

Put \(m_a(p)=N^a(p)\), beginning with \(m_0(p)=p\), where the subscript here is an orbit index. The packet's target is the \(k\)-th site \(q\in B\) in the interval specified by \[
                      G/2\le d^*_{m_{i-1}(p)}(q)\le3G .             \tag{6.7}\label{eq:6-7}
\] If there is no such ordinal the target is absent. There are at most \(4G/g_0\) choices. To test a target at a site \(q\) uses just the prefix through that site. One checks the earlier default steps as far as \(m_{i-1}(p)\) and the count from there, all through \(q\) by fact 2. When the test is made for an offer use its own \(e\) in the first step \eqref{eq:6-6}, then use actual later sites. The orbit can be generated from the right test by fact 3 and the clearance condition.

Every target satisfies \[
                  99.49G<\ell(p,q)<111.01G.                       \tag{6.8}\label{eq:6-8}
\] Indeed add the bounds on \(i-1\) steps to \([G/2-2R,3G+2R]\). Conversely any site \(q\) with \[
                         100G\le\ell(p,q)\le110G                    \tag{6.9}\label{eq:6-9}
\] can be named for any chosen \(e\). Choose \(i\) so that \(\ell(p,q)-(i-1)G\in[G,2G]\). The sum of all errors due to the step lengths and the change of distance is bounded by \((108\cdot7+2)R<G/10\), so \eqref{eq:6-7} holds. Choose the corresponding \(k\). For the clearance choice the same packet names this site throughout all the trial bands. No part of the count depends on intervening unmeasured raw lengths.

\subsection{The deterministic trajectory}\label{sec:6-3}

At a probe \(p\) with incoming history \(A_p\) and value \(X_p\), use the tests \[
 \begin{aligned}
 C_p&:\quad u_p\notin\bigcup A_p,\\
 T_p(q)&:\quad u_t\in W_p\quad
               \text{for every }t=m_a(p),\ a\ge1,\ t<q .
 \end{aligned}                                                       \tag{6.10}\label{eq:6-10}
\] The union here is over the symbol sets in the 120 forecasts. If \(C_p\) holds, the packet has a target \(q\), and \(T_p(q)\) holds, jump to \(q\). Install the specified \(A'\) and \[
                              X_p g[p,q)+\gamma_p(q).               \tag{6.11}\label{eq:6-11}
\] Call this a reset. In every other case move to \(N(p)\), append \(W_p\) to the history, drop the oldest forecast and take the value \(X_p g[p,N(p))\). For auxiliary searches beyond the end, take products of factors clipped at the real end and use the tuple product through \(h_p\) as the initial multiplier of a step, continuing with the clipped product from \(h_p\) onward. This gives total rules even on the artificial extension. The probes of this trajectory are called \textbf{nonvirtual}.

For computations up to a cut we also need a prefix description. Expand a jump by inserting the default probes strictly between its origin and target, with the ordinary history updates and uncorrected products up to each of them. These inserted probes are \textbf{virtual}. By \eqref{eq:6-8} and the minimum default step there are at most 112. Consequently \(W_p\) is still stored at each and \eqref{eq:6-10} forces its test \(C_t\) to fail. Consecutive expanded probes have \(\ell\)-distance at most \(G+7R\), since a reset shortens at most the last step into its target. Nonvirtual probes have gaps of at most \(112G\) in this distance.

Here is a precise prefix test for the expansion. After a restart generate the default probes, testing possible reset endpoints in increasing site order. Before inserting a default probe at the current site \(j\), test whether an earlier probe since the restart, including the restart probe itself, makes a successful jump to \(j\) on the default orbit. If so, install its target history and \eqref{eq:6-11} and start again there. Otherwise record a default probe at \(j\) if one is due. A reset at a default probe takes priority.

For correctness, consider a stretch from one restart. Along the default orbit a successful jump precludes every later origin strictly before its target, because each of those probes fails \(C_t\). Thus two successful jumps computed on that orbit with origins \(p<p'\) must have first target at most \(p'\). The order of their endpoints is the order of their origins. The first successful endpoint encountered by the prefix test therefore comes from precisely the first successful origin. The inserted probes and incoming values agree with the expansion. Induction after a reset proves the assertion for the whole trajectory, including the possibility of no further jump.

For real sites all required decisions through \(j\) use only \(w[0,j)\). Every earlier time and instruction is settled by \S\,\ref{sec:5-3}. The question whether a target is \(j\) uses the earlier probes and the counts through \(j\) by \S\,\ref{sec:6-2}. In particular no test at this stage asks whether a target exists somewhere beyond \(j\). Formula \eqref{eq:6-4} gives the correction at \(j\). Thus we know the history and value on arrival at an expanded probe before reading its own instruction. At a nonvirtual probe the original deterministic rule can be restarted with that history and value. Nothing about the possible later failure of an earlier proposal is needed to determine the subsequent nonvirtual probes.

\subsection{A possible jump across an outgoing probe}\label{sec:6-4}

Let \(j\) be an expanded probe on the default stretch from the most recent reset, or from the initial probe if there has been no reset. Search for an earlier probe \(p\) on this stretch at most 119 probes back, satisfying \(C_p\) and with \(u_t\in W_p\) on all intervening probes \(p<t<j\). Include the beginning of the stretch among the candidates. On a reset at \(j\) the new stretch has no earlier probes. There is at most one such \(p\), since the forecast of the first would still be present at the second, contradicting the latter's \(C\). Call \(p\) a surviving proposal, whether or not it will ever succeed.

If an actual jump crosses \(j\) strictly, its origin survives by \eqref{eq:6-8}. Write \(j=m_a(p)\) and put \(r=i_p-1-a\). When \(r\le-4\), any target of this proposal lies strictly before \(j\), since four default steps exceed \(3G+2R\) in \(\ell\). Discard this proposal. For \[
                              -3\le r\le0                            \tag{6.12}\label{eq:6-12}
\] reject \(j\) as an outgoing probe. For \(r\ge1\) transmit \[
                          r,\ \rho_p,\ W_p,\ b_{p,j}.               \tag{6.13}\label{eq:6-13}
\] Its target test \eqref{eq:6-7} starts at \(m_r(j)\). To decide whether it crosses \(j\) require a target \(z'\) and \(u_t\in W_p\) from \(j\) inclusive on the default orbit strictly before \(z'\). Together with survival these are exactly the remaining requirements of \eqref{eq:6-10}. They suffice by the order argument in \S\,\ref{sec:6-3}, since no earlier successful endpoint was passed without resetting. If there is no crossing, \(j\) is nonvirtual. In particular a replacement instruction at \(j\) satisfying \(C_j\) rules out a crossing, since any transmitted \(W_p\) is still in \(A_j\).

\textbf{Availability of an outgoing probe.} Fix a nonvirtual \(q\) at \(\ell\)-distance at least \(110G\) from the chosen restart. We claim there is a nonrejected expanded probe \(j\) with \[
                           100G\le\ell(j,q)\le110G.                 \tag{6.14}\label{eq:6-14}
\] Choose the first expanded probe at or after the point \(110G\) back from \(q\) in measured distance, and likewise at \(102G\) back. These probes exist by the maximum step in the expansion. Their distances to \(q\) lie respectively in \([108G,110G]\) and \([100G,102G]\), since one step costs less than \(2G\). Their mutual distance lies between \(4G\) and \(10G\).

If both are rejected, each rejecting origin precedes its probe by at least 99 default steps, of cost greater than \(98G\) in total. Both origins are therefore before the earlier probe. Since each survives from its origin up to its respective probe, the two probes lie on the same stretch between resets. Distinct origins are impossible. The earlier forecast would still be present at the later origin and contain the symbol tested there. For the same origin, \eqref{eq:6-12} allows at most three steps between the two probes, of total cost less than \(4G\). This is a contradiction.

\subsection{Tests on a factor boundary}\label{sec:6-5}

The two tests at a cut \(c\) use independent claims. A claim consists of the requested instruction \((u,W,\rho)\), numerical values \(X,Y\), an incoming history and either \eqref{eq:6-13} or an absence symbol. Matching tags imply equal claims. We use the bound \(L\) from \S\,\ref{sec:6-6}.

\textbf{Left test.} From the initial probe or a supplied nonvirtual restart run the prefix computation to a nonrejected expanded probe \(j\) with \(j\le c\le j+H\). Check the incoming history and the surviving data in the claim. Require the trial left test on the letters \([j,c)\) and \[
                  X=X_j,\qquad u\notin\bigcup A_j.                 \tag{6.15}\label{eq:6-15}
\] In particular the actual instruction at \(j\) is not needed on this side.

\textbf{Right test.} Use the first \(1000L\) letters of the factor beginning at \(c\). Choose a right tag with its own claim, satisfying \S\,\ref{ch:4} and \eqref{eq:5-2} with the provisional tile. Require its proposed time \(\theta'\) to lie in \([c-H,c+H]\). Require the set of readings of \S\S\,\ref{sec:4-6}--\ref{sec:4-8} to be nonempty. Each reading gives an instruction, a putative product \(\Pi(vz)\) and a function \(t\mapsto\beta(z\cdot t)\) on \(M\). We impose two conditions for a proposed restart at a site \(q\) with \(R\le q-c\le L/2\), history \(A'\) and value \(Y\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  With the offered packet from the right claim, starting the first search at time \(c\), require the clearance of \S\,\ref{sec:6-2} and a target equal to \(q\). Require the packet's installed history to be \(A'\) and \[
               u_t\in W\quad\text{on the offered default probes
                             strictly before }q.                   \tag{6.16}\label{eq:6-16}
  \] The probes in \eqref{eq:6-16} begin at the first successor obtained with time \(c\). Every one lies at least \(R\) beyond \(c\).
\item
  For \textbf{each} reading, use its instruction as the instruction of a provisional initial probe. Give this probe the incoming history, value \(X\) and surviving data of the right claim. Start its first search at \(\theta'\) with the bit of the reading. Put \(h'=\theta'+2H\). In any product from that probe to a distant \(t\) use \(\Pi(vz)g[h',t)\), and evaluate the correction by \eqref{eq:6-4} with the claimed data. If \eqref{eq:6-13} is present, resolve it by \S\,\ref{sec:6-4} using this reading's default orbit. If the earlier jump crosses and ends at \(z'\), install its specified history and the value \[
             X g[j,z')+b_{p,j}\big(g[j,z')\big),                  \tag{6.17}\label{eq:6-17}
  \] where both occurrences of \(g[j,z')\) use the putative product just specified. Continue at \(z'\). If there is no crossing, use the deterministic rule from the initial probe itself. Require that this procedure reach \(q\) as a nonvirtual probe with exactly \(A',Y\). Passing strictly beyond \(q\), including by a crossing that ends later, fails this check.
\end{enumerate}

Here is how to interpret the second condition entirely within the right factor. In coordinates with \(c\) at \(H\), put a dummy initial site at zero with time \(\theta'+H-c\in[0,2H]\). After it keep only sites with coordinates at least \(H+R\). Their true membership and local data are available on the observation window, with the conventions at the end of \S\,\ref{sec:6-1}. The resulting site set has the same spacing and density bounds, since from the start of the retained suffix one finds a site within \(2M_0\) including the artificial end sites. For the initial search every query of \(\lambda\) already starts in the retained suffix by \S\,\ref{sec:6-2}. All sites near the first threshold, and all later sites used, are also there. Thus omitting the other sites has no effect. For the first product the initial probe's position is immaterial, as the supplied product reaches through \(h'\) on the observed side. A surviving countdown is positive, so even a crossing resolved by \eqref{eq:6-17} ends well beyond \(h'\). This also explains why we excluded \eqref{eq:6-12}.

\textbf{Soundness.} Start the left computation at a true nonvirtual restart or the true beginning. On agreement, \eqref{eq:5-3} gives the true time and the right set contains the true reading. The hypotheses of the preceding paragraph apply, so the reset test resolves any crossing exactly. Formula \eqref{eq:6-17} is correct because the incoming value at a virtual probe is the uncorrected product from the crossing origin and \eqref{eq:6-5} carries its correction. The demanded restart at \(q\) is therefore genuine.

On disagreement the instruction at \(j\) uses the left \(u\) and the right \(W,\rho\). By \eqref{eq:6-15} the probe passes \(C_j\), hence is nonvirtual. The first step is the offered one by clearance. Condition \eqref{eq:6-16} gives \(T_j(q)\), making the jump genuine. The correction is \(Y-X_jg[j,q)\) by \eqref{eq:4-7} and \eqref{eq:6-4}, so the restart is again correct. This inference uses the offer independently of any alleged common data, which is why the right test requires at least one reading.

\textbf{Existence.} Fix a nonvirtual \(q\) and a nonrejected \(j\) from \eqref{eq:6-14}. Use true values \(X_j,X_q\) and the true histories \(A_j,A_q\) in the requested data, together with the true surviving data. Choose any \(u\) satisfying \eqref{eq:6-15}. Such a symbol exists because at most \(120^2\) symbols occur in \(A_j\). Choose the clearance bit and packet naming \(q\) by \S\,\ref{sec:6-2}. Take \(W\) containing the symbols of the offered default probes strictly between \(j\) and \(q\), fewer than 120 by \eqref{eq:6-8}. These choices work simultaneously for every \(c\in[j,j+H]\).

Apply the local trial lemma with this claim. The true reading passes the second condition by the trajectory computation. On every extra reading the instruction is the requested one. Its symbol rules out the survivor by \eqref{eq:6-15}. Clearance and \eqref{eq:6-16} make it jump to \(q\), and \eqref{eq:4-2} gives value \(Y\) using that very reading's product. This verifies the universal test and supplies a matching cut whenever the margins of \S\,\ref{sec:6-6} hold.

\subsection{Ends of words and finite factors}\label{sec:6-6}

Put \[
                 L=10^4(1+G/g_0)M_0 .
\] From any position \(x\), a site occurs in \([x+g_0,x+g_0+3M_0]\). Its last \(g_0\) positions are counted in \(\ell\). Thus every stretch of \(4M_0\) letters gains at least \(g_0\) in \(\ell\), and a stretch of \(L/10\) gains at least \(200G\). This estimate includes the artificial continuation and the right computation with a dummy site. In particular every default step or successful jump has raw length less than \(L/10\).

The same window bound suffices to decide an individual step, with a further \(3M_0\) letters for reading the last sites. Indeed at most 108 default steps lead to the reference in \eqref{eq:6-7}. For existence or absence of the target one can read through the first site exceeding the upper threshold there, with overshoot at most \(3R+1\) by the waiting argument for \eqref{eq:6-6}. The same search starting at the current probe suffices for a survivor with its positive countdown, at most 109 as encoded and at most 108 on an actual report. To check the forecast it suffices to go to the first default probe at or beyond the target, at most one further step. All these searches, including the clearance check in the offer, cost less than \(120G\). In the right test no new proposal after the demanded \(q\) has to be considered. Since \(q-c\le L/2\) and \(10M_0<L/10\), the test uses strictly less than the specified window of \(1000L\) letters. Its outcome on avoiding words is unchanged if this window is extended. A putative initial record uses the stated bounds on its time and packet, and a malformed report can be rejected. On genuine factors the artificial end cannot affect these tests.

On the whole word begin at the first site \(s\) at or after \(10R\) with empty history and \(xg[0,s)\). Run the deterministic rule while the current nonvirtual probe \(p\) satisfies \(p+L\le n_w\), where \(n_w\) is the word length. At the first later probe finish by multiplication with the remaining raw product. If there is no initial site in range take the raw action on the word. The lookahead bound ensures that every executed step uses true sites and products. Every decision and additive correction is independent of the initial \(x\). Distributivity and multiplication of successive products therefore give the affine output \(xT(w)+\gamma(w)\) in \eqref{eq:6-2}.

The following languages consist of bounded words satisfying the indicated tests on the factor alone. All choices on a factor are existential. One may reject factors outside the avoidance condition.

\begin{itemize}
\tightlist
\item
  \(E_{xy}\) uses length at most \(5000L\) and the whole-word rule with input \(x\) and output \(y\).
\item
  \(P_x\) uses length in \([1000L,2000L]\). Start at the beginning as above and apply the left test of \S\,\ref{sec:6-5} at the end of the factor. Use the prefix computation through the proposed outgoing probe, with no end truncation.
\item
  \(U_0\) uses length in \([1000L,2000L]\). Apply the right test at the beginning and, from its supplied restart, the left test at the end as for \(P_x\).
\item
  \(Q_y\) uses length in \([1000L,3000L]\). Apply the right test at the beginning and from its supplied restart finish by the deterministic rule including the end truncation, with output \(y\).
\end{itemize}

In an avoiding word every factor is again avoiding. The right test is preserved when a next cut is chosen, since only the first \(1000L\) letters are used. Its supplied restart has at least \(R\) letters of known past in the new factor, so all subsequent site predicates agree with those in the whole word. At the outgoing probe all earlier site data are settled by the prefix through that probe, by \S\,\ref{sec:5-3}. Whenever an outgoing boundary is used, at least \(1000L\) letters follow it, so no end truncation could have intervened. Thus at each boundary of any factorization the soundness assertion of \S\,\ref{sec:6-5} transfers a genuine restart to the next factor. The remaining suffix computation from that restart gives the same final value by \S\,\ref{sec:6-3} and the common true end. Induction gives soundness in \eqref{eq:6-2}.

For completeness use \(E_{xy}\) through length \(5000L\). On a longer word take a first cut, and then while more than \(3000L\) letters remain take another, each time between \(1000L\) and \(2000L\) from the current beginning. To see that this is possible, measure from that beginning. The initial or incoming probe lies within \(L\). Take the first nonvirtual \(q\) at or past \(1200L\). It lies before \(1200L+L/10\), since the trajectory continues that far and every step is shorter than \(L/10\). The measured length from the starting probe exceeds \(110G\), so \S\,\ref{sec:6-4} gives \(j\) satisfying \eqref{eq:6-14}. We have \(j\le q-G\) and \(j>q-L/10\). Section~\ref{sec:6-5} supplies a cut \(c\in[j,j+H]\), inside the requested interval, and the restart at \(q\) satisfies \(R\le q-c\le L/2\). The new suffix has at least \(1000L\) letters, so its incoming test is fixed before the next cut. This process terminates with a legal last factor, proving \eqref{eq:6-2}.

\subsection{Extracting the morphism}\label{sec:6-7}

Write \(D_{xy}=E_{xy}\cup P_x U_0^* Q_y\). The avoidance language \(A_{d,m_0}\) is star-free. It is the complement of the finite union of \(\Sigma^*u^{m_0}\Sigma^*\) over \eqref{eq:5-4}, where \(\Sigma^*\) itself is the complement of \(\varnothing\). With the specified \(\mathbb F_2\) action, \[
 A_{d,m_0}\cap T^{-1}(F)
  =
 A_{d,m_0}\ \cap\
 \bigcup_{\substack{s\in F\\ y\in V}}
                \left(D_{0,y}\cap D_{e_1,y+e_s}\right).
\] Indeed the two outputs differ by \(e_1T(w)=e_{T(w)}\) and the basis vectors are distinct. The only starred language is the finite language \(U_0\). Intersection is available by complement and union. This proves Theorem~\ref{thm:6-1}.\qed

Simply taking the union over \(m_0\) gives infinitely many expressions. The factor lengths, the onset of the end rule and the observation window can all depend on \(m_0\). The next sections handle the unrestricted problem with one finite construction.

\sourceNote{\emph{Lean references.} The outgoing probe and prefix computation use \texttt{GSH.\allowbreak{}Avoider.\allowbreak{}Chart.\allowbreak{}Valid.\allowbreak{}outgoing}\firstsource{039} and \texttt{GSH.\allowbreak{}Avoider.\allowbreak{}Chart.\allowbreak{}Valid.\allowbreak{}gate\_real}\firstsource{040}. See \texttt{GSH.\allowbreak{}Avoider.\allowbreak{}Inputs.\allowbreak{}boundary}\firstsource{041} and \texttt{GSH.\allowbreak{}Avoider.\allowbreak{}Inputs.\allowbreak{}split}\leansource{041} for the two factor directions, \texttt{GSH.\allowbreak{}Avoider.\allowbreak{}Inputs.\allowbreak{}graph\_value}\firstsource{042} for the affine graph and \texttt{GSH.\allowbreak{}product\_avoidance}\firstsource{043} for the theorem.}

\section{Many physical positions in one angular unit}\label{ch:7}

The local trial lemma needs only the bounded uncertainty in \eqref{eq:4-3}. The placement problem has a stronger requirement. After choosing one arithmetic witness we still want to vary a cut to meet local congruences and avoid a few forbidden intervals. We arrange this with two scales of tags and show how the scalar determines which scale to read.

The key case is a disagreement in the fine tag alone. Both sides then use the same coarse name, so the fine tag needs to reveal just that name's early data. The danger is a false fine signal in the presence of a coarse disagreement. We will use two short lists, with different tolerances, to prevent this signal from overruling a genuine coarse report.

\subsection{The extra requirement}\label{sec:7-1}

Keep \(P_0=DN\), the scalar \(\xi=Dt+r_p\) and the point \(s_p=p+\xi\) of \eqref{eq:5-1}. Section~\ref{ch:2} supplies \textbf{coarse} tags, angular summands \(a,b\) and a report at \(t\). A coarse primary may prescribe an \textbf{active} choice of physical remainder for an \(A_h\) trial. A \textbf{passive} choice fixes the physical remainders in advance. We use it in particular for \(P_h\) and the extra trials of \S\,\ref{sec:4-9}. This distinction has no effect on which coarse module owns the tag.

Fix positive coprime integers \(m,b_0\), put \(\mu=mb_0\), and fix a bound \(K\) on extra exclusions in \S\S\,\ref{sec:7-7} and \ref{sec:7-9}. Here \(b_0\) is a stride for a congruence test. We will fix a fine order \(d_*\) divisible by \(\mu\), then take \(D=d_*D'\) for a positive integer \(D'\). At an active trial the construction gives all the following choices.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  When requesting the coarse tag, prescribe \(0\le y<D'\).
\item
  After the coarse tag and angular summands have been found, choose any one of eight ordered bands inside \[
              [p+Da+d_*y,\ p+Da+d_*y+d_*) .
  \] Points in different bands have distance greater than \(3b_0+1\).
\item
  In that band prescribe any residue of the cut modulo \(\mu\). This last choice may depend on which positions are forbidden.
\end{enumerate}

For example, take further coprime moduli \(m',m''\) with \(m'm''\) coprime to \(d_*\) and dividing \(D'\). Then the base \(p+Da+d_*y\) can be prescribed modulo both by the choice of \(y\), independently of the still unknown \(a\).

Why use additional tags? Suppose \(\xi\) is divisible by \(D\) and \(c=p+Da+\alpha\) with \(0<\alpha<D\). The right then needs remainder \(-\alpha\) modulo \(D\). If \(\beta=-\alpha\) and the same right can match a smaller positive left remainder \(\alpha'\), their sum \(\alpha'+\beta\) is negative. There is a borrow in the angular digit. Merely leaving a whole interval of remainders free on one tag need not give the desired ordinary sum. We will allow the different choices to use different fine tags. A fine mismatch on one coarse tag will itself report a direct instruction.

\subsection{Physical arithmetic}\label{sec:7-2}

Let \(z\) be the ordinary end of the tile of \(p\) and \(z'\) the ordinary end of a provisional tile chosen on the right. Write \(\eta_0=\mathbf 1_{\{p=z\}}\), so \(\xi=z-1-p+\eta_0D\). Include a bit \(\eta\) in each coarse primary. The left and right tests use \[
\begin{aligned}
             X&=c-p=Da+\alpha, & 0&\le\alpha<D,\\
             Y&=z'-1-c+\eta D=Db+\beta, & -D&<\beta<D .
\end{aligned}                                                       \tag{7.1}\label{eq:7-1}
\] The second equation uses the right bit. When the right grid is a translate, first pull back \(z'\) and \(c\) by that translation. A physical tag consists of a coarse tag and, for an active choice, a fine tag. Equality of both components is called agreement.

On agreement the arithmetic tests below give \(0\le a+b<N\) and \(0\le\alpha+\beta<D\). In mode \(\eta=1\) require an extended provisional tile on the right. Also ask, on \textbf{each} arm, for a possible opposite arithmetic witness with the same tag and \[
                       a+b=0,\qquad \alpha+\beta=D-1.
\] This is a unilateral test, made before asking for these extra witnesses on the opposite arm. It forces both equations on agreement. Indeed, exchanging the two partners preserves the sum of the two angular totals and the sum of the two remainder totals. The new angular totals are nonnegative and their sum is zero. The new remainder totals are at most \(D-1\) and their sum is \(2(D-1)\).

In mode zero, \eqref{eq:7-1} puts \(p\) in \([z'-P_0,z')\). In mode one it gives \(p=z'\). Thus in both cases the provisional tile is the true one, \[
             t=a+b,\qquad r_p=\alpha+\beta,\qquad s_p=c+Y .
\] Conversely the true tile and \(\eta=\eta_0\) work for every realization of these ordinary sums. In mode one the opposite witnesses are the arms themselves.

For a contact at which the angular rule is to be used, assume \[
                 z-z'=jP_0+\epsilon,\qquad |\epsilon|\le C,
                  \qquad C=100 .                                   \tag{7.2}\label{eq:7-2}
\] In the ordinary range of \S\,\ref{sec:5-1} one can take \(|\epsilon|\le1\). In a translated comparison one needs the corresponding estimate in common coordinates. Cases settled by a separate priority before the angular rule do not need this hypothesis. Set \(k=\lfloor(\alpha+\beta+\epsilon)/D\rfloor\). Then \[
\begin{aligned}
        \xi&=[X+Y+D(\eta_0-\eta)+\epsilon]_{P_0},\\
          t&=[a+b+\eta_0-\eta+k]_N,\\
  r_p-\alpha&=\beta+\epsilon-Dk,\qquad |k|\le C+3 .
\end{aligned}                                                       \tag{7.3}\label{eq:7-3}
\] The bound follows at once from \eqref{eq:7-1}. Put \(r=[r_p]_{d_*}\) and \(r_0=105\). Thus the angular distance from \(a+b\) to \(t\) is at most \(r_0\) and the distance from \(\alpha+\beta\) to \(r\) modulo \(d_*\) is at most \(C\). We will even allow angular error \(r_0+1\) in the coarse tests. For the sharper tile estimate \(|\epsilon|\le 1\), replacing \(C\) by one in this calculation gives angular error at most five.

\subsection{A uniform row bound}\label{sec:7-3}

The physical equation in \eqref{eq:7-3} has only \(3(2C+1)=603\) possible errors \(e=D(\eta_0-\eta)+\epsilon\), independently of \(D\). In \eqref{eq:4-5} allow every such error and use the whole physical range of the putative left summand. For any intended displacement \(\ell\) the right summand is \(\xi-\ell\). Thus the target remainder cancels in the absolute caps of \S\,\ref{sec:4-5}, even when it varies on the \(A\) trials. For the relative caps on the \(P\) trials we will choose a common offset, including the remainder. The same argument applies to the translated range at the end of \S\,\ref{sec:4-9}. Consequently \eqref{eq:4-6} gives \[
                      C_{\rm row}=5000|\mathcal A|^2 .             \tag{7.4}\label{eq:7-4}
\] On agreement, \eqref{eq:2-8} fixes the relative caps because \[
                  [\xi]_{\widehat L_i}-X=D(v_i(t)-a)+\beta
\] for all the required levels. The right may keep its witnessing \(b,\beta\) fixed while considering alternative left summands.

In particular we can choose \(n\) in \S\,\ref{sec:4-1} \textbf{before} the fine order. The mixed application has \(s=n+4\) coarse modules. More generally, it suffices to know an upper bound \(s\) at this point. We also fix a finite set of data \(E\) sufficient for the direct rule after projecting a primary. It may contain all the bounded fields of \S\,\ref{sec:4-8}, including the rows for every ordinary family. A period word supplied at its own stage, a late guard and a complete coarse tag are all unnecessary in \(E\).

\subsection{The fine tags}\label{sec:7-4}

Put \(J=1+4s\). A \textbf{fine label} \(L\) consists of

\begin{itemize}
\tightlist
\item
  a level \(h\) and a datum \(e\in E\), to be read as the ordinary primary \((A_h,e)\),
\item
  a group \(g(L)\) among \(2J+3\) groups,
\item
  a copy number among \(10J+K+10\) copies.
\end{itemize}

Every group and every copy are available for every \((h,e)\). Use the preliminary clock of \S\S\,\ref{sec:2-3}--\ref{sec:2-4} with tolerance \(r_0\), seven clones of each fine label, and auxiliary fields for a band \(i\in\{0,\ldots,7\}\) and phase \(f\in[0,\mu)\). There are no prescribed digit positions in this clock, so the proof in \S\,\ref{sec:2-4} needs just seven clones. At most four are excluded by \(S\) there and at most two by the reported pair. The preliminary report \(P_{\rm f}\) is obtained by forgetting the clones. Keep the original full report for the uniqueness argument in \S\,\ref{sec:7-11}.

Use the existing bit words of the preliminary tags, of length \(l\). For each group add two layers of \(l\) digits each. Each digit has the same radix and uses constants \(\lambda_L\) at cyclic distances greater than \(4r_0\) from each other. The preliminary report ignores the additional digits. The following instructions use the signed complements of \S\,\ref{sec:2-3}, so that for each tag each total digit is still possible.

\begin{itemize}
\tightlist
\item
  In a tag's own group use its bit word in both layers. A zero bit fixes the left digit at zero. A one bit fixes the right digit at \(\lambda_L\) for the tag's fine label \(L\).
\item
  In every other group the first layer has left digits zero throughout and the second layer has right digits zero throughout.
\end{itemize}

In a layer of a group, say that \(L\) of that group is \textbf{indicated} if at least \(2l/9\) digits are within the test radius of \(\lambda_L\) cyclically. Use narrow radius \(r_0\) and wide radius \(2r_0\). Even at the wide radius a digit supports at most one label, so a layer indicates at most four. The fine signal is \[
 Q(r)=L\quad\text{if }P_{\rm f}(r)=(L,L)
   \text{ and both layers of }g(L)\text{ indicate }L
   \text{ at the narrow radius}.
\] It is \(\bot\) otherwise. The tests here use the canonical digits of \(r\). In particular \(Q\) is single valued.

Here are the packing details. Let \(W\) be the product of the radices of the preliminary and added digits, in any fixed order. Write \(u_L,u_R\) for their two signed packed values, of absolute value less than \(W\). Use \[
     P=10\mu,\qquad H_{\rm f}=PW,\qquad d_*=26H_{\rm f},
            \qquad b_i=2+3i .
\] For a tag with auxiliary values \(i,f\) take fine summands \[
     x=f+Pu_L+H_{\rm f}b_i,\qquad
     x'=u+Pu_R+H_{\rm f}(v-b_i),
       \qquad 0\le f+u<P,\quad 0\le v<26 .
\] In addition to each arm passing its own preliminary tests, require existence of some opposite preliminary arm on that tag. As in \S\,\ref{sec:2-5} this deletes only unused tags. We have \(|x'|<d_*\) and \[
           0\le x<d_*,\qquad [x]_\mu=f,\qquad
           H_{\rm f}(b_i-1)<x<H_{\rm f}(b_i+1).
\] These eight open bands have the required gaps. On agreement all totals are ordinary, with no carries. To realize a given \(0\le r<d_*\) with prescribed \(L,i,f\), request these data at the middle digits of \(r\). Choose \(u=[r]_P-f\) and \(v=\lfloor r/H_{\rm f}\rfloor\). The result has \(x+x'=r\). The bottom and top digits are ignored by \(P_{\rm f},Q\).

On any two fine arms whose sum is within \(r_0\) of \(r\) modulo \(d_*\), each canonical middle digit of \(r\) lies within \(r_0\) of its raw signed sum. Indeed the carry bound of \S\,\ref{sec:2-5} is \(\max(2,|z|)\) for incoming error \(z\). It applies starting at the bottom digit. Thus \textbf{different fine tags with the same fine label \(L\) force \(Q(r)=L\)}. The preliminary report forces \((L,L)\), and in each of the two additional layers at least \(2l/9\) positions have bits \((0,1)\) in order, hence raw sum \(\lambda_L\).

An active coarse tag will include a fine label \(L\) and a proposed fine residue \(k_{\rm f}\in[0,d_*)\). Require on both arms that the fine tag has label \(L\) and that its claimed preliminary report after projection is \(P_{\rm f}(k_{\rm f})\). If this report is a self-pair \((A,A)\), require \(g(A)\ne g(L)\). In that group check the narrow indication of \(A\) in the first layer on the raw right digits, and in the second on the raw left digits. In each case require the result to equal that computed from \(k_{\rm f}\). On agreement the digits being checked are exactly the total digits in those layers, by the zero rule for other groups. Thus \(Q(r)=Q(k_{\rm f})\). We have verified the signal without asserting \(r=k_{\rm f}\). On the intended realization take \(k_{\rm f}=r\) and avoid the one possibly excluded group.

\subsection{Combining the two scales}\label{sec:7-5}

Choose \(D=d_*D'\). The coarse primary carries the following choices.

\begin{itemize}
\tightlist
\item
  \textbf{Active.} Specify \((L,k_{\rm f},y)\) with \(0\le y<D'\). Check that the primary projected to its family and direct data is exactly the \((A_h,e)\) carried by \(L\). Require the fine witnesses of \S\,\ref{sec:7-4} and set \(\alpha=d_*y+x\), \(\beta\equiv x'\pmod{d_*}\). The right also checks \(|\beta|<D\) and \(0\le\alpha+\beta<D\) for \textbf{every} left remainder allowed by this choice and fine tag.
\item
  \textbf{Passive.} Specify \((a_0,r_1)\) in \([0,D)^2\). There is no fine tag. Require \(\alpha=a_0\) and \(\beta=r_1-a_0\). Use \(Q([r_1]_{d_*})\) as the proposed signal.
\end{itemize}

The universal right check loses no active choices. Indeed choose \(x+x'=r\), put \(\beta=r_p-\alpha\), and consider another \(\widetilde\alpha=d_*y+\widetilde x\) on that tag. Then \[
                 \widetilde\alpha+\beta
                  =d_*\lfloor r_p/d_*\rfloor+\widetilde x+x'
\] is ordinary since \(0\le\widetilde x+x'<d_*\). Passive choices work for every desired \(\alpha\) by taking \(a_0=\alpha,\ r_1=r_p\). Together with \S\,\ref{sec:7-2} this proves the ordinary-sum assertions.

For the comparison of different arms project each full coarse label to a value in a finite set \(\mathcal V\). The projection is \((L,k_{\rm f})\) for an active label and \(([a_0]_{d_*},[r_1-a_0]_{d_*})\) for a passive label, with the two types distinguished. Add this right test on active tags. In every group other than \(g(L)\) the wide indications of the first layer on the raw right digits must equal the wide indications read there on \(k_{\rm f}\). This passes on the intended realizations by the zero rule and \(k_{\rm f}=r\), independently of the chosen band and phase.

For a pair of projections \(e,e'\) in left-to-right order define a set \(F(e,e')\) of fine labels. Include every label in the group of either active member. In each other group include all labels given by the following \textbf{wide} test.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1550}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1600}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.6850}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Left}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Right}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Layer and value at which to test}
\end{minipage} \\
\midrule
Active & Active & First layer of the proposed right \(k_{\rm f}\) \\
Active & Passive & First layer of the passive right residue \\
Passive & Active & Second layer of the passive left residue \\
Passive & Passive & First layer of the sum of their respective left and right residues modulo \(d_*\) \\
\bottomrule
\end{tabular}}\par\medskip

This adds at most four labels in each of the other groups. At any contact satisfying \eqref{eq:7-2}, \[
                      Q(r)=L\quad\Longrightarrow\quad
                                  L\in F(e,e').                     \tag{7.5}\label{eq:7-5}
\]

To see this, suppose \(g(L)\) is outside the groups already included. With two active members the left contributes zero in the first layer. The narrow indication on the true total gives a wide indication on the raw right digits by the carry bound of \S\,\ref{sec:7-4} and \eqref{eq:7-3}. The extra right test transfers it to \(k_{\rm f}\). With one active member use the layer where that member contributes zero. The passive residue can be represented by its canonical digits, which obey the same carry bound. With both passive members use the canonical representation of their sum and compare to \(r\) by the same estimate with the other summand zero. This proves \eqref{eq:7-5}.

\subsection{Two short lists in the angular clock}\label{sec:7-6}

Given only \(t\), we want a short list of possible pairs of coarse projections. We need it both at the true \(t\) and at a nearby nominal sum. Put \[
            \delta_-=\lfloor\delta/3\rfloor,\qquad
            \delta_+=\delta,\qquad \delta_-\ge r_0+5 .
\] Here \(\delta\) is the digit tolerance in the coarse report. It may be increased further at the coarse stage.

For either \(\nu=\delta_-,\delta_+\) form the list \(S_\nu(t)\) from the canonical angular digits \textbf{before} the priority and filtering tests of \S\,\ref{sec:2-6}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use the common cyclic sum with tolerance \(s\nu\). Include the ordered pair of different full labels reported there, if any.
\item
  In every module use the bit digits of \S\,\ref{sec:2-4} at tolerance \(\nu\). For each full label indicated by at least \(2l/9\) positions include its self-pair. Here \(l\) is the length for this module.
\end{enumerate}

Keep the full pairs for the arithmetic verification and project both entries to \(\mathcal V\) for \S\,\ref{sec:7-7}. We denote either version by \(S_\nu\). By \eqref{eq:2-1} the common sum contributes at most one pair. Each module contributes at most four. Thus the list has size at most \(J\).

For distinct coarse tags and an angular total \(t\) within \(r_0+1\) of \(a+b\), the ordinary report gives the two full labels in order. Moreover their pair occurs in \(S_{\delta_-}(t)\). Indeed the error at each reporting digit is at most \((r_0+1)+4\) by \S\,\ref{sec:2-8}. To see the allowance of four even with a signed guard, use an agreeing left witness for the right, change from its guard to the actual left guard, then compare the two signed digit expansions. The change of guard has magnitude less than twice the guard order, which divides each module weight. Thus the first division costs at most two more units of error, and two more suffice in the digit comparison of \S\,\ref{sec:2-5}. For different full labels sum the errors on the common digits. For identical full labels the two tags belong to the same module. Its ordered bit positions give the asserted self-pair.

If \(t,t'\) are within \(r_0+1\) cyclically then \[
                       S_{\delta_-}(t)\subseteq S_{\delta_+}(t').     \tag{7.5a}\label{eq:7-5a}
\] Indeed each canonical digit changes by at most \(\delta_-\) cyclically, by ordinary division. Thus an indication at one of the counted positions stays an indication at the wider radius. The common sum changes by at most \(s\delta_-\), and \(2\delta_-\le\delta_+\).

Both full lists can be supplied as auxiliary fields of each coarse tag and verified at \(a+b\) on \textbf{coarse} agreement alone. The common cyclic sum is determined by the right and the fixed common left contributions. In foreign modules the left bit digits are zero. In the tag's own module ask for two count tables on the very same bit word of \S\,\ref{sec:2-4}. At a one bit the left knows the digit sum on agreement. It verifies the indicated counts at both tolerances. At a zero bit the right knows the sum and adds those counts. Thus for a fixed right on a coarse tag the two lists agree for all possible matching lefts. On the right require at least one such arithmetic left witness and check the claimed lists against it.

For completeness, the two tables preserve simultaneous coverage. Use as pattern letter the pair of classifications at a position, each a full label or blank. Use a column for each pair (tolerance, full label), with the requested count of one bits of that classification. Both patterns and column indices can be included in one finite alphabet, with dummy columns set to zero. These are allowed table functions in the bit construction of \S\,\ref{sec:2-4}. The wide columns are the original counts. All previous restrictions on the bit word and requests for fixed positions are retained. The lists range over a finite set already known from the full labels, independently of the concrete tags and bit lengths. On an intended realization request the lists computed from the target \(t\).

\subsection{The decision at an actual origin}\label{sec:7-7}

On an active coarse tag with fine label \(L_0\) impose the additional test \[
           L_0\notin\bigcup_{(e,e')\in S_{\delta_+}(a+b)}
                                      F(e,e').                     \tag{7.6}\label{eq:7-6}
\] Use its claimed wide list so that the test is unilateral. It is valid at the nominal sum on every coarse agreement, including one with unequal fine tags.

For a desired \((A_h,e)\) at a given scalar, the lists at \(t\) and the preliminary report at \(r\) are known before choosing any arithmetic witnesses. Avoid at most \(2J\) entire groups excluded by the list in \eqref{eq:7-6} with \(a+b=t\), and the one group possibly excluded by \(P_{\rm f}(r)\). In a remaining group at most \(4J\) labels are excluded by \eqref{eq:7-6}. There are enough copies for \((h,e)\) even with \(K\) further individual labels forbidden. Request such a label, \(k_{\rm f}=r\), and the chosen \(y\). This makes all the choices of \S\,\ref{sec:7-1} available on each requested coarse realization.

Here is the rule at the origin. Compute \[
              M(t,L)\ \Longleftrightarrow\
                    L\in\bigcup_{(e,e')\in S_{\delta_-}(t)} F(e,e').
\] If \(Q(r)=L\ne\bot\) and \(M(t,L)\) fails, use \((A_h,e)\) from \(L\) for \textbf{both} entries of the reported pair. Otherwise use the original coarse report projected to families and direct data. Apply \S\,\ref{sec:4-8} to this pair. In particular a pair obtained from \(L\) uses its prefix, a free entry at \(h\) and its row for \(A_h\) to define the set of centers. On the set one uses the combined direct instruction and \eqref{eq:4-7}. Off the set one uses the table of \S\,\ref{sec:4-1}.

We check the assertions of \S\,\ref{sec:4-2}.

\begin{itemize}
\tightlist
\item
  On a coarse mismatch the actual projected pair is in \(S_{\delta_-}(t)\). By \eqref{eq:7-5} any fine signal is blocked. The original report therefore applies and gives the actual two entries in order.
\item
  On a coarse agreement with unequal fine tags the common choice must be active. Both fine tags have the same fine label \(L_0\). By \eqref{eq:7-3} and \S\,\ref{sec:7-4}, \(Q(r)=L_0\). The nominal sum \(a+b\) is near \(t\), so \eqref{eq:7-5a} and \eqref{eq:7-6} give \(\neg M(t,L_0)\). The rule uses the pair from \(L_0\), as required by the primary check in \S\,\ref{sec:7-5}.
\item
  On a physical agreement the fine signal, both lists and the coarse report are verified at the true scalar. Hence the claim of the resulting pair, possibly empty, is verified as well.
\end{itemize}

In either mismatch case the true center belongs to the prescribed set by \S\,\ref{sec:4-5} and \eqref{eq:7-3}. In all cases that set has size at most \(|\mathcal A|C_{\rm row}\). The pair used by the rule is a function of the scalar alone. In particular it is fixed when we exclude indices by \S\,\ref{sec:4-8}. This proves the arithmetic refinement. The additional geometric priorities of \S\,\ref{sec:4-9} are treated separately in the applications.

\subsection{Application to position tests with sparse exclusions}\label{sec:7-8}

Suppose that over the eight bands the references used in a test can change at at most two points. More precisely, if two candidate positions \(x<x'\) have different references, some point of a specified set of size at most two belongs to \((x,x']\). Suppose that at most two more intervals \([v,v+3b_0]\) are forbidden. For fixed references suppose that the remaining tests prescribe one class modulo \(m\) and allow at least one class modulo \(b_0\).

Each change can separate candidates within at most one band. Each forbidden interval can meet at most one band. Hence at most four bands need be discarded. In a surviving band the references are constant on the candidates. Combine the two residue conditions by the Chinese remainder theorem and then use the corresponding physical realization in that band. The displacement from the base is less than \(d_*\), so targets attained exactly there with fixed references and tolerance at least \(d_*\) are preserved.

For example, the references in \S\,\ref{sec:11-3} are the last past marker and the next future marker. In a sufficiently short interval each can change only once, at a past marker or just after a future marker. For a fixed next reference \(T\), the test \([T-c]_{b_0}>m\) leaves at least one class if \(b_0>m+1\). The argument also works for any other eight sets of candidates with the stated spacing and all residues, for instance intervals of length \(\mu\) beginning at \(v+10i\mu\), \(0\le i<8\). These fit inside \([v,v+1000\mu)\) and can be used in choosing a periodic offset.

\subsection{Additional vetoes when an earlier ordinary contact is possible}\label{sec:7-9}

Later a higher-priority rule at \(p\) may inspect a hypothetical earlier origin \(\widehat p\). Keep a candidate only when the following two values agree between the origins.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The \textbf{full coarse report} \(P(t)\) before the decision of \S\,\ref{sec:7-7}.
\item
  The fine signal \(Q(r)\) even when blocked by the short list.
\end{enumerate}

At the right of the earlier ordinary contact impose a veto whenever the coarse report at the inspected scalar has the right's own full label in second place. For an active right veto also when the fine signal there is its own fine label. These tests apply where that ordinary contact is possible and the inspected scalar is available from the right. At a mismatch one of the vetoes must apply if the two values agree. This follows from the first two cases of \S\,\ref{sec:7-7}, using the full report before projection in the first case. On agreement both values at the true scalar are verified, including the unused one. A genuine common translation preserves the scalar.

There is an elementary budget for avoiding these vetoes. Suppose the inspected scalars are contained in a given set of size at most \(K\). At most \(K\) fine labels are excluded, as allowed in \S\,\ref{sec:7-7}. Independently include a field with \(K+1\) values in the coarse primary, ignored by the direct rule. Choose it outside the values in all second entries of the inspected coarse reports. This avoids the first veto. When the candidate set depends on a trial one must justify a uniform bound and the order of these choices, as will be done at the application. Product marks remain a separate priority.

\subsection{Order of size choices}\label{sec:7-10}

First fix the bounded direct fields, the alphabet of observations, the numbers of further selectors and excluded indices, and the allowances of \eqref{eq:7-4}. Choose \(n\) by \S\,\ref{sec:4-1} and then \(s,J\) and the bounded data set \(E\). Fix \(K,m,b_0\) before the fine clock. Its order \(d_*\) is now fixed. The fine label can carry \(E\) even if the coarse trial is to use arbitrarily large auxiliary data later.

Choose microscopic marker spacings, reading radii, additional coarse moduli, \(D\), and any small-period thresholds in the order of Section~\ref{ch:11}. The projections of \S\,\ref{sec:7-5} now have a fixed alphabet. Choose the full coarse primary sets, separation tolerances and copy requirements before constructing the coarse modules. The auxiliary list fields of \S\,\ref{sec:7-6} use the full coarse labels, which are known at this point. The auxiliary data supplied only at a later stage can still depend on the preceding dimensions as in \S\,\ref{sec:2-6}. In particular there is no dependence of \(d_*\) on these dimensions.

\subsection{Uniqueness at fixed or nearby physical positions}\label{sec:7-11}

For a right arm require that its tag have a possible matching left arithmetic witness. A left arm used for uniqueness can likewise require an opposite witness. These are existence tests on arithmetic data alone. All intended pairs survive. Use the argument of \S\,\ref{sec:2-5} separately at each scale. In the coarse clock, take an agreeing pair and evaluate the full report at its angular total. It omits the pair's full label. Replace the left by a second left on another coarse tag, at angular distance at most \(w+1\), where \(w\ge2\) and \(w+5\le\delta\). At the same angular total the new mismatch forces the omitted label in the right entry. Indeed the reporting-digit error is at most \(w+5\) by the estimate of \S\,\ref{sec:7-6}. This is a contradiction. The argument uses only the wide report, so \(w\) may exceed \(r_0\). A second right is handled by exchanging sides. At fine scale use the original preliminary report with clones, obtaining separation at radius \(r_0\).

In detail, write two summands of the same orientation as \(U=Da+\alpha\) and \(U'=Da'+\alpha'\) with \(|\alpha|,|\alpha'|<D\). Suppose \[
               \operatorname{dist}_{P_0}(U+Dj,U')\le w,
                       \qquad |j|\le1,\quad w\ge2 .
\] By division at \(D\) the distance of \(a,a'\) modulo \(N\) is at most \(w+1\), since the carry from \(\alpha-\alpha'\) and the error has magnitude at most \(w\). The distance of \(\alpha,\alpha'\) modulo \(d_*\) is at most \(w\). Hence the coarse tags coincide under the bound on \(\delta\) above. If also \(w\le r_0\), the fine tags coincide. A passive choice on the common coarse tag has no fine component.

In particular at fixed \(p,c\) the left tag is unique. For right tests at \(c,c'\) with ordinary ends differing by \(j'P_0+\epsilon\), \(|\epsilon|\le C\), use \(w=C+|c-c'|\) and absorb the mode difference in \(Dj\). At \(c=c'\) even the fine tag is unique. For a larger strip in which only the projected right information is needed, increase \(\delta\) to accommodate its width. This alters neither the physical error set in \eqref{eq:7-3} nor the list bound \(J\). These conclusions require the indicated estimate on the tile ends, with the appropriate translation removed.

\sourceNote{\emph{Lean references.} The arithmetic tests use \texttt{GSH.\allowbreak{}FineSignal.\allowbreak{}Coupling.\allowbreak{}endpoint}\firstsource{044}, \texttt{GSH.\allowbreak{}FineSignal.\allowbreak{}Coupling.\allowbreak{}coarseMismatch}\firstsource{045} and \texttt{GSH.\allowbreak{}FineSignal.\allowbreak{}Coupling.\allowbreak{}fineMismatch}\leansource{045}. For the two lists see \texttt{GSH.\allowbreak{}Coarse.\allowbreak{}Place.\allowbreak{}nested}\firstsource{046}. The final placement uses \texttt{GSH.\allowbreak{}Pinning.\allowbreak{}Assembly.\allowbreak{}Request.\allowbreak{}active}\firstsource{047}, \texttt{GSH.\allowbreak{}Mix.\allowbreak{}Bands.\allowbreak{}Trial.\allowbreak{}choose}\firstsource{048} and \texttt{GSH.\allowbreak{}Pinning.\allowbreak{}Assembly.\allowbreak{}eastFine}\firstsource{049}.}

\section{The problem with unbounded powers}\label{ch:8}

Theorem~\ref{thm:6-1} allowed the exponent in the avoidance condition to grow, with a new dictionary for each exponent. We now want one dictionary for \textbf{all} words. The difficulty can already be seen on a long interval of period \(q\le d\). Far from its ends the interval has no marker of scale \(d+1\). A bounded factor cannot span such an interval. Cutting off pieces of it is easy, but the same pieces can then occur between two unrelated dictionary words.

Our aim is \eqref{eq:6-2} on all words, with \(U_0\) replaced by a larger finite dictionary \(U\). This section gives the precise compatibility condition and explains the two kinds of cuts. The constructions establishing the condition occupy Sections~\ref{ch:9}--\ref{ch:28}. Section~\ref{ch:29} assembles the finite languages.

\subsection{Two tests at a cut}\label{sec:8-1}

A position is a gap. Letter \(i\) occupies \([i,i+1)\), and \(W[i,j)\) consists of the intervening letters. Write \(W[:j]=W[0,j)\) and \(W[i:]=W[i,|W|)\). The intended deterministic answer on a whole word \(W\) with starting observer \(x\in V\) will be denoted by \(\Phi_x(W)\).

Each nonfinal ordinary factor ends with a sending test. Each noninitial ordinary factor starts with a receiving test. A \textbf{contact} consists of a sending test at a gap \(c_L\), then zero or more intervening words called \textbf{pads}, then a receiving test at \(c_R\). With no pads, \(c_L=c_R\). We also compare the gaps in a spelling obtained by deleting whole turns of powers. In that spelling positions can coincide even when several operations intervene.

The ordinary middle factors \(U_0\) and the finite pad set \(U_{\rm pad}\) go into the \textbf{same} dictionary \(U=U_0\cup U_{\rm pad}\). In any proposed factorization choose a use for each ambiguous factor and group all consecutive pads between ordinary factors. The first and last factors are ordinary. All sequences of pads are allowed, including arbitrarily many changes of period and phase. An agreement of arithmetic names is a case of the proof. There is no test comparing the names across a contact.

\subsubsection*{What a witness is allowed to remember}

A sending or receiving test can be witnessed by a choice on a whole word. Following \S\,\ref{sec:29-1}, call such a choice a record \(c\) and write its public data as \[
         (W_c,x_c,a_c,b_c,h_c),\qquad
      0\le a_c\le b_c<|W_c|,\qquad b_c\le h_c\le |W_c|.
\] Here \(a_c\) is the outgoing gap of the sending factor, \(b_c\) is the incoming gap of the receiving factor, and \(h_c\) is the extent of the required observation on the right. An intended choice leaves a word of \(U_{\rm pad}^*\) between its two gaps. The word \(W_c\) may be arbitrarily long. It is a witness to a condition on a \textbf{bounded} factor. Since the alphabet is finite, there are only finitely many possible factors of the stipulated length, even with this freedom of witnesses.

A record \(e\) can receive a nonempty suffix \(v\) if \(v=W_e[b_e:]\) or if \(v\) begins with \(W_e[b_e:j)\) for some \(b_e<j<|W_e|\) and \(h_e\le j\). In the second case nothing is assumed about the rest of \(v\). There are two objectives.

\begin{itemize}
\tightlist
\item
  \textbf{Availability.} For each \(W,x\) choose records on \((W,x)\) in the regions needed by the bounded-factor construction of \S\,\ref{sec:29-4}.
\item
  \textbf{Joining.} For any independent records \(c,e\), every \(z\in U_{\rm pad}^*\) and every \(v\) received by \(e\), prove \[
        \Phi_{x_c}\big(W_c[:a_c]\,zv\big)
                =\Phi_{x_e}\big(W_e[:b_e]\,v\big).
  \]
\end{itemize}

Here \(z\) replaces any pads in the intended choice of \(c\). The observer on each side is the starting value on its own witness. Both calculations start again at the beginning of their respective words. In particular an altered suffix can change the earlier history until we prove an appropriate stability assertion.

To see why these are the right objectives, consider a middle factor \(u\) with an incoming record \(e\) and outgoing record \(c\). \textbf{Within} this factor require the same witness word \(W\) and starting value for \(e,c\), and require \(b_e<a_c,\ h_e\le a_c,\ u=W[b_e,a_c)\). Appending \(zv\) gives the incoming calculation on \(W[:b_e]\,uzv=W[:a_c]\,zv\). The joining equality can therefore be used at the next boundary, with an entirely unrelated receiving record. Repeating this substitution passes from the initial calculation to the final one. Availability will give a factorization using a single genuine witness throughout.

\subsubsection*{Where the positions come from}

A high choice, denoted \(\mathsf H\), uses a site \(p\) and the angular scalar of Sections~\ref{ch:4}, \ref{ch:5} and \ref{ch:7}. The two gaps \(a_c,b_c\) of an intended high choice coincide. A high sender begins its action at \(p\) and uses a cut to its right. A high receiver in general seeks a continuation at a later site. There are additional trials with nominal cuts beyond all ordinary local observations.

A low choice, denoted \(\mathsf D\), uses a power of a primitive word of length at most \(d\). Its sending and receiving orientations are denoted by \(\mathsf U\) and \(\mathsf V\). On a sufficiently long power we choose the two gaps near opposite ends so that the entire intervening word is a sequence of identical pads. No further long power in the neighborhood is needed. At an actual contact these two low arms can meet on one power or on distinct powers. Either arm may also meet a high. Thus joining has four cases according to the two independent choices. The adjectives high and low describe how positions are found. Both choices contribute to the same single star.

\subsection{Powers and their ends}\label{sec:8-2}

A \textbf{phased word} is a doubly infinite periodic string with a value at each integer position. Its period \(q\) will mean its least positive period. The necklace of the word is the class under rotation of a block of length \(q\). Select one aligned rotation for each necklace with \(1\le q\le d\). An aligned gap begins such a rotation. All aligned gaps in a fixed phased word form a single class modulo \(q\), since two different classes would give a smaller period. The choice of rotation will be made in Section~\ref{ch:11}.

Recall from \S\,\ref{sec:3-1} that two phased words of periods \(q,q'\) coincide if they agree on \(q+q'-s\) consecutive letters, where \(s=\gcd(q,q')\). In particular agreement for one common multiple of the periods suffices, since \[
                   \operatorname{lcm}(q,q')\ge q+q'-s,
\] as follows from \((q/s-1)(q'/s-1)\ge0\).

In a finite word take a maximal interval of agreement with a given phased word. Its endpoints are called natural. The right one, \(r\), is the first disagreement or the end of the word. Between the first and last aligned gaps \(\ell,r_0\) we have \(n=(r_0-\ell)/q\) complete aligned copies. The natural endpoints are less than \(q\) letters before \(\ell\) and after \(r_0\), respectively. A \textbf{support} is such a maximal agreement with \[
                      q\le d,\qquad nq\ge 2K_{\rm pre} .
\] This is a length threshold in letters. We will take \(K_{\rm pre}=\Delta\ge100d\), where \(\Delta\) is a site parameter of Section~\ref{ch:13}.

The natural intervals of two distinct supports overlap in fewer than \(2d\) letters. Indeed a longer overlap identifies the phased words, and maximality identifies the intervals. Their left and right endpoints therefore occur in the same strict order. The corresponding assertions hold for the aligned intervals. Two distinct supports can have at most one common aligned gap in their intersection, endpoints included. Two such gaps at positive distance would be separated by a multiple of both periods, enough to apply the preceding periodicity fact. Every long enough occurrence on a fixed phase extends to a unique support.

For each aligned rotation \(t\) use the pad \(t^P\) with one common integer \(P\) chosen so large that even one pad extends to a unique support on its phase. Adjacent identical pads continue the same power. Two adjacent different pads belong to distinct supports which share the gap at their junction as an aligned gap. The same conclusion applies when a pad and an aligned low arm have different necklaces. The short overlap bound and the order of endpoints will let us process a chain of such groups from left to right.

A count seen from the left is written \(x\), and one seen from the right \(y\). In the same support, if the intervening part consists of \(z\) pads on that phase, the relation is \[
                          n=x+y+zP,\qquad z\ge0 .                   \tag{8.1}\label{eq:8-1}
\] At a common gap \(c\) with no intervening pads use the complementary rounding \[
             x=\lfloor(c-\ell)/q\rfloor,\qquad
             y=\lceil(r_0-c)/q\rceil .
\] Indeed \(r_0=\ell+nq\), so \(x+y=n\), including \(x=-1,\ y=n+1\) on the partial first copy. On the partial last copy \(y=0\). A true low arm or pad on this support uses an aligned position at its own end. At a common aligned gap between different supports the short overlap bounds the missing right age of the earlier one and the missing left age of the later one. Thus the count tests need both arbitrary insertions of \(P\) and cases where one of the two ages is small or even \(-1\).

\subsection{The intended computation}\label{sec:8-3}

Let \(T:\Sigma^*\to M\) be a morphism to a finite monoid acting on the right by endomorphisms of a finite abelian group \(V\). The letter \(V\) in italics denotes this group throughout. On a whole word the computation has a control and a running observer \(X\in V\). At each step the control determines the next control and an affine update \(X\mapsto Xg+b\). Neither choice depends on the actual value \(X\).

For example, a prescribed update may take the form \[
                         X\longmapsto (X-X_*)g+Y_* .
\] Here \(X_*,Y_*\) are numerical claims read by the control. The operation is performed for every \(X\). The proof of a physical test can then use \(X=X_*\) to conclude that the output is \(Y_*\). This is valid for singular actions too. A whole-word witness can use its starting observer to select or check a cut, while the computation of the control on a fixed word remains independent of that starting observer.

We distinguish the \textbf{raw word} from the \textbf{structural word} on which the calculation runs. In raw order assign disjoint intervals to the supports. Their input and output records are called ports. In some intervals remove a multiple of \(P\) complete copies. A deleted product can be absorbed into sufficiently many surviving copies of the same power by eventual periodicity. If too few remain we insert the product explicitly as a stamp of width zero. The presence of a stamp matters even if its product is the identity. The operations at one gap are ordered, including when the output of one interval and the input of another coincide. The product of the structural word, including stamps, will be exactly \(T(W)\) by Section~\ref{ch:12}.

The structural word has possible sites \(\mathcal F\) of spacing \(g=d+1\). Only certain sites are visited. The default successor preserves order among the ordinary visits. The distance used for scheduling charges just a bounded terminal portion of a long gap. At a visit \(p\) the angular computation can specify a correction and propose a new history at a later target. A low status can also give a proposal. A hard status ends a segment at a designated output with its own closing action. A soft status can compete with high proposals for a later change. The decisions and the order of applications will be specified in Sections~\ref{ch:18}--\ref{ch:27}.

Two separate verifications are needed.

\begin{itemize}
\tightlist
\item
  \textbf{Affine dependence.} Every step with a successor must decrease a nonnegative integer measure. If the monoid products remaining before and after it are \(m,m'\), its multiplier must satisfy \(gm'=m\). A final step must have \(g=m\). These local equations suffice. Indeed start two computations in the same control with observers \(X\) and \(0\). The difference after a step is the original difference multiplied by \(g\), and induction shows that their final difference is \(Xm\). At the true beginning \(m=T(W)\), giving \(\Phi_x(W)=xT(W)+\Phi_0(W)\).
\item
  \textbf{Joining.} At a forced contact the proposed correction and transfer must actually be used despite all competing proposals. On agreement we can instead verify what the true calculation does. Either proof must give the equality of \S\,\ref{sec:8-1} on the actual suffix. In particular the receiving side of a record chosen for one genuine transfer must also work when an unrelated sender forces a direct action. Equality of final answers can suffice even if the histories briefly differ. This is the reason for comparing calculations beyond the nominal target in Sections~\ref{ch:24}--\ref{ch:26}.
\end{itemize}

The control can consult the structural word. Only certain information about a prefix is needed as a finite state in the count calculation. It would be circular to let the alphabet of these states contain complete instructions naming arbitrary states of the same system. Section~\ref{ch:27} separates the calculation through one hard output from the choice of a restart after that output.

\subsection{Arithmetic requirements}\label{sec:8-4}

The high calculation uses the ordinary angular families \(A_i,P_i\), jointly \(\mathsf O\), and three additional families. The two unshifted extra families \(\mathsf E'_i,\mathsf E'_o\) have nominal displacements beyond the ordinary observations. For the shifted family \(\mathsf E\) use nominal displacement \(a^*=Da+\alpha\) in letters and actual cut \[
                          c=p+a^*+eS,\qquad e\ge1,                 \tag{8.2}\label{eq:8-2}
\] in the coordinates of the placement. Here \(S=hDN+1\) is the period of the grid away from resets. Use \(e=0\) on unshifted tests. We can choose \(S\ge5\Delta\). When the grid translates by \(eS\), on arithmetic agreement the receiving side obtains \(s_p+eS\) by \eqref{eq:7-1}, without necessarily knowing \(p,a^*\) or \(e\). A coarse estimate on \(p+eS\) then follows from the scalar. At a break of the phased word we may lose this translation. Sections~\ref{ch:14}--\ref{ch:16} will handle those cases separately.

A second clock acts on the count in \eqref{eq:8-1}. Its output, the \textbf{status}, is determined by the residue of \(n\) modulo \(P\). A left or right entry is called an \textbf{incidence}.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.3500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.6500}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Status}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Data needed}
\end{minipage} \\
\midrule
None, also called passive & No low action \\
Left only & A \(\mathsf U\) datum and information about the opposite age \(y\) \\
Right only & A \(\mathsf V\) datum and information about the opposite age \(x\) \\
Both & Both low data \\
\bottomrule
\end{tabular}}\par\medskip

A nonempty status has an additional soft or hard designation. The status concerns the calculation on the support. It need not describe the physical placement on a genuine agreement, which may even be passive. On a mismatch the count calculation must expose exactly the incident low arms with their designated data. In particular a low arm on such a contact cannot be lost to a small passive count.

The shifted placements of \eqref{eq:8-2} also use this clock. The long counts of their two orientations have low-level names of type \(\mathsf H\) including their complete high tag. Thus there are \textbf{two} equality questions. If the high tags coincide but the long low tags differ, equality at the high level does not certify the auxiliary claims at the low level. The low status in this case is empty. In a range where a genuine long agreement could have an incidence, Section~\ref{ch:10} supplies a second test at the angular origin to force the appropriate high instruction.

\subsubsection*{Order of construction}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Before the angular trials fix the direct instruction alphabet and the loss bounds in Lemma~\ref{thm:4-1}. Before choosing the fine order in \S\,\ref{sec:7-4} fix its label data. These can include bounded lists, indices into bounded histories, elements of \(V\) and maps on \(M\).
\item
  After the angular construction, the low clock can use all angular tags, periods and phases through \(d\), bounded angular positions and specified residue classes. A high instruction still uses its earlier alphabet. The intermediate calculation of Section~\ref{ch:27} uses bounded projections of the low data whose ranges are already fixed.
\item
  Once the count clock is built, its entire tag set can be used in the unilateral tests and in choosing the final literal length bounds. A test returning one bit may inspect arbitrarily many of those digits. Where an earlier alphabet needs this result the \textbf{number of such bits} must have been bounded before the count clock.
\end{enumerate}

All clocks, field alphabets and bounds so chosen are finite. Whole witness words have no such bound. The notation \(n\) in the count sections denotes the number of complete copies, with \(n_{\rm ang}\) used for the angular levels when needed. From Section~\ref{ch:9} onward write \(DN\) for the ordinary angular tile length in letters. The symbol \(P_0\) will then denote the count weight in \(P=Z_0P_0\) \textbf{in copies}. Write \(T_0\) for a low modulus, \(Q_0\) for the small-period cutoff, and \(P(t)\) with an argument for the coarse report. A size requirement \(a\ll b\) asks for a sufficiently large constant factor to meet the listed margins, subject also to any stated upper bounds.

\sourceNote{\emph{Lean references.} The whole-word records and joining obligation are \texttt{GSH.\allowbreak{}Mixed.\allowbreak{}Trial.\allowbreak{}Cut}\firstsource{050}, \texttt{GSH.\allowbreak{}Whole.\allowbreak{}Menu.\allowbreak{}Joins}\firstsource{051} and \texttt{GSH.\allowbreak{}Whole.\allowbreak{}Choices.\allowbreak{}rooted}\firstsource{052}. For aligned gaps and counts see \texttt{GSH.\allowbreak{}Mixed.\allowbreak{}Geom.\allowbreak{}Run.\allowbreak{}Yes.\allowbreak{}common}\firstsource{053} and \texttt{GSH.\allowbreak{}Mixed.\allowbreak{}Geom.\allowbreak{}Run.\allowbreak{}Yes.\allowbreak{}split}\firstsource{054}. The affine argument is \texttt{GSH.\allowbreak{}Mixed.\allowbreak{}Engine.\allowbreak{}Valid.\allowbreak{}affine}\firstsource{055}. The reduction is \texttt{GSH.\allowbreak{}Whole.\allowbreak{}Rooted.\allowbreak{}graph}\leansource{006}.}

\section{Independent tests on the count of a power}\label{ch:9}

We solve the arithmetic problem on one support. The data of an offer are tested on that offer's side alone. Whenever a quantity is said to be verified on an agreement, equal tags include common auxiliary fields claiming the quantity, or the right test computes it without such a field. Conditions on the two sides separately must imply the assertion when the tags agree. For every desired agreement there must actually be a choice of the fields which works. For several claims we require this simultaneously.

There are two distinct jobs. A pair carrying the same long tag must support exact calculations on the \emph{total}. After an arbitrary join, the word has to reveal which of the \emph{individual} offers need a correction. The bottom of the count will identify pairs of unequal long tags by \S\,\ref{ch:2}. Short pieces need their own comparisons because they cannot be moved far enough to realize a prescribed tag. We add these comparisons above the bottom, then use the highest coefficients to keep all nontrivial corrections away from small powers. All this arithmetic is on the exponent of a repeated word.

\subsection{Statement}\label{sec:9-1}

Fix any finite alphabets for the low instruction. A \(\mathsf D\) primary includes both a left datum \(d_-\) and a right datum \(d_+\), with a bounded residue as in \S\,\ref{sec:9-2}. Give each shifted high offer a primary of type \(\mathsf H\) at this level, including its entire high tag. Also give it a choice of a group in \([1,8]\) and of one of two colors. These choices refer to this section's comparison digits and modulus \(T_0\) only. They are independent of those for the second calculation at \(s_p\). Allow arbitrary further finite fields specified before the count clock is built, as parts of primaries or as auxiliary data. In particular this construction can serve regardless of the size of a fixed finite set of controls.

There are three types of left count, and four of right count.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1300}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1850}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.6850}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Side}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Notation}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Meaning}
\end{minipage} \\
\midrule
left & \(\mathsf U\) & A left low offer \\
left & \(\mathsf L\) & A long left count in a shifted high offer \\
left & \(0\) & A short exposure \\
right & \(\mathsf V\) & A right low offer \\
right & \(\mathsf R\) & A long right count in a shifted high offer \\
right & \(0\) & A short exposure \\
right & \(\mathsf P\) & A right count for an unshifted extra offer \\
\bottomrule
\end{tabular}}\par\medskip

The symbol \(\mathsf P\) used alone here is different from the ordinary angular families \(P_i\). The long pairs are \((\mathsf U,\mathsf V)\) for \(\mathsf D\), and \((\mathsf L,\mathsf R)\) for \(\mathsf H\). A \emph{long tag} has just one such type. The short exposures and \(\mathsf P\) have no long tag. Every actual use in this section has \eqref{eq:8-1}. Subscripts on a long tag distinguish concrete names, including copies.

\begin{countlemma}
There are integers \(W,C,P_0,Z_0\) with \(W\mid C\mid P_0\) and \(P=Z_0 P_0\), a function \(\Theta\) of integer counts with \[
               \Theta(n)\le n/P_0<\Theta(n)+2,\qquad
               \Theta(n+P)=\Theta(n)+Z_0 ,                      \tag{9.1}\label{eq:9-1}
\] and a function of \([n]_P\) giving a status as in \S\,\ref{sec:8-4}. Its two possible entries are called incidences. The tests have the following properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On every use except an agreement on a long tag there is a left incidence with datum \(d_-\) exactly for \(\mathsf U\) and a right incidence with datum \(d_+\) exactly for \(\mathsf V\). In particular a pair of different \(\mathsf H\) tags gives none. At a single incidence the information in \S\,\ref{sec:9-2} on the opposite age is recovered.
\item
  On a long agreement the status, indicated opposite-age projections, and \([n]_W\) are verified. Put \(t_0=[\Theta(n)]_{Z_0}\). The status is always none unless \(90\le t_0\le Z_0-11\). A nonempty status is called soft for \(t_0<200\) and hard otherwise. On an actual soft use under part 1 all contributing low offers have individual top coefficients at most 202. On a \(\mathsf D\) agreement the bounded count and offset tests below are available as well.
\item
  Every \(n\ge0\) with \(\Theta(n)\ge200\) has agreeing \(\mathsf D\) offers with \(n=x+y+zP\) for some \(z\ge0\). Their individual top coefficients are at least 100. If \(\Theta(n)\ge1000\) we may have both coefficients greater than 490 and both \(x,y>490P_0\).
\item
  For \(n\ge30C\) and \(\Theta(n)<1000\) we may choose agreeing \(\mathsf H\) offers with \(x+y=n\), \(x,y\ge8C\) and the congruences of \S\,\ref{sec:9-2}. The available choice is plain for \(\Theta(n)<80\) and informed otherwise. These terms label the corresponding high tags as well. Any two plain \(\mathsf H\) offers as \(\mathsf L,\mathsf R\) have status none, even on agreement. For \(0\le n<30C\) an unshifted placement of short left age with nonnegative opposite age always permits the short right range.
\end{enumerate}

The availability in parts 3 and 4 is for arbitrary allowed primary and auxiliary data subject to the stated consistency and choice conditions. One can demand as many independent copies as any fixed finite bound. Additional restrictions in later applications, in particular prohibiting an \(\mathsf H\) agreement at a hard status, have to be checked separately.
\end{countlemma}

The final core \(C\) can be arbitrarily large after \(W\). Section~\ref{ch:10} gives a refinement using a subset of the same digits. The number of additional answer bits used for upper tests in this section will be bounded independently of the number of concrete low tags. One test can be a conjunction over an entire block indexed by those tags.

\subsection{Congruences at the bottom}\label{sec:9-2}

Use a bound \(Y_0\) for exact small right counts. Take \(Z\gg Y_0\) for the short left counts and all early errors in terminal positions. These may include all angular displacements, the early thresholds, periods, and bounded offsets in the applications. Increase \(Y_0\) first to include all tiny overlap counts. The two roles \(0\) have ranges \[
                      -1\le x\le Z,\qquad 0\le y\le50C .
\] On a left opposite \(\mathsf V\) only \(x\ge0\) is needed. We can also allow \(-1\) by reserving its residue. For an aligned \(\mathsf U\) or \(\mathsf V\) there is no rounding at that gap.

Fix a positive modulus \(B_0\) including the required eventual periods for the single exposed count, in particular \(\tau\), as well as the following requirements on \(\mathsf L\). Write a physical placement as \[
                  c=\ell+qx+\delta=p+a^*+eS,\qquad
                       0\le\delta<q .                             \tag{9.2}\label{eq:9-2}
\] The distance \(p-\ell\) is bounded in absolute value by the early parameters. The phase and desired residue of the number of copies may be prescribed compatibly, along with a residue on \(e\) for each of a finite list of pairwise coprime moduli. For example let \(A_0\) be a multiple of \(q\tau\) and of the position-test moduli, let \(S\) be coprime to \(A_0\), and suppose the prescribed phase and lift give a class of \(c\) modulo \(A_0\). Use separate moduli for \(e\), with product \(L_*\) coprime to \(A_0\). The Chinese remainder theorem gives one positive \(e\) satisfying all requirements. Replacing \(e\) by \(e+jL_*A_0\) changes \(x\) by \(jSL_*A_0/q\). Take \(B_0\) divisible by \(SL_*A_0/q\) and by \(SL_*\) in all the finitely many prescribed cases. Then some class for \(x\) modulo \(B_0\) gives all these requirements, apart from positivity of the displacement, which follows later by size. The arithmetic does not require \(e\) to be recoverable from a high agreement.

First take \(T_0\) divisible by \(4B_0\) with \(T_0\ge 1000(B_0+Y_0+Z+1)\). Take \(W'\) coprime to \(T_0\) and large enough to encode by distinct residues strictly between \(Z\) and \(W'-1\) the needed records for a long left count. Such a record can specify the high tag, \(p-\ell\), \(a^*\) and phase. Use \[
                          W=W'T_0 L
\] for any sufficiently large integer \(L\). It may include more periods fixed \textbf{after} \(W',T_0\) but before this count construction. This freedom will matter for finite-state computations through an entire power.

In addition to any earlier prescribed class for \(x\bmod B_0\) on \(\mathsf L\), require the following congruences.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.1300}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.8700}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Type}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Requirement}
\end{minipage} \\
\midrule
\(\mathsf U\) & \(x\equiv0\bmod T_0\) \\
\(\mathsf V\) & \(y\equiv0\bmod W'\) and the primary carries \([y]_{T_0}\) \\
\(\mathsf L\) & \([x]_{W'}\) gives its long record, and \([x]_{T_0}\) is within \(T_0/1000\) of its color center \(T_0/4\) or \(T_0/2\) \\
\(\mathsf R\) & \([y]_{T_0}>Y_0\) \\
\(\mathsf P\) & \(T_0/8\le[y]_{T_0}\le5T_0/8\) \\
\bottomrule
\end{tabular}}\par\medskip

There are further upper tests on \(\mathsf P\). On a desired \(\mathsf D\) agreement with \(n_0=[n]_W\), take \(\xi\in[0,W)\) congruent to zero modulo \(T_0\) and to \(n_0\) modulo \(W'\). Use \(\eta=n_0-\xi\). Thus \([\eta]_{T_0}\) is prescribed for the right datum. On an \(\mathsf H\) agreement choose \(Z<\xi<W-Z\) in the requested class for \(\mathsf L\) with the prescribed \(W'\) code and color, and again set \(\eta=n_0-\xi\). Both color intervals contain representatives of every class modulo \(B_0\). At most one color is lost to the \(\mathsf R\) requirement, since the two intervals enlarged by \(Y_0\) at either end are disjoint modulo \(T_0\). The \(W'\) condition is independent by coprimality, and a sufficiently large \(L\) gives the indicated margin from both ends. On \textbf{plain} tags only, use \[
                         \xi'=\xi-W,\qquad \eta'=\eta+W ,
\] and on all other tags put \(\xi'=\xi,\eta'=\eta\). Thus \(\xi'+\eta'=n_0\) on agreement, \(|\xi'|<W\) and \(-W<\eta'<2W\). The strict inequality for \(\xi'\) uses the positive color center in the plain case. Include the values in checked auxiliary data.

On a single left incidence the opposite \([y]_{T_0}\) is \([n]_{T_0}\). We shall recover \(y\) exactly through \(Y_0\) and otherwise use its residue with a large flag. On a single right incidence \([x]_{W'}=[n]_{W'}\) distinguishes the exact short \(x\) from the long code, and \[
                      [x]_{T_0}=[n-[y]_{T_0}]_{T_0}.
\] In particular this does not require decoding the long age from a modulus coprime to the one carrying the code. Values with no consistent interpretation can be given a fixed default. All these rules are functions of the count and the reported primary. Unverified auxiliary data on the far side of a contact are never used in them.

\subsection{A reporting core and a change of coordinates}\label{sec:9-3}

Use the integer report of Section~\ref{ch:2} above \(W\). It has order \(D_0\), and we put \(C=WD_0\). We may use \S\,\ref{sec:2-6} with two modules as in Section~\ref{ch:10}. Put an unused top digit of radix 100 with fixed left value 2 after padding and take the tolerance for integer sums at least 10. Obtain \[
                    1\le\alpha<D_0,\qquad |\beta|<D_0
\] for the two signed summands. Here \(\alpha,\beta\) are core summands, unrelated to the physical remainder of Section~\ref{ch:7}. If \(M\) is the weight of the added digit, the signed part below it has magnitude at most \(M\). The possible equality comes from the single omission of \S\,\ref{sec:10-2}. The added digit therefore gives a strict positive lower bound. The signed bound on the right can always be tested, without loss on a diagonal. The core report is the report of the canonical digits of \[
                         [\lfloor n/W\rfloor]_{D_0}.
\] On unequal long tags it gives the two actual primaries, since normalizing \(\xi'+\eta'\) contributes a carry of magnitude at most 2 to the core. All the subtractions and higher terms below are multiples of \(C\). On matching tags the core report is verified. Its construction knows all primary and auxiliary alphabets used in it in advance. We give the details for later tests requiring only bounded new alphabets below.

Above this core put a neutral digit of radix 1000. Its left value \(i\) is 100 at \(\mathsf D\), zero at \(\mathsf H\), with signed complement \(j\) as in \eqref{eq:2-2}. Set \[
                M_c=1000C,\qquad Q_c=1000M_c,\qquad a_0=10 .
\] There will be comparison digits of product of radices \(J_c\ge 10\) above the weight \(M_c Q_c\). Set \(P_0=M_c Q_c J_c\). Use the following canonical coordinates on any integer \(n\): \[
 \begin{aligned}
 w&=[n-20C]_{M_c}, & H_c&=\lfloor(n-20C)/M_c\rfloor,\\
 Z_c&=H_c-a_0 w-Q_c/2,& z_c&=[Z_c]_{Q_c},\\
 U_c&=\lfloor Z_c/Q_c\rfloor,&
 \Theta&=\lfloor U_c/J_c\rfloor .
 \end{aligned}                                                        \tag{9.3}\label{eq:9-3}
\] The comparison digits of the count are the ordinary digits of \([U_c]_{J_c}\). Thus adding \(P_0\) leaves \(w,z_c\) and the comparison digits unchanged and raises \(\Theta\) by one. Also \[
          n=20C+w+M_c(a_0w+Q_c/2+z_c)+M_cQ_c U_c .
\] The terms before the last are positive and below \(2M_cQ_c\). This gives \eqref{eq:9-1}, including when \(\Theta=-1\).

A long offer has physical age \[
 \begin{aligned}
 u&=\xi'+W\alpha+Ci, & x&=10C+u+M_c A+M_c Q_c L_c,\\
 v&=\eta'+W\beta+Cj, & y&=10C+v+M_c B+M_c Q_c R_c .
 \end{aligned}                                                        \tag{9.4}\label{eq:9-4}
\] For \(\mathsf H\) we have \(0\le u<C\), and for \(\mathsf D\) we have \(100C\le u<101C\). On all offers require \(-102C<v<M_c+2C\), with \(v>-2C\) on \(\mathsf H\). The ranges contain all desired agreements. Indeed, on a diagonal we have \(u+v=w\) by \eqref{eq:2-2} and the bottom prescription. The signed values \(L_c,R_c\) are made up of the comparison digits with top coefficients \(\mu,\nu\) in units of \(J_c\).

In ordinary mode require \[
              A=a_0u,\quad 0\le B<2Q_c,\quad
                      0\le B-a_0v-Q_c/2<Q_c.                       \tag{9.5}\label{eq:9-5}
\] These are independent tests. On every agreement we then have, allowing \(zP\) pads in \eqref{eq:8-1}, \[
       z_c=B-a_0v-Q_c/2,\qquad U_c=L_c+R_c+zZ_0J_c .               \tag{9.6}\label{eq:9-6}
\] For a desired count take \(B=z_c+a_0v+Q_c/2\), which belongs to \([0,2Q_c)\) by the bounds on \(v\). The role of the subtraction \(a_0w\) in \eqref{eq:9-3} is that the right gets the exact \(z_c\) on agreement without a test involving the unknown left summand \(u\).

Allow one exceptional mode, only at \(\mathsf H\), to serve \(n\ge30C\) when \(U_c=-1\). In fact \(H_c\ge0\) at every such count and \(U_c\ge-1\). Require \(L_c=R_c=0\) with all their individual digits zero. This is possible by the nonnegative pairs used on \(\mathsf H\) below. Use one of the following two alternatives, fixed in the tag.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use \(A=a_0u,\ 0\le B<2Q_c\) and require \(-Q_c\le B-a_0v-Q_c/2<0\). For \(H_c\ge a_0 C\) put \(B=H_c-A\). This is nonnegative and less than \(Q_c\) since \(U_c=-1\). The right obtains \(z_c\) by reduction and the comparison digits are all maximal on any such agreement.
\item
  Use \(A=0,\ 0\le B<a_0C\). For \(H_c<a_0C\) put \(B=H_c\). Then \(-Q_c<B-a_0 w-Q_c/2<0\) for all \(w\). Again all comparison digits are maximal. We shall not need the exact \(z_c\) in this case.
\end{enumerate}

In either alternative \(\Theta=-1\) modulo \(Z_0\) on agreement even after pads. Long \(\mathsf H\) ages on every mode are at least \(8C\) when their comparison parts are nonnegative. The comparison parts on \(\mathsf D\) can use signed digits and will have sufficiently large positive top coefficients.

For a short left or right age use \(u=x-10C\) or \(v=y-10C\), with zero higher contributions. At \(\mathsf P\) use the ordinary expansion of \(y-10C\), allowing a signed top quotient, so \[
  v=[y-10C]_{M_c},\quad B=[\lfloor(y-10C)/M_c\rfloor]_{Q_c},
          \quad R_c=\lfloor(y-10C)/(M_cQ_c)\rfloor .
\] Require \(0\le y\le1500P_0\) at \(\mathsf P\). Every sum at a contact normalizes with a carry \(\eta_c=\lfloor(u+v)/M_c\rfloor\) of magnitude at most 2, and \[
 U_c-(L_c+R_c+zZ_0J_c)
           =\left\lfloor\frac{A+B+\eta_c-a_0w-Q_c/2}{Q_c}\right\rfloor .
\] This too has magnitude at most 2 since \(0\le A\le101a_0 C\), \(0\le B<2Q_c\). With signed summands of magnitudes less than the current radix the \S\,\ref{sec:2-5} bound propagates through every comparison digit. In particular a canonical comparison digit differs cyclically by at most 2 from the sum of the offered digits, including on unrelated types.

\subsection{Detecting a small right age}\label{sec:9-4}

If the actual use is \((\mathsf U,0)\), then \[
              w=u+y-10C\in[90C,141C],\qquad
                 [H_c-a_0w]_{Q_c}=[-a_0(y-10C)]_{Q_c}.
\] Indeed no carry occurs at \(M_c\) here, and the higher comparison and top terms are multiples of \(Q_c\) in \(H_c\). Use as a test for this case \[
 \begin{gathered}
         80C\le w<160C,\quad
         [z_c+Q_c/2]_{Q_c}=[-a_0(y'-10C)]_{Q_c},\\
            0\le y'\le50C,\qquad y'\equiv n\bmod T_0 .
 \end{gathered}  \tag{9.7}\label{eq:9-7}
\] There is at most one \(y'\) because \(50a_0 C<Q_c\). The first comparison uses just the neutral digit. On agreement it is available on the right, as is \(z_c\) except in the second exceptional mode. In that mode \eqref{eq:9-7} is false. If its first comparison holds, \(B-a_0 w\) is between \(-160a_0 C\) and \(-79a_0 C\), out of the indicated range even modulo \(Q_c\). Thus the truth of \eqref{eq:9-7} and the projection of \(y'\) up to \(Y_0\) with an overflow symbol are verified using bounded fields.

For any single left incidence use this projection if \eqref{eq:9-7} holds, and the overflow symbol otherwise. Supply \([n]_{T_0}\) as well. On an actual \((\mathsf U,0)\) the result is correct. On \((\mathsf U,\mathsf P)\) and \((\mathsf U,\mathsf R)\) even an accidental pass cannot have \(y'\le Y_0\) by the last comparison and \S\,\ref{sec:9-2}. This is all the information needed about the opposite age. In particular a test with a large permitted short range need not send a count of order \(C\) to a low primary.

\subsection{Comparison digits for the different types}\label{sec:9-5}

Use fresh digits for the comparisons below. At each digit of radix \(b\) require \eqref{eq:2-2} on the matching long tags. On \(\mathsf H\) both sides in these digits are nonnegative, so any fixed value on one side is zero. Unless specified otherwise fix a zero left on all unused long tags. A role \(0\) has zero digits here.

Designate a subset of comparison digits as tested for \(\mathsf P\). At each such digit all \(\mathsf H\) left values are zero except possibly in one group. There they may lie in a set \(I\) containing zero, as described below. Write \(F_b\) for this \(I\) or for \(\{0\}\) when all are zero. The subscript \(b\) in \(F_b\) includes the position of the digit. Require each tested digit of \(R_c\) at \(\mathsf P\) to be within cyclic distance 100 of \(F_b\). The other digits have no such requirement.

Here are elementary pairs used for the comparisons. Take \(h>10^6\) divisible by four. All integers in an interval are included, and the left and right sets are given in that order.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At radix \(7h\) use \(I=h\{0,1,3\}\), \(J=h\{0,2,3\}+[0,h)\) and \(\delta_1=5h+h/2\). The sum fills the digit, and \(\delta_1+I\) is at distance at least \(h/2\) from \(J\) cyclically since the difference of the unscaled index sets misses 5.
\item
  At radix \(27h\) use \[
   \begin{aligned}
   I&=h\{0,1,3,9\},\\
   J&=h\{0,1,4,6,7,8,9,10,12,13,14,15,16,17\}+[0,h),
                 \qquad \delta_2=7h-h/2 .
   \end{aligned}
  \] The sum fills the digit. The index set of \(I+I\) is \(\{0,1,2,3,4,6,9,10,12,18\}\) and misses the index set of \(J\) translated by 7. Thus \(I+I\) and \(\delta_2+J\) are separated by at least \(h/2\).
\item
  For \(\mathsf D\) use the signed disjoint pair of \eqref{eq:2-3}, again of separation at least \(h/2\).
\end{enumerate}

For singletons otherwise use radix \(100h\) with the constant \(s=20h\). Every fixation at one side of a long tag is implemented with the signed complement on its other side. A short exposure does not change its digit on account of these prescriptions.

For clarity name the following patterns, using \(d,e\) for the respective low data including any required primary residues and using \(0\) for the short role. The letters in the first column are local to this proof.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2100}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3650}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4250}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Pattern}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Arms}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Required incidence}
\end{minipage} \\
\midrule
\(A_d\) & \((\mathsf U_d,0/\mathsf P)\) & left \(d\) \\
\(B_e\) & \((0,\mathsf V_e)\) & right \(e\) \\
\(F\) & \((0/\mathsf L,0/\mathsf P)\) & none \\
\(G\) & \((0,\mathsf R)\) & none \\
\(C_d\) & \((\mathsf U_d,\mathsf R)\) & left \(d\) \\
\(D_e\) & \((\mathsf L,\mathsf V_e)\) & right \(e\) \\
\(E\) & \((\mathsf L,\mathsf R)\) & none \\
\(J\) & \((\mathsf U,\mathsf V)\) & both \\
\bottomrule
\end{tabular}}\par\medskip

Only the first four are used as \textbf{signatures}, tests on the canonical comparison digits. The last four lines refer to \emph{unequal} long tags and are dealt with by the core report when no signature passes. In every comparison involving a signature, require on that signature closeness to its indicated sets of possible sums in the comparison digits, allowing cyclic error 110 with a possible \(\mathsf P\) contribution and 3 otherwise. In forming the sets use \(F_b\) for the contribution of \(\mathsf P\). The tests below specify all restrictions. The signature \(A_d\) identifies the left datum in either case. After this identification use \eqref{eq:9-7} to extract the opposite projection as in \S\,\ref{sec:9-4}. At a fixed digit take the union over compatible arms in the pattern being tested at that comparison. For \(F\) at a tested digit we can even use \(F_b+F_b\). Impose the indicated group choices and the aggregate tests below separately. The requirements on different digits of one pattern are simultaneous.

\subsubsection*{Comparisons independent of the concrete tags}

All digits in comparisons involving \(A\) or \(F\) are tested for \(\mathsf P\). In descriptions such as \(\mathsf U=s\), fix that contribution on every matching tag with the stated restriction. In a digit for group \(k\) only the indicated tags of that group have special pairs.

\begin{itemize}
\tightlist
\item
  \(A\) against \(F\). Use \(\mathsf U=s,\ \mathsf L=0\).
\item
  \(A_d\) against \(A_f\) for \(d\ne f\). Use \(\mathsf U_d=0,\ \mathsf U_f=s,\ \mathsf L=0\).
\item
  \(A\) against \(B,D\). Use \(\mathsf L=0\) and pair 3 on every \(\mathsf D\).
\item
  \(A\) against \(G\). Use a digit per group \(k\), with pair 1 on that group, \(\mathsf L=0\) on the others and \(\mathsf U=\delta_1\). Require the \(A\) condition on all these digits. A \(G\) of group \(k\) has value in \(J\) up to carry at the digit for \(k\), far from \(\delta_1+I\). For the \(G\) signature allow the union over such choices of \(k\).
\item
  \(A_d\) against \(C_f\) for \(d\ne f\). Use the same digits with \(\mathsf U_d=\delta_1,\ \mathsf U_f=0\).
\item
  \(B_e\) against \(F\) or \(D_f\) with \(f\ne e\). Use \(\mathsf L=0,\ \mathsf V_e=s\) and, in the second case, \(\mathsf V_f=0\). Separate \(B_e\) from \(B_f\) for \(e\ne f\) by the same prescription.
\item
  \(B\) against \(G\). Use \(\mathsf V=s,\ \mathsf R=0\).
\item
  \(B\) against \(C\). Use \(\mathsf R=0\) and pair 3 on every \(\mathsf D\).
\item
  \(F\) against \(C\). Use a digit per group \(k\) with pair 2 on this group, \(\mathsf L=0\) on the others and \(\mathsf U=\delta_2\). The \(F\) sums are in \(I+I\) up to the allowed errors. A true \(C\) with group \(k\) gives a value near \(\delta_2+J\).
\item
  \(F\) against \(D\). Use \(\mathsf L=0,\ \mathsf V=s\).
\item
  \(G\) against \(C\). Use \(\mathsf R=0,\ \mathsf U=s\).
\item
  \(G\) against \(D\). Use pair 1 on all \(\mathsf H\) with \(\mathsf V=\delta_1\) on the low tags. The separation is between \(J\) and \(I+\delta_1\).
\end{itemize}

Each comparison separates the stated sets by more than the combined errors, directly from the fixed values and the three pairs. The total number and sizes of these digits are known before constructing the core. Thus for agreement data we can include their actual two summands as auxiliary fields. Their prescribed values in the existence proof can be fixed in advance for any requested primary and true total by \eqref{eq:2-2}.

\subsection{Comparisons indexed by concrete names}\label{sec:9-6}

The following additional digits are built after the core. The terms ``core report'' and ``core agreement'' refer to the ordinary signed clock through \(C\), excluding all these digits.

\textbf{\(A\) against \(E\).} If the core report is of type \((\mathsf H,\mathsf H)\) let \(k\) be the group of its right entry. Otherwise the following \(A\) test is vacuous. Make one digit per concrete \(\mathsf H\) tag \(j\) of each group, using pair 1 on \(j\) only, \(\mathsf L=0\) elsewhere, and \(\mathsf U=\delta_1\) throughout. Test all these digits on every \(\mathsf P\). For \(A\) require all digits belonging to \(k\) within 110 of \(\delta_1+I\). At a true \(E\) on distinct tags \(i,j\) its core report gives the group of \(j\) and its digit for \(j\) is within 2 of \(J\), which is incompatible. At a \(\mathsf D\) agreement the required totals are known on the right. At an \(\mathsf H\) agreement require the actual group to differ from \(k\) if specified. This is one choice condition against the verified core report. It is available since the true report at a fixed count is determined before choosing the realizing tag. The right then also knows every required total.

\textbf{\(B\) against \(E\).} In another digit for each \(\mathsf H\) tag \(j\) take \(\mathsf R=0\) at \(j\), \(\mathsf L=0\) on all other high tags and \(\mathsf V=s\) throughout. These digits are untested on \(\mathsf P\). Use the very same group \(k\) as for \(A\) against \(E\) and again impose no test when it is unspecified. For \(B\) require all digits of this group within 3 of \(s\). A true \(E\) fails at its right tag \(j\), since its different left tag gives zero there too. The left knows the whole block on a \(\mathsf D\) agreement. On an \(\mathsf H\) agreement the group choice already made ensures that the right knows every required digit.

\textbf{All signatures against \(J\).} In a block with one digit of radix \(100h\) per concrete \(\mathsf D\) tag let \(A_i\) be \(s\) on coordinate \(i\) and zero elsewhere. Also put \(A_{\varnothing}=0\). Use cyclic maximum distance in the product. Make three such blocks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Fix the \(\mathsf U\) vector at \(A_i\) on tag \(i\) and put \(\mathsf L=0\) throughout. Test for \(\mathsf P\). In \(A\) require the total vector within 110 of some nonempty address, in \(F\) within 110 of zero.
\item
  Interchange \(\mathsf U,\mathsf V\) in the preceding prescription, keeping \(\mathsf L=0\). In \(B\) require proximity within 3 to a nonempty address.
\item
  Use the first orientation with \(\mathsf R=0\). In \(G\) require proximity within 3 to zero.
\end{enumerate}

The latter two blocks are not tested on \(\mathsf P\). In the first orientation reject a \(\mathsf V\) vector \(\gamma_j\) of tag \(j\) if \[
                  \operatorname{dist}(A_i+\gamma_j,A_f)\le300
            \quad\text{for some }i\ne j,\ f\text{ possibly empty}.      \tag{9.8}\label{eq:9-8}
\] Here \(i\) is nonempty. In the reverse orientation reject on the other side. The rule is imposed separately in each of the three blocks. Every distinct pair in \(J\) thus avoids all the indicated neighborhoods allowing for the carry. At a desired diagonal with total vector \(z_*\), a rejection on tag \(j\) implies that \(z_*\) is within 300 of \(A_j-A_i+A_f\). Such a coefficient vector is unique by separation of \(-s,0,s,2s\). Its positive support contains \(j\) and has size at most two. Thus at most two candidate tags are lost per block. On agreement one side has each whole total vector because the other side is fixed. A bounded number of truth bits suffices.

\textbf{Decision.} Use any passing signature first, with deterministic tie breaking. Otherwise use the core report, taking its left entry if of type \(\mathsf D\) and its right entry if of type \(\mathsf D\), and declaring none when the report is absent. At this point the decision is provisional, subject to the top condition below. Every short signature passes on the use it describes. The comparisons of \S\S\,\ref{sec:9-5} and \ref{sec:9-6} separate every pair with incompatible required output involving at least one signature. For example \(A_d\) and \(C_d\) can overlap, and \(B_e\) and \(D_e\) can overlap. They give identical projections by \S\S\,\ref{sec:9-2} and \ref{sec:9-4}. For every use of distinct long tags the core report is accurate. This proves the status assertion before the top condition. It also proves the exact verification property for a true agreement. In particular the signature tests have made no added demands on arbitrarily spliced pairs of unequal long tags.

\subsection{Top coefficients}\label{sec:9-7}

Write \(L_c=\mu J_c+L_1,\ R_c=\nu J_c+R_1\), where \(L_1,R_1\) are the signed comparison digits and \(|L_1|,|R_1|<J_c\). At \(\mathsf H\) both are nonnegative. In ordinary mode at any agreement \(0\le L_1+R_1<J_c\) and \[
                       \Theta(n)=\mu+\nu+zZ_0 .                    \tag{9.9}\label{eq:9-9}
\] At every long arm, with positive or negative comparison digits, \eqref{eq:9-4} gives \[
        |x/P_0-\mu|<2,\qquad |y/P_0-\nu|<2
\] on the respective sides, using \(J_c\ge10\). For two long arms the error in \(\Theta(x+y)-\mu-\nu\) is at most 4 by the carry estimate in \S\,\ref{sec:9-3}.

Use \(\mu=0\) on \(\mathsf H\). In ordinary mode use \(0\le\nu\le85\) for plain and \(51\le\nu\le1500\) for informed. In exceptional mode require plain and \(\nu=0\). These conditions, including the type, can be tested by fields of bounded range. For \(n\ge30C,\ \Theta(n)<1000\), choose the ordinary mode with \(\nu=\Theta(n)\) if \(U_c\ge0\), and otherwise the appropriate exceptional mode. Choose plain for \(\Theta(n)<80\) and informed for \(\Theta(n)\ge80\). All desired comparison digits in ordinary mode can be split by \eqref{eq:2-2}. The resulting ages sum to \(n\) by \eqref{eq:9-3}--\eqref{eq:9-6} with \(z=0\), also in exceptional mode by its construction. An \(\mathsf H\) left has \(x<2P_0\) and every \(\mathsf H\) right has \(y<1502P_0\). For \(n<30C\), a short left leaves at most \(30C+1\) for any nonnegative right exposure.

On \(\mathsf D\) use two modes, indicated by a bit before building the core. Take \(Z_0\) a sufficiently large multiple of 100, greater than \(10^7\), after constructing all concrete names.

\begin{itemize}
\tightlist
\item
  In normal mode use \(100\le\mu,\nu\le0.35Z_0\).
\item
  In far mode assign each concrete tag \(i\) of this mode its own \(a_i\in(0.42Z_0,0.43Z_0)\). Choose all nonzero ordered differences distinct at distance greater than 500 from each other and zero. For instance translate sufficiently spaced powers of 4 into this interval, taking \(Z_0\) large enough. Fix \(\mu=a_i\) on that left and require \(0.23Z_0<\nu<0.60Z_0\) on the right. On the right of \(i\) reject \[
                     \nu+a_j\in[Z_0-20,Z_0+220]
                             \quad\text{for any other far }j .    \tag{9.10}\label{eq:9-10}
  \]
\end{itemize}

For a desired count with \(200\le\Theta(n)<1000\) set \(\theta=\Theta(n)\). For \(\Theta(n)\ge1000\) set \[
                      \theta=1000+[\Theta(n)-1000]_{Z_0}.
\] Always \(200\le\theta\le\Theta(n)\) and \(\theta\le Z_0+999\). Use the normal mode through \(0.70Z_0-2\), with the sum \(\theta\) divided as equally as possible. Above this take a far tag \(i\) and \(\nu=\theta-a_i\). Its range condition holds. A rejection would give \(a_j-a_i\) in a fixed interval of width 240. Hence at most one candidate \(i\) is lost. There is no field advertising the index of the other concrete tag. With \eqref{eq:9-9} we obtain \eqref{eq:8-1}, since \(z=(\Theta(n)-\theta)/Z_0\) is a nonnegative integer. The two large lower bounds for \(\Theta(n)\ge1000\) follow from these choices and the individual age estimates.

Now keep a nonempty provisional status only for \(90\le t_0\le Z_0-11\). Every single-incidence use in part 1 with a real low arm has \(\Theta(x+y)>90\) and \(\Theta(x+y)<0.60Z_0+1510\), by the age bounds and \eqref{eq:9-1}, even with the tiny negative allowance. No such use is suppressed. For a pair of actual \(\mathsf D\) tags in different modes or two normal ones the maximum sum of top coefficients is at most \(0.95Z_0\) and the minimum is 200. Two distinct far tags have sum between \(0.65Z_0\) and \(1.03Z_0\), and \eqref{eq:9-10} excludes every wrap into \([Z_0-10,Z_0-1]\), \([0,89]\) or even \([90,199]\) after the error of at most 4. Thus every genuine nonempty use of part 1 is retained. If it is soft we must have \(\Theta(x+y)\le199\) before pads. Each low top coefficient is then at most 202 by the individual bounds and \(x+y<201P_0\). Even for \(x=-1\) we have \(y\le201P_0\) and hence \(\nu<203\) by the strict individual age estimate. Every plain \(\mathsf L,\mathsf R\) has status none, by part 1 on different tags and on agreement since then \(t_0\le85\) or \(t_0=Z_0-1\).

On an \(\mathsf H\) agreement the two bounded top coefficients and the mode give all the required top tests. On a far \(\mathsf D\) agreement the right has the exact \(\mu+\nu\) from its own fields and tag. At a normal agreement send each coefficient capped at a fixed constant, say \(10^5\). Check each on its own side. This suffices for all fixed small tests since no wrap is possible, and the cap can be increased before the core. In particular all decisions by \(t_0\) in this section are available. At a desired agreement the truth of each test at the far top depends on the sum, which was fixed before choosing a concrete tag.

\subsection{A list of offset tests on a low agreement}\label{sec:9-8}

For an integer argument \(n\) write \[
             G_c(n)=U_c(n)+1,\qquad
             R^*(n)=\lfloor(n-10C)/(M_c Q_c)\rfloor.
\] For every \(n\), \[
                        0\le G_c(n)-R^*(n)\le1.                  \tag{9.11}\label{eq:9-11}
\] Indeed \(\lfloor(n-10C)/M_c\rfloor=H_c+\epsilon\) with \(\epsilon=0,1\), and \(G_c(n)=\lfloor(H_c-a_0w+Q_c/2)/Q_c\rfloor\). The difference of the numerators is in \([0,Q_c)\). In particular the individual ordinary comparison digits differ cyclically by at most one. At a genuine \(\mathsf L\) we have more. For \(|\delta'|<C/10\) one has \[
                           G_c(x+\delta')=L_c .                    \tag{9.12}\label{eq:9-12}
\] In fact \(H_c(x+\delta')=Q_c L_c+A-1\) and \(w(x+\delta')=M_c+u-10C+\delta'\). The quotient left over from \(A-1-a_0 w(x+\delta')+Q_c/2\) is zero for either \(A=a_0u\) or \(A=0\).

Order all comparison digits tested for \(\mathsf P\) below all untested ones. Use the canonical comparison digits of \(G_c\) for the intrinsic test \[
      \text{each tested digit is within cyclic distance 6 of its }F_b .
                                                                      \tag{9.13}\label{eq:9-13}
\] For \textbf{any given finite list} of offsets \(\delta'\) fixed before the core and satisfying \(|\delta'|<W\), the truths of \eqref{eq:9-13} at \(n+\delta'\) are simultaneously verifiable on a \(\mathsf D\) agreement. We give the details since a table indexed by all the concrete tags cannot itself be stored at an earlier stage.

On agreement the neutral digit is known on the right and the bottom residue \(n_0\) is in the tag. For \[
                       k=\lfloor(w+\delta')/M_c\rfloor
\] a positive carry needs maximal neutral digit, maximal core total and the bottom carry. A negative one needs the corresponding minima and bottom borrow. Both core extrema can be checked. With only ordinary digits this is just the simultaneous formal extremum test of \S\,\ref{sec:2-5}. On a negative assertion choose a deviating digit with left summand fixed, using the selectable-digit clause, at most two such choices for both tests. The right looks for such a witness. With the one omitted tuple of Section~\ref{ch:10} the maximum is the expansion with all digits maximal \textbf{except} for the initial address digit one unit below its maximum. The truncated order is \(H_bN_1-1\) so its last permitted value is \(H_bN_1-2\). The left summand in the address digit is fixed by the tag, so the right checks this particular initial digit at both extrema. All remaining checks are the ordinary ones. For the two full reporting modules we request up to two fixed left digits per module, one per failed extremum. The supplementary digits have their own witnesses as in \S\,\ref{sec:10-3}.

Now \[
 \begin{aligned}
 Z_c(n+\delta')-Z_c(n)&=-a_0\delta'+(a_0 M_c+1)k,\\
 U_c(n+\delta')-U_c(n)&=
       \left\lfloor\frac{z_c-a_0\delta'+(a_0 M_c+1)k}{Q_c}\right\rfloor .
 \end{aligned}
\] The right knows \(z_c\) by \eqref{eq:9-6} and therefore knows this difference exactly. The fixed tested comparison digits are in the checked auxiliary data. Of the post-core digits the tested ones are the \(A\) against \(E\) block and the first block of \eqref{eq:9-8}. Both have fixed left on every \(\mathsf D\), so the right sees their exact totals. This is an initial segment of all comparison digits. The right can therefore add the displayed difference and one, read those digits of \(G_c(n+\delta')\) and check the whole list of truth bits. These bits depend on \(n\) before choosing any tag.

\subsubsection*{Small remaining counts}

Let \(\rho=[n]_P\). At a \(\mathsf D\) agreement we can also verify the exact \(\rho\) through any fixed bound \(C_1<W\) and otherwise a flag \(\rho>C_1\). A candidate \(0\le r\le C_1\) needs \([n]_W=r\). It is the actual \(\rho\) if and only if \[
 \begin{gathered}
 w=M_c-20C+r,\qquad
 z_c=[-1-a_0(M_c-20C+r)-Q_c/2]_{Q_c},\\
                       U_c\equiv-1\pmod{Z_0J_c}.
 \end{gathered}  \tag{9.14}\label{eq:9-14}
\] This follows by \eqref{eq:9-3} applied to \(r\), where \(H_c=-1\), and by the inverse expansion of \(n\). The first check requires neutral value 980 and zero core. The right knows \(z_c\). For the final test require \(t_0=Z_0-1\) and all comparison digits maximal. The latter assertion is verified by the simultaneous extrema test, or its failure by a witness. In the fixed digits the values are already available. In each post-core family one side sees every total on a \(\mathsf D\) agreement and this side is fixed for the family. A negative assertion may specify a family and that side can search for any failure. All these choices are possible from the intended total before selecting the tag. For \(n\) at a true \(\mathsf D\) agreement we have \(\Theta(n)\ge200\) by \eqref{eq:9-9}, so a genuinely tiny remaining count always entails at least one full pad. No test of the actual positive number of pads is made.

\subsection{Order of choices and simultaneous availability}\label{sec:9-9}

To summarize the construction, fix the early moduli and all finite primary and auxiliary sets needed for the low roles. Choose \(W\) and the ranges of the bounded checks. The unbounded-in-the-core-size data in \eqref{eq:9-3}--\eqref{eq:9-14} are calculated unilaterally or tested by fixed-size answers. In particular the totals of all fixed comparison digits and the bounded preliminary choices of witnesses require only alphabets fixed before constructing the reporting core. The other comparison digits are supplied after the core, and \(Z_0\) after all of them.

For a desired agreement evaluate the report and the actual required truth values on the count itself. Select a permissible group and color as in \S\S\,\ref{sec:9-2} and \ref{sec:9-6}. Choose the mode, physical top prescriptions, bottom data and all auxiliary fields, using the free choice of the summands in each of the fixed comparison digits. The two high exclusions in \S\,\ref{sec:9-6} use the same group of the core report. Achieve the required core total and fields by Section~\ref{ch:2} with the additional constant number of selectable digits and copies. Put \(v=w-u\) in the lower part in the sense of the ordinary digit complements, which indeed gives this integer by the individual ordinary sums. Use the stated checksum prescription and comparison complements, and the proper top choice, for each candidate separately. The exceptional \(\mathsf H\) cases need all comparison summands zero and have the stipulated maximal canonical digits. All tests of those digits on an exceptional agreement use the known maximal digits directly. The address vetoes \eqref{eq:9-8} on \(\mathsf D\) remove at most six tags in all and the far veto at most one. Thus an increase of the desired copy bound by 10 suffices, even including the two additional losses of \S\,\ref{sec:10-3}. Each candidate not lost in these tests realizes the desired integer ages by the preceding calculations.

This completes the proof of the count lemma.\qed

The order just described is a dependency order for \emph{constructing} the tests. In evaluating one of them on a fixed finite word the entire list of digits is already fixed. A predicate which excludes a physical right arm by a very large age need not enter the finite control of the earlier angular calculation.

\sourceNote{\textbf{Lean references.} Canonical coordinates\firstsource{056}, exceptional modes\firstsource{057}, short exposures\firstsource{058}, signature comparisons\firstsource{059}, top coefficients\firstsource{060}, the independent tests\firstsource{061}, low supply\firstsource{062} and high supply\firstsource{063}. The implementation uses scalar addresses in the three blocks of \eqref{eq:9-8}. One can replace the displayed coordinate vectors by sufficiently separated powers of an integer greater than 6 and use a radix greater than ten times the largest address. Equality of the resulting combinations implies identity of the coefficient vectors by successive reduction in this base.}

\section{A second test at the angular origin}\label{ch:10}

A shifted high contact with a common angular tag can use different long tags of type \(\mathsf H\) at the low level. The count lemma then gives status none. The two low tags can make incompatible claims about the calculation. This matters in the informed range, where a genuine low agreement might have a soft incidence whose effect would have to be checked. We now give a way of forcing the actual high instruction on the problematic disagreement. It uses just a second test on the word, evaluated by the mathematical computation at the origin. No additional guesses by the factorization about competing origins will be used.

The issue in constructing this test is the following. On a \emph{different} genuine contact with an unshifted origin or a plain shift, a spurious positive test could override a required angular action. We therefore need both exact evaluation on agreements and an exclusion mechanism on disagreements. A rough estimate of the residue in the test suffices only for the latter purpose.

\subsection{The data and the projection}\label{sec:10-1}

Write \(H=10DN\) for the angular width, as in \S\,\ref{sec:5-1}. In this section \(a^*=Da+\alpha\) is a nominal length in letters, \(s=s_p=p+Dt+r_p\), and \(t=t(p)\). Assume all nominal lengths are below \(DN/100\). At a placement \(c=p+a^*+eS\) put \(e=0\) on unshifted arms. On every high agreement under consideration the right knows \(s+eS\) by \eqref{eq:7-1}. For the shifted agreements here we require the genuine grid translation and a common deep phased word of period \(q\le d\). Contacts at a break where these conditions may fail will be treated separately.

Consider a first break \(r\) of the unmarked phased word from \[
                             j=s+K_1 .
\] Use \(H\ll K_1\) fixed before the low calculation. All actual tests on this interval, including how to handle an absent or too early break, will be determined in the geometric construction. Here only the following numerical properties of such a test are used.

\begin{itemize}
\tightlist
\item
  On a genuine comparison requiring an informed low check, \(w_*=r-s\) has the form \(q n+\Delta_0\), possibly minus a multiple of \(qP\), with \(\Delta_0\) in a predetermined finite range and \(|\Delta_0|<W/10\). Here \(n\) is the count of the one support. The two sides on an agreement can give the endpoint offsets. On a low offer on this support we can request the test for all possible offsets.
\item
  For any deep contact where an opposition proof is needed, the receiving side can inspect the actual \(r-c\) and the phase \(q\). A test from an ordinary unshifted arm may inspect the word beginning a little later than \(j\), within its prescribed pure margin. When constructing a desired family at the same \(p\), the \(q,r\) needed for the list comparisons below are common to the family. In comparing physical and structural coordinates we use their actual common coordinates after omission of intervening pads. A change by a multiple of \(qP\) is harmless.
\item
  On a shifted terminal, if the test sees the departing word, \(|r-c|\) is small, bounded before \(W\) in the geometry. The shift \eqref{eq:9-2} is still genuine on the left. No matching assumption on the right is made in this case.
\end{itemize}

Take \(W\) so large that all bounds called small in this section, including \(|s-\ell|\) when \eqref{eq:9-2} applies, are below \(W/10\), with the same allowance for their required sums. Take \(H_b\) a sufficiently large multiple of every \(qW\), \(1\le q\le d\). A bottom block of the core in \S\,\ref{sec:9-3} will have order \(N_1\) and a digit of radix \(H_b\) above it, with the last value of the combined block omitted. Put \[
 B=H_b N_1-1,\qquad
 u_q(w)=\left[\frac{w(B+1)}{qW}\right]_B,\qquad
 \zeta_q(w)=[u_q(w)]_{N_1}.                                      \tag{10.1}\label{eq:10-1}
\] In particular \eqref{eq:10-1} uses integer division with no rounding even at an unaligned break. Arrange \(WB\mid C\). Then \(u_q(w)\) is unchanged on adding a multiple of \(qP\).

The basic relation is \[
 \begin{aligned}
 u_q(qW h+b)&=[h+(bH_b/(qW))N_1]_B,\\
 \zeta_q(qW h+b)&=[h+k]_{N_1},\qquad
 k=\left\lfloor\frac{h+(bH_b/(qW))N_1}{B}\right\rfloor .
 \end{aligned}                                                       \tag{10.2}\label{eq:10-2}
\] The last identity uses \(-B\equiv1\bmod N_1\). Thus a small perturbation \emph{in letters}, even one much greater than the tolerance of an individual bottom digit, changes the second projection by only a bounded number of bottom units when \(h\) has first been reduced to a bounded multiple of \(B\).

\subsection{Two modules in the low clock}\label{sec:10-2}

Use \S\,\ref{sec:2-6} on the long tags of Section~\ref{ch:9}, with two modules in this order.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The active module contains all \(\mathsf D\) and informed \(\mathsf H\) tags.
\item
  The passive module contains the plain \(\mathsf H\) tags.
\end{enumerate}

These names apply only to the low arithmetic in this section. For example a shifted informed high tag is passive in the physical arithmetic of \S\,\ref{sec:7-5}.

Use four selectable digits for the two reporting modules together. Include as auxiliary fields four bits for their extrema, two bits for the extrema of the supplementary digits and three indices in \([1,16]\) used below. Construct the two modules before choosing the radix of the supplementary address. The number of tags is now fixed. In increasing physical order use the following blocks.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.2900}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.7100}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Block}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Contents}
\end{minipage} \\
\midrule
Address & The address digit of \S\,\ref{sec:10-3}, of radix \(G_b\ge10^6\). \\
First module & The active module, including its own common coordinate, filter and address digits of \S\,\ref{sec:2-6}. \\
Supplementary digits & The sixteen copies of the color tests in \S\,\ref{sec:10-3}. \\
Truncation & One digit of radix \(H_b\). Omit the last value of the prefix through this digit. \\
Second module & The passive module, with all its own digits. \\
Bias & The upper padding and positive bias of \S\,\ref{sec:9-3}. \\
\bottomrule
\end{tabular}}\par\medskip

The order through the supplementary digits is \(N_1\), so the next weight after truncation is \(B=H_bN_1-1\). The preliminary report of the first module uses only digits within it. All ordinary reports are evaluated as in \S\,\ref{sec:2-6} on the canonical expansion, including the common coordinates even though they now straddle the omission. Section~\ref{sec:2-8} bounds the errors at every digit. We may take the digit tolerances to be \(10^5\). It will matter that \textbf{the address comes first}.

At an active tag give the \(H_b\) digit left zero. At a plain tag give every digit through \(N_1\) left zero. Give its \(H_b\) digit the fixed left value \[
              k_b=-\frac{H_b}{qW}
               \big(q\xi'+\delta-(p-\ell+a^*)\big).                \tag{10.3}\label{eq:10-3}
\] Use the ordinary signed right complement. The inputs in \eqref{eq:10-3} are fixed data before this clock. The left at an actual placement checks them. Indeed a long \(\mathsf L\) has \([\xi]_{T_0}\) at a color center to within \(T_0/1000\), so \(\xi\in[T_0/5,W-T_0/5]\). Take \(T_0\) larger than ten times the relevant positional bounds as allowed in \S\,\ref{sec:9-2}. Since \(\xi'=\xi-W\) on plain tags, the quantity in parentheses lies strictly between \(-qW\) and zero. Hence \(0<k_b<H_b\). No reduction of this digit modulo \(H_b\) is being made.

At a genuine plain left, \eqref{eq:9-4} gives \(x=\xi'+W k_b N_1\) modulo \(WB\). Substituting into \eqref{eq:9-2} gives \[
                             eS\equiv0\bmod B .                    \tag{10.4}\label{eq:10-4}
\] Indeed \(qW k_bN_1\) is minus the parenthesis of \eqref{eq:10-3} times \(B+1\). This exact cancellation would in general be false if one reduced an out-of-range integer in \eqref{eq:10-3} modulo \(H_b\). On an informed left there is instead a signed value \(a_1\) of the left digits through \(N_1\), \(|a_1|<N_1\), with \[
            eS\equiv qW a_1+q\xi'+\delta-(p-\ell+a^*)
                                         \pmod{qWB}.                \tag{10.5}\label{eq:10-5}
\] Both statements hold regardless of the opposite tag. On an unshifted arm \eqref{eq:10-4} holds since \(e=0\). In particular on genuine plain and unshifted high agreements the right with \(s+eS\) reads \(\zeta_q(r-s)\) exactly from \(r-(s+eS)\).

The data in \eqref{eq:10-3}--\eqref{eq:10-5} use only the finite alphabets and the two modules already chosen. A passive left at every active preliminary digit has the usual zero there. At all fixed digits and the supplementary ones use ordinary digit sumsets. If a truncation witness is needed, use the procedure in \S\,\ref{sec:10-4} below. Apart from the one omission, all signed ranges and exact intended digit sums used in Section~\ref{ch:9} are unchanged.

\subsection{The supplementary digits}\label{sec:10-3}

Provide eight groups and 1000 colors per group for this calculation alone. Every informed \textbf{angular} primary has one such pair \((g,i)\), with all pairs available. Every angular primary can carry lists of at most four colors per group. The list for its own group can be omitted on an informed primary. Include identical lists in the fine label and the corresponding coarse primary at \(A_h\). These are bounded fields known even before the fine construction. They change neither the instruction \(C(e,e')\) nor the correction in \eqref{eq:4-7}. Only the right arm has to substantiate a list. The group and color of an informed high tag are thus known in the primary of any long offer specifying that tag.

We first describe one copy of the color test. For each group put \(l\) supplementary digits in this copy, where \(l\) is the bit-string length of the active preliminary report. Reuse the same bits. Use nonzero constants \(\lambda_i\) for the colors, with cyclic separations at least \(10^4\) from one another and from zero. A low tag specifying an informed angular tag of group \(g\) and color \(i\) uses left zero at its zero bits and right \(\lambda_i\) at its one bits in group \(g\). Use left zero in all other groups and at all positions for \(\mathsf D\) and plain tags. The free side uses the signed complement of \S\,\ref{sec:2-3}.

Repeat this array sixteen times. On each tag the three indices of \S\,\ref{sec:10-2} select up to three arrays where the rule is replaced throughout by fixed left zero. This replacement lets us verify the extreme bits. For each true assertion of a minimum or maximum of a whole block the sides check their respective extrema. For each false assertion on the supplementary block choose one digit violating it and include its array among the indices. The right can then check the failure by looking for a violating digit in those arrays. Repetitions of indices are harmless. The corresponding negative witnesses on the two reporting modules use the four selectable digits, as in \S\,\ref{sec:9-8}. The address and truncation digits have a fixed left, and hence the right can check each of their totals. In particular it can enforce the omission at the truncation and can check the two special boundary values used in \S\,\ref{sec:9-8}.

A color scores in an array in group \(g\) at radius \(r_*\) if at least \(2l/9\) of its \(l\) total digits in that group are within cyclic distance \(r_*\) of the color constant. Call the color \textbf{indicated} in this group if it scores in at least thirteen arrays. At any radius through 1000 at most four colors score in one array. Thus at most four colors are indicated since \(5\cdot13>4\cdot16\). On a disagreement between two distinct low tags for the same informed angular tag, at every ordered \((0,1)\) bit the left is zero regardless of its selected indices. The right has its color at that bit outside its at most three replaced arrays. Consequently the true color is indicated even with digitwise error 100.

At the least digit of the projection put addresses \(A_j\) for all concrete informed low tags \(j\). Set \(A_0=0\). Require all sums of at most three nonzero addresses with repetitions to determine the multiset, separated cyclically by more than \(10^5\). To see existence, take powers of 10 multiplied by \(10^6\) with radix more than ten times the maximum value. A polynomial bound on the radix is also possible for any given number of tags, by successively excluding new collisions. At a step with \(m\) previous addresses there are \(O((m+1)^6)\) pairs of multisets to consider. When the two multiplicities of the new address differ at most one value is forbidden, and otherwise there is already no collision. Then scale and take a large radix as before.

On informed tag \(j\) fix left at \(A_j\) and write \(b_j\) for its right summand at this digit. At all other tags fix left zero. On an informed right reject if \[
     \operatorname{dist}(A_i+b_j,A_k)\le1000
        \quad\text{for any informed }i\ne j,\quad
                          k\text{ informed or }0 .                 \tag{10.6}\label{eq:10-6}
\] At a desired agreement this places the fixed total within 1000 of \(A_j+A_k-A_i\). Any two such expressions differing by at most 2000 have identical coefficient vectors, by moving negative terms to the other side. The positive support contains \(j\) and has at most two elements. Thus \eqref{eq:10-6} loses at most two low tags. These losses are included in the reserve of \S\,\ref{sec:9-9}.

Define a candidate from \(\zeta=\zeta_q(r-s)\) as follows, using only the digits through \(N_1\). Read the \textbf{preliminary} active report before the filter of \S\,\ref{sec:2-6}. Require that it give two informed primaries specifying the very same complete angular tag \(f\). Require the group of this tag to indicate its color at radius 100 and the address digit of \(\zeta\) to be farther than 200 from every \(A_j\), including zero. If these tests pass retain the group and color and the direct instruction data of \(f\) for use of that primary on both sides, with its selector of \S\,\ref{sec:4-9}. We will denote this candidate by \(\mathscr J\). The test can inspect the complete names at the low stage. Only the stated projection is used for the instruction. There is no field in \(f\) required to contain a copy of \(f\).

\subsection{Exact verification of shifted totals}\label{sec:10-4}

At an active diagonal put \[
 d_b=[\lfloor n/W\rfloor]_B=h_bN_1+v_1,\qquad
 a_b=[v_1]_{G_b},\qquad n_0=[n]_W .                               \tag{10.7}\label{eq:10-7}
\] The right knows \(n_0\) from the checked bottom data. It knows the address total \(a_b\) and truncation digit \(h_b\) because the left values there are fixed. The ordinary preliminary report on \(v_1\) is known by the unshifted agreement of \S\,\ref{sec:2-4}.

There is one additional condition on the selection of an informed primary. If this preliminary report names the same informed angular tag in both entries, \textbf{reserve its group}. Require the intended informed angular tag to be in a different group. At an agreement the requirement is checked against the claimed preliminary report. At a desired realization the true report depends on \(n\) alone in the already constructed system, so at most one group is lost before selecting the angular tag. This exclusion is independent of the one in \S\,\ref{sec:9-6} on the exposure groups. A \(\mathsf D\) tag needs no such restriction.

For an intended \(w_*=qn+\Delta_0\) up to multiples of \(qP\), apply \eqref{eq:10-2} with \(h=d_b\), \(b=qn_0+\Delta_0\). Put \(c_b=bH_b/(qW)\). Then \[
        \zeta_q(w_*)=[v_1+k]_{N_1},\qquad
        k=\left\lfloor\frac{(h_b+c_b)N_1+v_1}{B}\right\rfloor,
             \qquad |k|\le4 .
\] Indeed \(|b|\le2qW\) and \(0\le d_b<B\). We need only the candidate from this shifted value. Its test separates into two cases.

\begin{itemize}
\tightlist
\item
  If \(a_b\le20\) or \(a_b\ge G_b-20\), any shift of magnitude at most 10 puts the address within distance 30 of zero. No candidate is possible.
\item
  Otherwise a shift of magnitude at most 10 stays inside the least digit. All other digits, in particular the preliminary report and supplementary colors, are unchanged. Even the exact \(k\) is available to the right. For \(|j'|\le5\) the comparison \(k\ge j'\) is \[
                   v_1\ge (j'H_b-h_b-c_b)N_1-j'.
  \] Both \(v_1\) and \(a_b\) lie strictly between \(20\) and \(N_1-20\). Replacing \(v_1\) by \(a_b\) preserves each of these comparisons, since the coefficient of \(N_1\) on the right is an integer. This determines \(k\) and hence the shifted address \(a_b+k\). If the preliminary report specifies a group, that group is different from the actual informed one by the selection rule. In that group the left is zero throughout the sixteen arrays. The right therefore knows the color test as well. On a \(\mathsf D\) agreement the left is zero in all groups.
\end{itemize}

This proves exact verification for every requested offset. For a \(\mathsf D\) agreement one can do this simultaneously for the entire finite list. No table indexed by the concrete names enters the earlier construction. The same three indices used to verify extrema work for all offsets.

For the informed \(\mathsf H\) case the required true offset is \[
                        \Delta_0=(\ell-s)+(r-r_0),
\] in the coordinate system of the retained support. The common tag at the low level can carry \(p-\ell\), \(a^*\), \(s-p\) and the terminal offset \(r-r_0\). The left checks the first two and the relevant phase. The right verifies the last offset and \[
                       s-p=(s+eS)-c+a^*.
\] This uses \eqref{eq:7-1} on a genuine translated agreement. No claim about the value of an unbounded displacement has been transferred.

\subsection{The two exclusion lists}\label{sec:10-5}

The following calculations are on actual unmarked contacts. Assume the right sees the required \(r,q\) when the candidate is considered, except possibly at a terminal, dealt with below. Define its own reading \[
                          \zeta_R=\zeta_q(r-c).
\] In every group other than its own informed group, the right requires its high primary list to include every color indicated at radius 500 on the digits of \(\zeta_R\). An actual high primary which is not informed has to do this for all eight groups. The corresponding list in a fine label is checked to coincide with the primary list. These are requirements even on a right which will not meet a corresponding left.

At the origin exclude the following group-color pairs from \(\mathscr J\) before applying the selector.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  From \(P(t)\) exclude every informed group of either entry. At every other group exclude the colors in the \textbf{right} entry's list.
\item
  From \(Q([r_p]_{d_*})\) of Section~\ref{ch:7} exclude the colors in its lists.
\end{enumerate}

An absent report contributes no exclusion. At an informed angular tag require its own group-color pair not to be excluded by these two reports claimed in its agreement data. This requirement applies at the high level, even if a different low tag will be encountered. The first step excludes at most two whole groups and the two steps exclude at most eight individual colors in any remaining group. Also reserve the at most one group of \S\,\ref{sec:10-4} for the low agreement. These three group exclusions leave at least five of the eight groups. The reports are determined by \(p\) and the word before choosing the desired high tag. Thus this extra restriction leaves ample choices.

We verify why the right lists work. Put \(u_R=u_q(r-c)\). By \eqref{eq:10-4}, on an unshifted or plain left we have \[
          u_q(r-s)=
             [u_R+(a^*-(s-p))H_bN_1/(qW)]_B .
\] Here \(a^*-(s-p)\) is small. On an informed left use \eqref{eq:10-5} to get \[
  u_q(r-s)=
        [u_R+a_1+(q\xi'+\delta-(s-\ell))H_bN_1/(qW)]_B .           \tag{10.8}\label{eq:10-8}
\] In each case the last term is an integral multiple of \(N_1\) of magnitude below \(2(B+1)\). Hence \[
                    \zeta_q(r-s)=[\zeta_R+a_1+k]_{N_1},
                                  \qquad |k|\le5,                 \tag{10.9}\label{eq:10-9}
\] taking \(a_1=0\) in the first case. On all groups other than an actual informed left's own group, every supplementary left digit of \(a_1\) is zero. The ordinary carry estimate of \S\,\ref{sec:2-5} bounds the digit discrepancy there by 10, and 50 will suffice. Thus every indication needed at radius 100 for a candidate of a different group gives an indication at radius 500 in the right reading.

For an intended high family at a fixed \(p\) the value \(\zeta_q(r-s)\) is fixed. Supply all colors indicated there at radius 1000 in the required groups. These lists have length at most four and meet the right requirements by \eqref{eq:10-9}. This works even when \(q,r\) are only the common readings at the proposed right positions and the full candidate test from \(j\) might fail. For the ordinary unshifted positions \eqref{eq:10-9} needs only a common \(q,r\) and a small nominal displacement. If no position has to make the reading use empty lists. In particular the lists can be specified before the choice of arithmetic witnesses in Sections~\ref{ch:2} and \ref{ch:7}.

\subsection{The decision in each case}\label{sec:10-6}

Subject to the geometric conditions in \S\,\ref{sec:10-1}, give this candidate priority on an unmarked interval. If the candidate is absent, excluded, or fails its \S\,\ref{sec:4-9} selector, continue with the other angular rules. If it passes use the decoded direct instruction with \eqref{eq:4-7}. Start this action at the ordinary angular start.

\begin{itemize}
\tightlist
\item
  \textbf{Unequal coarse high tags on a genuine angular calculation.} By \S\,\ref{sec:7-7} the ordinary \(P(t)\) gives the two actual primaries. The exclusions remove the two possible actual informed groups, and \eqref{eq:10-9} ensures that at every other group the right list removes any candidate. Thus this priority cannot alter the decision.
\item
  \textbf{Equal coarse, unequal fine tags on such a calculation.} Both arms are in \(A_h\) with no shift. The fine signal is their true common fine label. By the compulsory list equality, it removes every candidate as just proved.
\item
  \textbf{Positive real terminal.} For an informed left with \(|r-c|\) small, \eqref{eq:10-5} and \eqref{eq:10-2} put \(\zeta_q(r-s)\) at \([a_1+k]_{N_1}\) with \(|k|\le5\). For a plain left use \eqref{eq:10-4} and \(a_1=0\). Thus the address digit is close to the actual left address or zero, contradicting the required distance greater than 200. The same argument for a short \(|r-s|\) excludes any such candidate even with no angular presentation at all.
\item
  \textbf{Informed high equality with different low tags \(i,j\).} Here the long counts belong to the same support. In addition to \eqref{eq:10-5} use the signed value \(b_1\) of the right summand through \(N_1\) and its signed \(H_b\) digit \(b_H\). By \eqref{eq:8-1} and \eqref{eq:9-4}, \[
   qn+\Delta_0\equiv
   qW(a_1+b_1+b_H N_1)+q(\xi'_i+\eta'_j)+\Delta_0
                                              \pmod{qWB}.
  \] We have \(|a_1|,|b_1|<N_1\), \(|b_H|<H_b\) and \(|q(\xi'_i+\eta'_j)+\Delta_0|<3qW\). Hence \eqref{eq:10-2} gives \(\zeta_q(r-s)=[a_1+b_1+k]_{N_1}\) with \(|k|\le10\). The preliminary report forces the two actual informed low primaries, since \(i,j\) are distinct, and they specify the same angular tag. By the sixteen-array calculation in \S\,\ref{sec:10-3} the required color is indicated at radius 100. The veto \eqref{eq:10-6} gives the required distance at the address. The genuine high agreement tests establish that the group and color are not excluded. The selector is verified on the actual left and therefore succeeds. Thus \(\mathscr J\) gives precisely the direct action of these two arms, \textbf{without using any low agreement claims}.
\item
  \textbf{All other genuine high agreements.} When the high computation may need the actual candidate, its exclusions are known. The unshifted and plain cases read the exact projection by \eqref{eq:10-4}, and an informed low agreement uses \S\,\ref{sec:10-4}. The candidate supplies at most one extra selector of \S\,\ref{sec:4-9} and thus costs at most a fixed number of lost \(A\) indices. Its prescribed direct values are fixed for the whole intended family, independent of the particular arithmetic witness.
\end{itemize}

This gives the asserted arithmetic compatibility. The small geometric errors in this section are in letters and do not include an unknown number of complete unrelated powers. The application still has to justify that the test at a real high contact cannot depend on such hidden powers and that any prefix calculation interrupted on the interval can supply the indicated finite data.

\sourceNote{\textbf{Lean references.} Supplementary arrays\firstsource{064}, extrema\firstsource{065}, physical layout\firstsource{066}, bounds on the shift\firstsource{067}, right verification\firstsource{068}, disagreements\firstsource{069} and the priority rule\firstsource{070}.}

\section{Choosing literal positions and phases}\label{ch:11}

Here we prove the position choices used on an ordinary, unshortened stretch. These are existence statements for cuts, with several simultaneous congruences. The corresponding restrictions on the physical factors are one-sided. We use the underlying letters for all microscopic markers, independent of products or presence bits at gaps.

\subsection{Parameters and tests}\label{sec:11-1}

Fix pairwise coprime odd moduli for the following three kinds of exact prescriptions, all coprime to \(\tau\). Each kind can use several of them. Let \(m\) be their product. A prescription may depend on the word and an intended label. Its required value in a physical test must of course be computable on the appropriate side. The kinds are

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  a residue of the physical position \(c\) relative to an earlier or later fixed reference,
\item
  a residue of \(T_m(c)-c\), where \(T_m(c)\) is the first microscopic future marker at or after \(c\),
\item
  a residue of \(c-V_m(c)\), where \(V_m(c)\) is the last microscopic past marker at or before \(c\).
\end{enumerate}

For the existence arguments of this section all references in the first kind are fixed over the attempted family. We can therefore write those requirements as absolute residues. An application with several alternatives for one label will first fix the intended alternatives. Distinct requirements using the same modulus are to specify the same residue.

Take \(b>10^4m\) coprime to \(2m\tau\). This is the stride \(b_0\) of Section~\ref{ch:7}. Choose the fine order \(d_*\) there, allowing the extra label exclusions of \S\,\ref{sec:7-9}. Their number can be any prescribed function of the early parameters, for instance \(100(m+2)^3\) or the larger budget of \S\,\ref{sec:17-4}. Then take \[
 B_m>10^5mb+10d_* .
\] Use the past rule of Lemma~\ref{thm:3-1} at spacing \(B_m\) on the underlying alphabet, writing its positions as \(L_m\). Take its reading radius \(k_0\) enlarged to exceed \(100(L(B_m)+100B_m)\). Use \(R_m(c)=L_m(c+k_0)\) as the forward marker test, interpreting the sets as indicators. The searches for \(V_m,T_m\) use \(L_m,R_m\) respectively. Require sufficient actual observation for these searches on the side where used. In the existence arguments we require genuine markers bracketing the intended region. An end symbol never counts as one. For example, if a whole interval long compared with \(k_0\) has no such marks, trimming \(O(k_0)\) letters off each end leaves a word of period less than \(B_m\) by Lemma~\ref{thm:3-1}. The exterior strips supplied by \S\S\,\ref{sec:12-3}, \ref{sec:28-3} and \ref{sec:29-4} exclude long powers on these scales and ensure that the searches have answers. All membership and search tests at a physical position are unilateral.

Choose coprime \(m',m''\) for the two coarse tests, each coprime to \(2\tau\), \(d_*\), \(m\) and \(b\). An unused channel may have modulus one. Otherwise use a modulus greater than \(100k_0\) such as a sufficiently large prime. The moduli can realize any fixed finite number of separated residues. In \S\,\ref{sec:19-5} it suffices to keep the absolute and forward exact tests and the forward coarse test. The past marker is still needed for the sparse restrictions. Use one additional requirement in each of the two orientations, with target residues chosen in advance. \[
\begin{array}{ll}
 T_m(c)-c\ge\Delta/5 &\implies
       T_m(c)-c\text{ is within }k_0\text{ of its target modulo }m',\\
 c-V_m(c)\ge g/8 &\implies
       c-V_m(c)\text{ is within }k_0\text{ of its target modulo }m'' .
\end{array}                                                        \tag{11.1}\label{eq:11-1}
\] Write \(M_m=mm'm''\). Take \(D\) a multiple of \(d_*M_m b\) above \(1000mb+M_m b\), and then choose a small-period threshold \(Q_0\gg D+k_0+10^5mb\). The angular construction uses \(n_{\rm ang}\), the number of ordinary levels chosen in \S\,\ref{sec:7-3}, with all \(d_i\) larger than \(10^4 Q_0\) and larger than the other necessary preassigned bounds of Section~\ref{ch:4}. The quantities \(g=d+1\), \(\Delta\) in \eqref{eq:11-1} will be chosen much larger than all nominal angular distances and observation widths, with \(g\ll\Delta\). In particular periods through \(d\) are much smaller than \(\Delta\). Use the choices of \S\,\ref{sec:7-10}, with these additional moduli fixed in the indicated order.

The relations of \S\,\ref{sec:7-1} hold with \(b_0=b\). In particular each active fine position interval contains eight bands as in \S\,\ref{sec:7-8}. The test moduli \(m',m''\) act on the base of that interval.

At every physical high left prohibit an \(L_m\) in \([c-3b,c]\). At every physical high right impose both of the following restrictions.

\begin{itemize}
\tightlist
\item
  When there is a first \(R_m\) in \([c,c+d]\), its distance from \(c\) must avoid the residue zero modulo \(b\). For an ordinary right \(\mathsf O\) it must avoid \textbf{all} residues \(0,1,\ldots,m\) modulo \(b\).
\item
  If \(w[c,c+5d)\) has period at most \(d\), form its unique doubly infinite extension of such a period and require the left restriction at \(c\) on that extension. The test is unambiguous by the period fact in \S\,\ref{sec:8-2}. Only \(k_0+3b\) letters of the extrapolated past are used.
\end{itemize}

We call these the sparse restrictions. Other requirements, in particular those on a very long prefix at an ordinary right, are additional. Their failure will be allowed to supply an alternative family.

\subsection{Alignment and permitted phases for a shifted offer}\label{sec:11-2}

On a periodic circle the microscopic markers either both occur or are both absent. In the first case the least period \(q\) is at least \(B_m\). In the second case \(q<B_m\) by \S\,\ref{sec:3-1}. We use the same preference for short-period prefixes in both the forward and past versions of Lemma~\ref{thm:3-1}.

First take \(q>Q_0\). We need an occurrence \(z\) of \(L_m\) such that the \(300Q_0\) letters preceding it admit no period \(\le Q_0\). Here all assertions refer to the infinite repetition. Some factor of length \(4Q_0\) has no such period, by overlap of adjacent windows and the period fact. If all \(L_m\) gaps are at most \(100Q_0\), take a marker following that factor, at most \(100Q_0\) past its end. Otherwise a gap greater than \(100Q_0\) contains an interval of length at least \(50Q_0\) of period less than \(B_m\) by \S\,\ref{sec:3-1}. Extend it to the first failure on the right, which exists since \(q>Q_0\). The key of length \(20B_m\) ending with the failing letter has no period below \(B_m\), again by the long common prefix. Its prefix makes the key preferred, so the past rule yields an \(L_m\) exactly \(40B_m\) gaps after the key ends. Its preceding \(300Q_0\) letters include the failure and more than \(2Q_0\) of the initial periodic part. They cannot have period \(\le Q_0\).

Choose an aligned position \(x_0\in[z,z+3b]\) such that \(T_m(x_0)-x_0\) is zero modulo \(b\). In that interval the next \(R_m\) changes at most once by spacing, so such a choice exists. This next marker is no later than \(z+q-k_0\) because \(L_m(z+q)\) holds and \(q>Q_0\). The left sparse restriction at \(x_0\) fails, as does the right one. Both failures are certifiable within just \textbf{one} complete aligned copy on the corresponding side. The first uses \(k_0+3b\) letters and the second uses at most the letters up to \(z+q\).

Choose also \(m\) consecutive phases in \([z+4b,z+12b]\) on which both microscopic references are constant in these coordinates, and the distances to the next \(R_m\) run through residues \(1,\ldots,m\) modulo \(b\) in decreasing order. Indeed the last \(L_m\) remains \(z\) and there is an interval of at least \(3b\) consecutive positions with a common next \(R_m\). The distance decreases by one in it. All these phases satisfy both sparse restrictions for a shifted offer, including the extrapolated test. At any of these phases a complete following copy violates the strengthened ordinary right restriction, as \(z+q-k_0\) is still an upper bound on the next marker. Their forward offsets \(\delta\) from the aligned phase are strictly positive and at most \(12b\). Both the aligned phase and all the permitted shifted phases have a preceding suffix of length \(400Q_0\) with no period \(\le Q_0\).

Use a canonical choice of the above positions for each necklace, for instance by starting with the lexicographically least rotation and resolving all choices in circular order. Thus both sides can determine the same alignment from a sufficiently long stretch of letters. The strictly positive offsets are the \textbf{only} allowed phases of a shifted offer at \(q>Q_0\). The tag needs only the large-period designation and the integer \(\delta\le12b\). It need not identify \(q\) or the necklace.

For \(q\le Q_0\) choose the aligned phase canonically without any mask constraint. Both shifted and extra unshifted trials can use all phases passing their respective tests. Specify the small necklace and the actual phase as separate finite checked fields, so an equality of these tags requires both to agree. When \(L_m\) occurs use the same \(m\) consecutive phases following any such \(z\) to obtain choices. In this case \(q\) can be less than \(k_0\), but it is at least \(B_m>12b\) and both references occur within distance \(q\). We use the long margins of the intended placements. No one-copy assertion is made here. If no \(L_m\) occurs, any phase in a long pure interior passes the sparse restrictions.

\subsection{Ordinary positions}\label{sec:11-3}

Let an intended ordinary family have span much smaller than \(g/8\) in letters, as is true even of the union of all ordinary bands. There is one reference \(t'\) for the first line of \eqref{eq:11-1}. Namely if its antecedent holds anywhere in the span, take that next future marker. All positions satisfying the antecedent have this same next marker. If two such positions were separated by a change of next marker, the earlier would have a marker at less than the span's length. If no antecedent holds use any reference. Use the reflected argument to choose \(v'\) for the second line.

\subsubsection*{\texorpdfstring{The \(A_i\) family}{The A\_i family}}

Use \S\,\ref{sec:7-1} to prescribe both coarse targets at the base \(p+Da+d_*y\) exactly relative to \(t',v'\). The bases for a desired \(y\) give those residues for every \(a\). Only a further displacement smaller than \(d_*<k_0\) is required. In this last interval the two microscopic references have at most two changes in all by the spacing \(B_m\). The left restriction removes at most one interval of length \(3b+1\). The extrapolated restriction can be charged to at most one further such interval, since all the qualifying prefixes have one common phased extension on the whole interval by their long overlaps. On a part where the references are constant the exact prescriptions reduce by the Chinese remainder theorem to one class modulo \(m\). At worst \(m+1<b\) forbidden classes modulo \(b\) come from the first \(R_m\) test, even if we test it beyond the stipulated horizon. Thus \S\,\ref{sec:7-8} gives a position for every otherwise surviving coarse witness. One can make the \(y\) choice before asking for those witnesses and the final phase choice afterwards.

\subsubsection*{\texorpdfstring{The \(P_i\) family}{The P\_i family}}

These positions lie inside a periodic word as in \S\,\ref{sec:4-7}. Write \(q_t\) for its least period and take \(\lambda_0=1000mb\). Throughout the intended band the microscopic tests agree with the tests on the doubly infinite repetition. They have margins exceeding \(10(q_t+k_0+\lambda_0)\) in the collars. If there are markers the two distances at any fixed phase are constant, at most \(q_t\). Otherwise the exterior references are common.

Fix first the guard contribution \(\alpha_0\) of an intended \(P_i\) tag. Include the upper digit of radix three of \S\,\ref{sec:4-2} once to make the whole contribution nonnegative. It can be fixed by \S\,\ref{sec:16-3} from the direct fields before choosing any remainder or any trial rows. Use \(F=M_m b\) in \S\,\ref{sec:4-2}. By \S\,\ref{sec:2-8} all displacements with this guard have \[
                 c\equiv p+D\alpha_0+\alpha\pmod{q_t\tau M_m b}.
\] The ordinary singleton \(\alpha\) can still be chosen anywhere in \([0,D)\). Work on a reference copy of the periodic word inside the intended band, taking a point congruent to \(p+D\alpha_0\) modulo \(q_t\tau M_m b\). We may give the band enough length for this and the next \(D\) positions. No tag need realize the reference point itself.

If there are markers, \(q_t\ge B_m\). Consider the first \(\lambda_0\) offsets starting at this reference point. The two references change at most twice in all. Take a piece of length at least \(\lambda_0/4\) where both are constant. The exact prescriptions reduce to one class modulo \(m\). This gives at least \(250b-1\) candidates. An actual left restriction removes at most \(3b+1\) positions there. The first \(R_m\) restriction removes at most \[
                     (m+1)(\lambda_0/(mb)+1)
\] of the candidates by coprimality of \(m,b\). Thus there is a permitted offset, apart for now from the extrapolated test. Neither antecedent of \eqref{eq:11-1} holds since \(q_t\ll g\). Fix the phase through this representative modulo \(q_t\tau m\). This preserves the absolute congruences, local distances, and product lift throughout the intended positions at that phase.

If there are no markers, the actual exterior references are common. Prescribe a class modulo \(M_m\) including both coarse targets exactly, and avoid the \(m+1\) forbidden classes modulo \(b\) by one further choice. This is possible by coprimality. Take a representative among \(M_m b\) consecutive letters from the reference point. Keep its lifted phase modulo \(q_t\tau M_m b\). The actual left restriction passes throughout this interior and a right restriction with bounded search horizon can only be weaker.

In either case take the offset of the chosen representative as \(\alpha\). This lies in \([0,D)\). Every realization now has its chosen phase and lift by the displayed congruence. No relative primality of the angular orders with the period is required. The certificate and split products are identical for the selected offset and lift. The extrapolated test can remove only \(k_0+3b+1\) further distinct positions. Indeed take the first position \(c_0\) with a qualifying \(5d\)-prefix, if any. Every such prefix has the same phased extension by the overlap. At distance at least \(k_0+3b\) after \(c_0\) the previous letters needed for this test are the actual ones, on which the left restriction has already passed. Provide the extra number of concrete angular copies. Different copies give different physical positions by \S\,\ref{sec:7-11}.

The certificate here contains the full \(q_t\) letters, available as auxiliary data in \(P_i\) because \(q_t<d_i\) and \(d_i\) is fixed before constructing that module.

\subsection{Extra positions}\label{sec:11-4}

An intended \(\mathsf E\) on any period, or \(\mathsf E'_i,\mathsf E'_o\) on a small period, has both margins in the pure word greater than \(k_0+3b+10Q_0\), with the right margin at least \(10Y_s\) and the left one on a shifted realization also at least \(10Y_s\). In particular these margins suffice for a complete reading of the microscopic tests whenever the circular markers exist. Fix all prescribed exact and coarse target residues of \S\,\ref{sec:11-1}.

If the microscopic markers occur on the period, use the \(m\) consecutive phases of \S\,\ref{sec:11-2}. Both distances are measured in the pure word and the last past marker is within \(12b\). The next future marker is within \(d\). Neither antecedent of \eqref{eq:11-1} holds. For a fixed occurrence of the \(m\) phases the equations on the two distances are congruences on the phase coordinate, with coefficients \(\pm1\), since the references are constant. Moving to another occurrence by whole periods preserves both distances. Write the remaining exact tests as \(c\equiv\rho\bmod m_0\), with \(m_0\mid m\) coprime to the moduli for the two distances. This is feasible by a lift of the phase if and only if the position of that phase is \(\rho\) modulo \(\gcd(q,m_0)\). These three conditions have simultaneous modulus dividing \(m\), so one of the chosen consecutive phases works. The needed lift in copies can also have any prescribed residue modulo \(\tau\), since \(m\) is coprime to \(\tau\). The prescription determines a position class modulo \(\operatorname{lcm}(q\tau,m_0)\).

If there are no markers, both exterior references are constant in these coordinates throughout the pure interior in question. Impose both coarse centers exactly and all exact prescriptions. This gives one class modulo \(M_m\). Choose the phase to realize the class modulo \(\gcd(q,M_m)\) and lift as before, with an independently prescribed residue in copies modulo \(\tau\). The sparse tests all pass, including the one on the extrapolated word. This uses the long right margin and the shorter \(k_0+3b\) left margin.

In particular we have fixed a class of physical positions modulo a divisor of \(\operatorname{lcm}(q\tau,M_m b)\) (extend a solution to the full modulus if desired). Products from either exterior to this class along the pure stretch agree for all sufficiently interior choices, by the period bound on \(T\). This constancy is needed only \textbf{within} a family using fixed prescriptions and a fixed lift. Distinct prescriptions may give different products.

\subsubsection*{Unshifted extras}

Take \(L_\phi=\operatorname{lcm}(M_m b,\{q\tau:1\le q\le Q_0\})\). Prescribe \(Da+\alpha\) modulo \(L_\phi\) using a singleton \(\alpha\in[0,D)\) and a class of \(a\) modulo \(L_\phi\). Indeed one can first satisfy the condition modulo \(\gcd(D,L_\phi)\) by \(\alpha\) and then solve for \(a\). This can be done before choosing the concrete angular tag.

For this purpose put an unused radix \(L_\phi\) after the initial large zero-left radix of \S\,\ref{sec:2-8}, taking the latter coprime to \(L_\phi\). Fix the left value in the new digit on the extra family to supply the requested residue of \(a\), by the inverse of the initial radix. All subsequent guard contributions have weights divisible by \(L_\phi\). Pad the orders \(L_i\) by fixed-zero-left factors divisible by \(L_\phi\), in particular \(L_{n_{\rm ang}}\). Thus the contributions from all the late modules have weights divisible by \(L_\phi\) as well. For an inner extra agreement the contributions to \(v_i(t)\) from the left below \(L_i\) are known modulo \(q\tau\), whatever choices are made in its guard digits. This is also the condition for the row estimate of \S\,\ref{sec:4-9}. The extra phase digit is known when constructing even the first module.

\subsubsection*{Shifted extras}

Choose \(h\) so that \(S=hDN+1\) is \(1\) modulo \(M_m b\) and every \(q\tau\) for \(q\le d\). For use in a later terminal test, after the angular clocks are complete make the following list of indices \(X\). An index includes the concrete angular \(\mathsf E\) tag and the independently usable exposure group and color of \S\,\ref{sec:9-1}, including any needed extra copy indices, all specified before the low clock. It need not include any concrete low tag. Use one positive integer \(A(X)\) per index so that sums of at most three distinguish multisets, also modulo a modulus \(L\) coprime to \(M_m b\) and every such \(q\tau\). For example take distinct powers of 4 and then take a prime greater than ten times their maximum and all required coprime factors. Give each \(X\) a private modulus \(m_X>DN\), all these moduli pairwise coprime and coprime to \(L,M_m b\) and the \(q\tau\). Require \[
 e\equiv A(X)\pmod L,\qquad
 e\equiv a^*\pmod{m_X},\qquad e\equiv0\pmod{m_F}\quad(F\ne X).
                                                               \tag{11.2}\label{eq:11-2}
\] Here \(a^*=Da+\alpha\) is the \textbf{actual} nominal length in letters, certified by the left arithmetic. This is a restriction on \(\mathsf L\). No angular tag is required to carry an array of these moduli.

After choosing \(X,a^*\), solve for \(e\) by \S\,\ref{sec:9-2} with \(A_0=\operatorname{lcm}(q\tau,M_m b)\) and \(L_*=L\prod_X m_X\). Use the position class already selected. This works even if the displacement \(a^*\) of one tag varies among possible realizations. Include all resulting divisibilities in \(B_0\). Under the long count construction, \(x\ge8C\) and \(p-\ell\) is bounded by an early constant. Thus \(e\) is positive. Every required lift of \(x\) preserves \eqref{eq:11-2} and the physical position constraints. In particular for an opposing length \(n\) as in \S\,\ref{sec:9-1} the same true placement satisfies both unilateral requirements and \(x+y=n\), using complementary rounding. On an \(\mathsf E\) agreement the fixed lower contributions of the angular guard digits are included in its auxiliary data for \S\,\ref{sec:4-9}. This is possible since the positive module can be constructed after the ordinary and guard digits. For the unshifted inner extra the variable contributions already satisfy the needed divisibility instead.

\subsection{Scale conventions and the two long-prefix prohibitions}\label{sec:11-5}

Use \(P_{\angle}=DN\) for the ordinary tile length throughout the mixed construction. This is \(P_0\) in Sections~\ref{ch:4}--\ref{ch:7}. In Sections~\ref{ch:9}--\ref{ch:30} we reserve \(P_0\) for the large unit of the \textbf{count} in \S\,\ref{sec:9-3}. These two lengths play different roles.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Fix the joint eventual exponent \(\tau\) as in Section~\ref{ch:4} and \(\tau_0\ge\max(\tau,2Q_0+2)\). Use \[
      k=(\tau_0+400)Q_0,\qquad
      B_{\rm pad}=\max(2\tau_0Q_0,k)
  \] for the seam margin and the reserve after an ordinary band. Set the coarse digit tolerance \(\delta\) of \S\,\ref{sec:7-11} large enough for all comparisons of right cuts in a strip of length \(2k+2\), for example greater than \(10k+1000\). This choice is made after the fine clock, whose error parameters in \eqref{eq:7-2}--\eqref{eq:7-3} are already fixed at \(C=100,\ r_0=105\). This \(C\) belongs only to the physical error bound in Section~\ref{ch:7}.
\item
  Enlarge the lower thresholds of the ordinary placements to exceed \(100k\). The widths \(w_i\) in \S\,\ref{sec:4-2} leave at least \(B_{\rm pad}\) letters after each ordinary band and satisfy the prescribed margins before \(\widehat B_i/3\). After all ordinary observations choose a width \(W_{\rm ord}\) dominating their extent, \(k_0+12b\), \(B_{\rm pad}\) and \(\tau Q_0\). Put \[
                    M_1=100W_{\rm ord},\qquad M_2=400W_{\rm ord}.
  \] Take all extra nominal displacements beyond \(10000W_{\rm ord}\). Increase the final zero-left padding so that \(k\le N\), all nominal displacements are less than \(P_{\angle}/1000\), and the weight of the last digit is less than \(N/1000\) in angular units. If \(h(t)\) is the contribution of that digit to \(t\), the right knows it on agreement and \(0\le s-p-Dh(t)<P_{\angle}/100\).
\item
  Put \(H=10P_{\angle}\) and \(K_1=1000H\). Choose \(d\) with \[
     d\ge\max\{\tau_0,\,10^8(K_1+1)^3,\,10^5 P_{\angle}\}.
  \] Set \(g=d+1\). On the letters decorated by gap products use the signals of \S\,\ref{sec:3-1} with spacing \(g\) and reading width \(R_Z=61g\). Apply the delayed grid construction of \S\,\ref{sec:5-2} with \(b_{\rm lead}=d<g\) and \(b_{\rm delay}=5H\). Its filling uses batches of \(10^8\) tiles with only the last tile extended. The bound on \(d\) ensures the room required in \S\,\ref{sec:5-2} for this filling. The starts of extended tiles are separated by at least \(10^7P_{\angle}\). The compulsory boundary is at \(z_0-d\) for a signal \(z_0\), and settlement follows as in \S\,\ref{sec:5-2}.
\item
  Take \[
   R=100g,\qquad Y_s=100R,\qquad
   \Delta=10^9 R,\qquad K_{\rm pre}=\Delta .
  \] With \(h\ge10^8\) chosen as in \S\,\ref{sec:11-4}, require \(S=hP_{\angle}+1\ge5\Delta\). At the bottom of the count clock take \(Y_0\) large enough for all tiny overlaps and \(Z\ge\max(Y_0,20\Delta)\) large enough for the early offsets of \S\,\ref{sec:9-2}. For the letter estimates involving \(Y_0\) below we can take \(Y_0\ge1000\Delta\). The formal proof has separate allowances for tiny overlaps and positional errors and can use the smaller bound \(500R+3d\) for the former. Take \(W\) after these data as in \S\S\,\ref{sec:9-2} and \ref{sec:10-1}. This choice is still free to accommodate the periods of \S\,\ref{ch:27}. After forming the count clock one takes \(G\ge10000P_0 d\) with the further room needed for the finite observations in \S\S\,\ref{ch:26} and \ref{ch:29}. None of these late numbers is part of an earlier angular primary.
\end{enumerate}

An unshifted extra left uses a small phased word from \(p+M_2\) through its cut. A shifted left uses one of the periods \(q\le d\) from \(p+M_1\) through its cut. These offers use the indicated phases, and both kinds of extra right must have the phased prefix of their designation for at least \(10Y_s\) letters. The positive left always has an actual long count \(\mathsf L\) of \S\,\ref{ch:9}. No bounded positive motion is used.

At an ordinary right \(\mathsf O\) reject under either of the following conditions.

\begin{itemize}
\tightlist
\item
  For some \(0\le h_0\le B_{\rm pad}\) and \(1\le q\le d\), the \(40Cq\) letters starting at \(c+h_0\) have period \(q\).
\item
  The first \(100Y_s\) letters from \(c\) have period at most \(Q_0\).
\end{itemize}

These are tests of the \textbf{literal} letters. A true earlier end precludes the indicated long factor. All physical tests must have enough information to decide these questions. For a formal angular designation at a hypothetical right we do not impose the first, post-clock, requirement. A real accepted receiver is still one of the possible designations.

Consider an intended ordinary cut in a region in which the encountered power has \(\Theta(n)<1000\), and its initial position \(\ell\) is not far before \(p\), say \(\ell\ge p-2\Delta\). We spell out what loss to these tests supplies.

\begin{itemize}
\tightlist
\item
  Loss to the first test gives \(n\ge40C-2\ge30C\) complete aligned copies, even if the least period is smaller than \(q\). Its natural start is by \(p+w_i\) in the first nonsmall case at level \(i\), or before \(p+M_1\) in the all-small case. All the long \(\mathsf H\) positions of \S\,\ref{sec:9-1} with the choices in \S\,\ref{sec:11-4} then have the required margins. If a further small-period test eliminates the entire family, a separate backup argument is needed.
\item
  For loss to the second test with \(n\ge30C\) the same conclusion holds. If \(n<30C\) take the unshifted inner extra band. The word is small, the extra cuts are after onset by the required margin and the right has more than \(10Y_s\) letters on it. The left age is short by the bound on \(\ell\) and the right age is at most \(30C+1\), giving the short pair \((0,0)\) of Section~\ref{ch:9}.
\end{itemize}

These two prohibitions are independent of the one-copy exclusions in \S\,\ref{sec:11-2}. At an unchanged cut where a large-period shifted left actually meets an ordinary right, \S\,\ref{sec:11-2} gives \(0\le r-c<q\) on the departing phased word. One complete copy would already exhibit a forbidden microscopic residue. On a small period the second test gives \(0\le r-c<100Y_s\). These facts will be used in the terminal decision.

This proves the simultaneous position choices subject to the stated exterior references, requested residues and power margins. We have not yet shown why all intended families can use fixed references, why further exclusions leave a usable index, or why changes between the two physical arms respect these same calculations.

\sourceNote{\textbf{Lean references.} Early moduli\firstsource{071}, microscopic reference tests\firstsource{072}, alignment on a circle\firstsource{073}, one-copy exclusions\firstsource{074}, placement in the bands\firstsource{075}, the two prohibitions\firstsource{076}, the grid\firstsource{077} and the scale choices\firstsource{078}.}

\section{Whole turns between independent factors}\label{ch:12}

We first give a projection of \textbf{any raw word}, before choosing a factorization. Its output, the structural tape, is again a word over a finite alphabet. Some symbols carry no letter. The tape records their order even when several occur at the same letter gap. We then show how to compare the projections of words obtained by joining physical arms, possibly across a string of pads. These two steps need different information. A projected interval on one whole word has definite endpoints and count. Comparing two such intervals across a cut will only require the endpoint and count tests visible from the appropriate side.

A \textbf{stamp} stores a monoid element at a gap. It interrupts a purity test even if its value is the identity. Position and distance always refer to numbers of retained letters unless symbol positions or raw coordinates are indicated.

\subsection{Conventions for the supports}\label{sec:12-1}

Use the supports of \S\,\ref{sec:8-2} for the threshold \(2K_{\rm pre}\) in \textbf{letters of complete aligned copies}. The choice here is \(K_{\rm pre}=\Delta\). We use \[
 100d\le\Delta,\quad 2Q_0+2\le\tau_0\le d,\quad
 \Delta+\tau_0+d\le C,\quad 100Cd\le P_0.
\] Choose \(\tau_0\) above the transient of every monoid power and \(P\) divisible by the corresponding eventual periods, as in \S\S\,\ref{ch:8}--\ref{ch:11}. For each support take the intrinsic status of Sections~\ref{ch:9}--\ref{ch:10} on its entire aligned count \(n\). We call a support passive when that status is none and active, or nonempty, otherwise. This use of ``active'' is distinct from inclusion in the raw list of barriers of \S\,\ref{ch:29}. In particular a bulky passive support can belong to the latter. A nonempty support has a left incidence, a right incidence, or both. These are mathematical attributes of the raw support. A factorization may have made no use of that support. A nonempty support necessarily has at least \(90P_0\) copies, by \eqref{eq:9-1} and the status test. It is soft if \([\Theta(n)]_{Z_0}<200\) and hard otherwise.

For an interval \(A=[\ell,r_0)\) with period \(q\) use the following preview. Look for a distinct maximal phased agreement of period \(\le d\) with at least \(10d\) letters in complete aligned copies and first aligned gap \(h'\in[r_0-2d,r_0]\). There is at most one, since two such intervals would overlap in at least \(8d\) letters. If present set \[
          w=\text{last aligned gap of } A\text{ at or before } h'.
\] If absent set \(w=r_0\). In particular \(r_0-3d\le w\le r_0\). Every next support with \(\ell_{\rm next}\le r_0\) is seen by this preview. Given the true right end of \(A\), a window of \(20d\) letters on either side suffices for this short test. Indeed a maximal left endpoint of the preview is less than \(d\) before its first alignment, and the required right extension is bounded. A true word end may intervene.

Also set \(b_A\) to the common aligned gap with the preview in their intersection (including endpoints) if one exists \textbf{and the preview has at least \(45C\) complete copies}. Otherwise set \(b_A=r_0\). Here \(C\) is the low core weight. Thus \[
                            w\le b_A\le r_0 .
\] By \S\,\ref{sec:8-2} the common gap, if present, is unique. Once the short preview has identified the second phase, the longer lookahead is a single truth value used only for an actual deletion. It will be checked directly on the physical word at a low right. Its threshold is strictly above the \(40C\) test on an ordinary high right and strictly below every exposed \(\mathsf D\) age. This distinction permits a product computation local to each interval.

\subsection{Disjoint ports and the product}\label{sec:12-2}

Work in raw order. At each support take \(u\) to be its first aligned gap at or after both \(\ell\) and the preceding support's output \(v_{\rm prev}\), dropping the latter requirement at the first support. Then \(\ell\le u\le\ell+3d\) by the overlap bound and the fact that we always take \(v\le r_0\). The input is \(u\). The default output is \(v=w\).

Let \(\rho=[n]_P\) and \(z=\lfloor n/P\rfloor\). Attempt deletion only when \[
         z\ge1,\qquad t_0=[\Theta(n)]_{Z_0}\in[0,2000]\cup\{Z_0-1\}.
                                                               \tag{12.1}\label{eq:12-1}
\] If attempted, set \(E=u+zPq\). If \(E>r_0\) make no deletion. Otherwise delete \([u,E)\). Put \(b=b_A\) unless \(b_A<E\), in which case put \(b=r_0\). Write \(m=(b-E)/q\). First use the following rule, subject to the right-incidence convention below.

\begin{itemize}
\tightlist
\item
  At \(m\ge\tau_0\) use \(v=\max(w,E+\tau_0q)\). Do not insert a product stamp.
\item
  At \(m<\tau_0\) use \(v=b\). Insert the product of the deleted power at \(u\) if \(q\le Q_0\) and at \(v\) if \(q>Q_0\).
\end{itemize}

In the deletion cases \(u\le E\le v\le b\) and always \(w\le v\le r_0\). In the first case at least \(\tau_0\) complete copies remain in the interval, and \(P\) is divisible by the eventual period. Thus its product agrees with the original one. In the second case we have either replaced the power in its original position, or moved its product through a power of the same word. This proves by multiplication in order the equality of the product on the whole resulting line with \(T(w_{\rm raw})\). In particular no equality in a group or cancellation of a product is required.

On a nonempty support the retained length in copies is at least \(90P_0\) before the port trims, since \eqref{eq:9-1} applies to \(\rho\) with \([\Theta(\rho)]_{Z_0}=t_0\), and \(\Theta(\rho)\in[-1,Z_0-1]\). Even if shortened, \(E+\tau_0 q<w\) by a large margin, so that the output would be \(w\). If there is a \textbf{right incidence}, let its intrinsic datum prescribe \[
                    v=r_0-j_A q,\qquad w\le v\le r_0 ,             \tag{12.2}\label{eq:12-2}
\] using \(v=w\) if malformed. Use precisely this output. This does not affect disjointness or the product since the retained interior still saturates. A left incidence alone keeps \(w\). In the resulting raw order every interval \([u,v)\) is disjoint from every other one, and the outputs are near their original ends without any accumulation of positional errors. Equality of an output and the next input is allowed. At a coincidence take the earlier computation through its output first. The stamps of an interval are processed inside its input and output.

There is a reason for \eqref{eq:12-2}. At an actual \(\mathsf D\) agreement the right half in the next factor must use the \textbf{actual} output gap, even for a passive deletion with \(v>w\). On an encounter with no agreement this same physical field has to prescribe the output of a forced right incidence. Accordingly put \(j_A\) in the physical right primary in every case, require its bounds on that side, and on an agreement check its equality to the actual output displacement. The tests of \S\,\ref{ch:9} supply the true primary on every unequal use which requires it. A matching pair can give another right datum when evaluated on the entire count. What matters in the matching case is equality of the \textbf{computed output displacement} and the offered one. The two cases therefore use the physical field differently.

\subsubsection*{Checking the longer preview}

Here and below a physical arm is taken from a legitimate cut of a rooted word as in \S\,\ref{ch:29}. The prefix up to a sending cut is retained literally. From a receiving cut one retains at least the specified initial part of the suffix, with an end test if required. The following facts about these witnesses are all we need here.

Every physical \(\mathsf U\) sees the true left end of its power, and every \(\mathsf V\) sees the true right end. Each sees the disagreement with the continued phase, or the corresponding word endpoint. By \S\,\ref{ch:9} their exposed ages exceed \(98P_0\). On the right of a low cut the required suffix extends at least \(P_0\) letters beyond the natural end, or to the true end if closer. So it covers the long preview, of radius \[
                    45Cd+20d\le P_0-100d .
\] This suffices even if the next power extends arbitrarily far beyond the preview. Once its beginning has been identified, it is enough to see that many letters or the first failure. If the next support meets the present one, the next physical \(\mathsf U\) or pad on it already witnesses the long test. At an arbitrary splice a right test carries only this one-sided information.

The preceding output can influence a new input only when it is near the new support. Any preceding support meeting an actual \(\mathsf U\) sees this very power as a long preview. Complete internal supports can therefore use the same test. At an agreed receipt the offered displacement supplies the actual preceding output. Thus the long preview at an output and the possible shift in the next input do not impose a simultaneous system of equations.

\subsubsection*{Small counts in the verification}

On a \(\mathsf D\) agreement \eqref{eq:12-1} uses just the small top tests of \S\,\ref{sec:9-7} and the remaining-count test \eqref{eq:9-14} of \S\,\ref{sec:9-8}, in the following sense. If \(\rho\) is in a fixed bounded initial range well below \(W\), it is known exactly and the true count contains a full turn since \(\Theta(n)\ge200\). Every endpoint and short residual decision is now known. The case \(E>r_0\) leaves a long power. If \(\rho\) is larger than that range, with range chosen above all port trims and exceptional stamp thresholds, retaining \(n\) copies or \(\rho\) copies gives the same ports, spelling in each fixed end collar and absence of a product stamp. The two long portions differ by a multiple of \(P\). For the action of any preassigned finite transition system whose eventual periods divide \(W\), they are identical provided the range also exceeds its transients and collar lengths. This uses the very same observation if the retained interior is acted on by affine maps. In particular a test of whether \(z=0\) is unnecessary in this long case. The finite transition system required in the application must be fixed before \(W\). The actual computation on a raw word always uses the definite rule \eqref{eq:12-1}.

\subsubsection*{The structural alphabet}

Write the ordinary letters outside the disjoint port intervals literally. Each interval contributes the following sequence, called a frame.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  An input symbol gives \(q\), its primitive template extended periodically to \(d\) letters, and the start trim \(u-\ell\) in letters.
\item
  Write the optional additional mark of \S\,\ref{sec:12-3}, then any initial stamp of \S\,\ref{sec:12-2}.
\item
  Write the surviving complete copies literally, followed by any terminal stamp of \S\,\ref{sec:12-2}. There is at most one product stamp in a frame.
\item
  An output symbol gives the end trim \(r_0-v\) in letters, passive or the indicated soft or hard incidences, and their finite records. Later one may also put an external control on the output. Only a hard output is a seal, including a hard single incidence.
\end{enumerate}

This syntax does not charge any time or distance for structural symbols. Only letters and product stamps contribute to the monoid product. In particular the projection with arbitrary permitted external labels has product \(T(w_{\rm raw})\). A frame of an active support has at least \(80P_0\) surviving copies after trims and carries neither stamp nor additional input mark. For finite control we can use a weaker syntax, admitting all concatenations of letters and frames with the stipulated primitive templates and both trims divisible by \(q\), at most one product stamp per frame, and requiring just \(L\) surviving \textbf{letters} and no stamps or input mark on an active frame. The threshold \(L\le80P_0\) is fixed before the late low modulus. In \S\,\ref{ch:23} a hard left-only restart can then prepend a synthetic soft left frame with the saved template and end trim, zero start trim, a sufficiently long pure interior and zero left claim. It supplies a permissible history without adding a second copy of a paid product.

\subsection{Additional marks and bounds on the physical sides}\label{sec:12-3}

Distinguish the structural tape from the \textbf{observed word}. Scan a tape from the left. Accumulate stamps between letters in their written order. Attach the product to the following letter, distinguishing absence from presence with product the identity. Preserve the final gap product separately for the final answer. Inputs and outputs are skipped in this scan. For tests of periodicity, the formal end and everything to its right carry a fixed letter marked with the identity. The following two rules add presence marks of product the identity.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If a support \(A\) with \(q\le Q_0\) is shortened and \(\rho q\le20d\), put a mark at its input \(u\) when the preceding distinct support ends at an aligned gap at least \(\ell-3d\). Here use the preceding interval's full last aligned gap in the raw word. This is in addition to the stamp in \S\,\ref{sec:12-2}, if any.
\item
  In the resulting text give each nonempty support its own break just after its long pure interior. At its output \(v\) look for the first letter failing its phased agreement or a presence mark or the true end, counting from \(v\) inclusive. If there is no such break within \(10d\) letters, put a presence mark at \(v\). Make these tests simultaneously on the text before the current additions.
\end{enumerate}

Rule 1 is written on the tape. Rule 2 is an observation at the \textbf{retained} output. Equivalently apply it when the preexisting observation on \([v-3d,v+10d+1)\) has no marks and has some period at most \(d\). The last \(3d\) pure letters of the frame force the continued phase by \S\,\ref{sec:8-2}. Successive active outputs are separated by much more than \(10d\). Each such frame now has its first break following the pure interior in \([v,v+10d]\). Without a disruptive deletion near \(v\) the natural right endpoint gives a break within \(4d\), so rule 2 has no effect. Its result can be pending at \(v\) without changing any numerical product.

\subsubsection*{What the arms certify}

The following facts hold on the corresponding sides of \textbf{every} allowed splice. Each follows from a condition on a rooted witness, preserved by the literal restrictions in \S\,\ref{ch:29}.

\begin{itemize}
\tightlist
\item
  Each high arm has a strip of \(G\) raw letters on its own side containing no \(M_{\rm ext}=4000P_0\) complete aligned copies of any period \(\le d\). A low arm with individual top coefficient \(\le490\) comes from a nonbulky barrier, since both offers chosen for a bulky barrier have top coefficient \(>490\). On this low witness the \(3G\) margins of \S\,\ref{ch:29} exclude other bulky powers. The smaller bound \(202\) in \S\,\ref{ch:9} applies in particular to each arm needed at a forced soft incidence.
\item
  A high left comes from a site \(p\) of \S\,\ref{ch:13}. In its literal prefix there is a word of length \(20g\) with no period \(\le d\), beginning at \(i\) with \(|i+\Delta-p|\le5R\), where \(g=d+1\). An unshifted cut \(a\) is at most \(100R\) beyond \(p\) and satisfies \(i+20g+30d\le a\) and \(a+2d\le i+2\Delta\). On a positively shifted cut the actual \(\mathsf L\) power begins at a witnessed natural endpoint \(\lambda\) with \(\lambda\le p+100R\) and \(\lambda+2\Delta+2d\le a\). Its aligned count up to the cut is less than \(2P_0\). The left sparse test of \S\,\ref{ch:11} applies in both cases.
\item
  An ordinary right at \(b\) has no prefix of \(40Cq\) letters of period \(q\le d\). At an extra right the actual phased prefix of \S\,\ref{ch:11} and its ending are witnessed. Its remaining natural length is less than \(1502P_0q\). The right sparse tests of \S\,\ref{ch:11} include both rejection of a forbidden copy and the extrapolated left test. Count from \(b\) by the ceiling convention of \eqref{eq:8-1}. In particular the end alignment, even on an unaligned cut, is visible from this side.
\item
  For every such phased word continuing at least \(40Cq\) letters to the right, let \(y\) be this last count. The status at \(x+y+zP\) is passive for \(-1\le x\le2\Delta\) and every \(z\ge0\). The ordinary case is vacuous. At an extra right the long prefix identifies a unique phase, by overlap. The test follows from the signed short range of \S\,\ref{ch:9} and the actual right posture, with all turns accounted for by the residue. No hypothesis about the actual left is used here.
\end{itemize}

These properties are unchanged when the continuation beyond the prescribed margin is replaced. For example, any power extending to the inner \(G/2\) from the far end of a high strip would exhibit \(4000P_0\) aligned copies in the strip, since \(G\ge 10000P_0 d\). A shorter power internal to the strip has its natural endpoints witnessed. The guarded strip can still meet a power crossing the splice. The next estimates address exactly this ambiguity.

Here are useful precise age conventions for a support incident at a gap where maximality could be unknown.

\begin{itemize}
\tightlist
\item
  On an unshifted left, membership in its natural phased interval implies \(-1\le x\le2\Delta\le Z\). If the interval began at or before \(i\) it would contain the whole key. On a shifted left, either it is the actual long phased word or overlap with the left suffix gives an age of at most \(2d+1\) in magnitude. This follows from \S\,\ref{sec:8-2} since the phased suffix at a positive left contains at least \(2d\) letters. The former use has the checked \(\mathsf L\) count. The latter has type \(0\).
\item
  On the right, an ordinary arm has \(0\le y\le40C+2\) on any such interval by its first prohibition. An extra right has its own checked posture or a different phased extension with at most \(2d+1\) copies, of type \(0\). The statements allow the cut to be in a partial end copy. At any aligned contact with a \(\mathsf D\) or a pad the corresponding counted ages are nonnegative integers.
\item
  At a meeting between two long intervals of different phases use just the tiny extension into the other, of type \(0\), on each missing side. An internal meeting with a pad is aligned on that pad and uses the actual tiny extension, without any rounded residue guessed from the other template.
\end{itemize}

In each case where two counts are used on a support, \eqref{eq:8-1} is exact, including \(x=-1\) with \(y=n+1\) in the first partial copy when no pads intervene. No inscription by an ordinary left or right is needed to classify an extension with type \(0\). The assertions are upper bounds in the proof.

\subsection{Deleting a complete chain of pads}\label{sec:12-4}

Fix a contact of physical tests with sufficiently large margins as above. Include all intervening pads. Combine adjacent pads on the same aligned phased word. On each side combine also any \(\mathsf D\) on that same support with the adjoining pad group. Two \(\mathsf D\) on the same support with no intervening unlike pad are treated on their one count by Section~\ref{ch:9}. We first consider all other cases.

Consecutive pad groups are on successive distinct supports. At the change from one to the next the physical gap is their common aligned cut. Indeed these are both maximal agreements containing a whole long pad, and a third support strictly between them would have to fit within the two overlap margins. No support can recur after a group on another template. The same statements hold at the junction with a \(\mathsf D\) on another support. The physically exposed large \(\mathsf D\) count itself witnesses the long interval there.

For a group with pads write \(L_A,R_A\) for the raw gaps beginning and ending \textbf{just its pads}, and \(z_A\) for their number. Its full count is \[
 n_A=x_A+y_A+z_A P,\qquad
 L_A=\ell_A+x_A q_A,\qquad R_A=r_{0,A}-y_A q_A .                \tag{12.3}\label{eq:12-3}
\] The count on an outer side is that of the physical exposure on this template, possibly an incident short extension. On an internal side it is the tiny extension of the corresponding overlap. For a \(\mathsf D\) on a group without pads use \(z_A=0\) with the same convention for the opposite gap. When a shifted left or an extra right has its own long power distinct from the adjoining group, that power itself receives only a tiny opposite extension. This applies also if the two high arms meet without pads on distinct extensions.

We record the statuses, using the count lemma.

\begin{itemize}
\tightlist
\item
  A group with just a left low arm has exactly its left incidence with the actual datum, and one with just a right low arm has just that right incidence. By the single-incidence bounds of \S\,\ref{sec:9-7}, before the actual pads, the count is between \(98P_0\) and \(0.60P+1510P_0\), so there is no wrap through \(P\). If any full turns are deleted here they are precisely these pads in number, with large margin. There is no stamp in the interval. On a left-only group the output is \(w\).
\item
  Every other group in the chain, including a pad with only tiny extensions, has status none unless it carries \textbf{both} actual \(\mathsf L\) and \(\mathsf R\) with the same long tag. The exception requires one support extending across both arms. Indeed a nonempty status forces \(x_A+y_A\ge90P_0\). Since \(x_A<2P_0\) we get \(y_A>88P_0\). This rules out an internal group ending, so that the high right test applies. Its signed condition excludes \(x_A\le2\Delta\). This in turn rules out an internal group beginning or an unshifted high left. Both arms must be long. By the count tests both use the same positive low tag. That agreement checks the actual status. As proved in \S\,\ref{ch:20}, in a comparison of two high witnesses the name then includes the same concrete high tag and the same auxiliary data on both sides. The same conclusions hold at a high contact without pads. To see the complete enumeration, a missing \(\mathsf D\) exposure on an outer side is \(0,\mathsf L\) on the left or \(0,\mathsf R,\mathsf P\) on the right. A different right template at a left \(\mathsf L\) gives type \(0\) on this left template even if the right itself claims another long word. Section~\ref{ch:9} covers all these combinations. In particular the two \emph{separately} long ages in such a case have not been added as if on the same support.
\item
  For every pad group with no actual low arm we have \(0\le x_A+y_A<1505P_0\). It follows from \eqref{eq:9-1} that \eqref{eq:12-1} attempts to delete exactly \(z_A\) pads. This includes the case where both long tags agree and the status is nonempty. In that case the retained length is huge and both actual high ages are at least \(8C\).
\end{itemize}

We prove that in all these attempted deletions \[
                    u_A\le L_A,\qquad E_A\le R_A .                 \tag{12.4}\label{eq:12-4}
\] The second follows at once from the first. On a first group bearing a left \(\mathsf D\), its age already gives the first inequality. If it is immediately preceded by a different left-only \(\mathsf D\) group, that group's \(w\) lies at or before \(\ell_A\) by the short preview.

Now suppose the first pad is reached from a high left. Failure of \(u_A\le L_A\) would require a previous support with output strictly after \(L_A\), since \(L_A\) is aligned. That previous support ends within \(2d\) of \(L_A\) by overlap with \(A\), and includes the whole preceding key region on an unshifted left. This is impossible. On a shifted left the long pure suffix identifies precisely that previous support by overlap. The new group is different, so the previous support has its actual \(\mathsf L\) and only a tiny opposite extension. It is passive, has fewer than \(P\) copies and its \(w\) is at or before \(\ell_A\). This proves \eqref{eq:12-4} at the first group. The argument applies also to the entry to a right \(\mathsf D\) after a high exposure, using its aligned entry gap in place of \(L_A\). A preceding internal support projecting into that entry with an unseen shortening is excluded by the same argument or the high exterior guard.

At an internal junction with another pad or an unlike right \(\mathsf D\), the preview sees the next huge support with at least \(45C\) copies. Its common cut is exactly the physical junction \(R_A\). Thus \(b_A=R_A\) and \(E_A\le R_A\) by induction. For a group with no low arm, its status is none in this internal case, and both possible choices of \(v_A\) give \(v_A\le R_A\). A left-only group also satisfies this by its \(w\). Consequently the next input is at or before its aligned pad start or the entry to the right \(\mathsf D\). This proves the induction, however many groups are present.

For each group actually shortened there is a convenient representative of the retained letter word. Move the deletion of \(z_A P\) copies from the input to the actual block \([L_A,R_A)\). The spelling of the remaining letters is unchanged by periodicity on \([u_A,R_A)\), since both deletion lengths are the same multiple of \(q_A\). For successive groups these entire comparison intervals need not be disjoint. In fact they end and start in that order, with the next input possibly \emph{before} the preceding pad end. To justify the move, do it \textbf{from right to left}. Each shifted deletion begins at the physical common gap and cannot intersect a preceding unshifted deletion. Its comparison interval begins at or after the preceding output, which is at or after the preceding deletion end. All following deletions have already been moved past its comparison interval. Thus each move preserves the spelling of the whole text.

This last argument changes only the representative of the ordinary letters. The ordered positions of marks and the actual ports are measured by the original disjoint rule. A projected coordinate on a retained interval can be continued linearly by the at most \(3d\) end offsets to locate its nominal \(\hat\ell,\hat r_0\) even when another deletion affects a letter in an overlap.

\subsubsection*{The resulting gaps}

For a high-high contact all the actual pads have been deleted in this representative. Thus \(c_L,c_R\) become a single gap \(c\), with the literal left and right texts in the protected collars on their respective sides.

For a left-only group \(A\) let \(h_A\) be its gap at \(r_{0,A}-y_Aq_A\) after any shortening on \(A\) itself. In retained coordinates this means \(\hat r_{0,A}-y_Aq_A\). For a right-only group \(D'\) let \(h_{D'}=\hat\ell_{D'}+x_{D'}q_{D'}\). These lengths count the actual exposed ends, independently of whether the turns of the low support itself were erased. In the above representative one obtains the equalities of gaps \[
\begin{array}{c|c}
\text{contact}&\text{retained gaps}\\ \hline
\mathsf U,\mathsf H & h_A=c_R\\
\mathsf H,\mathsf V & c_L=h_{D'}\\
\mathsf U,\mathsf V\text{ on different groups}& h_A=h_{D'} .
\end{array}                                                        \tag{12.5}\label{eq:12-5}
\] Indeed only pads of intervening groups require subtraction between the displayed positions and they have all been deleted. When a left-only group meets an immediately following different pad or low group at a common aligned gap, its output satisfies \(v_A\le h_A\). The right-only input satisfies \(u_{D'}\le h_{D'}\) by \eqref{eq:12-4} and the corresponding entry argument. A high right on a different extension can itself have an unaligned phase. The assertion \(v_A\le h_A\) is not needed then and need not hold. For two unlike low groups \(h_A-v_A\) is at most \(3d\) and the extension from \(u_{D'}\) to \(h_{D'}\) at most \(2d\). In coordinates on an individual edge these statements include any earlier translations of that whole edge. In a same-template \(\mathsf U,\mathsf H\) case \(h_A\) can be far \textbf{before} \(v_A\), and in a same-template \(\mathsf H,\mathsf V\) case \(h_{D'}\) can be far after \(u_{D'}\). The large opposite ages are then those of \S\,\ref{sec:9-2}. In particular long projections in \eqref{eq:12-5} are used from the appropriate end, never inferred as a small residue interpreted as an exact count.

The mark coordinates where several structural steps share a gap still require an order. For example the product between a left claim and a right receipt across unlike groups must include the actual stamps there. For an ordinary gap \(i\) within the retained word, take the first symbol boundary reached on consuming \(i\) letters. Write \(T[i,j)\) for the product to the corresponding boundary at \(j\). Multiplication over successive intervals follows by splitting the \textbf{symbol} word. Any final symbols are read after the last such boundary. At a frame cut one can instead split the symbol word just after its output. At an active frame interior or on reaching its output the two product conventions coincide through that frame, since its closing symbol and its possible external label contribute the identity. The other symbols at the same gap, in particular those of succeeding frames, belong to the continuation. Equation \eqref{eq:12-5} locates each claim. Its product to a later receipt must still be computed along this ordered tape.

\subsection{Positions of the stamps at a contact}\label{sec:12-5}

Put \(k=(\tau_0+400)Q_0\), chosen \(\le P_{\angle}\) in \S\,\ref{ch:11}. We prove that on a high-high contact \textbf{all} marks caused by the intervening groups are in \[
                              [c-k,c].                            \tag{12.6}\label{eq:12-6}
\] We will also specify the corresponding assertions needed on mixed contacts. Denote by \(A\) a shortened pad group with no low arm. Its input, in the retained spelling, is \(L_A-u_A\) letters before the joined gap. This uses the move in \S\,\ref{sec:12-4}, or just subtraction of earlier deletion lengths. It is true at every group since all intervening literal material up to that group consists of deleted pads. At a mixed contact take the gap in \eqref{eq:12-5}.

\subsubsection*{Product stamps}

First let \(q_A\le Q_0\). A product stamp occurs at \(u_A\) only if \[
                      b-E_A<\tau_0q_A .
\] If \(b\ge R_A\) then \(L_A-u_A=R_A-E_A<\tau_0 Q_0\). This always covers an internal junction. Suppose \(b<R_A\) at the last group. There is a genuine following preview \(B\) with at least \(45C\) copies, starting no later than \(b\) and agreeing beyond \(R_A\) for at least \(45Cq_B-2d\) letters. This excludes an ordinary right by \S\,\ref{sec:11-5}. A right low arm on a different group has \(b=R_A\), so we need only consider an extra high right. Its own length-\(10Y_s\) prefix has exactly the phased word of \(B\) by overlap. If \(q_B\le Q_0\), the overlap from \(b\) to \(R_A\) has length less than \(2Q_0\) by \S\,\ref{sec:8-2}. If \(q_B>Q_0\), the phase at \(R_A\) must be a permitted shifted phase of \(B\). Its preceding \(400Q_0\) letters cannot agree with a word of period \(\le Q_0\), by \S\,\ref{sec:11-2}. Hence in either case \[
                       L_A-u_A < (\tau_0+400)Q_0 .
\] This explains the use of the longer preview in \S\,\ref{sec:12-1}. Testing only a short preview could put the stamp far back on the unobserved part of an ordinary contact.

Next let \(q_A>Q_0\). The stamp is at \(v_A=b\). At an internal junction it is precisely at the joined gap. On a final group against \textbf{any} high right the one-copy right mask gives \(y_A=0\). Thus \(r_{0,A}=R_A\). If \(b<R_A\), the long preview \(B\) agrees on a full aligned copy of \(A\) ending at \(R_A\), and gives the next \(5d\) letters there. Its extrapolated past at that gap must fail the sparse left restriction, using just that copy. This is prohibited by the right. Hence \(b=R_A\) here too, and with \(v_A=b\) the stamp is at the joined gap. This argument uses the extrapolated test even at an extra right whose own phase need not be aligned.

\subsubsection*{Additional marks}

For the first rule of \S\,\ref{sec:12-3} we have \(x_A q_A\le20d\). An unshifted left at a first such pad is impossible. The preceding support in that rule ends within \(23d\) of \(L_A\) and is much longer than \(\Delta\), so contains the required nonperiodic key. A shifted left on this same phased word would have age at least \(8C\), also impossible. A shifted left on a different phased word gives overlap less than \(2Q_0\) if small, and less than \(400Q_0\) if large by the suffix property of its permitted phase. For an internal group use the same proof with the preceding pad, or different left low arm, at its \textbf{aligned} phase, which has the same suffix property if large. Thus \(L_A-u_A\le400Q_0\) for every such mark.

There is no new mark under rule 2 on a high-high contact. A nonempty support with its ending near the high left would be excluded by the key, or be precisely the shifted left support with a tiny opposite age, of status none. In the one possible straddled nonempty case the true \(\mathsf L,\mathsf R\) agreement has both ages at least \(8C\). Its terminal overlap and the whole \(10d\) break test lie in the protected ordinary suffix. The true natural break is present. A different nonempty support ending near an unseen part of the chain would have to be a group of the chain or lie in a \(2d\) overlap, neither of which permits such an interval. These statements also apply when there are no pads. The exterior guard excludes all other local deletions that might have changed the word or caused an additional presence mark. This proves \eqref{eq:12-6}.

On a \(\mathsf U,\mathsf H\) contact any supplementary break mark on the left-only support itself is at or before \(h_A\) if a different pad group intervenes. If the output lies after the joined gap on its own power, the right observes the unchanged terminal preview and there is no such mark. On a \(\mathsf H,\mathsf V\) contact the right incidence ends far after the contact in its own retained power. At a different previous power from the high left, the incident status on that previous power is none. In either orientation the intervening pad marks satisfy the preceding bounds. Consequently up to the protected distance \(G/2\) the high arms have the indicated literal spelling. On the right there may be a mark at the initial gap, and we leave \(4d\) letters of clearance at the far end when testing purity. On the left only the last \(k\) letters and the final gap can have changes of product due to the chain. The actual directed products through those letters are taken on the structural line.

\subsection{An apparent same-phase continuation}\label{sec:12-6}

Let the high left be shifted on a phased word of period \(q\). Suppose that in the retained spelling a right prefix of length at least \(3d\) continues this same phased word from the joined gap. Suppose further there is no mark in \eqref{eq:12-6}. Then any hidden group is on this same support. In particular on an actual deep shifted high comparison one is entitled to use \eqref{eq:8-1} with the \textbf{actual} long left and actual right posture on that single support.

First let \(q\le Q_0\) and suppose there is an intervening unlike group \(A\). Take the first one. Its preceding extension comes from either the shifted left or a pad on the original phase, so \(x_A q_A<2d\) by overlap. In the absence of a stamp, at least \(\tau_0\) complete copies in \([u_A,v_A)\) must remain by \S\,\ref{sec:12-2}. In the retained coordinates the input is within \(2d\) before the joined gap. Thus the first \(q_A+q\) letters of this remaining word are in the common pure region of the two arms. They exist since \(\tau_0\ge2Q_0+2\). By \S\,\ref{sec:8-2} the phased words agree. All coordinate translations in bringing the comparison to the gap on the preceding phase are multiples of its period. On the \(A\) side the comparison starts at its actual input, before its own deletion, which preserves that phase. This contradicts the different maximal agreements.

For \(q>Q_0\) the permitted phase is not aligned. The first pad, if present, is on a different support \(A\). If \(q_A>Q_0\) we have \(x_A=0\) by the sparse left test and thus \(u_A=L_A\). At an internal junction \(b=R_A\) and on a last group against a high right the same was proved in \S\,\ref{sec:12-5}. Thus \(m=0\) and a stamp is mandatory. If \(q_A\le Q_0\) the preceding \(400Q_0\)-suffix test gives \(x_Aq_A<400Q_0\). We also have \(y_A q_A<2d\) by overlap with the next pad or the \(3d\)-letter continuation on the right. In the latter case the right prefix itself gives the required literal agreement. Thus \(\rho q_A\le20d\). The original shifted left lies on a distinct long support with last aligned gap at least \(L_A-d\). No intervening support fits between these two, by their overlap. The first additional mark of \S\,\ref{sec:12-3} is mandatory. This again contradicts the assumption.

In the application the two arms need not both specify a shift. For example a long extra unshifted right of period at most \(Q_0\) can continue a shifted small left. The preceding proof uses the actual spelling on the right. It gives the short or \(\mathsf P\) posture of that extra right. Conversely no such inference of a long \textbf{left} count is made merely from an unshifted extra left.

\subsection{Locating a small period on the structural line}\label{sec:12-7}

Consider an interval of the observed word agreeing without marks with a phased word of least period \(q\le Q_0\), of length at least \(4K_{\rm pre}\). After discarding \(10d\) letters at each end it is contained in a single retained raw phased agreement, in the following sense. There is a raw support on the same phase whose retained interval between ports contains that trimmed subinterval. Its extension from the ports by the nominal endpoint offsets recovers the aligned count, minus any deleted turns. If the original observed right end is a first break (possibly a stamp or a word end), the nominal last aligned gap is within \(20d\) of it. The corresponding assertion holds at a maximal left end.

Here are the details. Take a deletion whose projected input lies at distance at least \(3d\) from the two ends. A stamp at the input is impossible. If \(m\ge\tau_0\) the first \(q_A+q\) retained letters there force the deleting phase to equal the observed one. If \(m<\tau_0\) with a stamp at the output, either that stamp interrupts the observed interval, or the retained letters extend at least \(3d\) to the right and give the same equality of phases. In the latter case the deleting period would be \(\le Q_0\), which places the stamp at the input, a contradiction. This includes coincident input and output. Thus one can restore all deleted turns in the portion trimmed by \(3d\) without changing its phased agreement. Each restoration is by a full multiple of the observed period on the correct phase. The restored letters in this portion form one contiguous raw interval of that phase, hence are on one maximal raw agreement. Its length gives a genuine support, with at most a partial copy lost at either end. A deletion with input to the left of this portion creates no extra gap inside the restored portion. If its remaining interval extends into it, the letters used there are the literal suffix of that interval.

The actual outer ports of the resulting support trim at most an additional \(3d\) at either end of its aligned interval, and erasing its own full turns preserves the phase. This gives containment of the \(10d\)-trimmed portion. Within its retained interior the spelling is pure and no other stamp can occur. Indeed the only marks of the support itself can be at its ports, and other port intervals are disjoint. If the observed right end is maximal, that interior cannot extend beyond it. The possible aligned offsets give the stated \(20d\) estimate, and likewise on the left. Uniqueness follows by disjointness. This proves the assertion also through an arbitrary number of zero-width intervals.

This result permits taking an offset in the test \eqref{eq:9-13} when the small-period terminal rule measures the length of a long visible interval. In particular it does not amount to adding the post-core comparison digits of several unrelated raw supports. For a large period we have proved the more restricted assertion of \S\,\ref{sec:12-6}. We make no general claim of maximal-interval preservation at all large periods.

A second version will be useful at a high receiver. If the whole observed interval is in a strip in which raw coordinates translate \textbf{letter by letter}, the same conclusion holds for all \(q\le d\). In that case take the literal preimage of the interval and its maximal raw phased agreement directly, then use the \(3d\) trim and the less than \(d\) alignment errors at each end. The occurrence of such a strip on the right, including through a spliced contact, follows from \S\,\ref{sec:12-5}.

\sourceNote{\emph{Lean references.} Projection and product\firstsource{079}, port arithmetic\firstsource{080}, observed marks\firstsource{081}, four contact types\firstsource{082}, trace through a chain\firstsource{083}, same phase\firstsource{084}, small-period recovery\firstsource{085}.}

\section{Sites, visits and decisions from the past}\label{ch:13}

We separate \textbf{sites}, which are possible appointments, from \textbf{visits}, which are made by following a selected path. The path has a default successor \(N(p)\) and may be restarted by the rules of \S\S\,\ref{ch:22}--\ref{ch:26}. Let \(P_{\angle}\) denote the ordinary tile length of \S\,\ref{ch:11}, in letters. Thus \(P_{\angle}=DN\) in the two-digit notation of \S\,\ref{ch:7}. The choices used below are \[
 g=d+1,\qquad R=100g,\qquad \Delta=10^9R,\qquad Y_s=100R,\qquad K_1=10000P_{\angle}.
\] We use \(D_{\rm a}\) for a distance in units of \(\Delta\). No step updates a letter coordinate for an administrative symbol.

\subsection{The base list}\label{sec:13-1}

Consider the observed word of \S\,\ref{sec:12-3}, with ordered products at gaps and the supplementary marks. The finite alphabet used for selecting the signals and building the grid is the letter alphabet times ``absent or a monoid element''. An unmarked phased agreement means that every gap attached to its letters has no mark. A present identity product breaks the agreement.

Apply \S\,\ref{sec:3-1} with spacing \(g\) in the following forward convention. A signal \(z\) corresponds to a selected length-\(20g\) key starting at \(z+40g\). The signal window is \([z,z+61g)\), required to fit in the word. The selected signals \(\mathcal Z\) also drive the grid of \S\,\ref{sec:11-5}. Initially take \[
                  \mathcal F_0=\mathcal Z+\Delta+R ,
\] keeping gaps at most the word length. This is a strict past test.

At a gap \(b\) test for the first failure of a phased continuation on the \(100R\) preceding letters. Equivalently, for every end \(b\) of a maximal \textbf{unmarked} phased agreement of period \(\le d\) and length at least \(100R\) on the structural word, make a replacement. Two such ends have distance at least \(100R-2d\) by \S\,\ref{sec:8-2}. Compute the ordinary center as the last aligned gap at or before \(b\) on that extension. A center within \(d\) is found from its last \(100R\) letters. Use the following specification on a designated nonempty interval instead.

Let \(A\) be a nonempty support or an active frame in a permissible history, with \(\hat r_{0,A}\) interpreted using its recorded end trim. Write \(v_A\) for its output and \(j_A\) for its offset in copies from \(\hat r_{0,A}\) as in \eqref{eq:12-2}, using the actual offset also in the absence of a right incidence. Use retained coordinates for \(v_A\) and all further positions. Its break \(b\) of \S\,\ref{sec:12-3} follows a pure length far exceeding \(100R\). Let \[
        t_A=\min(v_A+j_A q_A,\ v_{\rm next}),                     \tag{13.1}\label{eq:13-1}
\] where \(v_{\rm next}\) is the next completed output of any support, or the end of the tape when there is no such output. Count the next delimiter even when it is at the very same letter coordinate. Use \(t_A\) for the center at this \(b\). Thus \(v_A\le t_A\le v_A+3d\) and \(|t_A-b|\le10d\). In a calculation terminated at a hard support we need no replacement using its outgoing portion until the new control is specified. The uses in an uninterrupted segment are for soft supports and any designated start of that segment.

For every such center \(t'\) remove \(\mathcal F_0\) in \[
               [t'+\Delta-2R,\ t'+\Delta+5R]
\] and add the single site \(t'+\Delta+3R\) if it lies within the word. Call this site the post of the interval. This gives \(\mathcal F\) (also written \(\mathcal F^\dagger\)). Replacement windows are disjoint and the list has spacing at least \(g\). A test for membership at \(x\) uses only the strict past of \(x\), with all its port annotations. Indeed the observations around a relevant \(b\) fit in \([b-110R,b+2R]\), including the possible following delimiter through \(v_A+3d\) and the additional break at \(v_A\). We need only the last long pure portion and whether an earlier designated output is in the stated short collar. The result is known even before all operations at gap \(x\). A post defined from an earlier completed prefix is subject to the same convention on still pending delimiters. No membership test requires knowing the eventual absence of a later post.

Every \(x\in\mathcal F\) has a \(z_0\in\mathcal Z\) with \[
                        |z_0-(x-\Delta)|\le 4R.                  \tag{13.2}\label{eq:13-2}
\] This is clear for retained sites. For an inserted site, the length-\(20g\) key ending with the failing letter at \(b\) has least period \(\ge g\). Otherwise the periodic continuation of its long pure part with either indicated period would force agreement at \(b\). This includes failure by a presence mark. Its prefix of length \(20g-1\) lies on the pure word, so the preferred-key clause of Lemma~\ref{thm:3-1} gives the selected signal \(z_0=b+1-60g\). The available margins follow from the \(100R\) preceding letters and the existence of the post. A true end as the break has no post inside the word. The replacement rule can be defined there as well, since none of the affected sites are visited. Consequently the key for \(x\) lies inside \([x-\Delta-10R,x-\Delta+10R]\) as required in \S\,\ref{sec:12-3}. Conversely a pure unmarked interval \([a,b)\) of period \(\le d\) precludes all sites in \[
                 [a+\Delta+10R,\ b+\Delta-10R].                   \tag{13.3}\label{eq:13-3}
\] If it ends a long maximal agreement, the first site following the site-free part at its end is its post, provided the post occurs. Indeed \(\mathcal F_0\) has no sites from \(a+\Delta+10R\) to \(b+\Delta-2R+10d\) by its actual keys. The replacement removes the rest up to the post, and the other insertions are too far away. The same conclusion with no further site holds up to an earlier end. These estimates apply at the terminal interval of every nonempty support.

\subsection{Distance and the default successor}\label{sec:13-2}

Use a strict stopping position \(b_{\rm stop}\). At the true end take it to be one more than the number of retained letters. At the first hard output we include its whole frame in the tape used for observations, but stop visits already at its early interior gap specified below. A site used by the following rules must lie strictly before the stop.

Assign density one to the unit interval at \(x\) if \([x,x+40\Delta]\) meets \(\mathcal F\) at a site strictly before the stop, and zero otherwise. Let \(D_{\rm a}(a,b)\) be the sum of these densities over \(a\le x<b\), divided by \(\Delta\). We use it only for ordered arguments. At any site this entire past distance function is determined, since a test reaching the current site or farther already meets it. A gap of consecutive sites costs between \(g/\Delta\) and \(40+1/\Delta\). The extra \(1/\Delta\) allows the tick at the earlier site. The cost from any point to the first site at or after it, or the boundary if earlier, is at most \(40\). Conversely a raw displacement of at least \(5\Delta\) ending at a site costs at least \(5\). Before a new site, it suffices to compute sums between finitely many distinguished points with fixed cutoffs, using saturated counters with a delay of at most \(40\Delta\) retained letters.

Let \(f(x)\) be the first site at or after \(x\), with value \(b_{\rm stop}\) if missing. In iterated comparisons one may treat all values at or beyond this stop as \(+\infty\). At an ordinary origin \(p\in\mathcal F\) use the scalar position \(s_p\) of \eqref{eq:5-1}, whether or not a later angular instruction points elsewhere. Put \[
    f_1(p)=f(s_p+\Delta+300R),\qquad N_0(p)=f(f_1(p)+5\Delta).
\] Every soft support \(A\) with a right incidence designates its post \(p_A=t_A+\Delta+3R\) as compulsory. This is independent of whether the corresponding proposal ever succeeds. Use \[
 N(p)=\min\big(N_0(p),\ \text{first compulsory post strictly after }p\big).
                                                                    \tag{13.4}\label{eq:13-4}
\] For a segment without an earlier starting convention start visits at the first site. After a visit take the default successor up to any operation actually replacing it. No operation at a gap is allowed to cause a second visit there. We take a regular arrival also at the last gap of a word if due there, at the \textbf{first} incidence before subsequent zero-width steps. In particular a numerical payment on that arrival is not lost on a continuation of length zero.

Both successor functions are nondecreasing, using the given infinite value. Indeed \(s_p\) is nondecreasing even through the one extra position of an extended tile. A completed ordinary step from a site costs between 5 and 100. Reaching the first threshold costs less than 2, the two waits cost at most 40 each, and the second displacement costs at most 5. Conversely the last \(5\Delta\) letters before the endpoint all have density one. If the compulsory post shortens a step, its preceding interval has a huge site-free interior. No site occurs there through the position just before this post, so the lower bound still holds for any genuine site as start. The upper bound 100 applies also to a final incomplete step to a stop, by truncating any unfinished threshold or wait.

For any active frame put \[
             s_A^{\,0}=\hat\ell_A+100\Delta,\qquad
             \sigma_A=v_A-100\Delta .
\] A hard frame stops the preceding ordinary segment at \(s_A^{\,0}\), exclusively. The terminal rule can then account separately for the product to its actual output. A soft frame has an opportunity at the slot \(\sigma_A\). We use \(L\ge1000\Delta\) in the syntax of \S\,\ref{sec:12-2}, so these two ordered positions lie strictly inside the frame. There are no sites through \([s_A^{\,0},\sigma_A]\) or from that slot to the post, excluding the post. A slot can accordingly be recognized at the completed output before the next site. The slot and the output belong to the same interval of successive sites, so that the latter can be used to index the announcement. Hence every uninterrupted default orbit passing a slot with a right incidence reaches its post if the segment extends through it. Any earlier possible final site before the post lies before the slot. For successive slots the post of the first occurs before the second, with at least \(40\Delta\) raw letters from the first slot to its post. The last \(40\Delta\) letters before the first post are charged and lie between the slots. The distance between the slots is thus at least 40. This gives an absolute bound on the number of slots in a default step. The same bound with two endpoints allowed applies in the initial and final pieces. A post strictly after a current site cannot make an earlier site a visit retroactively.

\subsection{What is determined at a later site}\label{sec:13-3}

Two tapes can have the same relevant past without agreeing on every passive delimiter near a splice. The equalities used below are those of the observed letters with their marks, the products, the center and compulsory-center tests, and the active output records on the prefix in question. The short interval lookup of \S\,\ref{sec:13-6} is also preserved when its full range has been read. These equalities follow, in particular, from agreement on all symbols up to the given gap with the indicated reserves for the simultaneous observations.

Suppose \(x\in\mathcal F\), \(x\ge p+\Delta+299R\). By \eqref{eq:13-2} there is a signal \(z_0\ge p+295R\) with its full window available by \(x\). Its mandatory grid boundary lies less than \(g\) to its left, far beyond \(p+K_1+10P_{\angle}\). Thus \S\,\ref{sec:5-2} settles all tiles in that neighborhood regardless of further letters. Before this bound on \(x\) is reached no site can pass the first threshold in \eqref{eq:13-4}. An intervening compulsory post must follow a much greater raw gap. Consequently at a site \(x\) we know whether \(N(p)\) has been reached and know its value if reached. The same holds for the first pick \(f_1(p)\). Iterating gives the visited prefix up to any change of the default rule.

Here is a more precise form of the angular lookahead bound. Let \(p\) be a site with \(x=N(p)<b_{\rm stop}\). Beginning at any position in \([p,p+R]\), follow a period \(q\le d\) on unmarked letters to its first break \(r\). This test requires at least \(q\) initial letters, and a marked letter after them or the formal end counts as a failure. At \(x\) one has all of the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The grid and the marked word through \(p+10^8 R\).
\item
  The first break, the letters and marks through \(r+10^8 R\), and the bounded interval observations of \S\,\ref{sec:13-6}. For a long search it suffices to keep the capped length and its residues in the indicated finite moduli.
\item
  The grid through \(r+10^8 R\) unless there is a compulsory center \(t'\) with \(|t'-r|\le10g\). In that case suppress the later grid lookup used by a shifted terminal or shifted mark prescription. The raw break observations, the local prescriptions and the interval test are still available.
\end{enumerate}

To prove the bounds, first take the ordinary double step. We have \(f_1(p)\ge r+\Delta-10R\). Indeed the first threshold is at least \(p+\Delta+300R\). If it is already at or beyond \(r+\Delta-10R\) the bound follows directly. Otherwise it falls inside \eqref{eq:13-3}, since the periodic interval began by \(p+R\). The first site meeting the threshold must then lie beyond that forbidden interval. The second pick adds at least \(5\Delta\). Thus \(x\) has a settling signal of \eqref{eq:13-2} beyond \(r+5\Delta-14R\). Its mandatory boundary is beyond every requested grid position, and the signal window ends before \(x\).

Next suppose \(x\) is a compulsory post. Its pure interior extends at least \(8\Delta\) before its break \(b\) and has no sites in the resulting forbidden range through this post, with the post itself omitted. In particular \(p+3\Delta\le b\). A trial starting by \(p+R\) cannot continue beyond \(b\), since otherwise agreement on the long common part would force the same continuation there. If \(r\) is within \(\Delta\) before \(b\), it too lies inside that pure interior or equals \(b\). In the interior the common part again forces continuation, hence \(r=b\). Its center is within \(10g\), so item 3 suppresses its grid query. Otherwise the signal for \(x\) is far enough to settle the grid through \(r+10^8R\). In either case \(x\) is late enough for the letters and marks of item 2. Conversely, if a compulsory center is within \(10g\) of \(r\), its post is after \(p\), and the successor cannot pass it. The ordinary double step would pass it by the preceding bound. Thus this is precisely the exceptional post. This also proves the prefix determination of the suppression test. A request whose next default visit does not occur before the stop is treated by the incomplete-registration rule.

A true shifted terminal on a high-high contact cannot be lost to the suppression. The departing shifted word has only a short opposite extension there, or the other support is unlike, or there is a mark due to the chain. In the first two cases the long left faces \(0\) on its own power, hence its status is none. Here and below an extra right on the same extension giving the stipulated \(10Y_s\) prefix is a \textbf{deep} contact, even if less than \(100Y_s\) remain. In the marked case \S\,\ref{sec:12-5} excludes a real nonempty straddling interval. A different nonempty support ending in that collar would overlap the long pure suffix by far more than \(2d\). In an actual high \textbf{agreement} through the void an intervening soft right incidence, if any, must be observed in verifying the agreement as explained below.

\subsection{Reading a suffix without the visit at its start}\label{sec:13-4}

A physical high right at \(c\) uses a bit \(\theta\in\{0,\lfloor g/2\rfloor\}\) and the first site \[
                a_c=f(c+\Delta+400R+\theta) .                     \tag{13.5}\label{eq:13-5}
\] Use the clearance radius \(\Lambda=P_{\angle}+K_1\). Require every site to have distance greater than \(\Lambda\) from the threshold in \eqref{eq:13-5}. This is a right test, even if the gap \(c\) carries a mark. Only the portion of the list needed for the finite distance bounds below will be used. The required raw margins are specified in \S\,\ref{ch:29}.

\textbf{Visibility.} We prove equality under replacement of the prefix. This formulation allows a right name to be chosen on a complete reference word. Assume an arbitrary continuation has been attached consistently on both sides of the comparison. Measure positions relative to the two copies of the receiving gap \(c\), which need not have equal absolute coordinates.

First compare the projected letters strictly after the gap. In the high strip they agree with the corresponding literal letters by \S\,\ref{sec:12-5}. The supports beginning strictly inside the common suffix have the same natural endpoints, translated phase, count and end tests. At most their first input needs care. A preceding port reaching across that input can move it by at most \(3d\). In this case the new run is in the guarded strip and has fewer than \(4000P_0\) copies, so it has no deletion. Its spelling and output, including a possible right trim, are independent of its input. A previously unseen nearby end can change the extra-input test only at a deletion. Thus from the first such output onwards the remaining projection is the same. If there is no output, the remaining literal letters are common. A support crossing the receiving gap itself has remaining natural length less than \(1502P_0d\), and subsequent supports whose input might be in its collar end before \(5700P_0d\), within the protected strip. These bounds use \(1502+4000<5700\) and \(5700+4000<10000\), with lengths scaled by \(P_0d\). They leave room for all alignment errors. This gives equality of the observed words at positive offsets, including the final end convention. A final hard closing, if used as a stop, must also translate. It cannot be hidden at \(c\), because the entire \(G\) strip is present.

Now consider a break at least \(110R\) after the receiving gap. The ordinary center is visible from the common suffix. An adjustment for a support starting strictly after the gap is the same on both words, since the output, its trim and its subsequent outputs agree. A support with missing beginning but with such a break must use the ordinary center. Indeed the natural break is in the guarded literal suffix, and before the next output its terminal alignment is reached. The next support could truncate it only by a deletion, excluded here. If this hidden support has a compulsory post, the unmarked pure stretch ending at the break begins no later than \(180R\) after \(c\). For an actual crossing this follows from the literal continuation from \(c\) and the \(3d\) end errors. The larger allowance accommodates all the preceding short tests.

It follows that sites agree at every offset at least \(\Delta+200R\). Indeed the break for an insertion or removal there has offset at least \(200R-5R-10d>110R\), and the entire signal window for a retained site is in the common suffix. In particular we can use the smaller visible list starting only at \(\Delta+250R\). A compulsory designation in this range that fails to agree can only belong to the first site of the visible list. In fact between its threshold and a hidden post there is no site by \eqref{eq:13-3} and the end replacement. Thus \textbf{all default orbits from the list agree}, since \eqref{eq:13-4} tests only strictly later compulsory posts. The same proof works with \(300R\) in place of \(400R\) and perturbations of size at most \(\Lambda\). The scalar in a future threshold is available by the right grid rule of \S\,\ref{sec:5-2}. Costs between these sites are unchanged, since later sites and stops agree. This argument applies to the complete tape before limiting the calculation to a particular episode. For a shorter episode the assertion is used only through the common stop or the protected prefix of \S\S\,\ref{ch:24}--\ref{ch:26}.

\textbf{Clearance.} Ordinary intended positions, including the unshifted extras, can be confined to \([p,p+P_{\angle}]\). The two intervals of thresholds obtained from the two choices of \(\theta\), enlarged on both ends by \(\Lambda\), are disjoint with joint diameter less than \(g\) by \(4(P_{\angle}+\Lambda+1)<g\). At most one contains a site. With the other bit the first site is common to the family. For positive positions lying on a common unmarked pure stretch from \(a\) to \(b\), the weaker bounds \(a\le c+300R\) and \(c+500R\le b\) already put all the corresponding enlarged intervals inside \eqref{eq:13-3}, giving the same first site for either bit. The \(10Y_s\) reserve of \S\,\ref{ch:11} is sufficient. This justifies the choice of a common first site even through the different whole-period lifts.

\textbf{Default step on an angular agreement.} On an unshifted agreement \eqref{eq:7-1} verifies the scalar position \(s_p\). For a positive lift of displacement \(eS\) in the deep common phase it verifies \(s_p+eS\). Indeed the grid queries near \(p\) translate by \(eS\). Every reset affecting the first query must come from strictly beyond the permitted onset, by the delay in \S\,\ref{ch:11}. The key windows up to the last translated query are interior to the pure phase, using the \(10Y_s\) reserve. There are no such signals and the undisturbed periodic grid translates by \(eS\). Both thresholds for \(f_1(p)\) therefore give the same first pick by \eqref{eq:13-3}. The second pick agrees as well. If a hidden compulsory post can intervene, the common low record verifies its designation. This proves equality of \(N(p)\) in the two calculations after translating by the receiving-gap displacement. It does not require decoding the absolute location of the opposite origin. The extension to later visits is given by visibility.

\textbf{The first visit for a proposed change.} A directive carries the bit for \eqref{eq:13-5}. Use the following starting point \(b_*\) in that formula for the mathematical calculation.

\begin{itemize}
\tightlist
\item
  Use \(s_p\) for an ordinary high command, including the test of Section~\ref{ch:10}. A deep lift can translate the pick as above.
\item
  At a near mark, shifted mark or shifted terminal use the directed point of that prescription, clamped below at \(p\).
\item
  A left-only low frame uses the representative of \(h_A\) described below.
\end{itemize}

Require the selected first site to exist. For a high issue require also that it be at most \(N(p)\), which must itself be live. Otherwise no such issue succeeds. These are prefix tests by the time of the proposed next visit. At a forced direct high comparison Sections~\ref{ch:14}--\ref{ch:17} show that the pick equals the one from some point within \(\Lambda\) of \(c\). By clearance it is exactly \(a_c\). To see why this list contains \(N(p)\), consider first a local cut. The double step reaches beyond the threshold, as does an intervening compulsory post by its long preceding gap. At a shifted cut the pure stretch to the cut forces the intermediate pick to be at least \(c+\Delta-11R\) by \eqref{eq:13-3}. The second pick more than covers the remaining distance. Any compulsory post intervening that early must come from that stretch itself. It cannot do so before the threshold at a physical high cut. A crossing active support has remaining length exceeding \(88P_0\) in copies, and an active support wholly before the cut would either contradict the key or coincide with the shifted support with only a tiny right age, hence be passive. Equivalently the absence of a nearby compulsory post is exactly the clearance needed in the terminal case of \S\,\ref{sec:13-3}. The rank of \(N(p)\) in this list is the index used on the calculating side.

For a left-only low issue the physical point \(c=h_A\) is given by \eqref{eq:12-5}. Write \(v_A\) for the retained output. Use the exact point for a short age. For a large age, \S\,\ref{ch:9} supplies a representative \(h\) between \(c\) and \(v_A-500R\), with \(h-c\) a multiple of \(S\) and with the required residues. Both points lie strictly inside the active frame. The pure-gap argument makes their picks identical. The grid at the two points agrees up to translation, since each reset affecting the earlier point is beyond it, and before the later point plus its reset margin the key lies on the pure interior. Thus the high reading is unchanged. In the implementation take \[
 f\big(\max(v_A+1,\ h+\Delta+400R+\theta)\big),
\] where \(h=c\) in the exact case. This is the same first site as before. For a long age the threshold lies in the site-free range extending up to the post of this frame. From a short age the same argument applies if the threshold is at most \(v_A\). No reading or no later site gives no successful command.

For this low issue use the rank of the first default visit \textbf{at or after} the first site of the list. From \(\sigma_A\) the cost to the post is at most 40 if present. More generally the threshold lies at most \(2\Delta\) past the output, for a cost at most \(42\) from the slot. Thereafter the pick costs at most 40 and the crossing default step at most 100. A request needing a visit that does not occur before the stop fails.

For all these uses make slots for ranks \(e\) of sites \(f_e\) beginning with \(f_1=a_c\) in the visible list (the subscript here is an enumeration, distinct from \(f_1(p)\)). Require the slot only for \[
                         D_{\rm a}(a_c,f_e)\le300 .                \tag{13.6}\label{eq:13-6}
\] Each consecutive pair of sites costs at least \(g/\Delta\). Thus \(\lfloor301\Delta/g\rfloor+2\) slots suffice by spacing, and the actual first-visit choice always has a slot. Use its single entry from then on in the mathematical calculation. It is known by that visit from the prefix, without the rest of the list. For verification on the physical right use \textbf{all} the permitted entries, each with the default orbit from the corresponding site. Forcing a common target from these entries is possible by the later naming argument. The distance condition is necessary here because arbitrary lists of \(\lfloor301\Delta/g\rfloor+2\) successive sites without \eqref{eq:13-6} would not provide a constant cost bound.

\subsection{A post on a receiving low arm}\label{sec:13-5}

A physical right on \(B\) may announce an earlier completed history, or be used on a contact forcing that very announcement. It uses the actual \(v_B\) given by its physical field in \S\,\ref{sec:12-2}. In \eqref{eq:13-7}--\eqref{eq:13-8} the expression \(r_{0,B}-v_B\) always denotes the recorded end trim in letters, so both terms are in the same coordinate system. Retain a delimiter at every completed port, including passive ones. For an arbitrary admissible prefix at \(v_B\) keep the maximum excess \(\kappa\) of a pending center beyond \(v_B\), or zero. This is just the remaining upper bound of \eqref{eq:13-1} before the next truncation. All centers of preceding intervals have been fixed at or before \(v_B\) because this is itself a truncating delimiter for them. At most the center of the last interval can extend farther and that by at most \(3d\). This statistic is finite. Start it at zero, subtract one down to zero for each letter, reset to zero at a passive output, and reset to the actual end trim at any active output. Leave it unchanged at other structural symbols. This does not require predicting the next delimiter.

Impose on the announced state, and on any state installed by an intrinsic right incidence, \[
                       \kappa\le r_{0,B}-v_B .                    \tag{13.7}\label{eq:13-7}
\] Here the right side is the bounded offset of \eqref{eq:12-2}. At a passive completion the bound holds since all earlier centers are truncated. At a real nonempty completion the new center obeys precisely this bound. Select an installed state from histories satisfying this condition. The empty history is always allowed. Thus the restriction is preserved at a verified transfer, regardless of the previous entering state.

Use on a physical small right the prospective post \[
       p_*=\min(v_B+(r_{0,B}-v_B),v_{\rm next})+\Delta+3R           \tag{13.8}\label{eq:13-8}
\] with the same next-port convention. It is visible there, in the protected suffix. In any earlier announced prefix all inherited compulsory posts are at or before \(p_*\) by \eqref{eq:13-7} and the identical truncation on the next delimiter. The hypothetical \(p_*\) itself may be absent in that prefix. We can still calculate \eqref{eq:13-4} starting at it. The thresholds lie in the shared suffix past all the uncertainty about earlier postings. All later nonempty intervals use their true suffix data. A later compulsory post still forces every default orbit reaching it to pass through it. To compare a default orbit from an earlier genuine post \(p'\le p_*\) with this one, extend \(N\) by its formula to \(p_*\). Both the ordinary double step and the next strictly later compulsory post are nondecreasing on the same line. Hence \[
                         N^i(p')\le N^i(p_*)
\] for each applicable \(i\). The same argument works when a stop intervenes, using the infinite-value convention. There is no requirement to add \(p_*\) as a site on a prefix with incompatible earlier letters. In particular a reset at a hard right which installs an earlier prefix uses \textbf{its} pending center, without an extra compulsory post from the hard interval just closed.

\subsection{One interval for the second arithmetic test}\label{sec:13-6}

Here is the geometry for \(\mathscr J\). On the structural word from \(j=s_p+K_1\) require an unmarked phased prefix of period \(q\le d\) and length at least \(5Y_s\). Use its first break \(r\). Require a single actual support \(A\) of this phase on the annotated line, with nominal aligned endpoints \(\hat\ell_A,\hat r_{0,A}\) and retained ports as in Section~\ref{ch:12}, such that \[
 \begin{aligned}
       p &\le u_A+10\Delta,\qquad u_A\le j+10d,\\
       v_A&\le r+20d,\qquad r\le v_A+10d .
 \end{aligned}                                                        \tag{13.9}\label{eq:13-9}
\] Require its period to be \(q\). The retained interior and the phased prefix then agree on \([j+10d,r-10d)\), since both spell this part of the same tape. With \(r>j+20d\) this interval is nonempty. There can be at most one by disjointness. If none exists omit this candidate. For a valid one, \[
 \begin{aligned}
       r-s_p &= q(n_A-zP)+\Delta_0,\\
       \Delta_0&=(\hat\ell_A-s_p)+(r-\hat r_{0,A}),\qquad
                    |\Delta_0|\le20\Delta ,
 \end{aligned}
\] where \(zP\) counts the copies actually deleted. The bound uses \(0\le s_p-p<g\), \(K_1\le R\), the port offsets of at most \(3d\) and \(\Delta\ge10^9R\). In particular a test at the two port gaps can return just the signed sum \((\hat\ell_A-p)+(r-\hat r_{0,A})\) and the record at \(v_A\). The scalar adjustment \(p-s_p\) is performed separately. Thus the only intrinsic information required from the interval is the list in \S\,\ref{sec:10-4} for these offsets. The output stores the necessary table for all signed letter offsets in \([-20\Delta,20\Delta]\). Its argument for the entry in question is exactly the signed sum just given minus \(s_p-p\). This read uses the same frame even if it is passive. The tape never needs to store \(n_A\) in full. The ending comparison also works if \(r\) is just before a port. The necessary port or its absence through \(r+100d\) is settled as in \S\,\ref{sec:13-3}. In particular one need not recognize a support on a guessed physical right merely in order to test the existence of a competing \(\mathscr J\).

To see this last point on a genuine high agreement, if \(0<r-s_p\le5K_{\rm pre}\) then \[
              0<(r-s_p)(B+1)/(qW)<B
\] is an integer multiple of \(N_1\) since \(B+1=H_bN_1\) and \(qW\mid H_b\) in \eqref{eq:10-1}. Thus \(\zeta_q(r-s_p)=0\) and no candidate is possible. Take all small margins within \(W/10\) as before. In the remaining case the test necessarily concerns a long enough genuine support even if \eqref{eq:13-9} is not imposed in verifying a physical agreement, as follows.

\begin{itemize}
\tightlist
\item
  On an unshifted agreement \(j\) is after the cut. In the protected literal suffix there are over \(4K_{\rm pre}\) letters on this phased word. The maximal raw interval containing them gives a support with end within \(d\) of \(r\) and output within \(4d\). There is no further deletion in this portion, and if actual pads on this phase preceded the suffix they have been removed exactly in the representative of \S\,\ref{sec:12-4}. The start is at most a partial copy after \(j\) and cannot be more than \(5\Delta+2K_1\) before \(s_p\). If it begins on an intervening distinct group its backwards overlap there is less than \(2d\). If it extends into the literal left, the key of \S\,\ref{sec:12-3} prevents such an early start. This also gives \(u_A\le j+10d\). A hidden change of a preceding port by \(3d\) does not affect any of these estimates.
\item
  On a deep shifted high agreement, and also when we need to force an informed high equality with different low tags, the prefix from \(p+M_1\) on the left and the right prefix have the same pure extension. In the absence of a mark near the seam, \S\,\ref{sec:12-6} supplies the single genuine support. Its retained start and end satisfy the same bounds by the key and the pure margins. In the informed case both ages are long and \(j\) is interior. A positive arm at a literal break instead uses the terminal exclusion of \S\,\ref{sec:10-6}.
\end{itemize}

These assertions are only needed if the priority for marks described below did not apply. The ordinary high arm therefore verifies \(\mathscr J\) without a hidden support test by using the actual visible \(r\) with the formula of Section~\ref{ch:10}. On a plain deep agreement it uses \(s_p+eS\) and \eqref{eq:10-4}. An informed low agreement uses the exact calculation from its own fields. The same argument for a prescribed physical comparison never calls on an approximate estimate of a numerical carry in place of an exact determination.

For the physical lists of \S\,\ref{sec:10-5} use the following readings.

\begin{itemize}
\tightlist
\item
  On an ordinary right inspect the word from \(c+P_{\angle}+K_1\). If there is a phased agreement there of length at least \(3Y_s\) and period at most \(d\), use its least period and first break to give \(q,r\). Otherwise no list requirement is imposed. This probe is \textbf{past} \(j\) in every actual ordinary comparison, even for an unshifted extra left. Hence if the candidate needs the lists, its \(5Y_s\) prefix supplies this reading. On an intended ordinary family any successful probes give the same \(q,r\), since their starts differ by less than \(P_{\angle}\) and their common part exceeds the sum of the two periods. The list can be chosen from that common reading, whether or not the full test from \(j\) holds.
\item
  On an extra right use its own long literal prefix and end. A relevant unshifted comparison with that right finds the same phase at \(j\) by overlap. A deep shifted comparison also has the same extension. On a positive genuine terminal no list argument is required.
\end{itemize}

For a real unshifted left only the ordinary position error in \S\,\ref{sec:10-5} is needed, even when the middle of the agreement at \(j\) is not the word at \(p\). On every actual informed deep left any intervening unrelated whole turns were excluded by \S\,\ref{sec:12-6}. Thus all list comparisons on required inequalities are covered as well. This completes the geometric verification of the arithmetic hypotheses of Section~\ref{ch:10}.

The one-support convention will also be useful for a small-period terminal comparison. For an unmarked small period extending from at latest \(p+M_1\) to \(r\) with \(r-s_p>5K_{\rm pre}\), \S\,\ref{sec:12-7} gives the source and terminal estimates. Its start lies within \(5\Delta+2K_1\) of \(s_p\) by \eqref{eq:13-2}. Consequently \[
              \left\lfloor (r-j)/q\right\rfloor
                    = n_A-zP+\delta',\qquad |\delta'|<7\Delta+3K_1 .
\] The offset bound follows by writing \(r-j=(r-s_p)-K_1\), using the exact formula above and dividing by \(q\). For \(\mathscr J\) the shorter interval is excluded arithmetically. A small-period shifted terminal prescription uses \eqref{eq:15-1}, whose first test implies \(\lfloor(r-j)/q\rfloor>100Z\). This also rules out every reading with \(r-s_p\le5K_{\rm pre}\). This is why the offset list of \S\,\ref{sec:9-8} suffices even on a cold portion of the word containing unboundedly many deletions.

\sourceNote{\emph{Lean references.} Signal windows\firstsource{086}, slots and compulsory posts\firstsource{087}, distance\firstsource{088}, angular lookahead\firstsource{089}, prefix stability\firstsource{090}, suffix comparison\firstsource{091}, low post\firstsource{092}, interval read\firstsource{093}.}

\section{Marked cuts and large-period endings}\label{ch:14}

In \S\S\,\ref{ch:14}--\ref{ch:16} we define four rules at a site \(p\), in order of priority. They depend only on the observed word of \S\,\ref{sec:12-3} and the angular data. Which prescriptions actually take effect is the subject of \S\S\,\ref{ch:18}--\ref{ch:26}.

A \textbf{direct} prescription takes a primary \(e\) on the left and a primary \(e'\) on the right. It uses the left input fields, including the stated value \(x_e\), and the right response fields, including the desired value \(y_{e'}\). Write \(C(e,e')\) for this instruction. Its additive correction for an appointment at \(m\) is \[
                         y_{e'}-x_e g[p,m) .                       \tag{14.1}\label{eq:14-1}
\] Here and below \(g\) on an interval denotes the action of the ordered structural product of \S\,\ref{sec:12-4}. This is a constant translation for any values stated in the primaries. We can store the translation after an intermediate gap \(a\) as the function \(h\mapsto y_{e'}-x_e(g[p,a)h)\) of the remaining product, without knowing the appointment yet. On a forced physical contact we will use equality of the actual input with \(x_e\) to obtain \(y_{e'}\). Neither claim is assumed true in defining the prescription.

\subsection{The decisions to be made}\label{sec:14-1}

Besides \(A\) and the \(P_i\), use the three late roles \(\mathsf E'_i,\mathsf E'_o,\mathsf E\). The positive role \(\mathsf E\) includes all the exposure choices of \S\,\ref{ch:9}. Index the system \eqref{eq:11-2} by \textbf{concrete angular tags}, so an equality of tags identifies the same global address and private modulus. These tags include the choices of copies required below. The low arithmetic for two realizations of the same angular tag can still differ.

In earlier vetoes a \textbf{spare} is a separate name in a reported primary, invisible in the direct fields. With \(m\) the phase budget of \S\,\ref{sec:11-2} put \(L_b=2m+m^2\) and \(K_f=2(L_b+1)\). Allow \(K_f+1\) choices of spare, the budget of \(K_f\) scalar exclusions in \S\,\ref{ch:7}, and \(L_b^2\) selectable reporting digits in addition to the previous requirements. These bounds precede the coarse clock. The number of concrete tags and their private moduli may depend on the completed clock.

Write \(x,y\) for physical arithmetic summands \textbf{before} any lift by \(eS\). On every physical high test impose the unilateral conditions for direct use, including the late selector check of \S\,\ref{ch:4} on a late left. The right at \(c\) uses its provisional tile and the delayed grid of \S\S\,\ref{ch:5} and \ref{ch:7}. In a translated contact these computations concern the neighborhood of \(p+eS\). The test on the right never guesses the number of whole lifts. In any nearest-integer prohibition we check both integers at a tie. A lift specifically required by a proof below is strictly closer than half a unit.

Classify a high-high contact without a seam mark as follows.

\begin{itemize}
\tightlist
\item
  With an unshifted left, use the angular calculation at \(p\).
\item
  With a shifted left on a phased word and a right of one of the extra types on the same continuation for \(10Y_s\) letters, call the contact deep. Use the angular calculation by translation as in \S\,\ref{sec:13-4}. In particular \eqref{eq:7-2} holds after translation also for unequal angular tags.
\item
  Every other contact with a shifted left is a terminal. If the right is ordinary, \S\,\ref{sec:11-5} gives \(r-c<q\) on a large period and \(r-c<100Y_s\) on a small one. For different extensions the bound is \[
                       r-c<q+q'-\gcd(q,q')
  \] by \S\,\ref{sec:8-2}. On the same necklace with a different phase it is \(r-c<q\). In these estimates \(r\) is the natural first failure on the departing word, with \(0\le r-c\).
\end{itemize}

Use the following order for the mathematical instruction at \(p\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The first applicable mark rule of \S\,\ref{sec:14-2}.
\item
  The candidate \(\mathscr J\) with \eqref{eq:13-9}, the exclusions of Section~\ref{ch:10} and its selector.
\item
  The terminal candidate at \(j=s_p+K_1\), with the large-period or small-period rule according to the least period there, subject to the suppression of \S\,\ref{sec:13-3} and its own selector.
\item
  The rule of \S\,\ref{sec:7-7}, including the extended ordinary report rule of \S\,\ref{sec:4-9} for a late left primary.
\end{enumerate}

The third step requires an unmarked phased prefix of length at least \(5Y_s\) at \(j\), of least period at most \(d\), with first break \(r\) satisfying \(2(r-j)\ge S\). If a reading is missing, omit its prescription. In steps 2 and 3 form each proposed pair \textbf{before} testing it on alternative local tuples. On each tuple apply the selector for that candidate. Failure continues to the next rule. In the last step the test is the prefix and suffix membership test on an ordinary left, the selector on a late left. A mark instruction in step 1 has no such tuple condition. No instruction uses a proposed factorization of the word.

\subsection{A mark as the first priority}\label{sec:14-2}

Take the first marked gap \(z\) in \([p,p+P_{\angle}]\). If there is none, search from \(p+M_1\) for a phased word of period at most \(d\) up to its first break \(z\). Require that this break be marked, \(2(z-p)\ge S\), and the later grid lookup at \(z\) be unsuppressed as in \S\,\ref{sec:13-3}. Here \(M_1\) is the first cutoff in \S\,\ref{ch:11}. If either search succeeds, use its mark for the two lookups below.

Write \(B(z)=T(z)-1-z\) with \(T(z)\) the ordinary end of the tile containing \(z\), before extension. Use the \(k\) of \eqref{eq:12-6}.

\begin{itemize}
\tightlist
\item
  Look for a live arithmetic left at \(x\) with cyclic distance at most \(k\) between \(x\) and \(z-p\) modulo \(S\). Live means its tag has some allowed arithmetic right, too.
\item
  Look for an arithmetic right at \(y\) with cyclic distance at most \(k+2\) between \(y-D\eta\) and \(B(z)\) modulo \(P_{\angle}\), for some \(\eta\in\{0,1\}\).
\end{itemize}

If both lookups succeed, issue \eqref{eq:14-1} with these two primaries and directed point \(b_*=z\). Otherwise continue to step 2. Neither lookup uses an actual physical test at a hypothetical position. In particular the private congruences of \eqref{eq:11-2} are unnecessary here.

Two passing left displacements differ by at most \(2k\), since each is less than \(P_{\angle}/1000\) and \(S>P_{\angle}+2k\). Two passing rights differ cyclically by at most \(2k+4\) after allowing the difference of the two modes. With the separation tolerance \(2k+9\), \S\,\ref{sec:7-11} gives a common coarse tag on each side. This determines the direct fields, even when several fine displacements pass.

For a genuinely marked high-high contact, \eqref{eq:12-6} places the first such mark in \([c-k,c]\). On an unshifted left this strip starts after \(p\) by the lower bound on allowed displacements. A shifted left supplies the required pure interval to the first mark, and \S\,\ref{sec:13-3} excludes suppression. Thus \(x=c-p-eS\) passes the left test. On the right all true tile queries near \(c\) use signals beyond this strip. The ordinary ends of the provisional tile and the tile at \(z\) differ by a multiple of \(P_{\angle}\) up to one letter by the extension spacing. With \eqref{eq:7-1} the right error is at most \(k+1\). Hence we have the actual instruction, with the directed point within the prescribed clearance.

Conversely, if the seam is unmarked, no other mark can activate this priority. The initial bounded neighborhood lies inside the protected arms. An unmarked pure interval from \(p+M_1\) continuing through the protected margin on the right would have at least \(M_{\rm ext}\) consecutive copies on that literal arm. The beginning on the high left lies within its guard by \S\,\ref{sec:12-4}. Another erasure or a supplementary mark there would require a shortening excluded by those same margins, by \S\,\ref{sec:12-5}. This justifies the priority even when neither unilateral test can certify the absence of a seam stamp.

\subsection{A bounded list for large periods}\label{sec:14-3}

Suppose the prefix at \(j\) has least period \(q>Q_0\). Use its phase to form a list of gaps \(c_t\in[r-2d,r]\). Require one of the permitted positive left phases of \S\,\ref{sec:11-2} and at least one of the following two conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(0\le r-c_t<q+Q_0\).
\item
  The \(4d\) literal letters starting at \(c_t\) agree with an extension of least period \(Q_0<q'\le d\) with permitted positive right phase there and \(0\le r-c_t<q+q'-\gcd(q,q')\).
\end{enumerate}

Use the literal-letter component of the observation for the second test, completing the right end with a fixed default as in \S\,\ref{ch:3}. A true terminal has one of these properties by \S\,\ref{sec:14-1}. An ordinary right actually satisfies \(r-c_t<q\), and a small extra right is covered by the first test without identifying its word. In the second test we can shorten the original right prefix since \(4d<10Y_s\).

The first test gives at most \(2m\) positions by spacing \(q\). In the second, all the long right prefixes have one extension. They overlap by at least \(2d\), so \S\,\ref{sec:8-2} applies. For each pair of allowed phases two gaps would be separated by at least \(\operatorname{lcm}(q,q')\), impossible by the strict range bound in that test. Thus the number of distinct positions is at most \[
                              L_b=2m+m^2 .                         \tag{14.2}\label{eq:14-2}
\]

Define \[
    e_t=\operatorname{round}((r-j)/S),\qquad J_t=e_t S ,
\] and require \(e_t>0\) and \(|r-j-J_t|\le4d\). This identifies the integer uniquely. A true terminal satisfies it for \(e_t=e\), because \(c-p-eS\) lies between 0 and \(P_{\angle}/1000\), \(0<j-p\le K_1+P_{\angle}<d\), and \(r-c<2d\). Decode \(X\) by \([e_t]_L=A(X)\) and \(a_X^*=[e_t]_{m_X}\) as in \eqref{eq:11-2}. Require a live arithmetic left of positive role and tag \(X\) at this displacement. Do \textbf{not} check the other private residues here. They were required on the genuine physical lift. This test only requires \(r-s_p\) modulo \(S\) times a common multiple of \(L\) and the private moduli, together with the lower bound already checked on \(r-j\).

Write \(\zeta(u)=Dt(u)+r_u=s_u-u\). Let \(\operatorname{top}\) truncate to a multiple of the length at the last coarse level, in letters. As in \S\,\ref{ch:7}, matching arithmetic fixes \(\operatorname{top}(\zeta(p))\) from the tag and the right summand, with truncation error in \([0,P_{\angle}/1000)\). Define \[
  \widetilde p=s_p-\operatorname{top}(\zeta(p)),\qquad
  \widehat p=c_t-J_t-a_X^* .
\] Keep positions with the particular phase offset specified by \(X\) and \[
                      |\widehat p-\widetilde p|<P_{\angle}/50 .   \tag{14.3}\label{eq:14-3}
\] Over this neighborhood the scalar satisfies \[
 \operatorname{dist}_N\left(t(u)-t(v),(v-u)/D\right)\le5 .         \tag{14.4}\label{eq:14-4}
\] Indeed the change of ordinary tile end differs from a multiple of \(P_{\angle}\) by at most one, and rounding and the possible extended position each cost at most one unit on each side. Two distinct retained positions differ by a nonzero multiple of \(q>Q_0>10D\) and less than \(P_{\angle}/25\). Their scalar values at \(\widehat p\) are therefore distinct.

Also require equality of the two full projected reports \[
           P(t(\widehat p))=P(t(p)),\qquad
           Q([r_{\widehat p}]_{d_*})=Q([r_p]_{d_*}) .              \tag{14.5}\label{eq:14-5}
\] Here \(P\) is the report before any fine priority, and \(Q\) is the fine signal. Use the grid with its fixed continuation at the ends for all lookups. The sites of genuine physical comparisons have the required small lookback.

We need to compare the surviving scalar values to \(t(p)\) without requiring access to the whole scalar in an agreement test. Regard an integer as specified by the decoded reporting digits and one residual field, obtained by subtracting the weighted sum of the decoded reporting blocks from the integer. For each ordered pair of surviving scalar values, choose a field distinguishing the pair by a fixed function, using the residual field for an equal pair. At most \(L_b^2\) fields are requested. Keep the position only if its scalar agrees with \(t(p)\) in \textbf{all} these fields. Distinct scalar values cannot both pass, since the field selected for that pair occurs in the common test. This proves uniqueness of the position.

At the surviving position \(c_t\) look for an arithmetic right at \(y\) with \[
     \operatorname{dist}_{P_{\angle}}\bigl(B(c_t)+D\eta,y\bigr)\le 1,
                       \qquad \eta\in\{0,1\}.
\] The small-separation assertion of \S\,\ref{sec:7-11} gives a unique angular tag if one exists. Use its right fields with \(X\) on the left, the selector of \(X\) and directed point \(b_*=c_t\). A failed lookup omits this candidate.

On a genuine terminal the true interval has not been suppressed by \S\,\ref{sec:13-3}. Its code gives \(\widehat p=p\) for the true \(c_t=c\). This position therefore survives and is unique. The provisional tile gives the specified right test, including a possible unit of error. The true selector succeeds, and \(\mathscr J\) cannot intervene by \S\,\ref{sec:10-6}. This proves the required direct prescription even when a right on a different large phased word has the \textbf{same} angular name.

\subsection{Earlier unilateral vetoes}\label{sec:14-4}

Suppose this candidate exists while we physically use an unshifted or deep contact \[
                            c=p+a_f^*+e_f S ,
\] where \(e_f=0\) on unshifted lefts. We have \(e_f<e_t\). A larger shift would have continued through \(r\) and at equal positive shift \(r-c\le4d+K_1+P_{\angle}<10Y_s\), impossible in a deep use. In fact \(r-c>S/2\), and the nearest integer to \((r-c)/S\) is \(e_t-e_f\). The margin follows from \(|r-j-e_t S|\le4d\) and \(K_1+P_{\angle}<d\). On an extra right, its \(10Y_s\) prefix must have the large extension, by overlap with the phased word from \(j\). Only a positive right can have that extension. On an ordinary right the left must be unshifted in the comparisons considered here.

\subsubsection*{Ordinary rights}

Use the probe from \(c+P_{\angle}+K_1\) of \S\,\ref{sec:13-6}. If it gives a large period and break \(r\), take every positive nearest integer \(d'\) to \((r-c)/S\). For this probe overestimate the list of left possibilities as follows. Decode \[
                  d'\equiv A(X)-A(F)\pmod L
\] for a tag \(X\) and a tag or empty symbol \(F\ne X\), setting \(A(\varnothing)=0\). The ordered pair is unique if it exists. For each cut \(c_t\) of \eqref{eq:14-2}, test \[
     \widehat p=c_t-d'S-[d']_{m_X}
        \quad\text{when}\quad |\widehat p-c|<P_{\angle}/10.
\] Reject if the right component of \(P(t(\widehat p))\) is the right's own reported primary including the spare, or if on an active right \(Q([r_{\widehat p}]_{d_*})\) gives its own fine label. This is unilateral. The delayed grid at every tested argument is obtained from the suffix by \S\,\ref{ch:5}.

In a true earlier comparison with the candidate, \(e_f=0\) and \(F=\varnothing\). The reading is the true one by \S\,\ref{sec:13-6}, \(d'=e_t\), and \eqref{eq:14-3} puts \(\widehat p\) in the tested neighborhood. An unequal coarse tag would give the right component just prohibited by \S\,\ref{ch:7} and \eqref{eq:14-5}. With equal coarse and unequal fine tags, \S\,\ref{ch:7} and \eqref{eq:14-5} give the prohibited fine label. Thus this candidate cannot replace the prescription at a physical angular mismatch.

On an intended ordinary family all successful probes give the same \(r\) and extension by \S\,\ref{sec:13-6}. There are at most two roundings across the family, since the unshifted displacements vary by less than \(S\). For each rounding there are at most \(L_b\) prospective scalars. The same test on a small period below uses at most one scalar per rounding. Therefore at most \(K_f\) scalars are to be avoided in all. Each forbids at most one spare, and their fine exclusions have exactly the form of \S\,\ref{sec:7-9}. Take this whole list before choosing any realization. No choice depends on the distinguishing field tests of \S\,\ref{sec:14-3}.

\subsubsection*{Positive rights}

Let \(h\) be the concrete angular tag on a positive large right, with \(r\) the end of its own phased prefix. For every positive nearest integer \(d'\) to \((r-c)/S\), reject \([d']_L=0\) and reject every \([d']_L=A(X)\). If \[
                      [d']_L=A(X)-A(F)\pmod L,\quad X\ne F,       \tag{14.6}\label{eq:14-6}
\] require \(h=F\). Each nonzero difference is unique and cannot be a single address.

In an earlier actual competition we have proved \(d'=e_t-e_f\). If \(e_f=0\) the single-address veto applies. Otherwise take \(F\) to be the earlier positive \textbf{left} tag. Equality \(X=F\) would give the zero veto. Thus \eqref{eq:14-6} forces \(h=F\). Again no required angular mismatch can be displaced.

For the cost on an intended positive family write \(z=d'+e_f\) before reduction modulo \(L\). This is a nearest integer to \((r-p-a_f^*)/S\), giving at most two possibilities independently of the tag. Moreover \(d'=z-A(h)\) modulo \(L\). Every rejection therefore gives \[
                    z=A(h)+A(X)-A(F)\pmod L,\qquad h\ne F ,
\] allowing empty \(X,F\) where appropriate. For a zero rejection take both empty. Fix one representation for each \(z\). In comparing another to it, move the negative terms across, giving sums of at most three addresses on each side. The support property of \eqref{eq:11-2} forces the other rejected tag to be among the two positive terms of the fixed representation, since it cannot be its own negative term. At most four concrete tags are lost over both centers. This argument does not assume that the low realizations of those tags use common positions or ages.

\subsection{Verifying the large rule at an earlier agreement}\label{sec:14-5}

We use an equality argument. Compare a donor word on which the right was chosen in agreement with its intended left, and the physical splice with another left of the same angular tag. The two positions \(p\) and the two nominal displacements may differ. Use coordinates relative to \(c\) on each word. All right summands and right literal data used below coincide. The aim is equality of terminal prescriptions, including absence and the relative directed point. The right test can therefore be made on the donor.

On an unshifted agreement the common right summand gives \(s_p=c+y\) by \S\,\ref{sec:7-2}. The observed future from \(j=s_p+K_1\) agrees, including the first break if a large candidate is possible. Thus we have the same \(r-j\), the same phases and literal data for \eqref{eq:14-2}, and the same decoded \(X,a_X^*\) and offset \(\widehat p-s_p\) for each possible cut. For the suppression and end tests we use \S\S\,\ref{ch:12}--\ref{ch:13} as detailed below.

On a deep shifted agreement, let \(F\) be the common earlier angular tag. The common right gives \(s_p+e_f S=c+y\) on each word, hence \(j+e_f S\) as well. The extension through \(c\) fixes the least period and phase at the break. Suppose one side has the required positive decoding in \S\,\ref{sec:14-3}, with \(|r-j-e_tS|\le4d\). The argument of \S\,\ref{sec:14-4} uses only these requirements and the deep margin to give \[
       d'=e_t-e_f>0,\qquad |r-(j+e_f S)-d'S|\le4d .
\] It follows that this very \(d'\) is the unique rounding on both sides. The zero veto gives \(X\ne F\). The global address of \(X\) is \([A(F)+d']_L\) and the private read is \([d']_{m_X}\) by the foreign-zero requirement on the \textbf{actual} lift of \(F\). On the other word with earlier lift \(e_f'\), the proposed count \(d'+e_f'\) now has the same global address and private read. This proves transfer in both directions. Testing the other private residues of the proposed count here could destroy this equality. We have \[
                 \widehat p+e_f S=c_t-d'S-a_X^*
\] in common coordinates. An earlier unshifted small extra agreement cannot concern this large-period candidate, by overlap.

In either case the agreement gives the same truncated value \(\operatorname{top}(\zeta(p))\) and the same pair of reports at \(p\) by \S\,\ref{ch:7}. For every location passing \eqref{eq:14-3}, the required reading at \(\widehat p\) agrees by the grid comparison of \S\,\ref{sec:13-4}. Indeed the prospective location, translated by the actual lift, is within \(P_{\angle}/10\) of \(c\). Thus \eqref{eq:14-5} and the entire set of scalar values to be distinguished are identical. The bare tile readings in \([r-2d,r]\) agree by the delayed grid on the common suffix. These arguments use only the agreed arithmetic and readings in the two words, even when the actual shifted origin is hidden.

Finally, the right on the donor requires equality of the tests against \(t(p)\) at the selected fields for every arithmetic left of its own tag. To see that this requirement is affordable, prescribe the reporting digits in the construction of \S\,\ref{ch:2} before requesting the realizing tag. The residual field is fixed as well. On a match, subtract the weighted decoded blocks from the left plus right integer. Varying a reporting digit in the left summand changes the full sum and that subtraction by the same amount, since the decoded block is the genuine sum there. The remaining left contribution, including the guard digits of \S\,\ref{ch:16}, is fixed for that tag. This argument holds on all relevant roles except the inner unshifted small extra, already excluded here. We have proved equality of the terminal choice with the same right fields, query and relative start.

Suppression near a compulsory center requires one additional observation. If its whole support is in the common suffix the test transfers literally. At a crossing, \S\,\ref{sec:13-4} gives equality of this bit on plain agreement and on an informed agreement with the same low tag. For distinct low tags on an informed angular agreement \(\mathscr J\) has already forced the direct prescription by \S\,\ref{ch:10}. In particular the verification makes no pre-clock request to name concrete positive tags or their moduli.

\sourceNote{\emph{Lean references.} Priority\firstsource{094}, mark rule\firstsource{095}, cut list\firstsource{096}, field separation\firstsource{097}, display\firstsource{098}, unilateral tests\firstsource{099}, address loss\firstsource{100}, relative read\firstsource{101}, replay\firstsource{102}.}

\section{The count test at a small-period terminal}\label{ch:15}

We now consider a terminal of \S\,\ref{sec:14-1} on a period \(q\le Q_0\). This section supplies its count conditions. They bar earlier ordinary and positive rights. For the positive veto the cost has two alternatives. Either an entire exposure group avoids the only potentially large class of losses, or the same count supplies a band of unshifted placements. Section~\ref{ch:16} treats competition from the unshifted extras themselves.

\subsection{Which unshifted extra to use}\label{sec:15-1}

For the chosen small phased word apply the following test \(I\) on the left.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If all ordinary answers of \S\,\ref{sec:4-3} are small, set \(I=1\).
\item
  Otherwise take the first nonsmall answer, say at level \(i\). Set \(I=1\) if the word agrees with this phased continuation throughout \([p+w_i,p+M_2)\), and \(I=0\) otherwise.
\end{enumerate}

The cutoff \(w_i\) is in letters. The small answers and the index of the first failure of smallness are determined before using the scalar, so this test is intrinsic to the given prefix. For the unshifted extras require the phased agreement from \(p+M_2\). Choose \(\mathsf E'_i\) when \(I=1\), and \(\mathsf E'_o\) when \(I=0\), with subscripts denoting inner and outer. A small positive placement requires \(I=1\) and the stronger onset from \(p+M_1\).

In the tag of an unshifted extra include a bit declaring whether \textbf{both} \(I=1\) and this stronger onset hold through the cut. On agreement this is the bit for the entire interval to the break, since the right supplies the continuation on the same necklace and phase. Thus the outer tag never declares both conditions, and an inner tag may declare either result. For a loss of an intended ordinary offer to the two long-prefix prohibitions of \S\,\ref{sec:11-5} the indicated small replacement has \(I=1\). In the nonsmall case the attempted cut was in the corresponding \(P_i\) band and the encountered onset is by \(p+w_i\). A loss to the further prohibition in \S\,\ref{sec:15-3} can give a later onset.

Why is the inner module available before the full ordinary orders? It uses the smaller modulus of \S\,\ref{sec:4-9}. In detail, for \(I=1\) the true tuple, its flags and the final split product through the cut are constant over all scalars with a prescribed residue modulo \(q\tau\). Through the initial small answers everything is fixed. If there is a first nonsmall answer, a marker realizing it would be in the interior of the periodic region and so violate marker spacing, since \(q<d_i\). Thus the raw answer is the cap. A possible backward close marker at that level is fixed. From then on all raw answers are caps, with backward bits zero on subsequent levels. Every moving endpoint moves by a multiple of \(q\tau\). The buffers of \(\tau q\) periodic letters at the endpoints give unchanged products by saturation, moving one endpoint at a time as in \S\,\ref{sec:4-9}. With all answers small the products require no moving endpoint.

The left at the actual cut tests the recorded values for \textbf{all} compatible scalars in this residue class. The right on agreement tests the scalar residue for all allowed arithmetic lefts of the tag. It also joins the remaining part of the final product. This proves the assertion even when the displacements within the given phase vary. Outer and positive names can instead use the modulus of the last ordinary level, allowing all numerical caps to be recovered.

\subsection{The intrinsic condition}\label{sec:15-2}

For the small period found at \(j=s_p+K_1\) require the same unmarked extension back to \(p+M_1\), the test \(I=1\), and the single interval of \eqref{eq:13-9}. Retain the conditions on length and suppression in \S\,\ref{sec:14-1}. Set \[
 e_t=\operatorname{round}((r-j)/S),\quad J_t=e_t S,\qquad
 n_*=\lfloor(r-j)/q\rfloor .
\] Require \(e_t>0\) and \(|r-j-J_t|\le300Y_s\). Decode \(X,a_X^*\) as in \S\,\ref{sec:14-3}, requiring a live arithmetic positive left for this necklace. The two tests of Section~\ref{ch:16} will use different amounts of information about the phase at a prospective terminal position.

Let \(\lambda_X\) be the center \(T_0/4\) or \(T_0/2\) of \(X\) in \S\,\ref{sec:9-2}. Require \[
 \begin{gathered}
 \operatorname{dist}_{T_0}(n_*,\lambda_X)\le T_0/100 ,\\
 \operatorname{dist}_{b}\big(\operatorname{digit}_{b}(G_c(n_*)),F_b\big)
                       \le 6\quad\text{at every tested digit}.
 \end{gathered}  \tag{15.1}\label{eq:15-1}
\] The location is part of the digit index \(b\). Use exactly the tested digits of \S\S\,\ref{sec:9-5}--\ref{sec:9-8}. Here \(Z\ge20\Delta\) is the short left bound. Recall \(T_0\ge1000Z\) and \(Z<C/10\), since \(C\) is a positive multiple of \(W\), itself a multiple of \(T_0\). The color test implies \(n_*>100Z\). Hence a prefix with \(r-s_p\le5\Delta\) cannot pass. On the one interval the entry at the offset in \S\,\ref{sec:13-6} supplies the tests of \eqref{eq:15-1}, by \S\,\ref{sec:9-8}. In particular, removal of a whole pad changes neither test. It changes \(G_c\) by a multiple of the product of the comparison moduli, and \(T_0\) divides \(P\).

For a true small terminal \(0\le r-c<100Y_s\). Thus \(e_t=e\), the count and its decode are correct, and the left supplies \(I=1\) and the early onset. Its nominal long age \(x\) puts it far into the pure word. The single support from \S\,\ref{sec:12-7} contains the long interior of the shifted left, including when \(r-c<10Y_s\) and an argument from deep overlap is unavailable. The nominal first alignment \(\ell\) differs from \(j\) by at most \(5\Delta+3K_1+3d\) by the key, the onset and the port trims. Since \(x=\lfloor(c-\ell)/q\rfloor\) in the representative of \S\,\ref{sec:12-4}, \[
                     |n_*-x|\le Z .                               \tag{15.2}\label{eq:15-2}
\] Indeed the floor arguments differ by at most \((100Y_s+5\Delta+3K_1+3d)/q\). The \(T_0/1000\) error of the actual left then gives the first test of \eqref{eq:15-1}. By \eqref{eq:9-12}, \(G_c(n_*)\) has the actual long left comparison digits, so the second test holds as well.

Write \(D_c=M_cQ_c\) and \(R^*(v)=\lfloor(v-10C)/D_c\rfloor\). By \eqref{eq:9-11} \(0\le G_c(v)-R^*(v)\le1\). For \(|u-v|\le D_c\) we have \(|R^*(u)-R^*(v)|\le1\). If \(|v-u-y|\le D_c\) then \[
      |G_c(v)-G_c(u)-\lfloor y/D_c\rfloor|\le3,\qquad
      |R^*(v)-R^*(u)-\lfloor y/D_c\rfloor|\le2 .                  \tag{15.3}\label{eq:15-3}
\] Indeed compare \(v\) to \(u+y\) and allow one floor carry. On taking any individual digit of such a sum allow one further unit for the carry into it. All arguments may be signed, using Euclidean remainders. A perturbation by \(a\) changes a digit by cyclic distance at most \(|a|\), by the same floor calculation. These elementary bounds require no information about untested digits.

\subsection{A further prohibition on an ordinary right}\label{sec:15-3}

Inspect the right prefix from \(c+M_1\) of small period. Require for this prohibition at least \(3Y_s\) letters and first break \(r\) with \(2(r-c)>S\). Use its least period \(q\) and \(v=\lfloor(r-c)/q\rfloor\). Reject if \[
 \begin{gathered}
 \operatorname{dist}_{T_0}(v,\lambda)\le T_0/50
          \quad\text{for some }\lambda\in\{T_0/4,T_0/2\},\\
 \operatorname{dist}_{b}\big(\operatorname{digit}_{b}(R^*(v)),F_b\big)
                   \le 12\quad\text{at every tested digit}.
 \end{gathered}  \tag{15.4}\label{eq:15-4}
\] Use its actual literal first break, with the usual exterior requirement of sufficient reading. No physical left data enter \eqref{eq:15-4}.

This prohibits every earlier ordinary right on a high-high use at which the small rule could apply. To see this let the earlier actual left have displacement \(a_f^*+e_fS\) with \(0\le e_f<e_t\). Then \(r-c> S/2\) by the rounding bound. If \(e_f>0\) the phased word continues through the first \(100Y_s\) letters after \(c\), already impossible on an ordinary right. Otherwise \(c\) is unshifted, including possibly in the extra band. The search from \(c+M_1\) is inside the required phased word with this very \(r\). Here \(|v-n_*|\le K_1+P_{\angle}+1\le Z\), and \eqref{eq:15-1} implies \eqref{eq:15-4} by \eqref{eq:9-11} and the near estimates. In these comparisons the unmarked interval through the seam is the literal one by \S\,\ref{sec:12-6}. The right would reject.

Suppose instead that an intended ordinary cut fails \eqref{eq:15-4}. The small period begins by \(c+M_1<p+M_2\). Its length to \(r\) is greater than \(S/2-M_1\), and the color bound gives \(v>100Z\). Thus the entire unshifted extra band lies on this phase with the required right margin. Choose its role by \S\,\ref{sec:15-1}. As in \S\,\ref{ch:11} the actual aligned left endpoint differs from \(p\) by at most \(Z-2d\), using the key and the onset, and the encountered support has \(\Theta(n)<1000\) by the intended high-region hypothesis.

For any such extra cut \(c'\) take \(x'=\lfloor(c'-\ell)/q\rfloor\) and \(y'=n-x'\). We have \[
          -1\le x'\le Z,\qquad |y'-v|\le Z,\qquad
                        0\le y'\le1500P_0 .
\] Indeed the cut can precede the first alignment by at most a partial copy. The two displacements differ by less than \(P_{\angle}\) and the last alignment is within one copy of \(r\), giving the middle estimate by floor division. The upper bound follows from \eqref{eq:9-1} and the bound on \(\Theta(n)\). Consequently \(T_0/8\le [y']_{T_0}\le5T_0/8\) by \eqref{eq:15-4}, and the tested digits of \(R^*(y')\) are within 14 of their \(F_b\). Thus we have valid \((0,\mathsf P)\) exposures across the band, even if there is no actual terminal code at \(r\).

\subsection{The prohibition on a positive right}\label{sec:15-4}

On a positive right of a small necklace with right age \(y\) and literal first break \(r\), use every positive nearest integer \[
                   d'=\operatorname{round}((r-c)/S) .
\] Reject \([d']_L=0\) and every single address \([d']_L=A(X)\). For an ordered difference \[
             [d']_L=A(X)-A(F)\pmod L,\qquad X\ne F ,
\] reject when the following conditions hold simultaneously. \[
 \begin{gathered}
       \operatorname{dist}_{T_0}(y,\lambda_X-\lambda_F)\le T_0/50,\\
 \operatorname{dist}_{b}\big(\operatorname{digit}_{b}(\lfloor y/D_c\rfloor),
                           F_b-F_{b,F}\big)
                  \le15\quad\text{at every tested digit}.
 \end{gathered}  \tag{15.5}\label{eq:15-5}
\]

Here \(F_{b,F}=\{0\}\) unless the exposure group of \(F\) is exceptional for this particular digit, when we allow \(F_b\). Use the digit's own prescription from \S\S\,\ref{sec:9-5}--\ref{sec:9-6}. In particular at a digit for a single low tag we may enlarge the nonzero allowance to its whole exposure group. In this test \(F\) need not be the receiving index. All of \eqref{eq:15-5} uses the unilateral right data and the fixed decoder.

Suppose the count test is active at an earlier actual high-high position with \(e_f<e_t\). A positive right there must have this same extension, by its \(10Y_s\) prefix and overlap. We have \[
 |r-c-(e_t-e_f)S|\le300Y_s+K_1+P_{\angle}<S/2 .
\] Thus \(d'=e_t-e_f\). An unshifted left gives a single address. A shifted left has the same necklace by overlap, with actual tag \(F\). If \(F=X\) there is a zero residue, even though the relative count is positive. Otherwise its two ages \(x,y\) satisfy \[
                       |n_*-x-y|\le Z
\] by \eqref{eq:8-1} and \S\,\ref{sec:13-6}. More explicitly, the last alignment on this retained power is at \(\ell+q(x+y)\) and within one copy of \(r\), and \(\ell\) is within \(5\Delta+3K_1+3d\) of \(j\). Intervening whole turns have already been removed in the representative of \S\,\ref{sec:12-4}. The two color tolerances \(T_0/100\) and \(T_0/1000\) with the error \(Z\) give the first test of \eqref{eq:15-5}. We have \(G_c(x)=L_c\) by \eqref{eq:9-12}, with the actual digit in \(F_{b,F}\). By \eqref{eq:15-1} and \eqref{eq:15-3} each digit passes with error at most \(6+3+1<15\). The earlier positive right is therefore rejected, even on an angular agreement.

Thus, for a competing small rule with a \emph{strictly later} lift, only the earlier unshifted extra rights remain. The possibility of the same lift at a deep contact will be treated by the terminal tests themselves in \S\,\ref{ch:16}.

\subsection{Cost of the positive prohibition and the unshifted backup}\label{sec:15-5}

Fix the word and origin for a desired small positive placement with \(30C\le n\) and \(\Theta(n)<1000\). On a chosen agreement \(x+y=n\). We first decide whether the unshifted band is already usable on its own count test. Say the \textbf{backup condition} holds if \[
 \begin{gathered}
       \operatorname{dist}_{T_0}(n,\lambda)\le T_0/30
           \quad\text{for one of the two centers},\\
 \operatorname{dist}_{b}\big(\operatorname{digit}_b(R^*(n)),F_b\big)
             \le19\quad\text{at every tested digit}.
 \end{gathered}
\]

If so, all cuts in the inner extra band have \(-1\le x'\le Z\), \(y'=n-x'\) and \(0\le y'\le1500P_0\) as in \S\,\ref{sec:15-3}. Consequently \(T_0/8\le [y']_{T_0}\le5T_0/8\), and the tested digits of \(R^*(y')\) are within 20 of the required sets. Reach those cuts with \((0,\mathsf P)\). The original long placement had the early onset and \(I=1\), so the inner choice is available. The same band can be used when an ordinary loss of \S\,\ref{sec:15-3} has already certified it. If instead \(n<30C\), short ages on both sides of the band suffice by \S\,\ref{ch:9}.

Suppose the backup condition fails. We exhibit \textbf{one fixed exposure group} \(g_0\) outside the exclusion from the reporting core at \(n\), such that \eqref{eq:15-5} is false for every positive left tag \(F\) of this group with its genuine left age \(x\), every \(X\) and \(y=n-x\).

To prove this, suppose temporarily that \eqref{eq:15-5} holds for such a pair. Then \[
              \operatorname{dist}_{T_0}(n,\lambda_X)
                      \le T_0/50+T_0/1000<T_0/30
\] by adding the left color. At any tested digit for which the group of \(F\) is not exceptional, \(F_{b,F}=\{0\}\) and the digit of \(G_c(x)=L_c\) is zero. That of \(R^*(x)\) is within 1 of zero. Apply \eqref{eq:15-3} to the exact sum \(n=x+y\) and allow a digit carry. Thus \[
          \operatorname{dist}_b(\operatorname{digit}_b(R^*(n)),F_b)
                            \le15+1+2+1=19 .
\] If the backup failed at the color test, no group can give this pair. If it failed at some digit, choose a group outside the one possible exceptional group at that digit. In either case also avoid the one forbidden group from the reporting core. Section~\ref{ch:9} supplies enough groups and proves the claimed uniform property.

Now for an intended offer with tag \(D'\) and lift \(e_f\), let \(z=e_f+d'\). As in \S\,\ref{sec:14-4}, the possible \(z\) form a set of size at most two. On a loss to the positive prohibition we have one of \[
        z=A(D'),\qquad z=A(D')+A(X),\qquad
        z=A(D')+A(X)-A(F),\quad F\ne X                            \tag{15.6}\label{eq:15-6}
\] modulo \(L\). If the last equation has \(F=D'\), the lost pair would pass \eqref{eq:15-5} with the very group \(g_0\) just constructed. This is impossible. The remaining losses are bounded by four concrete angular tags over the two centers, by the support argument of \S\,\ref{sec:14-4}.

The exposure group here concerns only the count comparison digits of \S\,\ref{ch:9}. The other high choices used by \(\mathscr J\) are on independent fields. Having chosen the exposure group, one of the two colors works uniformly for the bottom requirements by \S\,\ref{sec:9-2}. Indeed the upper restrictions on the right can exclude only a color whose center lies near \([n]_{T_0}\), and the remaining interval in the left digit has room for every required congruence modulo \(B_0\). Thus the estimate is independent of the later low realization.

This also accounts for simultaneous placement. Distinct concrete tags give distinct lifted positions by \eqref{eq:11-2} and the small nominal span. A deleted neighborhood of radius \(2k_0\) can remove at most \(4k_0+1\) of them. Reserve this many additional choices per preceding position in addition to the four lost to \eqref{eq:15-6} and the other angular exclusions. The backup decision and the fixed group are independent of all such deletions.

\sourceNote{\emph{Lean references.} First nonsmall level\firstsource{103}, inner test\leansource{032}, declaration\firstsource{104}, terminal input\firstsource{105}, floor estimates\firstsource{106}, trigger\firstsource{107}, ordinary right\firstsource{108}, fixed group\firstsource{109}, positive veto\firstsource{110}, unshifted band\firstsource{111}.}

\section{The angular test at a small-period terminal}\label{ch:16}

The count tests of \S\,\ref{ch:15} exclude ordinary and positive rights at earlier lifts, while preserving a family of unshifted extra agreements. We put guard digits into the angular clock to handle the remaining conflicts. They have two functions. They recover a small terminal instruction from a true contact, and they keep an earlier mismatch from being hidden by a putative terminal. The estimates use a deterministic finite address construction.

\subsection{Guard digits by necklace}\label{sec:16-1}

For a small necklace \(A\) of least period \(q\le Q_0\), a tag is \textbf{native} if it is an extra, shifted or unshifted, using \(A\) at any phase. Every other tag is \textbf{foreign}, including ordinary tags. Use disjoint blocks for the different \(A\). Fix \[
 r_1\ge1000,\qquad r_2=10r_1,\qquad H_Q=200r_2,\qquad b_Q=14H_Q .
\] Use radix \(b_Q\) for each guard digit with the residue arrangement of \S\S\,\ref{sec:2-8} and \ref{sec:11-4}. A fixed value on one side has the signed complement on the other as in \eqref{eq:2-2}.

Write \(\pi(e')\) for precisely the right response and bit of the direct instruction, including the desired value \(y_{e'}\). These are the data needed from \(e'\) in \eqref{eq:14-1} for any fixed left. They omit the disagreement rows, fine labels, spare names and all other fields immaterial to that output. The left here is late and uses no ordinary row from the right. We keep the full reporting primaries in the report of \S\,\ref{ch:7} and the veto of \S\,\ref{sec:16-7}.

\begin{itemize}
\tightlist
\item
  One orientation digit has right \(0\) on native tags and \(20r_2\) on foreign tags.
\item
  For every ordered pair of possible projections \((a,b)\) use a comparison digit. On foreign tags put right \(0\) for projection \(a\), and right \(20r_2\) for projection \(b\) when \(a\ne b\). Give every other tag, including all native ones, left \(0\).
\item
  For each phase \(\alpha\) of \(A\) use one phase digit. Fix left \(0\) on a positive tag of this necklace and phase. Fix a selectable left value in \(\{20r_2,40r_2,\ldots,400r_2\}\) on an unshifted extra of that same phase. Give every other tag right \(0\).
\item
  Add an address block as specified next. A native positive tag has left \(0\) throughout it. A native inner extra has a left vector \(A_h\) indexed by its concrete inner tag \(h\). A native outer extra uses an index from a separate fixed set of 1000 choices.
\end{itemize}

The selectable phase value and outer index are independent of the direct fields. The address vectors \(A_h\) are distinct in purpose from the scalar addresses \(A(X)\) in \eqref{eq:11-2}. We build them only after constructing the inner tags.

\subsection{Choosing addresses}\label{sec:16-2}

In every address digit on a foreign tag require the left and right entries in \[
      U=H_Q\{0,2,6\},\qquad V_0=[0,2H_Q)\cup[4H_Q,8H_Q)
\] respectively, with integral endpoints and entries. We have \(U+V_0=[0,b_Q)\). Let \(V^+,D^+\) be the cyclic \(r_2\)-neighborhoods of \(V_0,V_0-U\). Then \(V^+\subseteq D^+\), and \(D^+\) misses the open interval \[
                  (10H_Q+r_2,\ 12H_Q-r_2) .
\] The interval has length greater than \(H_Q\), so for any \(z\) at least one of the fourteen residues \(z-iH_Q\), \(0\le i<14\), misses \(D^+\).

Let \(I\) be the finite disjoint union of all concrete inner tags and the 1000 outer indices. Use one address digit for \textbf{every} function \(\varphi:I\to\{0,\ldots,13\}\). Thus the total number \(m_Q\) of these digits can be very large. Set \[
                    A_h(\varphi)=H_Q\varphi(h).
\] Include a dummy index \(\varnothing\notin I\) with address zero. For every vector \(z\) there are at most 41 indices \(h\in I\) satisfying \[
        z-A_h+A_f\in(D^+)^{m_Q}
             \quad\text{for some } f\in I\cup\{\varnothing\},\ f\ne h .
                                                                    \tag{16.1}\label{eq:16-1}
\]

Indeed, take 42 such indices if possible and choose one witness \(f\) for each. Draw the edges \(h\to f\) between the 42 chosen vertices. Every induced subgraph has outdegree at most one and hence average undirected degree at most two. Repeatedly remove a vertex of degree at most two and its neighbors. This gives fourteen independent vertices \(h_0,\ldots,h_{13}\). Use the coordinate \(\varphi\) which takes value \(i\) on \(h_i\) and zero elsewhere. All their witness addresses are zero at that coordinate. Now \(z(\varphi)-iH_Q\) belongs to \(D^+\) for every \(i\), a contradiction. The constant loss bound is independent of the number of inner tags and can be used when prescribing their copy budget.

\subsection{Compatibility with the signed report}\label{sec:16-3}

Specify the primary alphabets first, including all right projections in \S\,\ref{sec:16-1}. In the construction order of \S\,\ref{sec:2-6} take the inner module first. Its auxiliary data give the signed left values of \textbf{all} orientation, comparison and phase digits. These digits and the choices in them are fixed before the inner module. The auxiliary record can be chosen for any desired sum independently of which inner tag will realize it. Indeed for fixed projection, necklace, phase and selectable phase value, the permitted sets in those digits are independent of the later tag. The native address will then be fixed by the concrete inner tag. At foreign address blocks the pairs are the same \(U,V_0\) for every such tag. Hence any required totals can be obtained there without recording the decomposition.

Write \(\Phi\) for the entire order below the guard digits in the quotient clock. It is a multiple of \(L_\phi\) of \S\,\ref{sec:11-4}. If a separate initial radix with zero left precedes the phase digit, include it in \(\Phi\) and use the phase contribution already multiplied by that radix. Coprimality in \S\,\ref{sec:11-4} permits all required residues. The two digits together give a single fixed left value in \([0,\Phi)\) and its signed complement. Let \(Q_G\) be the product of the guard radices, now known once the inner tags have been constructed. The low part of an angular summand, in order \(3\Phi Q_G\), uses a phase entry modulo \(\Phi\), the guard vector and a top digit of radix three. Add \(\Phi Q_G\) on the left, and use the compensating entry on the right, as in \S\,\ref{sec:2-8}. This keeps the left entry in range while admitting all totals.

The physical weights of the guards are multiples of \(D\Phi\), so their variation is invisible modulo \(q\tau\) for \(q\le Q_0\). The other reporting weights are multiples of \(3D\Phi Q_G\). Thus the ordinary phase entry and the known physical remainder specify the left displacement modulo \(q\tau\), even at an inner tag. All ordinary orders have the required divisibility. The test on the right in \S\,\ref{sec:15-1} follows by adding its own summand. When the tile uses the extra position, the two minima tests of \S\,\ref{sec:2-5} handle the required zero angular sum. They apply also to a variable foreign address decomposition since every allowed left-right pair at a tag sums digitwise in range.

Build the ordinary modules, outer extra and positive modules with the entire lower left value as an auxiliary datum, checked on the left. Within a tag the signed guard vector is uniquely determined by this value. Indeed add the same compatible right to two possible encodings. Both give in-range digit sums with equal encodings modulo \(Q_G\), hence identical vectors. The same argument works for two right encodings against a fixed left.

For a \(P_j\) or large positive agreement the lower contribution can be chosen before collecting the union of rows of \S\S\,\ref{sec:4-5} and \ref{sec:4-9}. Every small block is foreign. The direct right projection is already prescribed, all the address blocks use \(U+V_0\), and the orientation and phase rules are independent of the rows. The initial phase entry for an extra is fixed by the position class, and on an ordinary placement we may use zero. Thus even the singleton physical remainder of \(P_j\) can be chosen afterwards. With a native small extra we can instead use the modulus \(q\tau\) of \S\,\ref{sec:4-9}. Indexing the foreign comparisons by the full reporting primaries would fail to justify this choice order.

\subsection{The candidate}\label{sec:16-4}

Use \S\,\ref{sec:15-2} and let \(A\) be the small necklace. For an integer \(w\), put \(F_G=D\Phi\) and let \(d_A(w)\) be the digits for \(A\) in the canonical guard vector of \(\lfloor w/F_G\rfloor\bmod Q_G\). In particular the argument \(w\) is in \textbf{letters}. Let \(l_A(X)\) be the signed left vector of the decoded positive tag, fixed by \S\,\ref{sec:16-3}. Use \(\zeta(u)=s_u-u\) as in \S\,\ref{sec:14-3}. Define \[
 \begin{aligned}
 \delta_t&=\zeta(j+J_t)-\zeta(j),\\
 G_A&=d_A(\zeta(p))+d_A(\delta_t)-l_A(X).
 \end{aligned}                                                       \tag{16.2}\label{eq:16-2}
\] Vector comparisons are in the individual cyclic digits of radix \(b_Q\) without any further carry.

\textbf{Carry bound.} Suppose two physical arithmetic summands \(x,y\) have guard vectors \(l,v\). Each has a signed lower part of absolute value less than \(F_G\), and modulo \(F_GQ_G\) the rest is \(F_G\) times its signed guard encoding. If \(w\) is within \(300F_G\) of \(x+y\) modulo \(P_{\angle}\), then \(d_A(w)\) is within 302 per digit of \(l+v\) on that block. Indeed \(F_GQ_G\) divides \(P_{\angle}\). Dividing by \(F_G\) with a floor gives error at most 302 in the full encoding. The units digit therefore has at most this error. At weight \(b_Q^i\), \(i>0\), the lower signed contributions have absolute value less than \(2b_Q^i\) together. Adding the encoding error and taking floors gives cyclic discrepancy at most 3. The same bound applies with canonical summands.

\textbf{Displacement bound.} For arguments \(u,v\) less than \(K_1+5P_{\angle}\) apart the change \(\zeta(u)-\zeta(v)\) differs cyclically from \(v-u\) by at most \(2D\). Indeed the change in ordinary tile ends is a multiple of \(P_{\angle}\) up to one extension, and the correction at an extended position changes by at most \(D\). Applying this twice with the same displacement shows that \[
  \zeta(p)+\delta_t\quad\text{is within }4D
       \text{ of }\zeta(p+J_t)\pmod {P_{\angle}}.
\] On a true terminal \(p+J_t=c-a_X^*\). The actual grid there and the provisional tile at \(c\) give \(\zeta(p+J_t)\) within \(101D\) of the sum of the physical arithmetic witnesses by \S\,\ref{ch:7}. The same holds on a real deep contact at the same lift, since \eqref{eq:11-2} fixes the tag and nominal displacement then. We have used only comparisons over short intervals, with no translation assertion across the break.

Combining these estimates, \(G_A\) is within \(r_1\) in every digit of the actual signed right contribution on either such contact. Apply the carry bound to the witnesses and then to the two canonical summands in \eqref{eq:16-2}. The total error is at most \(604<r_1\).

Use the following two alternatives.

\textbf{Foreign right.} Require the orientation in \(G_A\) within \(r_1\) of \(20r_2\), every address digit within \(r_1\) of \(V_0\) and the prescribed comparison digits within \(r_1\) of the fixed values for a foreign projection. At most one projection passes, since two different projections have a comparison digit with prescribed values \(20r_2\) apart. On a foreign terminal the actual projection passes. This recovers the response without guessing a terminal position.

\textbf{Native right.} Require the orientation within \(r_1\) of zero, and, on the phase digit for the phase \(\alpha\) of \(X\), require \[
  \operatorname{dist}_{b_Q}
     \big(d_\alpha(\zeta(p))+d_\alpha(\delta_t),0\big)\le r_1 .      \tag{16.3}\label{eq:16-3}
\] The proposed left value there is zero. Find the unique gap \(c_t\) with phase \(\alpha\) on the departing extension and \(0\le r-c_t<q\). At that gap require a possible arithmetic right of \S\,\ref{sec:14-3} which is native to \(A\) at a \textbf{different} phase. No physical continuation test at that hypothetical gap is needed. For \(\widehat p=c_t-J_t-a_X^*\) require the two report comparisons \eqref{eq:14-5}, together with \[
                  |\widehat p-\widetilde p|<P_{\angle}/50          \tag{16.4}\label{eq:16-4}
\] using \(\widetilde p\) of \eqref{eq:14-3}. At a genuine native terminal the phases must differ or the use would be deep. Hence \(r-c<q\) and \(c_t=c\). Both signed phase contributions in \eqref{eq:16-3} are zero, and the other tests hold since \(\widehat p=p\). Right arithmetic uniqueness from \S\,\ref{sec:14-3} gives the correct right projection.

The orientations separate the alternatives. Use the selector of \(X\) and the direct instruction with the recovered response and \[
                                  b_*=j+J_t .                     \tag{16.5}\label{eq:16-5}
\] At a true terminal \(b_*-c=s_p-p+K_1-a_X^*\), of absolute value at most \(\Lambda=K_1+P_{\angle}\). The true selector succeeds. In general \(b_*\) is within \(300Y_s\) of \(r\) by \S\,\ref{sec:15-2}. The relevant remote readings are within the margin of \S\,\ref{sec:13-3}. No previous priority preempts the true terminal by \S\S\,\ref{ch:10}, \ref{ch:12} and \ref{ch:14}.

It remains to justify the order assumption of \S\S\,\ref{sec:15-3}--\ref{sec:15-4}. An actual shift greater than \(e_t\) would have continued past \(r\) on the same extension. At equal shift, consider a deep use. Its actual right is native. The estimate following \eqref{eq:16-2} rules out a foreign response. If the native test succeeded, \eqref{eq:16-4} with \(a_X^*\) the true displacement would give \(|c_t-c|<P_{\angle}/20\). But \(r-c\ge10Y_s\) and \(r-c_t<q\). Thus a successful competitor on a deep or unshifted use has a strictly later lift.

\subsection{Data on an earlier extra right}\label{sec:16-5}

Let \(c=p+a_f^*+J_f\), \(J_f=e_fS\), \(0\le e_f<e_t\). Only a right of type \(\mathsf E'_i\) or \(\mathsf E'_o\) remains by \S\S\,\ref{sec:15-3}--\ref{sec:15-4}. Its extension must agree with the departing phased word since \(r-c>S/2\) and the overlap is longer than \(2d\), even when an ordinary left has displacement below \(M_1\). An earlier unshifted extra left agrees on the relevant necklace by its periodic suffix of length at least \(2Q_0\) after \(p+M_2\). The stronger onset test at the candidate then forces the declared bit to be one, hence excludes an outer left by \S\,\ref{sec:15-1}. So an earlier left can be ordinary, positive on \(A\), or inner on \(A\).

At either unshifted extra right take the break \(r\) of its own extension and every positive nearest integer \(d'\) to \((r-c)/S\). Write \(y=Db+\beta\) for the signed right summand. Whenever \(|r-c-d'S|\le500Y_s\), compute \[
          j'=c+y+K_1,\qquad \delta'=\zeta(j'+d'S)-\zeta(j') .      \tag{16.6}\label{eq:16-6}
\] Use this difference for the address and phase prohibitions below. Since \(|y|<P_{\angle}\) we have \(c\le j'\le c+2d\) and \(|j'+d'S-r|\le505Y_s\). Both queries are unilateral. The separate projected-report prohibition in \S\,\ref{sec:16-7} does not need the \(500Y_s\) cutoff.

In a genuine earlier competition \(d'=e_t-e_f\) satisfies the stated bound by \S\,\ref{sec:15-4}. We have \[
          j'=j+J_f+w,\qquad |w|\le3P_{\angle},\qquad
          \operatorname{dist}_{P_{\angle}}(\delta',\delta_t)\le4D .  \tag{16.7}\label{eq:16-7}
\] Indeed \(\zeta(j+J_f)=\zeta(j)\) by the deep translation of \S\,\ref{sec:13-4} when \(e_f>0\), and by \(J_f=0\) otherwise. Apply the displacement bound of \S\,\ref{sec:16-4} at the two ends with common displacement \(w\). The end near \(j+J_t\) need not be on the original phase.

On the intended unshifted agreement \(j'=j\) by \S\,\ref{sec:7-2}. The break is fixed, and the cuts vary by less than \(P_{\angle}\). Hence there are at most two values of \(d'\) and \(\delta'\) over this family. Apply the two difference tests below to every right guard witness consistent with the right tag and summand. On a match the digit sums are in range for every such witness. The estimates therefore bound losses even for this universal test.

\subsection{Vetoing a foreign candidate at an earlier disagreement}\label{sec:16-6}

Let \(h\) be the actual right tag's address index, \(z_h\) its signed right vector on the address digits of \(A\), and \(Z_h=z_h+d_{\rm addr}(\delta')\). Reject on any one of \[
        Z_h\in(D^+)^{m_Q},\qquad Z_h\in(V^+)^{m_Q},\qquad
        Z_h+A_f\in(V^+)^{m_Q}\quad\text{for some }f\in I,\ f\ne h .
                                                                    \tag{16.8}\label{eq:16-8}
\] The second test is redundant because \(V^+\subseteq D^+\). We display it to identify the positive-left case.

Suppose a foreign candidate succeeds at an earlier actual contact. Its proposed positive left is native on \(A\) and has all address digits zero. In the earlier contact \(\zeta(p)\) is within \(101D\) of the sum of its two arithmetic witnesses by \S\,\ref{sec:7-2} and the deep translation if needed. Thus the earlier left address vector added to \(Z_h\) belongs to \((V^+)^{m_Q}\). To see the errors separately, the candidate test costs \(r_1\), replacing the digits of \(\zeta(p)\) by the digit sums of the actual witnesses costs at most 302, and replacing the digits of \(\delta_t\) by those of \(\delta'\) by \eqref{eq:16-7} costs at most 302 more. Their sum is less than \(r_2\).

For an ordinary left the earlier contribution belongs to \(U^{m_Q}\), forcing the first rejection, and for a positive left it is zero, forcing the second. For an inner left it is \(A_f\), forcing the third unless \(f=h\). In that last case the right cannot be outer, since the index sets are disjoint. The actual angular tags agree because the inner index is the full concrete inner tag and the role is passive in the fine calculation.

For the cost on the intended agreement, \(Z_h=z-A_h\) with \(z=d_{\rm addr}(\zeta(p))+d_{\rm addr}(\delta')\) by ordinary sums. Every rejection implies \eqref{eq:16-1}, using the dummy zero index in the first two cases. At most 41 indices are lost per difference and 82 in total. On the inner module discard each copy number associated with any lost concrete inner tag. There are at most 82 such numbers, even if many tags use a copy number. On the outer module first select one surviving index among the 1000, independently of the concrete realizations.

\subsection{Vetoing a native candidate at an earlier disagreement}\label{sec:16-7}

For \textbf{every} positive nearest integer \(d'\) of \S\,\ref{sec:16-5}, consider first a single address \([d']_L=A(X)\) or a nonzero difference \([d']_L=A(X)-A(F)\) with \(X\ne F\). The cases are disjoint, and the indices unique. Use the test only for \(X\) specifying the present necklace. Find the unique gap \(c_t\) in the last \(q\) gaps through \(r\) with the phase of \(X\). Form \[
                        \widehat p_{\rm tr}=c_t-d'S-[d']_{m_X}.
\] When \(|\widehat p_{\rm tr}-c|<P_{\angle}/10\), apply the projected-report rejection of \S\,\ref{sec:14-4} at this point. Only the coarse part matters here, since the right is passive.

At an actual earlier unshifted left \(d'=e_t\) reads \(a_X^*\) correctly. At a shifted one of different index \(F\ne X\), \eqref{eq:11-2} gives zero for the earlier lift modulo \(m_X\), so the length is again correct. Thus \(\widehat p_{\rm tr}=\widehat p+J_f\), within the tested range by \eqref{eq:16-4}. Its scalar is the true one at \(\widehat p\) by \S\,\ref{sec:13-4}. On an angular mismatch \eqref{eq:14-5} forces the rejection exactly as in \S\,\ref{sec:14-4}. Across the intended unshifted family there are at most two readings of \(d'\), each yielding at most one scalar. They fit in the budget \(K_f\).

Finally, for every difference computed in \eqref{eq:16-6}, let \(\beta_0\) be the phase of the actual right and \(b_{\beta_0}\) its signed right contribution in that phase digit. Reject if \[
                    \operatorname{dist}_{b_Q}\bigl(b_{\beta_0}
                         +d_{\beta_0}(\delta'),0\bigr)\le r_2 .     \tag{16.9}\label{eq:16-9}
\] This covers in particular the remaining case \([d']_L=0\). Here \(e_f>0\) and the earlier positive tag is precisely \(X\) by \eqref{eq:11-2}. Its phase \(\alpha\) at \(c\) is \(\beta_0\) by agreement on the common continuation. Its left phase entry is zero. The same estimates as for \eqref{eq:16-8} now show that \eqref{eq:16-3} forces \eqref{eq:16-9}, without trying to subtract private residues of two lifts of the same tag.

On a desired extra agreement \(b_{\beta_0}\) is the fixed digit of \(\zeta(p)\) less the selectable left value of \S\,\ref{sec:16-1}. Each of the two possible differences excludes at most one value, by their spacing and the radix. There are twenty choices. Select one surviving phase value, an outer address index if appropriate and a spare primary before requesting the realizing tags. All the estimates are simultaneous since the possible scalars and differences have already been bounded over the whole family. The first test of this section requires distinct \textbf{reported} spares, while \eqref{eq:16-8} costs concrete inner tags.

\subsection{What is verified on agreement}\label{sec:16-8}

Compare the two words of \S\,\ref{sec:14-5}. On either word an ordinary agreement precludes a competing small terminal by \S\,\ref{sec:15-3}. At a deep positive agreement the same follows from \S\S\,\ref{sec:15-4} and \ref{sec:16-4}. A terminal at a common lift and a deep placement at that lift are incompatible. At an unshifted extra the candidate must use the native necklace of the extra, by overlap. On an outer agreement it cannot have the required onset and \(I=1\). It remains to compare the two words at an inner agreement.

Use coordinates relative to the cut \(c\). On the two words the intended and the actual left displacements need not coincide. Nevertheless the common right summand \(y\) gives \(s_p=c+y\) and \(j=s_p+K_1\) on both. The two readings from \(j\) agree because the common extension covers \(j\) and the future from there is shared. The break \(r\) is the same in these coordinates. The tag fixes the phase at \(c\) and the bit declared in \S\,\ref{sec:15-1}. Thus the conjunction of \(I=1\) and the onset through \(r\) has the same truth value. This conclusion uses the bit even when it is false.

By \S\,\ref{sec:13-4} the suppression decision is common. The span \(r-s_p\) is the same, hence so are the proposed \(e_t,X,a_X^*\) and both parts of \eqref{eq:15-1}. On success the length condition \(n_*>100Z\) ensures a single interval \eqref{eq:13-9} on each word by \S\,\ref{sec:13-6}. Shorter spans cannot supply a small candidate without the same count test. We can therefore impose the actual interval test without requiring a suffix to detect an earlier left endpoint.

For \eqref{eq:16-2}, both readings at \(j\) and \(j+J_t\) are fixed by the common suffix and the delayed grid. The first has the margin \(K_1\) from \(s_p\), and the second is within \(300Y_s\) of the common break and allowed by the suppression test. Hence \(\delta_t\) is the same. The left contribution to \(d_A(\zeta(p))\) is fixed on all required digits. The inner auxiliary field fixes the orientation, comparison and phase digits, and the concrete inner tag fixes the address on this native block. The right contribution is fixed by the common right summand and tag by \S\,\ref{sec:16-3}. On agreement the digits are exact sums. Thus the entire vector \(G_A\) is the same even though the untruncated number \(\zeta(p)\) could differ. Foreign tests and the phase check \eqref{eq:16-3} consequently agree.

In the native alternative the last gap \(c_t\) of the indicated phase and \(\widehat p-s_p\) are fixed by the common data. As in \S\,\ref{sec:14-5} the top and projected reports at \(p\) agree. So \eqref{eq:16-4} is simultaneous, and on success \eqref{eq:14-5} uses the same nearby grid reading on both words. The bare tile at \(c_t\) agrees as well. The two words therefore give the same prescription or both omit it. On success \eqref{eq:16-5} gives the same directed point relative to the cut. In this argument one compares the prospective instructions before applying their tuple selectors, which are handled by \S\,\ref{sec:4-9}.

Combining \S\S\,\ref{ch:14}--\ref{ch:16}, a true terminal supplies the direct prescription of the two actual offers. No earlier angular disagreement can be displaced by a terminal instruction, and the competing instructions on an agreement can be checked using the donor. We have made no assumption yet about when a direct instruction can be executed.

\sourceNote{\emph{Lean references.} Guard digits\firstsource{112}, address construction\firstsource{113}, same inner tag\firstsource{114}, budget\firstsource{115}, small rule\firstsource{116}, arbitration\firstsource{117}, declaration\leansource{104}, native block\firstsource{118}, agreement\firstsource{119}.}

\section{What the high tests supply}\label{ch:17}

We assemble \S\S\,\ref{ch:7}--\ref{ch:16}. The main conclusion concerns two words. A physical right is selected on a complete reference word, called its \textbf{donor}. Another prefix, followed possibly by whole pads, may meet that right. The directives on the resulting word must then give the response offered by the right or agree with the calculation on its donor. The distinction matters because the directive actually computed at a visit need not be the one offered there.

\subsection{Angular interface}\label{sec:17-1}

Use the following hypotheses.

\begin{itemize}
\tightlist
\item
  At an origin \(p\) on the mathematical line we have a live next default visit \(u=N(p)\) and enough width to complete the observations of \S\,\ref{ch:4}. At a physical cut \(c\) assume the protected margins of \S\S\,\ref{ch:11}--\ref{ch:13}. We use the default step through \(u\) before considering whether a payment will intervene.
\item
  A direct instruction has the finite alphabet of \S\,\ref{sec:4-1}, including the two values \(x,y\in V\) and a clearance bit. At every physical offer impose on each arm all the unilateral tests for that arm's role in the direct instruction. Those tests still apply if its partner is of a different family. The direct instruction at a meeting uses the prescribed left fields of the left offer and the prescribed right fields of the right offer.
\item
  At an intended placement use an unchanged interval with the clearances of \S\,\ref{ch:11}. For a long support encountered on failure of an ordinary test assume \(\ell\ge p-2\Delta\) and \(\Theta(n)<1000\). The later application will justify the required margins and the absence of an intervening hard support. Prescribe a finite number \(s_0\) of requests of the form \eqref{eq:11-1}, with common references as there. At all the \(A_h\) trials use one direct instruction with fixed numerical claims and clearance bit. The individual residue targets may vary by spare.
\item
  Additional fields common to an agreeing tag must fit the order of choice in \S\,\ref{sec:17-4}. The values to be sent must be fixed independently of the arithmetic choices still to be made. A field asserted by an arm needs the corresponding check on that arm. This applies in particular to the history data of \S\,\ref{ch:25}.
\end{itemize}

Here are the four conclusions we use.

\textbf{(a) Action by the next default visit.} The observed word determines a directive, a possibly directed starting point and a function \(F_p:M\to V\) giving the correction at \(m\ge u\) as \(F_p(g[u,m))\). Here \(g\) is the ordered product of the structural tape. The data, including the first visible site and the rank of the counting site \(u\) from \S\,\ref{sec:13-4}, are determined by \(u\). If the first visible site is unavailable by \(u\), retain the computed fields as in \S\,\ref{sec:18-1} and disable this application. The calculation of the fields does not use the incoming observer.

\textbf{(b) Forced action.} At a marked high-high seam or a true terminal, the calculated instruction is the direct combination of the two offers with \eqref{eq:14-1}. This holds also at an unmarked unshifted or deep angular mismatch, and at a deep informed angular agreement with different low tags. Its first visible site is \(a_c\) of \eqref{eq:13-5}. The first counting site \(u\) is an entry of \eqref{eq:13-6}. Consequently, whenever the numerical input agrees with the left claim and the instruction pays, its output is the right claim.

\textbf{(c) Verification on agreement.} On a remaining high-high contact compare the donor to the actual word, with all data taken on their respective structural lines. There are two possible outcomes.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The calculation on the actual word gives the offered direct instruction with ordinary start and the required action.
\item
  The two calculations have equal ordered products from their origins to their next default visits, equal directives, and identical correction functions. The next default visits, first visible sites and tests of availability agree after translation by the displacement of the receiving gaps. The common high tag certifies equality of the additional fields checked on its two \textbf{left} occurrences, the donor's and the actual one. Their unbounded prefixes can differ.
\end{enumerate}

For the \(A_h\) family the test must cover a list of possible replays. Each may use either outcome. We need the conclusion on the true replay only. On the periodic and extra families the local replay is exact.

\textbf{(d) Existence.} At the intended placement one can realize a family of agreeing positions, one per request, separated by more than \(2k_0\), satisfying the microscopic tests and all the arithmetic and replay requirements just described. Within a chosen family the first site \(a_c\) for the offered bit is common. The detectors in \S\,\ref{ch:20} will still have to leave a usable position. If a whole family has to be replaced by an extra family, its instructions and residue requests can be chosen afresh. The numerical input and desired output can be retained.

\subsection{Proof of the action assertions}\label{sec:17-2}

\subsubsection*{The two products}

Use \S\,\ref{sec:14-1} in its stated order. The rule is a finite function on the trial tuple and its flags. If a proposal fails its tuple condition continue to the next, using the table of \S\,\ref{sec:4-1} if none succeeds. Compute the tuple \(v\) and final entry \(z_u\) on \textbf{letters alone}. They give the letter product \(\Pi(vz_u)\). Keep separately the actual structural product \[
                             r_p^*=g[p,u)
\] with all its ordered stamps. Use the first arrival at each gap, so a stamp there belongs to the step leaving it. The two products can differ.

Let \(b_v(z)\) be the resulting function on final entries, after testing the flags. For a direct prescription it is \eqref{eq:4-7}. For the table without a prescription it is the chosen row of \eqref{eq:4-2}. The directive has claims \(x,y\). Test the identity \[
                      x\Pi(vz)+b_v(z)=y \quad\text{for every }z .
\] If it holds set \(F_p(h)=y-x(r_p^* h)\). Otherwise for \(z_u=(a,\varepsilon)\) set \(F_p(h)=b_v(ah,\varepsilon)\). Both tests and the two formulas are finite. A prescription, or even a table answer satisfying the identity, therefore has the direct numerical effect with the \textbf{true} linear part. If the interval has no stamps, \(r_p^*=\Pi(vz_u)\) and the first formula gives exactly the table correction as well, by substituting \(z=(ah,\varepsilon)\). For comparison across a later stamp we will use equality of both ordered and letter products on the common tail.

The priority inputs and their suppressions are determined by \(u\) by \S\,\ref{sec:13-3}, including the interval observation of \S\,\ref{sec:13-6}. The rank test of \S\,\ref{sec:13-4} and these calculations prove (a).

\subsubsection*{The forced cases}

The mark rule always has priority at a genuinely marked high-high contact by \S\,\ref{sec:14-2}. An actual terminal supplies the unique prescription by \S\,\ref{sec:14-3} or \S\S\,\ref{sec:15-2} and \ref{sec:16-4}, and its actual left passes the selector. The earlier \(\mathscr J\) test does not interfere there, by \S\,\ref{sec:10-6}.

At every other angular disagreement the exclusion lists bar \(\mathscr J\). The large-period terminal priority cannot replace this disagreement by \S\,\ref{sec:14-4}. A small candidate at a later lift is excluded by \S\S\,\ref{sec:15-3}--\ref{sec:15-4} and \ref{sec:16-5}--\ref{sec:16-7}. The same lift in a deep case is excluded by \S\,\ref{sec:16-4}. A longer actual positive shift could not have passed an earlier natural break. Hence the final angular rule applies. Different coarse tags give both true primaries by \S\S\,\ref{sec:2-6} and \ref{sec:7-7}. For an ordinary reported left the true tuple belongs to the prescribed set by \eqref{eq:7-3} and the row tests. For a late left its true selector succeeds. If only the fine tags differ the prioritized fine report supplies the common required instruction by \S\,\ref{sec:7-7}.

On a deep informed agreement with different low tags, \S\,\ref{sec:10-6} instead forces \(\mathscr J\) itself. The agreed high fields verify the two exclusion lists before using any low equality. The selector succeeds, and this case is also direct. The first site in all these cases is \(a_c\) by \S\,\ref{sec:13-4}. Here clearance transfers the pick from the directed point to \(c\), or from \(s_p\) to \(c\) after translation by a deep lift. This proves (b).

\subsubsection*{Agreement on two words}

Compare the right's donor with the actual splice. Use positions relative to the receiving gap \(c\) on each word. In this comparison the same angular tag and the same right summand \(y_{\rm ang}\) may be paired with different arithmetic lefts. On an informed agreement we are now entitled to the actual low agreement, including the tests on the crossing support. On a plain agreement its status is empty even with unequal low tags. The same holds on the unshifted agreements. By \S\,\ref{sec:12-5}, after the forced cases have been removed, both intervals from the respective origins to \(c+10P_{\angle}\) are free of marks. The two calculations have a common suffix of observations at positive offsets by \S\,\ref{sec:13-4}. Their next default visits are translated copies of each other and lie beyond \(c+10P_{\angle}\).

First compare the priority rules \textbf{before} applying the individual tuple conditions. On each word \eqref{eq:7-1} gives \(s_p+eS=c+y_{\rm ang}\), taking \(e=0\) on an unshifted arm. The coarse and fine reports agree by \S\,\ref{ch:7}, including the reports not used by the final rule. For \(\mathscr J\) apply the single-interval conclusion of \S\,\ref{sec:13-6}. On an unshifted or plain arm, \eqref{eq:10-4} gives the exact second projection from the translated scalar position. On an informed agreement \S\,\ref{sec:10-4} gives the test by its low fields and the true offset. The candidate and its exclusions are thus common. For the terminal choice use \S\S\,\ref{sec:14-5} and \ref{sec:16-8}. They also transfer absence, even if an earlier prescription might win on some tuples. A directed point at a terminal is described relative to the common break, so directions are compared by the same translation. The mark rule does not intervene here.

Take the intermediate endpoint \(a=c+10P_{\angle}\). This choice is important. The two sides need to check the local replay only on the first \(30P_{\angle}\) letters after the cut, although \(u\) can be arbitrarily farther away.

\begin{itemize}
\tightlist
\item
  At an ordinary offer the left supplies the prefix, bit and any required period certificate of \S\S\,\ref{sec:4-6}--\ref{sec:4-7}. The right's donor requires the following of all replays with those fields and the allowed caps, through \(a\). Either the answer equals its own, including the final entry and function on final entries, or the answer gives the offered directive with ordinary start and satisfies the identity above \textbf{for every final entry}. In these tests each replay applies every selector with its own flag values. The true alternative on the splice belongs to the tested list by left verification and the common right letters, using \S\,\ref{ch:7}. In the \(P_i\) case the exact reconstruction suffices.
\item
  At a late offer use the split data and the verification in \S\S\,\ref{sec:4-9} and \ref{sec:15-1}. The left checks its data on the entire actual displacement, including the whole lift when present. The right completes the product to \(a\) and verifies compatibility with all arithmetic lefts of that tag. The same data work on the splice. This yields the exact alternative.
\end{itemize}

To extend past \(a\), multiply the monoid component of the final entry by the common \textbf{letter} product from \(a\) to \(u\). Its bit is unchanged. A direct identity remains valid. In the exact alternative the letter products to \(a\) agree. Each also equals its own structural product to \(a\) by absence of marks there. The structural products from \(a\) to \(u\) agree by the common suffix, with no restriction on later stamps. Thus \(r_p^*\) agrees and both definitions of \(F_p\) give common functions in their respective cases. Finally \S\,\ref{sec:13-4} gives equal first picks relative to \(c\), including when a directive prescribes a different start from that offered, and the same test of whether this pick is reached by \(u\). This proves (c).

\subsection{Proof of availability}\label{sec:17-3}

\subsubsection*{Selecting an ordinary family}

Fix the offered direct data, including the numerical claims and the bit of \S\,\ref{sec:13-4}, before selecting a trial. Fix also the early label of \S\,\ref{sec:17-4}. There is no priority for marks on this intended unchanged interval. The possible \(\mathscr J\) and terminal instructions and the final angular report are fixed before using them on a tuple. In particular we cannot drop a selector just because it will fail on the intended tuple.

If all levels are small, consider all \(A_h\) together. The set prescribed by an ordinary comparison has at most \(|\mathcal A|C_{\rm row}\) centers by \eqref{eq:7-4}. In place of this set the last report can give one selector for a late left. At most two further selectors are needed, one for \(\mathscr J\) and one for the terminal. Thus the allowance \[
                             |\mathcal A|C_{\rm row}+3
\] for centers or prefix selectors suffices. By \S\S\,\ref{sec:4-1} and \ref{sec:4-9} each such exception costs at most two trials. Select \(h\) as in \S\,\ref{sec:4-8} with these exclusions. Every different replay in the tested union for that band has the offered direct instruction with ordinary start and the identity of \eqref{eq:4-2} for all final entries. The replays with unchanged prefix that use exact comparison have unchanged relevant flags and final entry by \S\,\ref{sec:4-6}. If some level is nonsmall, take the first such level for \(P_i\). Its certificate and the lift calculation of \S\,\ref{sec:4-7} give exact agreement. In either case we have the property in \S\,\ref{sec:17-2} for the entire band before choosing the actual arithmetic witnesses.

Use the uniformly bounded probes of \S\S\,\ref{sec:13-6} and \ref{sec:14-4} to choose the lists for \(\mathscr J\) and a reported spare outside the forbidden set. Include the fine exclusions and the comparison fields of \S\,\ref{sec:14-3}. Fix the guard contribution by \S\,\ref{sec:16-3}, then make the remainder and phase choices of \S\,\ref{sec:11-3} separately for each spare request. The rows are taken over all the permitted displacements in the resulting band, with this offset. In the \(A_h\) case the fine label can be chosen using \S\,\ref{sec:7-7} before requesting the concrete coarse realization. For \(P_i\) the certificate uses a period less than \(d_i\) and can be included as auxiliary data of that module. The uniform estimates and separation in \S\,\ref{sec:11-3} give the requested positions.

\subsubsection*{Replacement by a whole family}

Test every selected ordinary position for the prohibitions in \S\S\,\ref{sec:11-5} and \ref{sec:15-3}. If they all survive we are done. If \textbf{one} fails, take the phased interval it supplies. On a small period use the whole unshifted band if the count or the backup test prescribes it, including on a loss to \eqref{eq:15-4}. Use \(\mathsf E'_i\) or \(\mathsf E'_o\) according to \S\,\ref{sec:15-1}. In the other cases use the entire positive family. It then has \(n\ge30C\) and on a small period the backup test has failed by \S\,\ref{sec:15-5}. Choose the clearance bit and requests for the new family as in \S\S\,\ref{ch:11} and \ref{sec:13-4}. They need not be the ones for the discarded ordinary positions.

The phased interval supplies the margin on both sides throughout the relevant band. For each spare use \S\,\ref{sec:11-4} to prescribe the phase and the required displacement congruences. This fixes the split product and the data verified by \S\,\ref{sec:4-9}. In making this choice before the concrete tag exists, use the actual saturation on the periodic word. It keeps products the same through the whole band of the given class. At a physical comparison the two pieces are checked at the actual split. On an inner extra the variation permitted below the ordinary levels is by multiples of \(q\tau\), which suffices by \S\,\ref{sec:15-1}. On the outer and positive roles the full cap is available. This also gives the simultaneous opposite rows of \S\,\ref{sec:4-9}.

For the unshifted extra choose the bit of \S\,\ref{sec:15-1} and apply \S\S\,\ref{sec:16-6}--\ref{sec:16-7}. The reported spare, phase knob, outer index when needed, and at most 82 lost concrete inner tags are paid for separately. Thus a surviving unshifted family gives all the required agreements.

\subsubsection*{The order for positive placements}

Here the full aligned count \(n\) is fixed. Before choosing a numerical split or an angular realization do the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Choose the exposure group by \S\,\ref{sec:15-5}, avoiding the count exclusion of Section~\ref{ch:9} and, for a failed backup test, the single further group if necessary. Choose the color center in \S\,\ref{sec:9-2} which works uniformly for the bottom lifts at this \(n\). These choices concern the count comparison digits.
\item
  Independently choose the group and color of \(\mathscr J\). In particular on an informed placement reserve the \textbf{one} possibly occupied group of \S\,\ref{sec:10-4}, read from the preliminary active low report on \(n\) itself. In addition, the coarse angular report on \(t(p)\) excludes at most two groups by \S\,\ref{sec:10-5}. The fine signal excludes only colors. Thus at least five of the eight groups remain. In any such group the two angular lists exclude at most eight of the 1000 colors. This pays for the occupied group once. It has no effect on the exposure-group choice in item 1.
\item
  The right lists needed in the new primary are obtained from the fixed scalar and break by \eqref{eq:10-9} before choosing a position. The plain or informed type is fixed by the count. With the right response fixed, take the guard and phase contributions as in \S\,\ref{sec:16-3}. The angular agreement can now be requested. For each resulting concrete angular tag the low clock meets \eqref{eq:11-2}, the full position residue, its own agreement data and the age bounds by \S\S\,\ref{sec:9-9}, \ref{sec:10-3}--\ref{sec:10-4} and \ref{sec:11-4}. At this point the low name can also carry further finite data depending on that angular tag, as in \S\,\ref{ch:20}.
\end{enumerate}

In \S\,\ref{sec:14-4} at most four concrete positive angular tags are lost, over the two possible roundings \textbf{together}. On a small period the same bound holds after the exposure choice by \S\,\ref{sec:15-5}. One needs fresh angular tags here. Varying only the low realization of a single angular tag would not justify the bound.

\subsubsection*{Separation}

Each request independently has a supply of positions after the indicated exclusions. Distinct concrete angular copies yield distinct positions by \S\,\ref{sec:7-11}. Even with different lifts, equal positions give equal nominal displacements since these lie in an interval of length less than \(S\). In choosing positions successively, each previously chosen one precludes at most \(4k_0+1\) others within distance \(2k_0\). The reserve in \S\,\ref{sec:17-4} therefore suffices, including when the prescribed residue targets vary from spare to spare. This proves (d).

\subsection{Simultaneous size conditions}\label{sec:17-4}

We give an order of construction. Some constants, including the bounds in \S\S\,\ref{ch:19}--\ref{ch:21}, are fixed later in the exposition. They must be available at the places specified here. With \[
                    R=100g,\qquad Y_s=100R,\qquad
                    \Delta=10^9R
\] the ratios \(R/g\) and \(\Delta/g\) are known before \(g\). By spacing, a window of cost \(A\) contains at most \(2+\lceil A\Delta/g\rceil\) sites. In particular \(\lfloor301\Delta/g\rfloor+2\) slots suffice in \eqref{eq:13-6}. Thus these alphabets can be fixed by absolute bounds even though the lengths of the intervals of letters are not yet known.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Before the trials.} Fix the finite monoid and observer, their saturation exponent \(\tau\), the direct instruction alphabet, and the counts of requested spares and comparison channels. The extra early label can be any fixed finite type at this stage. For \S\,\ref{ch:25} use the observation there together with the phase of \(c-p\) in the comparison tables. The requested residues of \S\,\ref{ch:19} supply this phase in common for a whole family. The label need not include the actual periods, orders or letters of a later trial. Fix the product \(m\) of the exact position moduli. Use the bounds \(100,105\) of \S\,\ref{sec:7-3} for the physical and angular errors, respectively. Choose \(n_{\rm ang}\) by \S\,\ref{sec:4-1} with \eqref{eq:7-4} and the selector allowance of \S\,\ref{sec:17-3}. Use \(n_{\rm ang}+4\) reporting modules, one for \(A\), one for each \(P_i\) and one for each of the three extra families.
\item
  \textbf{Before the fine order.} Write \(L_b=2m+m^2\) and \(K_f=2(L_b+1)\) as in \S\,\ref{sec:14-1}. We may budget \(K'=100(m+2)^3\ge K_f\) inspected scalars, with \(10K'+100\) distinct spare primary values. These are separate from the \(s_0\) physical requests. Specify the early data, including the fine projections of \S\,\ref{sec:7-5}, the two kinds of group and color fields, the lists of \S\,\ref{sec:10-3}, and the common early label. Include the indicated prefix, bit and rows needed on a fine directive. No complete period certificates or realized guard fields are required. Use the stride \(b\) of \S\,\ref{sec:11-1} and the fine construction of \S\,\ref{ch:7}, including the phase and band tests. This fixes \(d_*\).
\item
  \textbf{Before the coarse modules.} Choose \(B_m,k_0,m',m'',D,Q_0,\tau_0,k\) in \S\S\,\ref{sec:11-1} and \ref{sec:11-5} in that order. Include the visibility bound \(L(B_m)\) when choosing \(k_0\). The common phase order \(\Phi\) of \S\,\ref{sec:16-3} can now be fixed. Give the coarse report separation through \(2k+9\) as required by \S\,\ref{sec:14-2}, increasing the digit tolerance as in \S\S\,\ref{sec:2-8} and \ref{sec:7-11}. This does not change the error budget in \eqref{eq:7-4}. Use \(L_b^2\) selectable reporting digits in addition to the earlier requirements. A sufficient number of concrete copies for each request is \[
            \max\{82,k_0+3b+1\}+s_0(4k_0+1)+1 .
  \] The maximum applies because the extrapolation cost on \(P_i\) and the extra-family losses are on different alternative supplies. No simultaneous payment of these losses on one supply is used.
\item
  \textbf{Building the modules.} Specify the full coarse primary alphabets of \S\S\,\ref{ch:2} and \ref{ch:7}. Use the actual small necklaces and phases only through \(Q_0\). Above this cutoff use the single large class and offset \(\le12b\) of \S\,\ref{sec:11-2}. Use the guard alphabet of \S\,\ref{ch:16}, with \(r_1\ge1000\). Build the inner module first in the construction order of \S\,\ref{sec:2-6}. It now determines the address dimensions of \S\,\ref{sec:16-2}, so we can finish the lower block with its top digit of radix three. All subsequent auxiliary alphabets may depend on the entire resulting order. We need no field indexed by all the concrete tags of its own module.
\item
  \textbf{Physical order.} Use the ordinary stages of \S\S\,\ref{sec:2-8} and \ref{sec:4-2} with \(F=M_m b\). Impose the lower bounds in \S\,\ref{sec:11-5}, in particular \(d_i>10^4Q_0\) at every stage and enough room for \(B_{\rm pad}\) and the microscopic searches. The multiple \(T_i\) must include all the requested phase divisors, obtainable with the factorial choice in \S\,\ref{sec:2-8} using \(B_*=\tau d_i F\). Include each period certificate in its own \(P_i\) module after choosing \(d_i\). Choose \(w_i\) for the resulting band before choosing \(\widehat B_i\) and the subsequent observation widths. Pad each ordinary order by the required phase modulus. After all ordinary observations choose the two onset cutoffs. Place the previously built inner module physically above the ordinary ones and use the other two late modules with the full ordinary cap information available. Finish the padding in \S\,\ref{sec:11-5}. This determines \(N,P_{\angle},H,K_1\). All these choices use only a finite recursion of length fixed before the fine construction.
\item
  \textbf{Geometric and count parameters.} Choose \(d\) with \(g=d+1\) as in \S\,\ref{sec:11-5}. The radius \(61g\) and the additional shift by \(d\) fit within \(R\). The general length bound \(L(g)\) is needed later for the exterior estimates of \S\,\ref{sec:28-3}. Take \(S\) as in \S\,\ref{sec:11-4} with the lower bounds in \S\,\ref{sec:11-5}, and form the addresses and private moduli \eqref{eq:11-2}. The small count channels, position moduli and parameters of \S\S\,\ref{ch:9}--\ref{ch:10} may now use the complete angular data. Choose the later order \(W\) with the additional periods of \S\,\ref{ch:27}. In particular the moving low name can be selected after the angular tag while realizing the supplementary fields of \S\,\ref{ch:20}.
\end{enumerate}

To make the last step valid it will be important that the histories used by the high labels have the bounded projections of \S\,\ref{ch:25}. A full finite control for evaluating an actual prefix can have much larger size. Its number of states is not an input to the early alphabets in this list.

\sourceNote{\emph{Lean references.} Selector budget\firstsource{120}, family choice\firstsource{121}, settlement\firstsource{122}, placement lists\firstsource{123}, group choice\firstsource{124}, extensions of a replay\firstsource{125}, comparison\firstsource{126}, physical realization\firstsource{127}, size choices\firstsource{128}.}

\section{Ordered opportunities for a correction}\label{ch:18}

The calculation on a word must make sense before a factorization is chosen. A high visit or a low incidence can propose a correction to the observer. A proposal includes instructions for the continuation and usually names a later site for the correction. We call the actual correction at the chosen target a \emph{payment}. Merely making a proposal has no numerical effect.

Suppose we splice the left test of one cut to the right test of another. In the forcing case we must show that a particular proposal wins on the spliced word. Its correction then cancels the transported input at the target. In the agreement case the calculation can make other choices. We must recover the same handoff from the two computations. Delaying the target gives time both to compare rival proposals and to see enough of a common continuation. Sections~\ref{ch:18}--\ref{ch:26} implement these two arguments.

\subsection{Positions and blocks}\label{sec:18-1}

We use the structural word and the distance \(D_{\rm a}\) of Sections~\ref{ch:12} and \ref{ch:13}. At a nonempty support \(A\) let \(u_A,v_A\) be the retained input and output. Let \(\hat\ell_A,\hat r_{0,A}\) be the nominal aligned ends obtained by undoing the two trims, each at most \(3d\) letters. Hats may be omitted on this line. Each status supplies its left incidence \(\mathsf U\), its right incidence \(\mathsf V\), or both. We call these the \emph{raw incidences}. They are recorded whether or not the support is ever used in a payment.

We distinguish the order of symbols, the letter coordinate, and the number of visits. Equal letter coordinates do not identify two symbols. In particular the gap at a coordinate is reached \textbf{before} the zero-width steps there. Take a payment due on arrival first, then use the resulting observer and control for the new proposals at that visit. Process the other symbols at the coordinate without another visit. Products include stamps in their actual order. A visit due at a bare last gap and a payment there count even with no remaining letters.

A segment runs through the first hard output, or to the end if there is none. In a segment ending at a hard \(A\), the exclusive bound for ordinary sites is \[
                     s_A^{\,0}=\hat\ell_A+100\Delta .
\] At a bare end the exclusive bound is the length in letters plus one. The hard operation is performed at \(v_A\). The gap from the bound to the output has no site. In particular, the later declaration that the support is hard cannot cancel an earlier arrival. A new segment may start with a prescribed history as in \S\,\ref{sec:23-4}. The low status that causes a hard boundary is determined independently of the payment decisions.

Start visits at the first available site of \(\mathcal F\) and use the successor \(N(p)\) of \eqref{eq:13-4}. We call the resulting list, with the following changes, \(\mathcal W\). An \emph{on-orbit} payment occurs on this default orbit. A \emph{general} payment can make the next arrival at a site strictly between the current visit and its default successor, or at the successor itself. In either case keep its classification as general and continue from the arrival. The latter convention matters for both the cache and the veto of \S\,\ref{sec:22-4}.

A block begins with a visit and includes each soft slot \(\sigma_A=v_A-100\Delta\) strictly before the next visit. Use an initial block with no high for positions preceding the first visit. The final block can be incomplete. Equivalently, label a letter position by the number of visits through it, so a visit itself receives its new label. Differences of labels count steps of \(\mathcal W\). Since \([\sigma_A,v_A]\) is site-free, a comparison using the ordinal of a slot can read it at the output. This observation does not move a numerical action or a position residue to the output.

The following bounds use the normalization of \S\,\ref{sec:13-2}.

\begin{itemize}
\tightlist
\item
  A full default step costs between 5 and 100. A shortened step costs at most 100. Each incomplete end piece costs at most 200.
\item
  An interval of cost \(b\) containing at most one shortened step meets at most \(b/5+6\) blocks. An interval of \(k\) blocks costs at most \(100(k+4)\). We justify separation of general arrivals below independently of the packing argument.
\item
  Successive slots are separated by at least 40 in cost. Thus a block has room for at most ten slots even with end conventions, and an interval of cost \(b\) meets at most \(b/40+4\) slots. Base sites can be more numerous. By spacing, and because the last \(g\) letters before each site are charged, there are at most \(2+\lceil b\Delta/g\rceil\) in the interval.
\end{itemize}

Each visit has a high opening and a forecast. At a site with a complete default step and enough trial width use the fields of Section~\ref{ch:17}. Otherwise use fixed fields. When the directed first site \(a_i\) from \eqref{eq:13-5}, computed with the instruction's own start \(b_*\) and bit, does not exist by the next default visit, the comparison position defaults to \(p_i\) and the proposal cannot pay. Keep any fields already obtained even on failure. In particular this convention does not remove a column against which another request is tested.

On an actual forcing high contact the first site is the physical \(a_c\). In a near comparison we also use the list \[
        \mathcal A(p)=\mathcal F\cap[p+\Delta+250R,N(p)] .         \tag{18.1}\label{eq:18-1}
\] It contains \(a_c\) on a physical high-high use under either alternative by \S\,\ref{sec:13-4}. At a completed historical step use the recorded next visit as the upper limit, even when that step was shortened. No historical list needs the unobserved end of a step interrupted by a payment.

\subsection{Positions of the single incidences}\label{sec:18-2}

A support carrying both incidences supplies a direct pair. Only a support carrying just one incidence needs an exposed position \(h\). In a mixed contact the other side of the cut is high. In retained letter coordinates its gap is \[
 h_A=\hat r_{0,A}-y_A q_A\quad(\mathsf U\text{ only}),\qquad
 h_B=\hat\ell_B+x_B q_B\quad(\mathsf V\text{ only}).
\] These equalities are \eqref{eq:12-5}. One age counts from the end and the other from the beginning. Forgetting that distinction would shift the positions in every comparison on a shortened interval.

The record at the output of the support gives the following information.

\begin{itemize}
\tightlist
\item
  For \(\mathsf U\) the opposite age \(y\) is exact through \(Y_0\). Otherwise we have a large flag and \([y]_{T_0}\), by \S\,\ref{sec:9-4}.
\item
  For \(\mathsf V\) the opposite age \(x\) is either exact in \([0,Z]\), or supplied with a large flag, \([x]_{T_0}\) and a record of the nominal high origin and claim, by \S\,\ref{sec:9-2}. On a true long exposure \(x>Y_0\).
\item
  An unavailable age gives a missing field. Use span zero for that field in a comparison, retaining all the other fields. Thus the default position is \(\hat r_0\) on a left incidence and \(\hat\ell\) on a right incidence. A missing field cannot certify a single pilot. A formal first partial copy of age \(-1\) in a high test does not need single-incidence service.
\end{itemize}

These are intrinsic data of the projected word. At a physical contact we will prove that the required data coincide with the physical readings. At other occurrences the calculation simply uses the fields it receives. If a search for a numerical claim has no answer, use zero in place of that claim. This convention is separate from the decision whether a proposal can pay.

\subsubsection*{A representative of a large age}

For a large age \(a\) use \[
                    a^\circ=Y_0+1+[a-Y_0-1]_{T_0}.              \tag{18.2}\label{eq:18-2}
\] For an exact age put \(a^\circ=a\). Store the span \(a^\circ q\) in letters and the exactness bit. A common bound for the spans is \[
                   b_{\rm age}=d\max(Z,Y_0+T_0).
\] Choose the minimum retained length \(L_{\rm in}\) of \S\,\ref{sec:27-2} at least this large and at least \(1000\Delta\). It can be fixed before \(W\). We will have \(L_{\rm in}\le80P_0\) on the final scales. The displacement of a long nominal high origin from the aligned start also fits in the signed range \([-b_{\rm age},b_{\rm age}]\).

Take \(Y_0\ge500R+3d\). In \(T_0\) include the tiling period \(S\), the moduli of the comparison and pilot tables, including the coarse pilot modulus, and the periods required by \S\S\,\ref{ch:9}--\ref{ch:11}. This is possible because these tables and the tiling precede the count construction. In particular no period of the full controller is being requested here. For a genuine large age, \[
         Y_0<a^\circ\le a,\qquad qT_0\mid (a-a^\circ)q .
\] Consequently replacing \(h\) by the position \(h^\circ\) calculated from the stored span preserves all signed position residues. A span at most \(3d\) on a genuine exposure is exact. This last assertion will be needed even at a test for an unintended mate.

There are two additional checks for \(\mathsf U\). By the long exposed left arm and \S\,\ref{sec:12-4}, \(u_A+1\le h_A\le v_A+3d\). Either \(h_A^\circ=h_A\) or \[
             h_A\le h_A^\circ,\qquad h_A^\circ+500R\le v_A,
             \qquad S\mid h_A^\circ-h_A .
\] In the second case all delayed grid queries needed for the translation lie in the unmarked periodic portion by the margins in Section~\ref{ch:13}. The grid translates by \(h_A^\circ-h_A\) by \S\,\ref{sec:5-2}. The two thresholds of \eqref{eq:13-5}, with the same clearance bit, give the same first site. Indeed from the earlier threshold to the later one the delay by \(\Delta\) places them in the site-free interval \eqref{eq:13-3}. More precisely, the earlier threshold is past \(u_A+\Delta+10R\), and the later one is at most \(v_A+\Delta-100R+\lfloor g/2\rfloor\). The thresholds themselves need not precede \(v_A\). Even when the position is exact and close to either end, the first site reached by this test, if present, is strictly after \(v_A\) by the post rule of \S\,\ref{sec:13-1}.

For the microscopic marker of \S\,\ref{sec:19-5}, the two positions differ by a multiple of \(q_A\). The window for this marker together with one period has length at most \(500R\). If there is a first marker strictly before \(h_A^\circ\) from \(h_A\), periodicity puts a first marker at the same relative distance from \(h_A^\circ\) within one period. Otherwise the two searches find the same marker, or both fail. In the first case both windows have been read by \(v_A\). In the second case they are the very same window. This proves invariance also for the requirement that a marker have been read by a specified later visit. The marker distance is unchanged in the first case and can only decrease in the second. Its residues, including the one in the coarse channel, are preserved. Therefore a genuine pilot satisfying the conditional coarse test of \S\,\ref{sec:19-5} still satisfies it at the representative. We only need this implication. The threshold \(5(t-h)\ge\Delta\) can cease to hold when the distance decreases.

For \(\mathsf V\) the large-age numerical test reads the nominal origin separately. It needs no grid query at the displaced position. Throughout, \(h^\circ\) is a device for comparisons and for the preceding single-position observations. It is never inserted as an extra symbol, a visit, or a place at which to sample the observer. Products through a retained interval and the state transformation of the whole interval use the actual symbols.

\subsection{Pairing the incidences}\label{sec:18-3}

In addition to a direct pair on one support, allow the following \emph{unlike pair}. Take a \(\mathsf U\)-only support \(A\) followed by a \(\mathsf V\)-only support \(B\). Require \(v_A\le u_B\), and require both opposite spans to be exact, nonnegative and at most \(3d\). There must be a letter coordinate \(h\) with \[
      v_A\le h,\quad u_B\le h,\quad
      h+y_Aq_A=\hat r_{0,A},\quad h=\hat\ell_B+x_Bq_B.
\] Call the two supports mates. For every such pair \[
 \hat\ell_B\le h\le\hat r_{0,A}\le v_A+3d\le u_B+3d
                            \le\hat\ell_B+6d.                      \tag{18.3}\label{eq:18-3}
\] In particular \(0\le u_B-v_A\le3d\). No additional nonempty support fits there, since each has length at least \(L_{\rm in}>3d\). This proves consecutiveness and uniqueness in both directions. The two roles preclude chaining. The test needs only the two records and the gap length capped at \(3d+1\). Keep every intervening step, including the full ordered sequence of zero-width steps.

At an actual \(\mathsf U,\mathsf V\) contact on different supports \eqref{eq:12-5} gives the common \(h\), the two port inequalities and the small spans on the exterior groups. The pad chain between the groups has passive status. The small spans are decoded exactly by \S\,\ref{sec:18-2}. Thus the two supports are mates. A disagreement of two low tags on the same support is instead covered by the direct pair in the count lemma.

We next exclude a false mate on either kind of mixed contact. The point is to use only the genuine side's exact small-span test. We cannot assume that an apparent mate supplies any genuine opposite age.

\begin{itemize}
\tightlist
\item
  At \(\mathsf U,\mathsf H\) a mate on \(B\) would imply \(\hat\ell_B\le h_A\), where \(h_A\) is the retained coordinate of the right cut. A later support in the pad chain is passive. For a support beyond the chain, the right guard and \S\,\ref{sec:12-4} identify its nominal start at the cut up to the common translation. In raw coordinates it would have to start at or before the right cut, with fewer than \(2d\) letters of its aligned interval before the cut. To see the latter bound, use the overlap bound of \S\,\ref{sec:8-2} at the last group of the chain, or at \(A\) if there is no intervening group. The guard precludes a separate intervening shortening which could move a more distant start into this collar. A nonempty support has at least \(90P_0\) copies, so this one would still have \(40C\) copies on the right. An ordinary right excludes that prefix. An extra right has the same phase by overlap. Its prescribed receiving age gives passive status against every opposite age in \([0,2d]\), including an added multiple of the pad period. This is precisely the small-opposite test in Sections~\ref{ch:9} and \ref{ch:12}. So \(B\) cannot be nonempty.
\item
  At \(\mathsf H,\mathsf V\) a proposed earlier \(A\) would have \(\hat r_{0,A}\ge h_B\), the retained coordinate of the left cut. The intervening pad groups are again passive. An earlier external support reaching this gap would reach the raw left cut with its aligned interval and end less than \(2d\) letters beyond it, by the left guard and the same overlap bound. An unshifted arm has the required aperiodic key in its past, incompatible with this long periodic suffix. A shifted arm has that very extension by overlap. The cut precedes the end of its first \(2P_0\) copies by the sending bound. Even adding the final \(2d\) letters leaves fewer than \(90P_0\) copies, also impossible on a nonempty support.
\end{itemize}

In particular a trim by itself is never a reason to identify two supports. In the first argument a hypothesized mate uses the \textbf{nominal} start. In the second it uses the \textbf{nominal} end.

Here is a bound on the delay of the mate test. During a default continuation, any site strictly after \(v_A\) and through \(v_B\) lies before \(\hat\ell_B+100\Delta\) by the void in \(B\). Thus all these visits lie in an interval of length at most \(3d+100\Delta\). Successive default visits cost at least 5, hence are at least \(5\Delta\) letters apart. There are at most 22 of them. In particular the finish block of a pair is at most 22 after its opening block, and by a site 22 blocks later the mate question is settled. For the latter claim, 22 visits after \(v_A\) but before the output on \(B\) would require at least \(21\cdot5\Delta\) letters. A search can also stop if the intervening gap has exceeded \(3d\) without any possible input. At a hard end the actual closing data are available. No other low opportunity interleaves a pair, although a high visit may do so.

Regardless of the outcome, the earlier \(\mathsf U\) is already an opening. Forecasts aimed at it never have to predict whether it will obtain a mate. On reading a \(\mathsf V\) record, the mate question is a past test. If a mate exists there is no new opening, even when some payment has dismissed the proposal of the earlier opening. This test uses the actual two support records across such a payment, never artificial rows from an installed forecast.

\subsection{Using the high designation at a single end}\label{sec:18-4}

\textbf{Single \(\mathsf U\).} Use \(h=h_A^\circ\) to recover the arithmetic designation of a high \textbf{right}. Write \(z_h\) for the end of the first \(DN\) positions of the tile containing \(h\). Look for a permitted right displacement \(y=Db+\beta\) of a high tag and a bit \(\iota\) such that \[
            y-\iota D\equiv z_h-1-h+\epsilon\pmod{DN},
                        \qquad |\epsilon|\le1 .
\] At the actual gap the receiving test and the tile drift bound in \eqref{eq:7-1} give this condition. It holds also at the representative by \S\,\ref{sec:18-2}. Subtracting two such congruences gives a discrepancy of at most two positions modulo \(DN\) after a correction by \(0,D\) or \(-D\). By \S\,\ref{sec:7-11} the high tag is unique, including the fine part when present. Read its response and clearance bit. Neither a left claim nor a guess about the number of deleted powers enters the test.

For the first-site search use \[
       f\big(\max(v_A+1,h+\Delta+400R+\theta)\big),
       \qquad \theta\in\{0,\lfloor g/2\rfloor\},
\] with \(\theta\) specified by this bit. The additional lower bound \(v_A+1\) is harmless by \S\,\ref{sec:18-2}. A missing age, a position outside the tape, an unavailable tag or the absence of a first site within the segment prevents ordinary service by this single. On a genuine use the \emph{same site} is obtained from the receiving side. At that site the tile reading and the threshold are fixed by the past. Indeed the threshold is at least \(\Delta+400R\) beyond the queried gap, so \S\,\ref{sec:13-3} applies even with a stamp at the gap. If there are several steps at \(v_A\) or at a later queried coordinate their order is preserved.

\textbf{Single \(\mathsf V\).} We require only the nominal high \textbf{left}'s numerical claim \(X_*\) and its origin \(p\). On the large branch the count record supplies \(p-\hat\ell_B\) and \(X_*\). Disallow an offset less than \(-\Delta\) and require the origin to be on the tape no later than \(s_B^{\,0}\). The true origin meets this bound by the onset and key requirements, since it is at most \(100R+d\) before \(\hat\ell_B\). The verified code has the correct displacement by \eqref{eq:9-2}. On the exact branch use \(h=h_B\) and seek the following witnesses.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A live site \(p\le h\) no later than \(s_B^{\,0}\), and a high left tag admitting a right partner, with permitted nominal length \(a^*\) and \(h=p+a^*+eS\) for an integer \(e\ge0\).
\item
  If \(e>0\), a valid register position for the displacement in \eqref{eq:11-2}.
\item
  No live site in \([p+2\Delta,h]\).
\end{enumerate}

For a true unshifted use \(0<a^*<g\), so the last interval is empty. For a shifted use the high arm gives a pure interval from \(p+200R\) up to at least \(h-k\), where \(k\le R\) covers the terminal marked strip of \S\,\ref{sec:12-5}. Formula \eqref{eq:13-3} excludes all sites in the stated interval. The opposite margin gives \(u_B\le h\le v_B\) on a real use. The live origin must precede \(s_B^{\,0}\), since the terminal void through \(v_B\) starts by then. This proves existence of all three witnesses.

For uniqueness, the later of two possible origins is at most \(h\) and is a live site. Hence the two origins differ by less than \(2\Delta\). Since \(S\ge5\Delta\) and \(0<a^*<g\le\Delta\), the two values of \(e\) coincide. At \(e=0\), site spacing now gives the same origin. At \(e>0\), one register contains the strictly positive nominal displacement and all others read zero. Equality of \(e\) therefore gives the same register and nominal displacement, and again the same origin. The left separation of \S\,\ref{sec:7-11} gives the tag, hence its claim.

The search is finite-state even when the distance from \(p\) to \(h\) is unbounded. Between the two marked gaps keep the length capped at \(S\) and its residues modulo \(S\) times every register modulus needed in \eqref{eq:11-2}. The remainder gives \(a^*\), and the quotient is known in those moduli. An intervening forbidden site can be marked and existentially tested. Complementation imposes its absence. The position \(h\) is at a bounded displacement from \(s_B^{\,0}\) on the exact branch. Projecting away the mark at \(p\) gives a unique answer by the preceding argument. In particular we need no unbounded list of possible origins. Any sites queried at or beyond a hard stop and through the output lie in the void, so the reading used at the hard is already settled at that output.

The numerical value read at \(s_B^{\,0}\) is \(X_*g[p,s_B^{\,0})\). For a subsequent payment at \(t\) the subtracted term will consequently be \[
                              X_*g[p,t).                           \tag{18.4}\label{eq:18-4}
\] Here \(g[p,t)\) is the ordered product from the arrival at \(p\) to the arrival at \(t\), including the intervening stamps. No intermediate correction is inserted in this product. The next paragraph supplies the geometric part of the argument that this is the real transported input on a forced contact.

\subsection{The gap before a right incidence}\label{sec:18-5}

\textbf{Gap lemma.} At a physical \(\mathsf H,\mathsf V\) contact suppose \(p\) is the true nominal visit in the retained computation. Its default successor is at least the post of \(B\) or the stop, whichever comes first. Every other nonempty output preceding \(v_B\) lies strictly before \(p\). In particular \(p\) and the opening of \(B\) have the same block number on this continuation.

We prove the assertion without using the value of the actual high directive at \(p\). Put \(u=u_B\). There are two geometric possibilities.

\begin{itemize}
\tightlist
\item
  In a direct approach \(u\le p+200R\). Disjointness puts every earlier nonempty output at or before \(u\).
\item
  Otherwise the shifted left supplies an unmarked interval \([a,b)\) with \(a\le p+200R\) and \(u\le b+R\), by the retained left view in \S\S\,\ref{sec:12-4}--\ref{sec:12-5}. An earlier nonempty support has raw end before the left cut plus \(2d\) letters, since the intervening pad groups are passive and the overlap of successive runs is less than \(2d\). It cannot extend \(2d\) letters into the shifted extension. Otherwise the two extensions agree, and the bound of \(2P_0\) copies at the sending cut, plus at most \(2d\) letters at the end, would give passive status. The shifted onset is by \(p+100R\). After the common translation, the earlier output is therefore at most \(p+100R+2d\). A possible earlier shortening outside the left guard gives an even earlier output. Here the guard is used to compare retained outputs with raw ends.
\end{itemize}

In both cases every earlier nonempty output is at most \(p+\Delta\). None can be at or after \(p\), because the last \(100\Delta\) letters up to and including such an output are site-free. Nor can a post from an earlier support be strictly after \(p\). There is no site from its slot up to, but excluding, that post. This also excludes an earlier compulsory post as an intervening visit.

If the first search \(f_1(p)\) succeeds before the stop, then \[
                        f_1(p)\ge u+\Delta-11R .
\] In the first case use its threshold \(s_p+\Delta+300R\) and \(s_p\ge p\). In the second, any earlier answer would lie between \(a+\Delta+10R\) and \(b+\Delta-10R\), contrary to \eqref{eq:13-3}. The second search starts another \(5\Delta\) later. It is now beyond the initial collar of \(B\), so by the post rule cannot return a site before its post. An unsuccessful search simply runs to the stop. No intervening compulsory post was possible. This proves the lemma. In fact at a soft right with its post before the stop, \eqref{eq:13-4} forces that very post as the next visit. At a hard right the path ends at the stop. The distance from \(p\) to the slot or the stop is at most the cost of the corresponding complete or incomplete step.

Thus an on-orbit payment cannot intervene here. A general payment in this gap will be excluded by \S\,\ref{sec:22-4}. Together these facts make \(p\) the last visit before the low opening and justify the transport in \eqref{eq:18-4}. In particular one need not show that the high request from \(p\) itself won.

\subsection{Opening and finishing a request}\label{sec:18-6}\leavevmode

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.3400}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2600}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Opportunity}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Opening}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Finish}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Target rule}
\end{minipage} \\
\midrule
High at \(p\) & high at \(p\) & high at \(p\) & high \\
Single \(\mathsf U\) & \(\mathsf U\) & \(\mathsf U\) & high \\
Single \(\mathsf V\) & \(\mathsf V\) & \(\mathsf V\) & right low \\
Pair, direct or unlike & \(\mathsf U\) & \(\mathsf V\) & right low \\
\bottomrule
\end{tabular}}\par\medskip

The middle columns determine comparison data. The last column determines what targets are permitted. For example, a single \(\mathsf U\) uses its own left claim and the high right at its exposed gap. A single \(\mathsf V\) uses the high claim just recovered and its own right packet. A pair uses only the left of \(\mathsf U\) and the right of \(\mathsf V\).

The opening or finish of a soft support is ordered at its slot and can be read from its output. At a closing hard include the true opening in the comparisons through closure. A right-only finish of an unlike pair has no new opening. No ordinary request is launched with a hard as its finish. A hard carrying only \(\mathsf U\) starts a new segment with an initial opportunity as specified in \S\,\ref{sec:23-4}. The same mate convention applies there. In particular the occurrence at the seal that is visible to earlier forecasts and the new opportunity in the following segment belong to separate calculations.

\sourceNote{\emph{Lean references.} The coordinate and mate tests are Incident ages\firstsource{129}, PortRef.Mate\firstsource{130}, the 22-block bound\firstsource{131} and ownership at actual contacts\firstsource{132}. See representative stability\firstsource{133}, microscopic readings\firstsource{134}, the right designation\firstsource{135} and the left claim\firstsource{136} for \S\S\,\ref{sec:18-2} and \ref{sec:18-4}. The gap lemma is the default step bound\firstsource{137} together with PaidV.before\firstsource{138}. The joint source\firstsource{139} implements the table.}

\section{Comparisons of ordinary requests}\label{ch:19}

Suppose \(i\) finishes before \(j\) opens. The forecast \(\mathsf T_i\) tests a row supplied by \(i\) against a column supplied by \(j\). The past test \(\mathsf C_j\) requires the negation of the same comparison. In a splice the earlier proposal can therefore be forced from the right arm, or the later one from the left arm. When the two tests apply, the proposals cannot both succeed.

A high and a low close together can share input on the wrong side of the physical cut for this argument. For these comparisons we replace the opposed signs by a priority rule. A low passing a predicate \(W_{\rm low}\) takes precedence even if its proposal fails for some other reason. Section~\ref{ch:20} shows how a high can check enough of this predicate on two separate arms.

\subsection{Units and order of choice}\label{sec:19-1}

We give simultaneous integer choices. The exact numbers are included to make clear which list lengths have to be known before choosing the angular alphabets. Fix \(K\ge10^6\). For the weak comparisons, their history, and the control of exceptional arrivals use \[
\begin{aligned}
 m_0&=10^{14}(K+10)^2,&m_h&=10^{10}m_0,\\
 M_{\rm hist}&=m_h+22,&R_l&=m_h+250,\\
 \Theta_*&=M_{\rm hist}+12000,&\eta&=1,\\
 c_*&=2\Theta_*+401,&a_0&=2\Theta_*+421,\\
 K_s&=1000(1+a_0+c_*+20),&s_*&=3(K+23).
\end{aligned}
\] Here \(K\) counts near blocks, \(m_0\) sets the packing scale, and \(m_h\) is the weak radius. \(R_l\) is a minimum age for recall of an older post. \(\Theta_*\) sets a clearance in blocks, unrelated to the top digit of a power count. The scales \(a_0,c_*,K_s,\eta\) are for thinning the exceptional arrivals. The interval \(s_*\) allows the four trials for the clearance condition of \S\,\ref{sec:24-1} in the selection of \S\,\ref{sec:24-3}.

For payment times and stored data take \[
\begin{aligned}
 \ell_{\min}&=5K_s+2\Theta_*+3+K+23+2m_h,\\
 \ell_{\max}&=100(2s_*+R_l+100000+K+(33+K)+\ell_{\min}+2),\\
 \ell_H&=100(M_{\rm hist}+\ell_{\max}+10000),\\
 L_f&=10^4\ell_H .
\end{aligned}                                                       \tag{19.1}\label{eq:19-1}
\] We will use \(\ell_{\max}+23\) for the terminal horizon and \(\ell_{\max}+23+K+1\) for the minimum maturity of a fresh high, both measured in blocks from the opening. The \(23\) allows the mate interval of \S\,\ref{sec:18-3}. The pilot and full qualification decisions have delays at most \(33+K\) and \(23+2m_h\) respectively. In particular the latter delay plus \(K\) is at most \(\ell_{\min}\). Store up to \(100\) forecast rows in each of \(L_f\) preceding blocks.

Let \(B\) be a common bound on the lists used in the comparisons, including the unions for a family of positions. These are lists of actual base sites, forecasts, columns, raw slots and tests derived from those slots. They are \textbf{not} lists of all possible states or all possible continuations. For each visible site use its one effective mathematical row or column, including the failure convention in \S\,\ref{sec:18-1}.

For definiteness set \[
\begin{aligned}
 b_*&=L_f+K+3+m_h,\qquad b'=1000(b_*+10),\qquad z_*=\Delta/g=10^{11},\\
 B&=100 M_{\rm hist}z_*+
    (2b'+2)+(2b'z_*+1)+100(L_f+1)+1 .
\end{aligned}
\] The notation \(b_*\) in this display is local. In a cost interval of radius \(b'\) around a fixed coordinate, the number of raw slots is bounded by \(2b'+2\) and that of base sites by \(2b'z_*+1\) by spacing and the charge before each site. A partial interval at an endpoint can only decrease the count. The terms \(100(L_f+1)\) and \(100M_{\rm hist}z_*\) cover the archived rows and the ranks in the recent list. The estimates of Sections~\ref{ch:20}--\ref{ch:26} fit these bounds. For example, \(100(k+4)\) units suffice to include \(k\) consecutive blocks, even with the two ends. The reverse estimate \(b/5+6\) for the blocks meeting cost \(b\) will be used only on a path with at most one shortened step in that range. The separation justifying that use in Section~\ref{ch:20} is proved in \S\,\ref{sec:22-4} without using the packing argument.

These numbers are fixed before the angular choices. In particular neither the number of concrete tags nor the count period \(W\) occurs in \(B\).

\subsection{Shift tables}\label{sec:19-2}

Take \(c_0=10B^2+10\) colors. Write \(\mathcal Z\) for the family of sets of at most \(B\) colors. We can choose one color outside the union of any \(B\) such sets. We also require two kinds of table on cyclic groups. Use a fresh modulus for each independent table, coprime to all earlier moduli and to \(2\tau\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A table \(E\) with values in \(\mathcal Z\) allows any collection of at most \(B\) demands \(z\in E(a\pm c)\) to be met by one choice of the shift \(c\). The color \(z\), position \(a\) and sign are specified separately in each demand.
\item
  A binary table \(B_{\rm bin}\) allows any set of at most \(2B\) positions \(a\) to be treated simultaneously, with \[
             B_{\rm bin}(c-a)=0,\qquad B_{\rm bin}(a-c)=1
  \] at every one of them. The bound \(2B\) covers the union of a past list with a future list.
\end{enumerate}

For the first construction use \(B\) coprime factors, each greater than \(c_0\). In a factor the residue of the argument specifies at most one color. Take the union of these choices. Give each demand its own factor, prescribing the shift there with the required sign. The Chinese remainder theorem gives the common shift.

For the second put \(b=2B\) and pad the list to length \(b\). Use \(b\) separate factors, with \(2b+1\) marked residues in each. Choose the marks so that a sum of two determines the unordered pair, repetitions allowed. For example take powers of four in a sufficiently large factor. The output is 1 if some factor sees a marked residue. In factor \(i\) put \(a_i-c=u\) for a mark \(u\). If \(c-a_j\) were marked too, say by \(u'\), then \[
                            u+u'=a_i-a_j.
\] Each \(j\) rules out at most two choices of \(u\). Some mark remains, independently in every factor. Combining the choices gives 1 on all forward arguments and 0 on all reversed arguments.

These constructions need no distribution theorem for primes. If \(P\) is the product of the factors to avoid, a new factor \(1+kP\) with sufficiently large \(k\) works. We use separate copies \(E,E',E_w,E'_w\) of the first table. All differences of positions in these tables are signed differences in \textbf{retained letters}. Translation subtracts the same origin from both positions.

\subsection{The ordinary table}\label{sec:19-3}

A high at \(p_i\) supplies an opening color \(x_i\) and a forecast \((Z_i,z_i)\) with \(Z_i\in\mathcal Z\). Its forecast position is the effective first site \(a_i\). A low opening at \(\mathsf U\) supplies a color \(u_i^c\) and a finish at \(\mathsf V\) supplies \((Z_i^V,v_i^c)\). The superscript denotes a color. The positions are respectively \(\ell_i\) and \(r_{0,i}\), taken on different supports in an unlike pair. The single opposite ends use \(h_i\) of \S\,\ref{sec:18-2}. Use the stored representative for a large span. Its table residues are the genuine residues.

This is the positive sign \(\mathsf T_i\) on a later opening \(j\). The past test \(\mathsf C_j\) requires the \textbf{negation} of the displayed entry.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1680}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2550}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2550}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.3220}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Earlier finish}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{High opening}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{\(\mathsf U\) opening}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Single \(\mathsf V\) opening}
\end{minipage} \\
\midrule
High & \(x_j\in Z_i\) & \(u_j^c\in Z_i\) & \(z_i\notin E'(h_j-a_i)\) \\
Single \(\mathsf U\) & \(x_j\in E(p_j-h_i)\) & \(u_j^c\in E(\ell_j-h_i)\) & \(B_{\rm bin}(h_j-h_i)=1\) \\
\(\mathsf V\) & \(x_j\in Z_i^V\) & \(u_j^c\in Z_i^V\) & \(v_i^c\notin E'(h_j-r_{0,i})\) \\
\bottomrule
\end{tabular}}\par\medskip

Denote block numbers by \(b(\cdot)\). A high at \(p\) is \textbf{near} a low with opening \(a\) and finish \(c\) when \[
             b(a)\le b(p)+K,\qquad b(p)\le b(c)+K .
\] This includes a visit between the two slots and a visit in the block of either. Use the weak rule below for these fresh competitors. Use the ordinary sign between two highs, between two lows, and between fresh competitors of opposite kinds outside this range. A specifically installed proposal uses its stored row even against the first fresh opening of either kind. No new weak test is imposed on it.

Distinguish two uses of the table.

\begin{itemize}
\tightlist
\item
  A proposal forecasts with its actual finish row and tests the actual opening columns in the interval of \S\,\ref{sec:22-1}. There is only one column for a paired opportunity. A \(\mathsf U\) opens regardless of the future mate decision. A \(\mathsf V\) alone on its support is a new opening just when it has no earlier mate.
\item
  The past test uses \textbf{all} earlier visit rows and raw output rows within \(L_f\) blocks, even rows of unsuccessful proposals. Thus for an unlike pair it keeps the provisional single-\(\mathsf U\) row as well as the actual \(\mathsf V\) row. For a raw row use its own block for the distance test. Against a fresh column of the same kind, high or low, require the negative sign. Against a different kind require it beyond \(K\). Retained rows at a restart use the age and compulsory flags of \S\,\ref{sec:21-5}.
\end{itemize}

This deliberate extra avoidance simplifies the past test. It cannot miss the necessary opposition. If the earlier low actually finishes before the later opening and is to be compared by the ordinary table, its finish row has been recorded with the correct age. A high between the halves of a pair is near, and no other low can interleave them. The forecast is never excused from testing an opening merely because that opening will fail. The intervals and the few exceptions concerning a hit itself are stated in Section~\ref{ch:22}.

\subsection{The weak comparisons}\label{sec:19-4}

Supply independent colors \(\bar u\) at \(\mathsf U\), \(\bar v\) at \(\mathsf V\), and an independent list \(\bar Z^V\) at \(\mathsf V\). Use the weak tables \(E_w,E'_w\). For a low with a specified opening and finish take the raw records at all nonempty outputs strictly before the opening within \(m_h\) blocks of it, and strictly after the finish within \(m_h\) blocks of it. The order of records matters even within one block. A raw record with both incidences has both colors and no single position. A raw record with only one incidence supplies its own \(h\) even if mated elsewhere. Use the default of \S\,\ref{sec:18-2} when the span is missing.

The tests are as follows. In each line the restrictions on \(j\) refer to its own support. They do not ask whether \(j\) qualifies or has a mate.

\begin{itemize}
\tightlist
\item
  For a single \(\mathsf U\) at \(i\), require \(\bar u_i\notin E_w(\ell_i-h_j)\) for every earlier \(\mathsf U\)-only \(j\), and \(\bar u_j\in E_w(\ell_j-h_i)\) for every later \(\mathsf U\).
\item
  For a single \(\mathsf V\) at \(i\), require \(\bar v_j\in E'_w(h_i-r_{0,j})\) for every earlier \(\mathsf V\), and \(\bar v_i\notin E'_w(h_j-r_{0,i})\) for every later \(\mathsf V\)-only \(j\).
\item
  For a pair at \(i\), require \(\bar u_i\notin\bar Z_j^V\) for every earlier \(\mathsf V\), and \(\bar u_j\in\bar Z_i^V\) for every later \(\mathsf U\). The two ends of the pair do not test one another.
\end{itemize}

Two disjoint opportunities of the same orientation whose mutual entries occur in both lists impose contradictory requirements. For example, for successive pairs \(i,j\) the color \(\bar u_j\) would have to belong and fail to belong to \(\bar Z_i^V\). The same argument works for apparent single targets on supports actually used in pairs. The three orientations need not oppose one another.

Define \(W_{\rm low}(i)\) by these tests, the two pilots of \S\,\ref{sec:19-5} and the requirement \[
                    b(\text{finish of }i)+2m_h\le b(\text{segment end}).
\] An unavailable span needed by the target's own pilot fails the predicate. The comparisons use the actual recorded past within the segment and the uninterrupted default continuation of the current calculation. If the segment starts with no past, there are no earlier records. The room test gives time to settle all future comparisons. A low finishing at the closing hard fails it.

A fresh ordinary low needs \(W_{\rm low}\). A fresh high is disallowed by \textbf{any} near opportunity satisfying \(W_{\rm low}\) whose opening belongs to the current episode. Here an episode starts at the initial position of the calculation or at a receipt where a new list of applications begins. At such a receipt cancel the old applications except for an order explicitly installed there. A low opened before this start cannot veto a new high by its own qualification. Its raw data can still be required as partners in weak tests, in detecting a mate, and in the ordinary history. In particular one must distinguish keeping those data from continuing to count that low as an application. This distinction matters when choosing a free checkpoint in \S\,\ref{sec:24-1}.

There are two boundary conventions. An application aimed at the closing hard itself can use the terminal rule of \S\,\ref{sec:22-1}. Also, a hard \(\mathsf U\) alone can give a new opening in the calculation after that hard, as explained in \S\,\ref{sec:23-4}.

\subsection{Pilots and position channels}\label{sec:19-5}

A \emph{pilot} is a list of residues predicting nearby positions. The purpose is to let a physical high detect a possible priority low even though the visits on one side of the high are hidden from the other.

Use two exact channels with addresses \(X_{L,s}\) and \(X'_{R,s}\). The subscripts \(L,R\) represent earlier and later comparison data of \S\,\ref{sec:20-1}. It is enough to encode the Boolean answers to every possible weak query. Specify a query by the orientation of the target, its weak fields and its positions relative to the cut, reduced modulo the product of the table moduli. Subtracting two relative positions gives the correct difference, so these answers determine every weak comparison with the chosen partners. This is a fixed finite set of names. It includes no pilot channel. The spare index \(s\) runs through \[
                     1\le s\le s_0=2B\big(5+(B+1)B\big)+1 .       \tag{19.2}\label{eq:19-2}
\] Give different addresses to different pairs of a name and an index.

Use two further exact channels. A label \(j\) in the first consists of a list of at most \(B\) residues in the \(X\) channel and an index \(s\). Its address is \(Y^{(0)}_j\). A label in the second has the analogous list in the \(X'\) channel and an index \(s\), with address \(Y^{(+)}_j\). In the first coarse channel of \eqref{eq:11-1} use a further address \(Y^\dagger_j\) with \textbf{the same label} as \(Y^{(+)}_j\).

In each address system sums of up to three addresses, allowing repetitions and an empty sum, determine the multiset. For a coarse address require that different such sums be separated in cyclic distance by more than \(100k_0\). To construct either system put \(G=0\) for an exact system and \(G=100k_0\) for a coarse one. Use a separate factor of order greater than \(4(G+1)\) for each label. Give each address value \(G+1\) in its own factor and zero elsewhere. Two different multisets differ in some factor by one, two or three times \(G+1\) up to sign. Thus they cannot be within \(G\) modulo the whole order. The factors can be taken pairwise coprime and coprime to \(2\tau\) and all preceding moduli. One can equally use separated powers in a large prime modulus. Include the exact orders in \(m\) of \S\,\ref{sec:11-1}. Only the \textbf{values} of the coarse addresses wait for \(k_0\). The extra microscopic direction, if used in that section, has no specified comparison value here.

For a low opportunity use these lists.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Opening.} For \(\mathsf U\) take a list supplied by its left datum and base \(x=\ell_i\). For a single \(\mathsf V\) take \(x=h_i^\circ\) and let \(p_h\) be the last visit strictly before the slot. Require that visit to exist and to be a \emph{regular arrival}. This means it was the initial first site or the default successor of some strictly earlier visit on this path. This is a test for membership in the default image. It does not identify the incoming edge. Require \(x-p_h=Y^{(0)}_j\) in its channel and take the list of \(j\). In either case the list must contain \(x-p\) for every visit \(p\) strictly preceding the opening within \(K\) blocks of it.
\item
  \textbf{Finish.} For \(\mathsf V\) take a list supplied by its right datum and base \(x=r_{0,i}\). For a single \(\mathsf U\) take \(x=h_i^\circ\) and let \(t=T_m(x)\) be the first genuine microscopic marker at or after \(x\) in the retained letters. Require \(t-x=Y^{(+)}_j\) in its channel. If \(5(t-x)\ge\Delta\), require \(t-x\) within \(k_0\) of \(Y^\dagger_j\) in the coarse channel. Take the list of \(j\). There must be a visit strictly after the finish within ten blocks, by which \(t+k_0\) has been reached. An end symbol does not count as a marker. In either case the list must contain \(a-x\) for every visit \(p\) strictly after the finish within \(K\) blocks and every \(a\in\mathcal A(p)\) of \eqref{eq:18-1}.
\end{enumerate}

These are residue tests in the channels of the respective lists. They do not round \(h_i^\circ\) to a base site. The finishing test uses the endpoints of completed historical steps for retrospective visits. A pair has no pilot demand concerning a visit between its two ends. That case is dealt with separately in Section~\ref{ch:20}.

At a physical \(\mathsf U,\mathsf H\) a test made at the actual gap suffices for the test at \(h_i^\circ\). By \S\,\ref{sec:18-2} the marker distance either stays constant or decreases by a multiple of all the relevant orders. In the latter case a coarse requirement at the representative was already required at the gap. Similarly the \(Y^{(0)}\) test for \(\mathsf H,\mathsf V\) uses only the true residue. This explains why the period \(T_0\) in \S\,\ref{sec:18-2} need include the pilot orders but no period of a subsequent computation.

All these tests settle by block \(33+K\) after the opening on an uninterrupted path. Indeed deciding the mate takes at most 22 blocks. The latest marker visit takes at most ten more. For the anchor lists, one step past the last of the \(K\) later visits suffices. The earlier observations are available on the actual history. The larger delay \(23+2m_h\) also settles the weak tests and the room requirement. At a boundary one uses the actual end if reached first.

\subsection{One-sided requirements}\label{sec:19-6}

We now give the assignments on the physical arms. The direct assignments concern the ordinary and weak tests. A high-high contact uses the additional detectors of Section~\ref{ch:20}. To see why the tests are unilateral, it helps to distinguish choosing a cut in one word from using its left or right half in a splice.

\subsubsection*{The lists being covered}

A witness for a cut includes its donor word, its computation from the initial observer and the particular cut chosen there. A donor can therefore make assignments covering more rows and columns than will be necessary in any one splice. What matters is that the portions \textbf{required} after the splice occur in the assignments of the respective donor. We use the following lists of size at most \(B\).

\begin{itemize}
\tightlist
\item
  On the left include the retained history, the earlier raw rows and weak projections, the settled high rows and the earlier site positions in range.
\item
  On the right include the later raw columns and weak projections, the effective high columns at possible future visits and the later sites in range. In particular include candidates at raw supports without testing the mate question.
\end{itemize}

For example, at a high one may form each list from the full set of sites and raw records in the radius \(b'\) of \S\,\ref{sec:19-1} around the origin, taking the appropriate projections and adding the archived rows on the left. A visit in the segment computation can have coordinates different from those on the physical word, because completed portions have been replaced at a hard. If the origin has coordinate \(i'\) in the calculation and \(i\) in the physical word, subtract \(i'-i\) from \textbf{all} left positions before taking residues. Use the physical word for the right positions. The same convention at a low uses the corresponding actual offsets of the aligned endpoints. This single translation preserves all differences and is also applied to the positions revealed from a stored row.

The lists for these broad requirements and the two smaller lists \(L,R\) addressed by the detector serve different purposes. We may enlarge the broad lists to simplify coverage. The detector addresses must describe precisely its prescribed smaller observations. Section~\ref{sec:20-1} states how these are fixed.

\subsubsection*{Assignments at a low}

At a physical \(\mathsf U\) choose \(u^c\) so that the middle column of \S\,\ref{sec:19-3} has the negative sign on every required earlier row. Each row forbids a set of at most \(B\) colors at the given \(\ell\). Independently choose \(\bar u\) outside the earlier \(E_w\) lists for a possible single and the earlier \(\bar Z^V\) for a possible pair. Each raw record contributes at most one of these two lists. Put every required difference \(\ell-p'\) into the opening pilot.

At a physical \(\mathsf V\) choose \(Z^V\) containing the required later \(x\) and \(u^c\), and \(v^c\) outside the required \(E'\) lists at the given \(r_0\). Choose \(\bar v\) outside the later \(E'_w\) lists and \(\bar Z^V\) covering the required later \(\bar u\). Include every required difference \(a-r_0\) in the finishing pilot. These choices cover the last row of \S\,\ref{sec:19-3} and the forward weak checks of either applicable orientation. In particular there is no demand at \(\mathsf V\) to read an earlier unseen mate on the right.

The low primary of Section~\ref{ch:9} can specify these finite fields directly. The ordered past check includes any older terminal still in force. In a terminal forecast the later low openings through the closing hard must be covered. On a true soft use the individual top coefficients of contributing low arms are at most 202 by \S\,\ref{sec:9-7}. Consequently such an arm comes from a nonbulky placement with the protected margins of Section~\ref{ch:28}. The inequalities for the actual placement also imply nonbulkiness if either individual top coefficient is at most 490. For an opposed use that is necessarily hard, the right at \(\mathsf V\) can discharge immediately. The soft or terminal forecast argument on that right needs no extension beyond a missing margin in a bulky placement. The hard still uses the left's input calculation and its exclusion of an older terminal. These exceptions do not alter the recorded fields at an agreement.

\subsubsection*{Assignments at a high}

Let \(p\) be the high visit, \(c\) the physical gap, and \(a_c\) the directed first site. The two signs are required for the different possible uses of this gap.

\begin{itemize}
\tightlist
\item
  \textbf{Left.} For a high opening choose \(x\) outside the earlier forbidden sets at \(p\). For a possible single \(\mathsf V\) at \(h=c\) require the negative sign in the last column. Thus \(E'(c-a_i)\) must contain each earlier \(z_i\), and \(E'(c-r_{0,i})\) each earlier \(v_i^c\). For an earlier single-\(\mathsf U\) row require \(B_{\rm bin}(c-h_i)=0\). Require also the earlier weak inclusions \(\bar v_i\in E'_w(c-r_{0,i})\).
\item
  \textbf{Right.} For a high forecast choose \(Z\) containing all required later high and \(\mathsf U\) colors and choose \(z\) outside the later \(E'(h_j-a_c)\) lists. For a possible single \(\mathsf U\) at \(h=c\) require \(x_j\in E(p_j-c)\) or \(u_j^c\in E(\ell_j-c)\), as appropriate, and \(B_{\rm bin}(h_j-c)=1\) for the last column. Require the weak inclusions \(\bar u_j\in E_w(\ell_j-c)\).
\end{itemize}

On a genuine forcing high the reference of the first row is \(a_c\) by \S\,\ref{sec:13-4}. On a single the use of \(c\) agrees with the required \(h\) in the respective channels by \S\S\,\ref{sec:12-4} and \ref{sec:18-2}. At a single \(\mathsf V\) no last-column test against the new high itself is needed. That high is near. The installed row of any earlier owner that is still in force is included.

With the exact addresses of \S\,\ref{sec:19-5} require \[
\begin{array}{lll}
 c-p=X_{L,s},& c-p=Y^{(0)}_j &\text{on the left},\\
 a_c-c=X'_{R,s'},& T_m(c)-c=Y^{(+)}_{j'} &\text{on the right}.
\end{array}                                                       \tag{19.3}\label{eq:19-3}
\] Require a genuine first microscopic marker on the right, with the coarse condition of \eqref{eq:11-1} for \(Y^\dagger_{j'}\). The labels \(j,j'\) name lists containing respectively the required \(c-p'\) and \(a-c\). In the first list include \(p'=p\). In the second include all possible required anchors of the single \(\mathsf U\) use. There is no requirement matching the two spare indices at an actual splice.

\subsubsection*{Why the assignments cover a splice}

We record the geometric reasons here, since overprediction on a donor would be useless if positions or references changed in an uncontrolled way.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Earlier data.} The earlier low supports and their outputs in the sending history have already been read. The deep slot precedes the output by \(100\Delta\) letters with no intervening site. A high row used against a low need only be settled if it is more than \(K\) blocks earlier. The margin then includes its default step. The early point \(s_A^{\,0}\) of a low and the remaining pure portion through the slot give the same earlier list. For a possible single \(\mathsf V\) at a high left, \S\,\ref{sec:18-5} and the general-arrival exclusion of \S\,\ref{sec:22-4} make \(p\) the last visit before the slot, with regular arrival. They leave no intervening raw low. Thus the prior sites through \(p\) suffice for \(Y^{(0)}\). On a splice that changes what is still pending, the comparison uses the actual earlier arrays, including the part transferred from the last payment. The uniformity up to the early point is proved in \S\S\,\ref{sec:22-3} and \ref{sec:27-4}.
\item
  \textbf{Later low records.} At a high-high contact any nonempty support not observed completely on one side at the junction is near and is treated in \S\,\ref{sec:20-2}. At a genuine \(\mathsf U,\mathsf H\) any different nonempty support giving a later opening has its data on the protected right. By \S\,\ref{sec:12-4}, a different run missing its start witness at the junction would have just a high extension and a short opposite, or belong to an internal pad group. Either gives passive status. The symmetric statement holds for earlier nonempty supports at \(\mathsf H,\mathsf V\). On a \(\mathsf V\) right the long retained end includes the short overlap and the start witness of a different next support. Use both its raw projections when present. These arguments also cover a low \textbf{before} the first visible future visit. No near exception is taken in a low-low comparison.
\item
  \textbf{Later high colors.} The first default successor in a high-high use belongs to the site list starting at \(a_c\). For the single \(\mathsf U\) use any earlier visits omitted from this list are near. On a \(\mathsf V\) suffix one may likewise omit an initial collar for forecasts of far high colors. At every required later site in the lists the delayed key and the neighborhoods used for the grid are in the protected suffix. For instance the search on a high right starts beyond \(c+\Delta+250R\). A low stretch with its start hidden at the junction and still covering that key and its later observations would give the key a period at most \(d\). Thus the raw input to the high calculation there, including the start witness of any applicable long stretch, is supplied by that suffix. Compute the \textbf{effective} color at the site on this data, including its default on failure. This uses the step and the additional protected margin of Section~\ref{ch:13}. An interruption cannot create a new column needed in a forecast that has already ended. Section~\ref{sec:22-1} specifies the omission for a general target in the very last block.
\item
  \textbf{Finishing pilots.} For a genuine single \(\mathsf U\), the first visit past the slot is at least \(v_A+\Delta-20R\) by the void at the output. Since \(c\le v_A+3d\), the anchors of that visit and subsequent ones are past the directed threshold and are on the visible list even when the visit itself is absent from it. On a physical \(\mathsf V\) the same argument puts the tested anchors beyond the initial collar. For the single \(\mathsf U\) marker test, a subsequent full step advances at least \(5\Delta\) letters. A key \(\Delta+O(R)\) before a subsequent site thus lies beyond \(c\) with room for the microscopic observation. The marker rule of \S\,\ref{sec:11-1} supplies a genuine marker there. Indeed if all the interior microscopic keys had short periods, their overlaps would extend a common short period through the large key. The marker domination bound and reading window fit in the margins chosen there. This gives the marker with its window by a visit within ten blocks whenever the ordinary use in question has the required continuation. Only the underlying letters enter that reading. Apply the one-way representative argument of \S\,\ref{sec:19-5}.
\item
  \textbf{Endpoints.} When the operative history has a different origin from the physical word, the retained forecasts on the left and the actual suffix on the right are taken from their respective coordinate systems as above. For a hard \(\mathsf U\) giving a new opportunity use the literal ending portion of the support preserved by the restart of \S\,\ref{sec:23-4}. It supplies the same exposed residues, future markers and later observations. If a forecast or a pilot needs more than the protected continuation, it can only be used with the separate verified closure or end alternative. This is the purpose of the inward bounds in \S\,\ref{sec:28-3}.
\end{enumerate}

\subsubsection*{Simultaneity of the choices}

Fix \(p,a_c\) common to an intended family and take the broad lists first. On a sweep inside one pure stretch the interval between candidates gives no additional sequence of low slots. A possible central support is treated separately. More precisely, the site and slot unions needed above are covered by the same donor arrays, independently of the choice of lift. The weak and ordinary table prescriptions on \(c\) are now simultaneous by \S\,\ref{sec:19-2}. Only the binary channel has two groups of requirements, of total size at most \(2B\). The high color and the forecast at \(a_c\) can be fixed for the whole family.

With those table residues fixed, the relative positions in the names \(L,R\) are known. Use the observations of \S\,\ref{sec:20-1} to specify \(X,X'\) for each spare. With the resulting residues of \(c-p\) and \(a_c-c\) the lists of \(c-p'\) and \(a-c\) can be written before placing \(c\). Indeed they use only the \(X,X'\) moduli. Give the corresponding \(Y\) labels the same spare index on their own side. The Chinese remainder theorem now prescribes the normal displacement and the exact forward-marker target. Use \S\,\ref{ch:11} for the conditional coarse requirement, and \S\,\ref{sec:17-3} for \(s_0\) positions separated by more than \(2k_0\).

No pilot contains a further pilot. The order of choice is the weak and ordinary tables, the answer names, the exact channels, then the coarse channel and the angular system. At a physical high these tests are external to the direct instruction. At a low the projected comparison fields are available in the primary itself. The remaining exclusions on a high are those of the next section.

\sourceNote{\emph{Lean references.} The constants are the ledger choices\firstsource{140} and the list bounds\firstsource{141}. Compare shift tables\firstsource{142}, ordinary signs\firstsource{143}, raw rows\firstsource{144}, weak signs\firstsource{145} and qualification\firstsource{146}. The position channels use three-sum addresses\firstsource{147}, answer names\firstsource{148} and the two pilots\firstsource{149}, with regular arrival\firstsource{150} for the opening pilot. The simultaneous prescription is Range.simultaneous\firstsource{151} with the two-coordinate inventory\firstsource{152} and the coverage conditions\firstsource{153}.}

\section{Detecting the nearby lows}\label{ch:20}

We prove two statements.

\begin{itemize}
\tightlist
\item
  At a protected high-high contact, with the required unaltered recent path, the current visit \(p\) has no near low satisfying \(W_{\rm low}\) on the continuation used to test it.
\item
  On a protected interval of the original word, failure to find a position passing the detectors costs only a small fraction of the visits. The estimate in \S\,\ref{sec:20-6} is independent of the number of angular labels.
\end{itemize}

The first statement concerns priority in a calculation on the \textbf{spliced} word. The second concerns the supply of cuts in a \textbf{single} word. A detector may reject a candidate on a false reading. In the supply argument we count these readings before charging the loss of any visit.

\subsection{Observation ranges}\label{sec:20-1}

Set \[
                      U_1=10^4(K+10),\qquad U_2=10^4(m_0+10).
\] Measure a support at its slot \(v_A-100\Delta\), using the capped cost of Section~\ref{ch:13}. A high uses the visit \(p\), the gap \(c\) in retained letters and the directed first site \(a_c\) of the physical right. By \S\S\,\ref{sec:13-3}--\ref{sec:13-4}, \[
              p\le c\le a_c,\qquad D_{\rm a}(p,a_c)\le200 .
\] Indeed an unshifted displacement costs less than 1. For a shifted one, outside its initial collar and final marked strip the long periodic interval has no sites by \eqref{eq:13-3}. Reaching the directed site adds the bounded initial displacement and one wait without a site. The slot of a nonempty support straddling a true high-high contact is likewise within cost 200 of \(p\), by the onset bound and the void in the power. The support itself may be arbitrarily long.

A \emph{raw target} is one support with its recorded orientation, or two supports meeting the mate test of \S\,\ref{sec:18-3}. Take the one-support target even if that support could have a mate. This convention adds harmless extra tests and makes the set of targets independent of the computation. In a two-support target use the first slot for its location. The cost between the two slots is at most 150. The first slot is \(100\Delta\) letters before the first output, the intervening gap is at most \(3d\), and in the second long power only the initial delayed collar and a bounded wait can contribute further cost before the second slot.

Call a nonempty support \textbf{central} if it is the exceptional support of \S\,\ref{sec:20-2}, hidden at the physical gap. For individual comparisons use these two lists.

\begin{itemize}
\tightlist
\item
  On the left take the raw supports with output strictly before \(p\) and slot within cost \(U_2\) of \(p\).
\item
  On the right take those with output strictly after \(p\), other than a central support, and slot within cost \(U_2\) of \(a_c\).
\end{itemize}

No output equals \(p\), by the terminal void. Include all the single projections of \S\,\ref{sec:19-4}, even those on eventually mated supports. The left list provides the earlier fields of the raw records, the right list the later fields. Write \(L,R\) for their weak answer tables in the coordinates based at \(c\), as in \S\,\ref{sec:19-5}. No pilot is recorded in \(L\) or \(R\).

\subsubsection*{Fixing the lists before choosing a position}

For a family in a single unchanged word fix the whole projected tape, the visit \(p\) and the common first site \(a_c\) before specifying \eqref{eq:19-3}. The cost tests and the order of all outputs relative to \(p\) are fixed. It remains to determine the central exception and the position residues relative to \(c\).

For an ordinary family the exception is empty. Indeed a central support at an ordinary candidate would violate the long-prefix prohibition of \S\,\ref{sec:11-5}. Use this empty exception for the whole family. If a candidate violates that prohibition and invokes the replacement of Section~\ref{ch:17}, start again with the replacement family.

In a positive placement both margins lie deep in one designated run. Any other nonempty run is on the same side of every candidate, by the \(2d\) overlap bound. In a small unshifted extra the right margin is long and the sweep starts at a fixed edge of the chosen short band. Every other relevant run beginning before that edge must end before it. Otherwise it meets the sweep and either overlaps the designated period too far or contains the key before \(p\) in a long unbroken periodic portion. Equivalently, divide the other runs into those ending strictly before the left edge and those beginning after it. The strict inequalities for those runs do not change within the sweep. These are the ordinary, interior and small-extra alternatives of the placement argument. In each successful case the unresolved set is fixed, with at most the designated run left over.

With this set fixed we can determine both lists in absolute coordinates. The broad assignments of \S\,\ref{sec:19-6} first prescribe the common table residues of \(c\), so \(L,R\) in relative coordinates are fixed too. After that we prescribe the exact address channels. There is no dependence on the final lift. The same observations cover a conditional placement argument in which we know only that every trial is available \textbf{or} that a whole alternative family can be used.

\subsubsection*{Targets and ranges}

Use the same left and right restrictions with \(U_1\) in place of \(U_2\) to select targets. Select a central support unconditionally. A raw target is tested if both its endpoints are selected, with a singleton counted at both ends.

For a selected target check the comparisons from \S\,\ref{sec:19-4} with those records of the observed lists strictly before the opening and strictly after the finish, in order of output. In physical terms one arm tests the contributions of its own side and obtains the missing information as in \S\S\,\ref{sec:20-2}--\ref{sec:20-4}. The smaller lists impose only necessary conditions. There is no test for the success of a partner or for the validity of a partner's pilots.

Every genuinely near low is selected. Its opening and finishing slots are within cost \(100(K+4)+150<U_1-1000\) of \(p\) by the near inequalities, the step bound and the bound for a pair. This covers also a visit between the slots. The possible change of reference to \(a_c\) costs at most 200. Every consulted slot and every selected target lies within cost \(U_2+2000\) of \(p\).

Here is the path assumption needed for necessity. In the current test go on by default. On the retrospective side take the genuine recent path, with no rewrite of the step data in the preceding \(m_h\) blocks, or back to the initial history if shorter. This is supplied by \S\,\ref{sec:22-4}. Then the block distance between two of the last mentioned slots is at most \[
                   2(U_2+2000)/5+6<m_h .
\] Indeed a path with \(m_h\) intervening ordinary blocks could not fit in the cost interval even allowing for the two partial ends. Thus qualification implies all the comparisons on the actual smaller lists. This argument uses the recent \textbf{steps}. A payment preserving those steps does not change the raw records or the cost.

\subsection{What can be central}\label{sec:20-2}

Let \(c_L,c_R\) denote the two exterior cut positions in the actual raw word. They can enclose pads, while both correspond to \(c\) on the retained tape. At a high-high contact every nonempty support has one of three descriptions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Its natural end is strictly before \(c_L\). Its output precedes \(p\).
\item
  Its natural start is strictly after \(c_R\). Its output follows \(p\).
\item
  It straddles the contact in a long low agreement. It is the unique central support and its output is the first nonempty output after \(p\).
\end{enumerate}

The implications in the first two descriptions work in reverse if the central support is excluded. This explains why the left and right lists in \S\,\ref{sec:20-1} can be obtained by the respective donors. The comparisons of cost on the left are settled at \(p\). On the right, costs relative to \(a_c\) use the same suffix observations, translated to the new origin.

To verify the trichotomy, apply the exposed-support classification in \S\S\,\ref{sec:12-4}--\ref{sec:12-5}. A long unwitnessed end reaching an unshifted high left would contain the key. On a shifted arm the preceding long exposure has to agree with the designated run by overlap. The ordinary right excludes a long initial power, and an extra right allows only its specified long exposure apart from the short overlaps. The remaining one-sided or internal pad cases are passive by the count rules. For a straddled nonempty support the long tags must agree. Its two exposed margins exclude any second one by overlap. A high site cannot occur in the interval from its slot through its output, so the slot and output give the same side relative to \(p\). The delayed key and the initial collar put \(p\) before this slot, and no other nonempty output can be between them. The same onset and overlap tests place every complete support on its stated side, even when an input or output was trimmed at the junction.

An unlike pair cannot have one complete endpoint on each side. To see this, restore the individual trims. A complete support \(A\) on the left has \(\hat r_{0,A}<c\) and one \(B\) on the right has \(c<\hat\ell_B\). Indeed if a natural end or start comes within \(5d\) of its cut, that part is translated literally by the bare guard. Further away the same order follows by monotonicity up to this last \(5d\) strip, since a trim is at most \(3d\). But the common gap of a mate in \eqref{eq:18-3} would give \(\hat\ell_B\le\hat r_{0,A}\). Thus, if \(p\) separates the two slots, the first support is complete on the left and the second is central. Every selected target lies entirely to the left, entirely to the right or is incident to the central support.

\subsubsection*{The check on a straddled support}

At a central support reject if \textbf{any} selected target incident to it passes the comparisons on the two actual smaller lists. This rule needs no pilot of the target. It includes a single, a direct pair and the possible mate on either side.

We explain how the rule survives splicing. This is more than a check that the central status is the same on two calculations. One has to transfer both the earlier comparisons and the question of a mate whose first half precedes \(p\).

A nonempty crossing forces a positive low name on the two high arms by Section~\ref{ch:9}. That name includes the concrete high tag and the additional agreement field. Thus the two high tags are equal, and the residues of their two nominal origins relative to their gaps agree in the table channels by the common high inscription. This latter equality is used to transport data stored relative to \(p\). The low agreement gives the actual central weak fields and the aligned end residues under translation. The right suffix, after applying its actual continuation, gives the same later records and the same possible mate of a central \(\mathsf U\) on that side. The short aperture for that mate is measured from the same directed site.

Use the following extra finite data on the common positive low name.

\begin{itemize}
\tightlist
\item
  Record the earlier weak projections in the \(U_2\) range, with positions relative to \(p\) in the table channels.
\item
  Keep the mate query of Section~\ref{ch:25} for a possible opposite span on the central support. For the detector also keep the refined query below.
\end{itemize}

For the refined query let \(u\) be the central input and \(e\) its start trim. For each possible opposite-age record \(\xi\), color \(\alpha\) and table residue \(\lambda\), store whether a \(\mathsf U\)-only support \(A\) before \(p\) in the \(U_1\) range can be the previous mate with these fields. Require \(\bar u_A=\alpha\) and \(\ell_A-p\equiv\lambda\) in the table channels. Require \(v_A\le u\), both exact spans \(Y,X\) from \(A\) and \(\xi\) to be at most \(3d\), and a common gap \(z\) with \[
           v_A\le z,\qquad u\le z,\qquad
           z+Y=v_A+\operatorname{endTrim}_A,\qquad z+e=u+X .
\] These are precisely the local mate equations \eqref{eq:18-3}. The test refers only to the left records, the start of the designated support and the argument \(\xi\). Its value does not require learning the true central span before the cut. The argument ranges over the early bounded records. In particular this field does not enumerate final low names. The designated start and trim in this query are fixed on a successful crossing by the left onset and the prefix agreement. The bounded overlap near the onset suffices even when the declared run was passive on the original side. No second candidate start can give a different long continuation with these margins.

To prove transfer suppose a target at the central support on the splice passed. For the singleton target take the same central target of the right donor. For a mate to the right take the corresponding genuine later mate in that donor. For a mate to the left, query the common field at the central opposite span and the actual earlier color and residue. The answer supplies a mate in the right donor with precisely the same pair data for the weak tests. Selection in the smaller range is included in the answer. In all three cases the copied target has the same orientation, colors, lists and relative positions. The earlier projections correspond by the first extra field and the later ones by the suffix. For a pair, one may use the whole earlier and later lists in this comparison. There is no intermediate record by \S\,\ref{sec:18-3}. A first half in the earlier list is a \(\mathsf U\)-only record, which contributes no earlier \(\mathsf V\) test for a pair. Likewise a second half in the later list contributes no later \(\mathsf U\) test. Hence the target in the right donor would have passed and caused rejection there.

This proves the assertion by separate arm checks on the common label. It does not assume the two halves of the joined computation are known to one arm.

\subsection{Finding the required pilots}\label{sec:20-3}

For a later target the right arm needs its opening pilot. For an earlier one the left arm needs its finishing pilot. A \(\mathsf U\) opening or a \(\mathsf V\) finish supplies the list directly. For the other two orientations we describe all attempts. Write \(h\) for the projected \(h^\circ\) throughout these attempts. The tests use the retained \textbf{letter} spelling, with no microscopic mark arising from a stamp or an operation of width zero.

\textbf{A later single \(\mathsf V\).} Use opening base \(x=h\). The right tries the list of \(j\) in either of the following cases.

\begin{itemize}
\tightlist
\item
  For some legal \(i,j\), \[
                     h-c=Y^{(0)}_j-Y^{(0)}_i .                    \tag{20.1}\label{eq:20-1}
  \]
\item
  For some live site \(p'\ge a_c\) within cost \(U_1\) of \(a_c\), \(h-p'=Y^{(0)}_j\).
\end{itemize}

Suppose the target is near and qualified. Its regular last visit \(p_h\) exists and \(p_h\ge p\). In case of equality, \(c-p=Y^{(0)}_i\) on the true left, so \eqref{eq:20-1} finds the pilot. Otherwise \(p_h\) is at or beyond the next visit after \(p\), hence at or beyond \(a_c\) on the continuation under test. The block bound puts it in the stated range. The second try finds the pilot. This does not require reconstructing the previous itinerary from the suffix.

\textbf{An earlier single \(\mathsf U\).} Use finishing base \(x=h\). Try no list of this type if \(h>c\). Otherwise let \(t=T_m(h)\) when it exists.

\begin{itemize}
\tightlist
\item
  If a first \(t\le c-k_0\) is visible, use the list named by \(t-h\) in the \(Y^{(+)}\) channel if legal.
\item
  If no such marker is visible, try every list of \(j\) satisfying \[
                     c-h=Y^{(+)}_j-Y^{(+)}_i                     \tag{20.2}\label{eq:20-2}
  \] for some legal \(i\). If also \(3(c-h)\ge\Delta\), try the lists of labels \(j\) with \(c-h\) within \(3k_0\) of \(Y^\dagger_j\) in the coarse channel.
\end{itemize}

Visibility of the first marker up to \(c-k_0\) is a left test. On a genuinely earlier target the visit \(p\) following the deep slot is at least \(\Delta-20R\) after its output, and \(h\) is at most \(3d\) after the output. Hence \(3(c-h)\ge\Delta\). If the target qualifies, its required first marker exists. If \(t\ge c\), then \(T_m(c)=t\) and \eqref{eq:19-3} makes \eqref{eq:20-2} true for the correct list. If \(c-k_0<t<c\), then \(5(t-h)\ge\Delta\) since \(10k_0<\Delta\). The predicate's coarse requirement puts \(c-h\) within \(2k_0\) of its coarse address. Thus these attempts include the required list in every case.

This argument is at the projected position, as is the mathematical predicate. The physical-to-projected implication for the pilot was proved separately in \S\,\ref{sec:19-5}. In particular there is no use of an approximate position to decide which side of a cut in the \textbf{same} long power contains a target. That case is central.

\subsection{The unilateral rejections}\label{sec:20-4}

At a later target, test the required comparisons using the actual right records, with the order restrictions of \S\,\ref{sec:20-1}. If they pass, try every prediction \(u\) in every candidate opening list of \S\,\ref{sec:20-3}. Reject the right arm if \[
                         u-(x-c)=X_{L',s'}                         \tag{20.3}\label{eq:20-3}
\] for a legal name and index and \(L'\) gives a positive answer on this target. The name of the target uses its relative positions at \(c\). Every left record precedes this target, so no order comparison on the hidden side is required.

For an earlier target, use the actual left records with the order restrictions, then the candidate finishing lists. Reject the left arm if the local comparisons pass and \[
                         u-(c-x)=X'_{R',s'}                        \tag{20.4}\label{eq:20-4}
\] for a legal name and index, with \(R'\) positive on this target. Again every hidden partner on the opposite side has the required order.

Suppose a near low qualifies at the high-high use under test. If it is incident to the central support, \S\,\ref{sec:20-2} already excludes it. For a later target the correct list tried in \S\,\ref{sec:20-3} contains \(x-p\). Its use in \eqref{eq:20-3} obtains the true \(L\) by \eqref{eq:19-3}. For an earlier target the list contains \(a_c-x\), since \(a_c\in\mathcal A(p)\). Its use in \eqref{eq:20-4} obtains the true \(R\). By \S\,\ref{sec:20-1} all the comparisons on these actual lists follow from qualification. Thus a required arm rejects. This reasoning applies even on a high agreement for which the mathematical instruction at \(p\) differs from the one intended physically. We used the entire anchor set of \eqref{eq:18-1}.

For completeness the same reasoning works if the calculation currently being tested has an earlier replaced history. Use the protected common portion through cost \(U_2+2000\) on both sides of the source, with the actual endpoint if reached earlier. The additional margins \(U_2+2202\) on the left and \(U_2+2200\) on the right suffice for the end and slot conventions. Translate the coordinates by the difference of the two source positions. A near target and each consulted partner have corresponding raw supports there. The mate test, table positions and aligned trims transport under this translation. Relative costs from a live site agree on the common portion, and the directed site belongs to the operative anchor set by the unchanged path at \(p\). For a later opening the translated visible list contains every required site. For an earlier single finish the search from \(h\) uses at most the common prefix through the gap and the verified first future marker with its window on the right. In particular an earlier unseen alteration outside this portion cannot contribute a different first marker. These are exactly the observations used above. The protected portions and the common continuation are supplied by the splice and renewal arguments of \S\S\,\ref{ch:25} and \ref{ch:28}.

\subsection{Counting false readings on a family}\label{sec:20-5}

Fix a visit \(p\) and an available family, one position per spare \(s\) in \eqref{eq:19-2}, after any replacement of the ordinary band. The positions are mutually separated by more than \(2k_0\) and have the same \(a_c\). Use the genuine, unchanged observations in this word. The union of targets on each side over the whole family has size at most \(B\), as does the visible-site union. Indeed each target starts at a raw output within cost \(U_1+3000\) of \(p\), with at most two possible orientations there. An endpoint of the segment can contribute at most one further record at the capped cost. Use the spacing of \S\,\ref{sec:18-1} and the lists of \S\,\ref{sec:19-1}. Each projected \(h\) is fixed for this counting argument.

We show that a rejection at any of the spares outside a set of size at most \[
                              2B\big(5+(B+1)B\big)
\] gives a target passing the comparisons on the \textbf{actual} two smaller lists. This need not be a qualified target. We only need its weak comparisons.

Fix first a later single target. In any successful try of \eqref{eq:20-1} we have \[
                  h-p=Y^{(0)}_j-Y^{(0)}_i+Y^{(0)}_{i(s)},          \tag{20.5}\label{eq:20-5}
\] where \(i(s)\) is the actual label at that spare, injective in \(s\). Fix one representation with \(j_*,i_*,i(s_*)\) if any exists. Moving the negative terms across, the sums of three on the two sides have identical multisets. Thus \(i(s)\) is one of \(j_*,i(s_*),i\). Discard at most two spares for the first two possibilities. For each remaining try \(i(s)=i\) and the only possible list is the direct one at \(h-p\). The visible-site tries give at most \(B\) additional fixed lists, one at \(h-p'\) per site in the union. No bound on the number of hypothetical itineraries is needed.

For an earlier single write \(t=T_m(h)\) in the whole word. We consider only spares with \(h\le c\), so the existence of a genuine next marker at \(c\) guarantees the existence of \(t\) whenever there is a try. If \(t\le c-k_0\), there is only the direct list at \(t-h\). The strip \(c-k_0<t<c\) costs at most one spare by separation. If \(t\ge c\) then \(T_m(c)=t\). For the tries of \eqref{eq:20-2} we now have \eqref{eq:20-5} with \(t-h\) in place of \(h-p\) and future labels in place of past ones. Discard at most two further spares. The remaining tries of this form give only the same direct list.

For the coarse attempts one needs a common reference \(t'\) only where \(3(c-h)\ge\Delta\) and no first marker from \(h\) is visible through \(c-k_0\). On these spares \S\,\ref{ch:11} gives \(t'-c\) within \(k_0\) of the coarse address of \(i(s)\). Hence \[
               t'-h=Y^\dagger_j+Y^\dagger_{i(s)}+\epsilon,
                    \qquad |\epsilon|\le 4k_0                   \tag{20.6}\label{eq:20-6}
\] in the coarse modulus. Two such sums are within \(8k_0\), so they have the same unordered pair of labels. This costs at most two spares.

Here is why one may use that common reference. In an ordinary free band impose the common coarse centers in the placement step, even when the physical conditional restriction alone would allow more choices. On a periodic band without microscopic markers use the common exterior reference. On a periodic band with markers, a full period carries a marker. The collar of the intended period in a periodic trial supplies an earlier forward marker with its complete window at a distance between \(k_0\) and \(k_0+2q\) before the cut, where \(q\) is that period. The deep shifted margins give the same conclusion in a shifted trial, and the small-period interior margin suffices at an unshifted extra. Since \(k_0+2q<\Delta/3\), a marker from \(h\) is already visible whenever \(3(c-h)\ge\Delta\). So there are no coarse attempts in these periodic cases. No coprimality of the period with the coarse modulus has been assumed.

For a target with a directly supplied pilot there was only one fixed list to begin with. In all cases, after discarding at most five spares per target, at most \(B+1\) fixed lists remain. For a prediction \(u\) in one such list a false \eqref{eq:20-3} would give \[
                     u-(x-p)=X_{L',s'}-X_{L,s}.
\] If nonzero the left side determines the ordered pair of addresses by uniqueness of sums of two. In particular it determines at most one current spare. If zero the guessed address and hence the answer on this target is correct. For \eqref{eq:20-4} use \(u-(a_c-x)\) in the same way. Each list therefore costs at most \(B\) spares. Summing over both directions gives the asserted bound. The check on a straddled support already uses the true data.

Since \eqref{eq:19-2} exceeds the bound by one, loss of every spare supplies a genuine weak comparison witness on one of the three orientations. Only one available family at each lost \(p\) is required for the argument.

\subsection{Packing}\label{sec:20-6}

We can specify the discarded visits before any candidate positions are chosen. On the full projected word make a catalog of raw targets, using one entry for each single or direct pair on its own support, and an additional entry for each unlike pair. Within a fixed orientation the entries are disjoint in the order of outputs. This follows from \S\,\ref{sec:18-3} and includes the single entries on mated supports. In particular each output lies in at most one interval of any fixed orientation.

Set \[
       w=\lfloor m_0/10\rfloor,\qquad b=U_1+3000,\qquad I=20.
\] Discard a visit if some item within cost \(b\) passes the weak comparisons with all items of the same orientation within cost \(100w+b\) of the visit, allowing at most \(I\) omitted items. Here a passing comparison with an earlier item means the required past sign against its final record. Against a later item it means the future sign using its first record. The sign is determined by the two immutable items and does not involve either a physical address or a payment decision.

The witness from \S\,\ref{sec:20-5} implies this discard. The witness is selected, hence within cost \(b\). For an item within cost \(100w+b\), both slots are within cost \(100w+b+150\) of the visit and within \(100w+b+350<U_2\) of either reference. Apart from the exceptional central record, every needed endpoint is therefore in the two comparison lists. Omitting items containing that record costs at most one in the chosen orientation. Even an allowance for 20 exceptional records would suffice. Internal passive supports are never catalog items.

Consider any interval of at most \(w\) consecutive visits with the general-arrival separation of \S\,\ref{sec:22-4}. There is at most one shortening between these visits since \(w<K_s\). Fix a single orientation and one witnessing visit for each distinct item used in this orientation in the interval. Any two visits there are within cost \(100w\). Hence the item witnessing one lies in the comparison range of the other. Two distinct items cannot both pass unless at least one omitted the other, by the opposed signs of \S\,\ref{sec:19-4}. If there are \(n\) items then \[
                        n(n-1)/2\le In,\qquad n\le 2I+1=41.
\] This counts omissions of the chosen representative of each item. No uniform omitted set over all its occurrences is needed.

All visits accounted for by one item are within cost \(b\) of its slot. Two such visits \(j-i\) steps apart cost at least \(5(j-i-1)\) even if the one shortened step is between them. They are at most \(\lfloor 2b/5\rfloor+1\) steps apart. Counting visits and summing over the three orientations gives the bound \[
        3\cdot41\big(\lfloor 2b/5\rfloor+2\big)
                         \le w/100\le m_0/1000.                   \tag{20.7}\label{eq:20-7}
\] For an interval of \(n\ge w\) visits split into pieces of length \(w\) and possibly one shorter piece. At most \((n/w+1)w/100\le n/50\) visits are discarded. This gives the supply estimate. It counts together the losses from the central rule and from both one-sided detectors. The distinct losses caused by exceptional arrivals, end restrictions and the choice of a common recipient are taken into account separately.

\sourceNote{\emph{Lean references.} For the two ranges see the screen\firstsource{154}, the fixed exceptional set\firstsource{155}, retained ends\firstsource{156}, mate order\firstsource{157} and the seam classification\firstsource{158}. The central transfer uses the positive low agreement\firstsource{159}, the auxiliary field\firstsource{160}, the mate test\firstsource{161} and the transport of questions\firstsource{162}. The rejection theorem is Link.rejects\firstsource{163}. For the count see marker estimates\firstsource{164}, the spare budget\firstsource{165}, the catalog\firstsource{166} and packing\_three\firstsource{167}.}

\section{Targets, installation and retained history}\label{ch:21}

A payment adds a correction at a definite later position, its \emph{target}. It discards all earlier requests as candidates for payment, including those still awaiting a mate. At an ordinary target it can install one further request, the \emph{installed owner}. The restriction to one applies to installations. The next episode may also have many competing fresh requests.

Write \(H,V\) for the two types in \S\,\ref{sec:18-6}, determined by the end offering the continuation. In particular a single \(\mathsf U\) has type \(H\). The same letters in the angular widths and the observer space keep their earlier meanings. We describe the target under the assumption that no other payment has yet interrupted the episode. Section~\ref{ch:22} decides whether this payment actually takes place.

\subsection{Starting a count}\label{sec:21-1}

Each fresh request has a first counting site. The count zero is at this site. All counts from it use the default successor \(N\).

\begin{itemize}
\tightlist
\item
  At a high visit \(p\) use \(N(p)\). It must be live.
\item
  At a single \(\mathsf U\) take the directed first site \(a\) of \S\,\ref{sec:18-4}. Use the first actual visit \(s\) at or after \(a\). Require \(s\) within 1000 blocks and cost 1000 of the opening at \(v_A\). In particular \(s>v_A\). An absent or late answer prevents service.
\item
  For \(V\) use the compulsory post \(p_B\) of the right incidence on \(B\). In an unlike pair the opening is at \(v_A\) but the post belongs to \(B\). A live post is required for an ordinary payment. If no such post exists, use \(v_B\) itself as the starting coordinate for computing the \emph{terminal} amount only. There is no fictitious visit at \(v_B\).
\end{itemize}

In the two \(H\) cases require the actual first counting site in the list \eqref{eq:13-6}. Equivalently it is a live site at or after the directed first site and within cost 300 of it. Its one-based rank in this list selects a single option. By \S\,\ref{sec:18-1} the rank is at most \(2+\lfloor301\Delta/g\rfloor\le B\). A wrong name at any other rank has no effect on the mathematical application. In contrast, the verification of an intended physical high right supplies options naming the same target with the same receipt data from \textbf{every} possible rank. The counts to it can differ.

For a \(V\) set \[
                   \operatorname{cap}(B)=N^{\ell_{\max}}(p_B).       \tag{21.1}\label{eq:21-1}
\] Use \(+\infty\) if any indicated site does not exist before the stop. The analogous hypothetical post \(p_*\) of \S\,\ref{sec:13-5} uses exactly this convention. At a physical small right one can ask for an alternative continuation from \(p_*\) without knowing the high left that might be attached.

\subsection{Three kinds of target}\label{sec:21-2}

The bounds on a fresh ordinary count \(n\) are \[
\begin{array}{ll}
  \lceil\ell_H/2\rceil\le n\le30\ell_H &\text{for }H,\\
  \ell_{\min}\le n\le\ell_{\max}       &\text{for }V .
\end{array}                                                         \tag{21.2}\label{eq:21-2}
\] An ordinary payment is at the first gap of a live site \(q\) strictly after the counting site. At a bare end this can include the last gap. Require \(q\le\operatorname{cap}(B)\) for \(V\). All three tests below use only positions through the proposed target.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{General.} Count \(n\) steps to a reference \(b\) and choose the \(k\)-th site \(q\) in \[
   \{s\in\mathcal F:s>b,\quad 1000\le D_{\rm a}(b,s)\le2000\}.      \tag{21.3}\label{eq:21-3}
  \] The ordinal is one-based and fits in \(B\) by the bound \(2+\lfloor2001\Delta/g\rfloor\). A general hit may shorten the last edge to \(q\). No default visit strictly before \(q\) may be skipped. If \(q\) happens to be the default destination, the payment is still general.
\item
  \textbf{On the orbit.} Use the \(n\)-th default successor itself. For \(H\) require also the aged post witness of \S\,\ref{sec:21-3}. This is a condition on the payment even if no installation is requested or an installation fails. An on-orbit \(V\) payment needs no such witness to pay.
\item
  \textbf{Terminal.} Only \(V\) can use this format. Require an actual closing hard \(A\) and \(s_A^{\,0}\le\operatorname{cap}(B)\) at its exclusive stop. The payment is made at the ordered end of the segment, through the hard output \(v_A\) including the closing steps. No installation is possible. A bare word end gives no terminal.
\end{enumerate}

For a live post the cap test at a coordinate \(z\) says that fewer than \(\ell_{\max}\) positive default steps from \(p_B\) have landed strictly before \(z\). Indeed the default sequence is increasing. This proves the prefix assertion also when a later extension might supply the missing steps in \eqref{eq:21-1}. With no live post the terminal test on the cap is automatic. An installation will inherit this same cap. A bound on the length of a terminal payment alone could incorrectly allow one after its ordinary cap had been passed.

The opening to a terminal payment is within \(\ell_{\max}+23\) blocks. The unlike span uses at most 22, a slot and the gap before its post are in the same block, and at most \(\ell_{\max}\) visits from the post inclusive can occur before the stop. Before the hard output there is a final incomplete block. These counts and \S\,\ref{sec:18-1} give a cost bound \(100(\ell_{\max}+30)\), allowing also the final wait inside the hard. A general hit has at most 401 blocks from the reference to arrival, since complete steps cost at least 5 and there can be a shortened final edge. Thus \(31\ell_H\) blocks suffice for any fresh \(H\), including the initial search. Unresolved requests expire at the last possible time of use. Their comparison fields can remain longer.

\textbf{Naming lemma.} From a genuine high visit \(p\), a live site \(q\) with \[
                100\ell_H\le D_{\rm a}(p,q)\le110\ell_H              \tag{21.4}\label{eq:21-4}
\] has a general name from every allowed first rank. From each rank whose orbit contains \(q\) it has an orbit name as well, subject to the separate witness condition. From \(p_B\), or from \(p_*\), every live site \(q\) of cost distance at least \(D_*=100(\ell_{\min}+1)+3001\) and at or before the cap has a general name, and an orbit name if on the orbit.

To prove this, start at the indicated first site. For \(H\) it is within cost 500 of \(p\) by \S\S\,\ref{sec:13-4} and \ref{sec:18-1}. Count to the first point \(b\) whose remaining cost to \(q\) is at most 1800. The answer is strictly before \(q\), since each step costs at most 100 and any final incomplete part costs at most 200. Its remaining cost is at least 1700 by minimality, so \eqref{eq:21-3} applies. For \(H\), the count to \(b\) is at least \((100\ell_H-500-1800)/100\) and at most \(110\ell_H/5\). For \(V\), the distance hypothesis gives at least \(\ell_{\min}\) steps and the cap bounds the count above. The strict inequality \(b<q\) suffices for this last bound even with the infinite-cap convention. The counts to sites on the orbit itself meet \eqref{eq:21-2} by the same step bounds. This proves the lemma.

\subsection{Cache of right incidences}\label{sec:21-3}

Keep a cache indexed by ages \(0,\ldots,\ell_{\max}-1\). At a visited site the new entry is blank unless the site is the compulsory post of a soft \(\mathsf V\). At such a post the entry stores the \textbf{immutable packet} of that right incidence, together with its actual prediction position \(\hat r_0\) in the table moduli. Translate the residues as the reference point moves. Neither the success of its original request nor a decision on its mate is required. The numerical correction for a recalled packet will be supplied separately.

At an ordinary target \(q\), first count the actual visits since the episode started, including the arrival at \(q\). There must be a positive number \(m\) of them. The site of a general hit counts once, whether or not the incoming edge was shortened. Form the arriving cache as follows.

\begin{itemize}
\tightlist
\item
  For age \(\lambda<m\), use the actual entry \(\lambda\) visits back from \(q\), including \(q\) at age zero.
\item
  For \(\lambda\ge m\), use the previous cache at age \(\lambda-m\).
\end{itemize}

Cutting a cache to width \(w\) means blanking all entries of age at least \(w\). Apply the following first cut, never exceeding the cache size.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4050}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4450}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Payment}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Width}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Additional condition for payment}
\end{minipage} \\
\midrule
General, either type & \(1\) & none \\
On-orbit \(H\), named age \(a\) & \(a+1\) & accessible post at age \(a\) \\
On-orbit \(V\), post age \(b\) & \(b\) & \(b>0\) \\
\bottomrule
\end{tabular}}\par\medskip

Here \(b\) is the original count from the post, including the age already spent at installation. An accessible post for lookup is a nonblank entry satisfying \[
                         R_l\le\lambda<\ell_{\max}.                  \tag{21.5}\label{eq:21-5}
\] For \(H\) this is the mandatory aged witness. If it requests a \(V\) installation it must use exactly that witness. For \(V\) the width \(b\) means that every proposed recall, and every post preserved for an explicit \(H\), must be \textbf{strictly later} than its own post. A terminal has no outgoing cache.

After the installation checks of \S\,\ref{sec:21-4}, cut again to width 1 if no installation succeeded, or to \(\lambda+1\) for an installed \(V\) recalled at age \(\lambda\). Keep the first cut unchanged for a successfully installed explicit \(H\). In particular the actual new entry at \(q\) survives every ordinary hit. Cuts only remove access. They cannot manufacture an older post. An accessible post has an uninterrupted ordinary orbit from the post through its use. An intervening general payment strictly after the post would have erased it, and an orbit payment changes no step. This is why subtracting the age of a recalled packet from its original count is valid.

These rules specify an actual transition even with incomplete or erroneous instructions. The deletion argument of \S\,\ref{sec:24-1} will show why so little history suffices at a free checkpoint.

\subsection{Packet syntax}\label{sec:21-4}

For clarity we give the entire installation part of the finite instruction. The mode of payment determines what it can do.

\begin{itemize}
\tightlist
\item
  An \(H\) action supplies replacement histories, an age, a permission bit and a map \(b:M\to V\). Only on the orbit can it install anything, namely the \(V\) at that age with that map. The permission bit does not affect the witness test.
\item
  A \(V\) packet contains a mask and a color, a requested numerical value, and a plan. The plan has an ordinary name or a terminal flag, replacement histories, and an optional installation. A terminal ignores the histories and installation. An ordinary \(V\) can supply an \textbf{explicit residual} of an \(H\). On the orbit it can instead give an age, bit and map to recall a \(V\).
\item
  An explicit residual contains an actual row of high or single-\(\mathsf U\) form, a remaining \(H\) name, one \(H\) action, and a map \(b:M\to V\). There is just one remaining count. All ranks choosing among the original options have by now been resolved.
\end{itemize}

For a recall, require the permission bit and an accessible entry at the requested age \(\lambda\) in the first cut. Use the actual packet in the entry. Take its row with the actual position residues, and subtract \(\lambda\) from its ordinary count. Its remaining cap is \(\ell_{\max}-\lambda\). A terminal still has its original window, with the test at closure, and acquires no new window. The installation supplies its map in place of the numerical claim at the old opening.

Require every remaining ordinary count positive, and at most \(\ell_{\max}\) for a recalled \(V\) or \(30\ell_H\) for an explicit \(H\). For the recalled \(V\) its original count was itself at most \(\ell_{\max}\). For a general order require at least \(\ell_{\min}\) steps remaining \textbf{to the reference}, at every installation. General names always have positive rank. A designated row and sufficient life in \S\,\ref{sec:21-5} are also required. Failure of any installation check leaves the ordinary payment in force with no installed owner. Failure at the later target of an installed owner can only affect that later payment.

The map \(b\) specifies the addition \(b(h)\) for the actual product \(h\) to the target. Advancing the origin through product \(a\) changes the map to \(h\mapsto b(ah)\). For example the remaining correction after an original claim \(X\) at \(t\) and a requested value \(y\) can be represented at \(q\) by \[
                        h\longmapsto y-Xg[t,q)h .
\] This is a map on the monoid alone. There is no argument for the actual entering observer. The observed first part and bit of a high table evaluation can likewise be fixed in such a map. When a live order is copied one uses its remaining map, including any subtraction already discharged on a hard. The precise signs are given in Section~\ref{ch:23}.

There is no circular packet definition. An \(H\) action contains an ordinal, never the \(V\) packet to which it might refer. An explicit residual can then contain a full \(H\) action, and an immutable \(V\) packet can in turn contain one such explicit residual.

\subsection{Retaining the past}\label{sec:21-5}

An ordinary hit at \(q\) starts a new episode. Keep separate the following three kinds of information.

\textbf{Comparison rows.} A replacement contains up to 100 cells per age \(1,\ldots,L_f\) and an optional dedicated cell at age zero. Each nonblank cell gives a row, including its position residues relative to \(q\), and a bit for unconditional use. For the dedicated cell the bit is always set. Replacement is wholesale. In particular, it may supply synthetic rows or omit a previous row. The dedicated cell leaves room in the new block for the actual fresh starts at \(q\).

To install an order, designate a nonblank cell with bit set, possibly the dedicated one. Require exactly the proposed row including position. A cell of age \(e\) has remaining life \(L_f-e\). With \(n\) the remaining count and \(\lambda\) the recall age, the following life must be available. \[
\begin{array}{c|c}
 \text{orbit} & n\\
 \text{general} & n+\ell_H\\
 \text{terminal} & \ell_{\max}-\lambda
\end{array}
\] The general allowance covers the distance after the reference. A previously installed owner interrupted on its way to a payment may use its own cell, with the elapsed time deducted. A newly copied fresh row can use the dedicated cell. The bit may remain set even for a dropped or failed order. The cell alone does not grant an installation.

Within the episode keep adding the actual high row of every visit and the row of every raw low output, whether or not its request could pay. This includes the potential single-\(\mathsf U\) row at the start of an unlike pair and the \(\mathsf V\) row at the finish. On a support carrying both, the row is that of \(\mathsf V\). Compare the column of a fresh opening with every such earlier row and every supplied cell of current age at most \(L_f\). Require the ordinary negative comparison if the row and column are both high or both low, or if the age exceeds \(K\), or if the bit is set. Use the row's own block and the column's opening block to compute the age. Thus for an unlike pair the extra row can be avoided even when it did not issue a forecast. For the pair's own \(\mathsf T\) only the actual row at the finish counts.

The weak veto on fresh highs is a different test. A low opening can exercise it only if it is issued in the \textbf{current episode}. A raw slot in a retrospective history can still be a partner in a qualification test or a mate. It does not by itself veto a fresh high after the payment. This distinction is needed at the clean visits of \S\,\ref{sec:24-1}.

\textbf{Recent visit history.} The underlying tape retains the real letters, stamps, low records and their order. The earlier visit path is read with compulsory visits marked at prescribed sites. An orbit hit leaves these marks unchanged. At a general hit one can change the marks, using just two reverse ranks. This is how the receiving side can reproduce recent visits even if the incoming step does not coincide with its own earlier path.

Let \(r\) be the previous episode start. In the actual raw site list strictly before \(q\), let rank zero mean the immediate predecessor. Two optional rank fields in \([0,B)\) name \(i\) and \(j\). The first is required for a successful replacement. A blank second field means \(j=q\). Require \[
 r<i<j\le q,\qquad
 k=\min\{n:N^n(i)\ge j\},\qquad
 1\le k\le M_{\rm hist},\qquad N^{M_{\rm hist}-k}(j)=q .
\] All named sites must be live and on the current piece, with the cuts at their first gaps. These tests use only the prefix through arrival. A reverse rank is unambiguous even across a long gap of zero cost, since it counts the actual sites. In a valid replacement mark \(i,j,q\) as compulsory, identifying repeated endpoints, and otherwise mark just \(q\). Previous marks through \(r\) stay fixed.

Consequently the new operative history from \(i\) to \(q\) has exactly \(M_{\rm hist}\) steps, ordinary except for a possible shortening into \(j\). The entry into \(i\) can itself be shortened, but lies outside this window. In the fallback case only the entry into \(q\) can be shortened on the current piece. The path used for subsequent tests is the resulting one. We do not also append the incoming last edge. The entire window costs at most \(100M_{\rm hist}\). The ranks needed for actual copies fit in the allowance of \S\,\ref{sec:19-1} by spacing.

In a current episode no further change is made before its first payment. Since a fresh general count and every installed general residual have the reserve \(\ell_{\min}\) to the reference, an actual general hit has ample preceding default history on this piece. Successive actual general arrivals are separated by that reserve, even with intervening on-orbit payments. The spacing argument in \S\,\ref{sec:22-4} will use this separation, and the small windows after a replacement have at most one shortened edge as just proved.

No change here alters the existence of an unlike mate. In particular a hit after a \(\mathsf U\) opening dismisses its ordinary application even if its mate has not yet appeared. The nominal input term and the pairing data are still needed if the mate turns out to be hard.

\textbf{Actual elapsed visits.} The cache of \S\,\ref{sec:21-3}, the time remaining on an order, and clearance around actual payments use actual elapsed visits. No replacement renews an allowance. Within the following episode the fresh tests use the operative history, and the ages of the supplied rows advance by the actual subsequent blocks. This separates the reconstruction of recent observations from both the cache and the lifetime of any active request.

\subsection{Size before the angular trials}\label{sec:21-6}

The ranks, ages, counts and lengths of arrays above have bounds fixed in \S\,\ref{sec:19-1}. The row symbols contain only a kind, early colors, masks, comparison residues and flags. In particular every mask is a set of size at most \(B\), even in a synthetic history. The actual geometric observations for the recent history stay on the tape. The two ranks do not encode a sequence of letters, microscopic distances or power counts. The monoid, observer space, and hence all maps \(M\to V\) are fixed.

This gives a finite early alphabet for the high direct combination, including its entire table of rank options. Following the order of \S\,\ref{sec:21-4} fixes the right packets next. Their installation fields do not include the control for restarting on a hard. That control is supplied separately at the low clock. The larger records needed for agreement can therefore store bounded data on these immutable packets without any recursive requirement on the early alphabet.

\sourceNote{\emph{Lean references.} The high\firstsource{168}, single-\(\mathsf U\)\firstsource{169} and right-incidence\firstsource{170} sources use the ranked names\firstsource{171}, cap test\firstsource{172} and ordered target test\firstsource{173}. See packet syntax\firstsource{174}, cache transitions\firstsource{175}, installation checks\firstsource{176}, life\firstsource{177}, stored rows\firstsource{178}, rank traces\firstsource{179} and reconstruction\firstsource{180}.}

\section{The chronological calculation}\label{ch:22}

An ordinary segment extends through its closing hard or to the true end. Partition it into episodes at the successful ordinary payments. Each new episode starts just after the incoming payment and before the fresh openings at that visit. Its data are the corrected observer, the history and cache of Section~\ref{ch:21}, and the one installed owner if there is one. At the beginning of a word there is no incoming order. Include low opportunities even before the first site. The restart at a hard is specified in \S\,\ref{sec:23-4}.

The point of separating episodes is that the test of a single applicant uses one fixed path. It assumes that no one else has paid yet. We first prove uniqueness and then show how to use this test without making any assumptions about the later path.

\subsection{Success in an episode}\label{sec:22-1}

Extend the operative history at the beginning of the episode by the ordinary default steps \(N\). Use this \textbf{one} extension for all the tests in the episode. Write \(b\) for its block label. Until the first actual payment it agrees with the actual continuation. At that payment a general arrival may shorten a step.

Put the installed order first, if present. Its opening and finish are just before the fresh starts of this episode. At each subsequent coordinate use the following order.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Reach the first gap. An incoming payment belongs to this gap.
\item
  Issue the fresh opening, if any, for the visit or for the low whose first output is here. Apply the mate rule on the full ordered tape. A right output ending an unlike pair is not another opening.
\item
  Read the ordered steps there. In particular a closing payment is through the closing symbols at the end of the segment.
\end{enumerate}

At a common letter coordinate this is only an order for tests. The actual products use the steps of the tape in their original order. A site and a low output cannot coincide, by the void around the latter. Every low, including a hard, supplies a column at its opening and a row at its finish. A hard finish supplies no ordinary launch on this segment. Its numerical action is specified in Section~\ref{ch:23}.

Here are the conditions for a request to be \emph{successful} on the default continuation. Keep the columns, forecasts and raw comparison partners of other openings even if their own requests fail.

\textbf{Permission.} For a fresh application impose \(\mathsf C\) of Sections~\ref{ch:19} and \ref{ch:21}, with all applicable earlier forecast cells and raw rows. A fresh low with a nonterminal target needs \(W_{\rm low}\). A fresh high needs the failure of \(W_{\rm low}\) for every near low opening of \textbf{this episode}. For a high \(v\) and low \(l\) nearness means \[
 b(\operatorname{open}l)\le b(v)+K,\qquad
 b(v)\le b(\operatorname{finish}l)+K .
\] This includes a visit between the halves of a pair. A single \(\mathsf U\) uses the low launch conditions even though it issues an order of type \(H\). A request installed at the beginning already has permission. It does not participate in the near exception.

\textbf{Target and time.} Require the actual source, numerical fields, applicable rank, name and live or closing destination of Section~\ref{ch:21}. A claim is a field, not an assertion of equality to the entering observer. Require the first counting point and the designated post witness whenever prescribed, and the cache readiness tests of \S\,\ref{sec:21-3}. Do not require a later installation to succeed. The hit must be after the finish of the request and in the segment. Use the following time tests on the default continuation.

\begin{itemize}
\tightlist
\item
  For any fresh ordinary applicant allow at least \(K+23+2m_h\) blocks from opening to hit.
\item
  For a fresh high require at least \(\ell_{\max}+23+K+1\) blocks from opening to hit.
\item
  For a terminal require at most \(\ell_{\max}+23\) blocks from opening to the segment end. This applies also to an installation of a terminal, with the installing visit as its beginning.
\end{itemize}

The fresh ordinary bounds hold at the intended applications by \eqref{eq:21-2}. Counting to a general reference suffices, even if the hit is in a partial block. The terminal bound follows from the post count in \S\,\ref{sec:21-2}. Insisting on these times explicitly will also handle bad data. An installed ordinary order can have only one orbit step left.

\textbf{Forecast.} From strictly after the finish through all openings strictly before the hit impose \(\mathsf T\). Include fresh starts at the receipt issuing an installation. For each applicable column require the positive table entry and life reaching the column, with age counted from the finish. Use the actual final row of the request. Skip near comparisons of a fresh high and low. There are just two further omissions.

\begin{itemize}
\tightlist
\item
  At a general hit omit any \textbf{high} whose opening is in the very block of the hit on the default continuation. This is the high of the last incomplete step. A hit at the default destination has a new block, so the preceding high must be included.
\item
  At a terminal omit subsequent highs. A terminal launch needs no weak qualification. Its other requirements remain, including the ordinary past comparisons at a fresh opening and the subsequent low comparisons through the hard.
\end{itemize}

Never omit a low merely because the current block is incomplete. If only its \(\mathsf U\) opening is yet visible, that is already its column. The hard closing a pair supplies no second column. An old low whose opening was dismissed before this episode does not issue anew at its finish.

Make the earliest successful payment. Transport the observer through the intervening products and add the specified correction. At an ordinary target use the history, cache and installation rules of Section~\ref{ch:21} and repeat. At a closing target end the segment with the prescribed addition through the hard. If no one succeeds, use the default hard action at a closing hard, or simply finish the tape at a bare end. There is no terminal action at a bare end. Ordinary payments through its last gap have already been tested.

\subsection{Opposition and uniqueness}\label{sec:22-2}

We prove a precise ordering assertion. Suppose \(i,j\) are both successful in the tests of \S\,\ref{sec:22-1}, with \(i\) opening first. Then \(i\) hits strictly before \(j\). Furthermore, if \(j\) opens before \(i\) hits, then \(j\) is a fresh high and \(i\) has a general hit in the block of \(j\).

To see this, the near case is impossible. For an ordinary low and high, one needs truth and one falsity of the same \(W_{\rm low}\). For a terminal at a low opening the latest possible end is at most \(\ell_{\max}+23\) blocks after it. A high born no more than \(K\) blocks before this opening, or at any time thereafter, cannot mature in this segment. This also rules out a fresh high born after an installed terminal.

Outside the near case, \(i\) finishes before \(j\) opens. Indeed two low opportunities do not interleave by \S\,\ref{sec:18-3}, a high has zero span, and a high between two halves of a pair would be near. Thus if \(j\) opens before \(i\) hits, the forecast of \(i\) should meet \(j\)'s column. Its positive comparison, including the required life, contradicts the negative one required at \(j\). This uses the row at the finish of \(i\), even if an additional earlier row was also recorded. An installed owner has its unconditional cell and is subject to this same argument.

There remain the two omissions in \S\,\ref{sec:22-1}. We have just excluded a terminal with a later successful high. In the other case \(i\) has a general hit in the very block of the later high \(j\). Its hit is strictly earlier than that of \(j\) by the maturity bound. This proves the assertion when the two intervals overlap. If \(j\) opens after \(i\) hits, its own hit must in any event be later. Openings at a payment site follow that payment in the order of tests.

Since an opening has only one allowed first count and the name has at most one target, the first payment and its command are unique. An installed owner passing all its own tests wins outright.

We will use a version without named destinations. Say an ordinary issue \emph{survives to a cutoff} \(c\) if it has permission, is nonterminal and satisfies its applicable forecasts for all openings after its finish with block label \textbf{strictly less} than \(c\). There is no last-block omission in this test. Two such issues on the same episode, each starting strictly before the other's cutoff, are identical. Otherwise the near case is impossible by the common weak test, and the earlier forecast through the later opening contradicts the later permission. This argument does not require a future target to exist.

\subsection{Decisions through a prefix}\label{sec:22-3}

Fix the ordered structural tape, making the endpoint fields of a support available at its completed output. We show that the payments through a given live site are determined by the prefix through arrival there. A closing operation is determined through the corresponding hard output. This claim concerns the structural tape. Its use on different literal words will require the prefix and aperture comparisons of Sections~\ref{ch:24}--\ref{ch:28}.

First fix a single episode and an arrival coordinate \(q\). Compare two continuations with common data through \(q\), including the earlier operative marks and the current episode's initial data. Suppose \(q\) is a live site in both. We can transfer every successful application hitting \(q\) from one continuation to the other.

\begin{itemize}
\tightlist
\item
  Earlier sites, the cost through \(q\), and all completed default steps are determined by \S\S\,\ref{sec:13-1}--\ref{sec:13-3}. A new compulsory post cannot be inserted before \(q\). The prefix also decides whether a pending default step has reached its destination. The tests at a general target need only the count to its reference and the rank through \(q\). The cap test of \S\,\ref{sec:21-2} is already decided. The actual earlier post entries, incoming age cuts and ordered products agree.
\item
  A high of a completed earlier step has its priority decision, any applicable \(\mathscr J\) test and the required forecast and column by the next visit. The one potentially incomplete high cannot itself reach a counting visit in time. Its column is precisely the one omitted when necessary at a general hit. The case of a general hit exactly at the next visit uses the completed step.
\item
  Each earlier low output is visible at the first site after its slot. No site between a possible hard stop and that output is awaiting a decision. A new \(\mathsf U\) needs only its present column for a subsequent comparison. Its potential mate does not change this column. At a \(\mathsf V\) the earlier mate test can be made with the prefix. The ordinary negative test can use the extra earlier raw rows of \S\,\ref{sec:21-5}. In the last incomplete block an unresolved high row is near every low opening there. No missing ordinary far comparison is being assumed.
\item
  At an ordinary fresh issue capable of paying by \(q\), its own launch, mate, counting option and qualification are settled. For a low the mate interval takes at most 22 blocks. The pilot and the room and partner tests are settled with delay \(23+2m_h\) from opening. For a high all possible near lows start at most \(K\) blocks later. Thus the time \(K+23+2m_h\) in \S\,\ref{sec:22-1} puts all the required answers in the prefix. A low veto considered here uses its actual earlier comparison partners and the same default continuation. An installation has permission and its fixed remaining data without these launch delays.
\item
  This supplies \(\mathsf C\), every required intervening column for \(\mathsf T\), the product and the resulting numerical map evaluation. At a general payment the replacement ranks are checked through \(q\) using only this prefix. At a terminal one has the whole closing segment, with no need for a qualification beyond the stop.
\end{itemize}

The transfer in both directions proves that the first hit, if through the common site, is the same. Start again there and repeat. Each ordinary payment advances strictly, so induction proves the assertion through the given site, including the last gap at a bare end. Through a hard, use the same argument up to the stop and then the full closing calculation. An observer transported to the early interior point of the hard is already known at its output. There is no correction to anticipate at the interior point.

In particular numerical decisions through a prefix can be made without resolving every candidate born in that prefix. A pending declaration, an unfinished high or a qualification using later partners can remain unanswered. For a port in the middle of an unfinished calculation we will keep its \emph{dependence} on the continuation, by the finite-state argument in Section~\ref{ch:27}.

\subsection{The veto near general hits}\label{sec:22-4}

The last possible exception to forcing is a general hit that omits the very high whose physical proposal we want to use. Also, near a general hit an operative history can differ from the actual sequence of arrivals. We exclude a small number of choices of the physical high sender. This restriction does not change the chronological calculation.

Write \(\Theta_* = M_{\rm hist}+12000\), \(\eta=1\) as in \S\,\ref{sec:19-1}. For a general order issued in an episode, let \(k\) be its actual first counting point and \(n\) its count to the reference. For an installation take its issuing visit and its remaining count. Set \[
                         \rho=b(k)+n.
\] This number is defined even if the default continuation never reaches that reference. Use the true opening, permission and option, including the checks on the supplied ordinary past and extra raw rows. Do not ask for a target or a successful later installation.

At a position of block \(t\) in this episode, before any earlier payment of the episode, test for an ordinary issue with this general name which survives to \(t-\eta\) and satisfies \[
                       \rho\le t+\Theta_*,\qquad t\le\rho+400.
\] Negative cutoffs are taken as zero. We call this the warning test. It deliberately ignores possible recent failures. An actual general hit on the default calculation is at most 400 blocks after its reference by \eqref{eq:21-3}, since the 400 counts only complete default steps before or at the hit. The shortened arrival may add one to the actual block number.

Here is the bookkeeping for counting warnings. Use \(u\) for the \textbf{actual} block number of a tested position and \(r\) for the episode start. Use \(b_{\rm act}\) for the actual block labels. Record a warning at \(u\) if the test holds before any strictly earlier payment in this episode and \[
      0\le (u-b_{\rm act}(r))-(t-b(r))\le 1 .
\] Allow the test in the incoming episode at its payment itself. Up to a first hit the two elapsed counts agree, except for the possible extra arrival just noted. The delay by one in the cutoff avoids needing an unresolved current block. At every physical high left exclude a visit of actual label \(v\) if some warning has \(u\le v\le u+\Theta_*\). This includes every actual general hit and \(\Theta_*\) visits after it. It also applies when the high might be used before a single \(\mathsf V\).

\textbf{Protection on a changed continuation.} At an unexcluded high \(p\), no successful general application in the current episode can have its target from \(b(p)\) through \(b(p)+\Theta_*\). Indeed the true permission and predictions of such an application imply survival to \(b(p)-\eta\). Its reference satisfies the two displayed inequalities at \(t=b(p)\). These assertions hold even if a different payment would be earlier. The warning at \(p\) itself would exclude it.

The same protection holds on a continuation with the same settled data through \(p\) as in \S\,\ref{sec:22-3}. To verify this direction, take a proposed successful general application on the changed continuation. Its counting point is at least \(\ell_{\min}-\Theta_*\) blocks before \(p\), by the reserve to its reference. Even for an installation this puts the counting point on the common side. By \eqref{eq:19-1}, \[
                         K+23+2m_h\le\ell_{\min}-\Theta_* .
\] Thus the applicable option, ordinary permissions, all relevant low qualifications and the earlier comparisons agree. Through the cutoff strictly before \(b(p)-\eta\) all needed columns agree as well. Transfer these tests alone to the witnessed prefix. They give the forbidden warning there. No transfer of a future rank search or a future failure time is required. This argument uses the corresponding episode and elapsed counts from \S\,\ref{sec:22-3}, so it works also with translated coordinates and equal earlier observations as in Section~\ref{ch:25}.

A payment intervening first would start a new episode. Any general order in it must have the reserve anew, so such an intervention cannot insert a general change in the short window. In particular no general hit can omit the protected high's column in its own block or interrupt the gap of \S\,\ref{sec:18-5}.

\textbf{Loss estimate.} We give the quantitative argument, since replacing a potential warning by a check only for an actual payment would not give one-sided protection. Let \(u_1,u_2\) be warning labels. For either warning the episode and the particular issue used to witness it have already started by the warning, with at least \(\ell_{\min}-\Theta_*\) blocks of age. In particular no excluded visit has zero-based index below \(K_s\).

Suppose \[
              |u_1-u_2|+\Theta_*+\eta+1<\ell_{\min}.
\] The two warnings belong to the same episode. Otherwise the later episode would have to start strictly before the earlier warning, by the preceding age bound, contradicting the absence of an earlier payment there. In their common episode write \(t_1,t_2\) for the tested labels. Their difference differs from the actual difference by at most one. Each witnessing issue starts strictly before the other's cutoff, so \S\,\ref{sec:22-2} gives the same issue and the same \(\rho\). Consequently \[
                        |u_1-u_2|\le\Theta_*+401.
\] If two excluded visits are at distance at most \(5K_s\), their warning labels are at distance at most \(5K_s+\Theta_*\). They satisfy the strict inequality above by \eqref{eq:19-1}. Hence the two excluded visits themselves are at distance at most \[
                          c_*=2\Theta_*+401 .
\] Moreover, two actual general hits must be farther apart than \(5K_s\) by the reserve of the later one. This proves the separation required in Sections~\ref{ch:19} and \ref{ch:20}, independently of their packing estimates. No separation of orbit payments is needed.

In particular, in any interval of \(n\) actual visits, by splitting it into pieces of \(K_s\) visits we lose at most \[
                  (c_*+1)\lceil n/K_s\rceil .                      \tag{22.1}\label{eq:22-1}
\] In an interval of \(K_s\) visits this is less than \(K_s/50\). The same estimates hold if one ignores unavailable positions at an endpoint. The special hypotheses near the beginning or end of a physical strip are handled separately.

\subsection{Consequence for a physical proposal}\label{sec:22-5}

Suppose an application has been justified at a physical opening. This means its actual fields and permission are correct, its target and applicable forecasts are valid on the uninterrupted continuation, and the calculation has reached its opening with no earlier payment still to process. Use the low tests of \S\S\,\ref{sec:19-4}--\ref{sec:19-6} for an ordinary low and the through-hard tests of \S\,\ref{sec:22-1} for a terminal. For a high require in addition the protection of \S\,\ref{sec:22-4} and the absence of qualified near lows from Section~\ref{ch:20}.

Then this application pays. If another successful issue would pay first, the ordering assertion of \S\,\ref{sec:22-2} forces that issue to be earlier. Its hit would nevertheless be after the proposed opening, by hypothesis. Thus the proposed application would have to be a high and the earlier one a general payment in that high's very block. This is ruled out by \S\,\ref{sec:22-4}. This also proves the assertion for a low opening whose mate or initial rank is still unresolved when the first apparent intervention is considered. A high's own incoming payment precedes its opening and is already taken into account. In the single-\(\mathsf V\) case \S\,\ref{sec:18-5} and the protection at the earlier high justify the approach to the low.

The conclusion is about this payment, including its numerical correction. The correctness of the ensuing computation, in particular the effect of any installation, needs the separate receipt arguments of Sections~\ref{ch:24}--\ref{ch:26}.

\sourceNote{\emph{Lean references.} The ordering and opposition lemmas\firstsource{181} apply to the episode\firstsource{182} with fresh and installed notices\firstsource{183}, additional raw rows\firstsource{184}, hard-finish suppression\leansource{139}, grants\firstsource{185} and first successful requests\firstsource{186}. See the prefix comparison\firstsource{187} and histories at actual sites\firstsource{188}. The warning is Hazard\firstsource{189} with actual-time accounting\firstsource{190}. Its diameter\firstsource{191}, loss estimate\firstsource{192} and protection on a changed continuation\firstsource{193} are separate lemmas.}

\section{Low contacts and hard operations}\label{ch:23}

The mathematical calculation uses numerical claims as constants. The verification at a physical contact proves that the appropriate claim is correct \textbf{on that use}. The proofs of opposition and uniqueness do not compare claims to the running observer.

For each physical choice keep a witness consisting of a whole original word with its initial observer. At a splice, use the left witness up to the cut and test the actual right suffix against the right witness. In particular, the left calculation begins at its original root. If the right suffix has changed, the right reference calculation is run on the old right prefix followed by the new suffix. The two initial observers are allowed to differ. Section~\ref{ch:28} will prove equality of the resulting final values.

Write \(X(t)\) for the observer through arrival at \(t\), including any incoming payment there. Specify the side of an operation if there are several at one coordinate. As in \eqref{eq:18-4} the product \(g[s,t)\) is in the order of the structural tape. In particular a pair of positions with equal letter coordinate may enclose a nonidentity product. We need three separate output values.

\begin{itemize}
\tightlist
\item
  A high right asks for \(y\) at a later site, with the receipt fields of Section~\ref{ch:21}.
\item
  A low right on \(B\) gives an \textbf{immediate} observer \(y_B\) and a control \(\alpha_B\) at the ordered output \(v_B\). These are the desired data in the right reference calculation after the whole support.
\item
  That same right can give a \textbf{later} observer \(Y_B\) in its immutable packet. This value is at the target of a possible soft payment, including a terminal one. Section~\ref{ch:26} constructs this alternative when needed.
\end{itemize}

There is no reason for \(y_B\) and \(Y_B\) to agree. The immediate control must satisfy the prefix and offset condition of Section~\ref{ch:27} if used for a hard restart. On arbitrary data, an inadmissible control is replaced by the empty starting control.

\subsection{The incoming calculation at a physical left}\label{sec:23-1}

At a physical high left require its nominal site \(p\) to be an actual visit, and its observer claim to equal \(X(p)\). Include the physical history tests and the veto of \S\,\ref{sec:22-4}. The full outgoing angular instruction might still be unknown. The right of a high-high use with a direct prescription can use \S\,\ref{sec:22-5} once its conditions are verified. For a possible encounter with a low right see \S\,\ref{sec:23-2}.

At a physical low left on \(A\), use the prefix of a proposed nonempty frame through its early point. Require \[
            x_A=X(s_A^{\,0}),\qquad s_A^{\,0}=\hat\ell_A+100\Delta . \tag{23.1}\label{eq:23-1}
\] The equality is on the hypothesis of a genuine \textbf{nonempty} use. Even a left taken from a passive support in its original word can be tested this way. In that case we use its actual entering state and the specified initial spelling of a nonempty frame. A low agreement will instead compare the true whole transfers in \S\,\ref{sec:28-1}. It need not give a genuine occurrence of \eqref{eq:23-1} inside the shortened frame.

Here is why this prescription and the earlier comparison checks are unilateral.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The left data determine the earlier supports, their final projections and the entering control and observer by the aperture bounds of Section~\ref{ch:12}. The current nominal alignment, phase and left trim are fixed. The whole previous calculation uses the deterministic prefix action described in Section~\ref{ch:27}.
\item
  On the nonempty hypothesis the frame begins with its header and an unmodified literal power. There is no initial stamp. From its input one reads \(100\Delta\) letters less the left trim to the early point, a positive length strictly less than \(L_{\rm in}\). The first gap there is unambiguous, and the prefix just read is independent of the unknown true count, further deletions, or hardness. This is the same prefix for every nonempty continuation under consideration.
\item
  By the site-free interval of Section~\ref{ch:13}, the remaining interior through \(v_A\) has no visit. Every visit earlier than the early point was before this void. Completed earlier steps have all their required data through arrival by \S\,\ref{sec:22-3}. An unresolved high spanning the onset is near the low. Its ordinary row is not needed for a far comparison at the low. An already installed forecast remains explicit. An incoming terminal through a possible hard acts only at its \textbf{output}.
\item
  The pending control at the early point supplies the earlier tests for the conditional start in \eqref{eq:23-1}. Use every applicable earlier row of \S\,\ref{sec:21-5}, including the provisional row of an earlier \(\mathsf U\) and earlier terminal forecasts. The earlier raw partners and positions for the weak tests are covered by the lists of \S\,\ref{sec:19-6}. A correction depending on an as yet unavailable low qualification cannot occur in the short unsettled approach by \S\,\ref{sec:22-1}. The bounded prefix queries used here are described in \S\S\,\ref{sec:27-3}--\ref{sec:27-4}.
\end{enumerate}

Use the middle column of \S\,\ref{sec:19-3} and the prescribed earlier weak and pilot choices. The ordinary past test is indispensable even on a hard use. For a forced nonempty continuation the common prefix gives the actual claim \eqref{eq:23-1}. It also gives the numerical value transported from there to the opening without any intervening payment. We do not assert a value at an unknown position deep inside an omitted power.

\subsection{\texorpdfstring{The single \(\mathsf V\)}{The single V}}\label{sec:23-2}

At an actual \(\mathsf H,\mathsf V\) contact on \(B\) the right is a single by \S\S\,\ref{sec:12-4} and \ref{sec:18-3}. Its gap on the left is \(h=c_L\). Recover \(p\) and the high left claim \(X_*\) by \S\,\ref{sec:18-4}. The default gap lemma of \S\,\ref{sec:18-5} and the protection of \S\,\ref{sec:22-4} leave no intervening visit through the slot of \(B\), or through its stop in the hard case. In fact the nominal high is itself a regular arrival. A payment on that arrival is already included in \(X_*\). There is no intervening nonempty output. Thus \(p\) is the last visit before this low opening and its preceding pilot observation is genuine. There are no further additions before the opening. At the indicated points \(t\) the observer equals \[
                                  X_*g[p,t).                        \tag{23.2}\label{eq:23-2}
\] All stamps in the approach are included. On a hard this assertion is through the ordered linear part at the output before the closing action.

The ordinary earlier-row check is the third column of \S\,\ref{sec:19-3} at \(h=c_L\), imposed on the high left. Earlier applicable visits before \(p\) are settled. The check includes the installed rows through the arrival at \(p\). The new high opening there is near. It is subject to the common weak test in the ordinary case and cannot mature by the close in the hard case. Its as yet unknown row is not needed for ordinary avoidance. The two physical arms give the required weak choices on an actual soft ordinary use by \S\,\ref{sec:19-6}.

This proves the numerical and earlier-comparison assertions even if the high at \(p\) eventually issues an unrelated instruction. For an arbitrary mathematical opening without this physical justification, use the nominal term \eqref{eq:18-4} with zero on failure. It is still independent of the entering observer.

\subsection{Fresh numerical orders}\label{sec:23-3}

First record the nominal incoming term at each nonempty output \(v_A\). For a left incidence use \(x_Ag[s_A^{\,0},v_A)\). For a right-only incidence use the recovered value at \(s_A^{\,0}\) from \S\,\ref{sec:18-4}, transported to \(v_A\). We call this the \emph{debit} at \(A\). It is computed even on data for which the numerical claim might be wrong. On a pair use the debit only at the first incidence.

For a fresh soft low, carry its debit through the actual product from the opening to the first counting site, or to the terminal starting point in \S\,\ref{sec:21-1}. The resulting map of the remaining product subtracts this transported term from the promised observer. In the following table \(t\) is the actual target and \(y_*\) denotes \(y\) for a high right and \(Y_B\) for a soft low right.

\par\nopagebreak\medskip
\noindent{\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5600}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.4400}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Origin}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Correction added at \(t\)}
\end{minipage} \\
\midrule
High with direct claim at \(p\) & \(y_*-xg[p,t)\) \\
Single \(\mathsf U\) or pair starting on soft \(A\) & \(y_*-x_Ag[s_A^{\,0},t)\) \\
Single \(\mathsf V\) & \(y_*-X_*g[p,t)\) \\
Opening reissued after a discharged hard \(\mathsf U\) & \(y_*\) \\
\bottomrule
\end{tabular}}\par\medskip

At a high with an unprescribed table use the actual correction of \S\,\ref{sec:17-2}. Reducing it to the first row requires the corresponding equality of data. For an installation use its remaining map, evaluated on the real later product. There is no additional nominal subtraction on recall.

For a genuine single \(\mathsf U\) the designated high right at \(h=c_R\) is used solely for its response and initial search. Section~\ref{sec:18-2} covers the representative of a large age. The high right does not act a second time on the observer between \(h\) and the output. For a genuine pair obtained by distinct low tags, either on one support or on unlike supports, both required fields are the actual ones. A single claim at the first \(\mathsf U\) suffices. Even at an unlike common gap its product extends all the way to the target.

On a forced fresh ordinary use the subtracted term equals the observer transported to the target in the absence of an intervening payment. For the second row this uses the void after \eqref{eq:23-1}, for the third it uses \eqref{eq:23-2}, and for the last the true input after discharge is zero. Section~\ref{sec:22-5} gives the payment once the permission, target and receipt checks hold. Hence the new observer is \(y_*\). The same calculation gives the final observer of the segment for a terminal. None of these equalities follows merely from agreement of low names.

\subsection{The ordered output of a hard}\label{sec:23-4}

Let \(B\) close the segment. Let \(A\) be the start of the opportunity finishing on \(B\) in this segment. This is \(B\) itself except for a right-only hard with an earlier unlike mate. Let \(w=v_B\) and write \(X_{\rm lin}(w)\) for the observer after all products through the hard, before its final correction. If no terminal succeeds, subtract the debit at \(A\) carried to \(w\) and add \(y_B\) if there is a right incidence, zero otherwise. The three single-support cases are therefore \[
\begin{array}{ll}
 X_{\rm lin}(w)-x_Bg[s_B^{\,0},w)+y_B
       &\text{both incidences},\\
 X_{\rm lin}(w)-x_Bg[s_B^{\,0},w)
       &\mathsf U\text{ alone},\\
 X_{\rm lin}(w)-X_*g[p,w)+y_B
       &\mathsf V\text{ alone without a mate}.
\end{array}
\] In the last line use the failure convention of \S\,\ref{sec:23-2}. Uniqueness of the start of a closing opportunity is exactly the uniqueness of a mate in \S\,\ref{sec:18-3}. Keep its nominal term even when its earlier ordinary application has been dismissed. The active support has no terminal stamp, and the output symbol has identity product. Thus transporting the debit to the first gap at \(v_B\) gives the correct term at the ordered output. A stamp on a \emph{subsequent} support with the same coordinate is outside this operation.

If a terminal succeeds, use its correction \textbf{instead of the entire default correction}. For instance, for a fresh order with input claim \(x\) at \(t_0\) and promised value \(Y_{\rm old}\) the result is \[
                   X_{\rm lin}(w)-xg[t_0,w)+Y_{\rm old}.           \tag{23.3}\label{eq:23-3}
\] For a discharged or installed order use its own prescription. The outgoing control is the same in either case. In \eqref{eq:23-3} a true payment puts \(Y_{\rm old}\) after the closing operation. No inversion of a product is needed.

\textbf{Control with a right incidence.} Use the control \(\alpha_B\) requested by that right after the admission check. This applies also to a hard completing an unlike pair. It is a prefix control, with whatever pending questions it represents. Do not also append a new competing old packet from the hard just closed. A prescribed control and the actual observer after closure are independent components.

\textbf{Control for a hard \(\mathsf U\) alone.} In the closing segment \(B\) was the last support, so it could not yet have a later mate there. Reissue it in the next segment with zero nominal debit. Here is a precise way to provide that initial history without retaining the old computation.

Take one artificial frame with the same period, phase, end trim and record, except that the left claim is zero. Give it zero start trim, no stamps, soft \(\mathsf U\)-only status, and \(L_{\rm in}+b_{\rm age}+1\) complete copies. Use as control the prefix state reached by reading this frame alone. It is an admissible history, including the end-trim condition of \S\,\ref{sec:27-5}. Its purity from the beginning leaves no earlier site, raw output or forecast. Its initial debit is zero. This state is a prescription for the \textbf{control only}. Put the actual numerical output of the preceding operation at its end. There is no second multiplication by the artificial power.

Keep the true continuation after that end. The gap, phase, right trim, exposed age and end-relative tests at a potential unlike mate are unchanged. The artificial length is large enough for the entire representative in \S\,\ref{sec:18-2} and the relevant past of its delayed thresholds. The first site for a single is computed with its actual transferred suffix, and counting begins at the first visible visit as usual. Use the ordinary future tests, including the applicable pilots and weak comparisons. There are no past requirements to meet before the artificial frame. A launch can still fail for lack of room. Sections~\ref{ch:24}--\ref{ch:28} use this construction only with the required receiving margin. In Section~\ref{ch:27} we distinguish the finite family of artificial prefixes exactly, so any past chosen to witness this state describes this same frame.

On a genuine forced hard left, or on a forced high left against a single hard \(\mathsf V\), an incoming terminal cannot take precedence. More generally let \(i\) be the actual opening that finishes on the hard, and suppose the approach to it and the ordinary earlier-row avoidance at it are established. There is no later separate low opening, and the segment ends within 22 blocks of \(i\). A fresh high born at most \(K\) blocks before \(i\) or any time after it cannot mature. A farther earlier applicant still able to pay after \(i\) would have to predict \(i\)'s column, even at a terminal. This contradicts the ordinary past check. An installation must also make that prediction. Finally \(i\) itself issues no ordinary request since it has a hard finish. This proves that there is no intervening payment after the opening, including a payment through the hard. Thus the true debit cancels, leaving \(y_B\) for a right incidence and zero for \(\mathsf U\) alone.

\subsection{Unlike pairs}\label{sec:23-5}

Let \(A\) carry \(\mathsf U\) and \(B\) carry the later \(\mathsf V\) of an unlike pair. On a physical contact the exact small spans give the same gap in \S\,\ref{sec:18-3} despite intervening pads. For a mathematical use the mate test is geometric and independent of any success. If \(A\) is hard use the artificial reissue after \(A\). Its end and the following positions are translated by the same amount, preserving the mate equations. There can be no intervening hard before \(B\), since no other nonempty support fits between them.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Soft, soft.} Open at \(A\) and finish at \(B\) as a single \(V\) request. Use \(x_A\) at \(s_A^{\,0}\) as input claim. An earlier dismissal prevents this fresh application and does not open a new independent \(\mathsf V\). Enter the packet of \(B\) at its post in either case.
\item
  \textbf{Soft, hard.} In the absence of a terminal, at \(w=v_B\) use \[
                    X_{\rm lin}(w)-x_Ag[s_A^{\,0},w)+y_B .
  \] Use \(\alpha_B\) subject to admission. Retain the nominal term even on a prior dismissal. On a forced use the last paragraph of \S\,\ref{sec:23-4} applies with opening on \(A\). In particular an older request could not interrupt the short interval before the mate was known. It would already have needed the opening column at \(A\).
\item
  \textbf{Hard, soft.} Close at \(A\) first. Use the provisional zero-debit opening with the \(V\) command of \(B\), including its alternative when necessary. The earlier subtraction is never repeated. On a true forced use the value after \(A\) is zero and no new high can mature within the span.
\item
  \textbf{Hard, hard.} Close at \(A\) as before. The default action at \(B\) simply adds \(y_B\) and takes the prescribed control. There is no prior applicant in the new history, and no high in the short span can intervene. On a forced use the value carried from \(A\) was zero.
\end{enumerate}

Even if an unrelated terminal paid through \(A\) on arbitrary data, the reissued claim is still zero. The control after each hard depends on that hard's data alone, independently of the debit, of the fate of the earlier application and of whether a terminal changed the numerical result. Two operations at a common letter coordinate are performed in their actual order, each exactly once.

\sourceNote{\emph{Lean references.} See the two distinct output fields\firstsource{194}, early prefix\firstsource{195}, physical opening\firstsource{196}, nominal debit\firstsource{197}, transport\firstsource{198} and payment\firstsource{199}. The hard fallback\firstsource{200} uses exclusion of other payments\firstsource{201} and the closing value\firstsource{202}. The artificial prefix\firstsource{203}, mate transport\firstsource{204} and zero-debit opening\firstsource{205} treat the remaining restart.}

\section{A common continuation at a high receipt}\label{ch:24}

Fix a word, its incoming state and its genuine calculation. Call this the \emph{reference calculation}. We want to use a physical high right taken from it even when a different prefix has been attached. The two calculations need not have visited the same sites. A direct instruction must bring the new calculation to an announced continuation of the reference one. On agreement, the comparison of Section~\ref{ch:25} has to give the value of that same continuation.

We first choose a position \(q\) on the reference calculation. Only \emph{after} this choice will we choose the earlier sending visit \(p\). In this section \(H,V\) denote request types as in Section~\ref{ch:21}. A ``visit'' in a count always means an actual visit unless an orbit is explicitly specified. We use \(B(i)\) for the block number of an opening, finish or visit \(i\), on the operative history in question.

\subsection{A checkpoint and its observable data}\label{sec:24-1}

In a segment ending just before a hard operation, or at the end of the word, mark the intervals of \textbf{actual ordinary payments}. An interval begins at the opening of its successful request, or at its installation if this is the successful issue, and ends at payment. For a pair the opening is the \(\mathsf U\) slot. An issue from a cached packet starts a new interval, still subject to its original deadline. By Section~\ref{ch:22} the intervals have disjoint interiors, including when several applications had the same proposed destination.

Inspect a visit \(q\) after any incoming payment and its installation, before the fresh starts there. A successful issue is \emph{held} if it pays strictly later and either began strictly earlier or was installed at \(q\) itself. In particular a fresh start at \(q\) is never held at this instant. The selection for a high right will use two kinds of checkpoint.

\begin{itemize}
\tightlist
\item
  \textbf{Free.} There is no held successful issue. Old proposals may still be on file. We also require the clearance condition below.
\item
  \textbf{Paying installation.} On the calculation used for selection, an incoming payment at \(q\) installs a \(V\) that will pay. This case requires its actual earlier post. In transferring the resulting receipt we will only need that the same \(V\) was installed there.
\end{itemize}

Here we use a strip far enough before the stop that no issue through \(q\) can give a terminal payment. In \S\,\ref{ch:26} we specify the corresponding test near a stop, including terminal issues.

\textbf{Clearance at a free checkpoint.} In the current episode, from its beginning up to \(q\), there must be no low opportunity with opening \(a\) and finish \(c\) satisfying \[
 B(a)<B(q)\le B(c)+K,\qquad W_{\rm low}(a,c).
\] Use the full low qualification, including the pilots. The finish and some arguments of the predicate may lie beyond \(q\). The condition applies to \emph{all} such qualified slots, including owners which will fail. At an incoming payment this is automatic. The new episode has no earlier opening. A slot from the preceding episode can still supply raw data for another test, and a forecast from it can still oppose a future opening.

The reason for the extra condition is that an unsuccessful low might yet veto a later high. A restart clears the low's application. One has to account for the possible veto before discarding that application.

\textbf{Receipt data.} Use the observer just after arrival at \(q\) and before its fresh starts. Give the operative comparison array of \S\,\ref{sec:21-5}, including unconditional flags, position residues and remaining lifetimes, also for rows of omitted owners. A finite encoding giving exactly the same conjunctions against all proposed columns at all later ages suffices for the ordinary past checks. Preserve the recent site history which supplies the short questions on that array. In a general instruction it is named by ranks. On the orbit it must be the genuine list on the common approach. The geometric data themselves, the raw comparison partners, the posts and unresolved mate questions are read from the actual tape. A \(\mathsf U\) opened before the restart cannot launch again on meeting a later mate. Its nominal data can still be needed for a hard operation.

At a free checkpoint supply no owner and discard access to posts before \(q\). In the second case use the ordinal of the installed packet's post \(p_C\), its remaining numerical map and its actual effective forecast cell. Recover the immutable packet from the tape with its own permissions, unexpired count, reference or deadline. Leave access from \(p_C\) onward. Enter \(q\) itself with the actual post there, if any, in both cases.

\subsubsection*{Dropping the unsuccessful applications}

\textbf{Restart lemma.} These data give the same final scalar on the remaining segment as the reference calculation.

First consider a free checkpoint on the same tape. Compare up to the next payment, or through the close of the segment if earlier. No pre-existing issue supplies that payment, by freeness. Every fresh launch sees the same ordinary past rows, including the applicable installed row. Any earlier weak veto that could distinguish the two computations would have to come from a qualified low with \(B(a)<B(q)\) and \(B(q)\le B(c)+K\). Clearance rules it out. Weak tests on fresh lows still use all their actual earlier partners. Mate decisions are unchanged. A launch after \(q\) therefore has the same initial permissions and the same later comparisons in both runs on this common default continuation.

Check also the required accesses. A fresh \(H\) pays more than \(\ell_{\max}\) visits after its opening and cannot need an entry before \(q\). A fresh \(V\) reaches its own post after opening or uses terminal service with no subsequent installation. Any post it uses at its payment, or which its explicit residual \(H\) may use, lies strictly after that post by \S\,\ref{sec:21-3}. These restrictions apply even to the geometric witness required when the installation of a \(V\) fails. Thus the first payment, its instruction, and the admitted part of its cache agree. At a general hit the earlier cache is erased. An on-orbit call keeps precisely the permitted part, with the same lower bound in both computations. From there the same reasoning applies at each payment. If no payment intervenes, both use the same products through the end, with the same nominal data at a hard.

Now suppose a \(V\) was installed at \(q\) by the selected incoming payment. Its permission has already been established. Its remaining count or cap, future tests and numerical map use the same post and suffix. Its effective forecast row is present on both sides. All entries from the referenced post onward which that instruction could use are available. Any intervening restriction excluding a more recent entry would also have excluded the referenced post. Indeed the two states at \(q\) have exactly the same available cache. The two cuts of \S\,\ref{sec:21-3} leave width equal to the age of the installed packet plus one. Since the referred post survived, every more recent post survived too. The comparison therefore still works if an extension changes which application will pay first after \(q\). On the selected calculation the installed request pays with the same effect, and on any such extension the runs from \(q\) agree at all the same tests. This gives the lemma in both cases.

This argument needs equality of the relevant observations. It imposes no equality on redundant states of automata recognizing those observations.

\subsubsection*{How much future is tested}

The choice is made using an actual calculation on a complete reference word. To use it in a bounded factor we need stability under \emph{all} changes beyond a sufficiently long common prefix. Let \[
 d_{\rm ord}=30\ell_H+1401,\qquad d_{\rm term}=\ell_{\max}+23,\qquad
 b_{\rm chk}=d_{\rm ord}+d_{\rm term}+23+2m_h+(33+K).
\] The first bound counts through an ordinary payment from its issue, allowing the first counting site and the final reference search of Section~\ref{ch:21}. The second is the block bound for a successful terminal from its issue. All questions about a qualified slot whose opening is earlier than \(q\) are settled using the last two allowances, for its span, weak partners and pilots.

Follow issues outstanding through \(q\) until the first payment, their last possible expiration or an earlier end. A proposed earlier failure cannot be justified by a fictitious intervening payment. One follows the actual first-payment test through the whole relevant interval. The bounds above suffice even for an owner installed at \(q\). Its later installations need no separate verification at the time of choice. By prefix determinacy in \S\,\ref{sec:22-3}, if two segments agree through a common site strictly more than \(100(b_{\rm chk}+1)\) in cost after \(q\), before either stop, then the calculations up to \(q\) agree. At a free checkpoint we recover clearance and absence of a held success by the preceding bounds. In the installation case we need only the incoming payment, its installed owner and the actual accessible post, all determined through \(q\). Equivalently one may use equality of the entire segments when the first stop or end is already fixed. The factor margins in Section~\ref{ch:28} will ensure this alternative, applied \textbf{after} replacing any earlier geometric history by the same permitted history in both tests. In particular the same receipt remains valid on the new reference calculation. Its later value may change.

\subsection{The two receipts}\label{sec:24-2}

We now compare two words. A high right retains a reference prefix and its initial condition, as in Section~\ref{ch:29}. Given the actual suffix, attach it also to the reference prefix and use the resulting reference calculation. The right can do this without the actual left prefix. The protected interval must certify the checkpoint of \S\,\ref{sec:24-1} and the following data. A change farther inside the suffix can affect the numerical answer on \emph{both} words. We claim equality for this pair of words, with the present suffix.

Compute the visible list from \(a_c\) on the right as in \S\,\ref{sec:13-4}. For every allowed first rank in \eqref{eq:13-6} give an instruction from that site. All must name the same \(q\) with the same action. The counts and the general reference ordinals can differ. The physical comparison and angular tests are additional requirements.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At a free checkpoint give a \textbf{general} name for each rank. Check \eqref{eq:21-2}, \eqref{eq:21-3} and the ordinal locating \(q\). Use the rank description of the actual operative recent history through \(q\), including its incoming edge, with the dimensions and verification of \S\,\ref{sec:21-5}. Give the forecast history and the empty owner. A shorter step on the prospective approach to this receipt must not be appended to the supplied history.
\item
  At a paying installation give an \textbf{on-orbit} name for each rank. Verify that the orbit from each first site passes, strictly later, through the same actual soft post \(p_C\) and then reaches the same \(q\). Check the counts, the age \eqref{eq:21-5}, the effective forecast cell, and the remaining instruction read from the actual packet with the announced map. The approach from \(p_C\) has at least \(R_l\) steps. The common recent history is therefore available, as is the entire cache from that post onward.
\end{enumerate}

In each case give the observer at \(q\) required by the reference calculation, after any payment and before the fresh starts. The role of the proposed count is finished upon reaching \(q\). No numerical action is performed a second time over the preceding aperture.

\textbf{Why a direct use delivers the receipt.} Suppose the comparison and input checks make the announced application the first payment as in \S\,\ref{sec:22-5}. This includes the direct choices of the angular rule and the \(\mathscr J\) rule, and the \(H\) application of a single \(\mathsf U\) as in Section~\ref{ch:23}. At an actual high-high contact the last incomplete block is protected by \S\,\ref{sec:22-4}. At a single \(\mathsf U\) the low column is already protected. The geometry gives a first counting rank among the tested ones. Thus the target is reached on the prescribed approach, without an intervening payment. An agreement supplying a direct instruction uses the very same reasoning.

Here is the common-suffix argument used at that target. Past the possibly different beginnings of the two tapes take corresponding cuts with a common remaining tape, including ordered marks and posts. The cuts are at complete frame boundaries. Use them after the beginning of the incoming episode on the actual side, with at least \[
                  1002+100M_{\rm hist}+100\ell_{\max}
\] in cost left to \(q\) on the reference side. The large lead to \(q\) permits this, even if the common frame boundary is some distance after the physical cut. Sections~\ref{ch:12}, \ref{ch:13} and \ref{ch:28} give the alignment and margins. Compare later positions by displacement from these two cuts. The arrivals are taken at the first gap for the indicated number of letters, before subsequent zero-width operations at the gap.

In case 1, the rank history through \(q\) lies in the common tape, well past any dependence of the site rule on the two earlier prefixes. The recent steps named on the reference tape can be recovered on the actual tape, including a possible exceptional step. The general hit erases earlier cache access. In case 2, even \(p_C\) lies beyond the uncertain beginning, since the remaining cost from \(p_C\) to \(q\) is at most \(100(\ell_{\max}+1)\). The packet is accessible on the incoming orbit, with the right age and position residues. No earlier restriction can exclude it because it was entered after the start of this approach. The two calculations have identical default steps, posts and normalized comparisons on the relevant interval. Hence the instruction is admitted in each case.

Beyond \(q\) the common remaining tape, the received array, the restored recent history and the retained cache give the same tests. Translate positions by the displacement of the cuts. Later rows and columns are translated together, so every position difference in a comparison is unchanged. Site ranks, competing payments and their ordering are preserved. At a general change the replacement is decoded on the same tape. At an on-orbit change the accessible entries are cut back at the same ages. Induction on the remaining ordered symbols gives the same continuation from equal observer values.

For the numerical assertion let \(e\) be the reference observer at the beginning of its current episode and \(x\) the part of that episode preceding \(q\). Write \(e\cdot g(x)\) for transport by the ordered product. There is no further reference correction inside \(x\). If \(q\) is paid, start the reference episode just after its payment, so \(x\) is empty. The payment on the actual word is required to deliver \(e\cdot g(x)\). The restart lemma and the comparison above then give exactly the reference final value. No prediction of the actual prefix before the receiving cut was needed.

\subsection{\texorpdfstring{Choosing \(q\) before \(p\)}{Choosing q before p}}\label{sec:24-3}

Take a long strip of the genuine calculation away from a hard operation and from either uncertain end. Assume for now the availability hypotheses of Section~\ref{ch:17} on its unchanged portion. In particular all supports to which we apply that result meet its count bounds and a required deep placement does not straddle a hard. We show how to supply the right data. Section~\ref{ch:25} treats the agreement verification.

First find a visit meeting the clearance condition. Put \(h=K+23\) and start at an interior visit of index \(i\). If there is a payment in the next \(3h\) visits we can use that paid visit for clearance. Otherwise the four visits of indices \[
                     i,\quad i+h,\quad i+2h,\quad i+3h
\] have the same current episode, with block numbers increasing by \(h\) at each step. If clearance fails at all four, choose one offending slot at each. Two are of the same orientation, since there are only three.

Write their two tested block numbers \(m<m'\), and their opening and finishing blocks \(a,c\) and \(a',c'\) respectively. By \S\,\ref{sec:18-3} the span of each slot is at most 22 blocks. Thus \[
 a<m\le c+K,\quad a'<m'\le c'+K,\quad h\le m'-m\le3h
\] imply \(a<a'\). Different opportunities are ordered and disjoint, so the earlier slot finishes strictly before the second opens. Moreover \(a'\le c+4h\le c+m_h\). The forward and backward weak comparisons for their common orientation in \S\,\ref{sec:19-4} contradict one another. This proves clearance at one of the four visits.

If the visit so obtained has a held successful issue, pass to its payment. It is a cleared instant. If an incoming payment there installs an actually paying \(H\), pass to that payment too. An \(H\) cannot install another \(H\). We now have either kind of checkpoint in \S\,\ref{sec:24-1}, having advanced at most \[
                         3(K+23)+2d_{\rm ord}
\] visits from \(i\). The strip must leave at least \(d_{\rm term}+1\) further visits to exclude a terminal crossing, and the margin for checking the receipt. For example \(10^5\ell_H\) in cost on either side of \(i\) covers the selection, the reverse band and the verification above, with the ordinary observation margins taken in addition. The selection can advance farther than the width of the reverse band.

Fix this \(q\). Take \(p\) in the reverse band \[
                    100\ell_H\le D_{\rm a}(p,q)\le110\ell_H .
\] The data at \(q\) are independent of \(p\).

\begin{itemize}
\tightlist
\item
  In the free case name \(q\) generally from every permitted first rank by \S\,\ref{sec:21-2}. The short history on the actual calculation uses real positions in the receiving suffix and at most one exceptional edge. This also holds when a previous general payment supplied the history. Give the observer, the rows and the rank data derived from that history, dropping the unsuccessful owners.
\item
  In the paying case take the post \(p_C\) actually used by the installation at \(q\). Its age is between \(R_l\) and \(\ell_{\max}-1\), inclusive. It lies strictly after every first site under consideration. Every default orbit from these sites passes through it by the compulsory post rule \eqref{eq:13-4}. A general hit strictly after \(p_C\) up to and including \(q\) would have erased access to it. An arrival by a general hit at \(p_C\) itself is allowed, since the entry is made after that hit. From \(p_C\) the actual steps therefore reach \(q\) by default, including any intervening on-orbit hits. The last \(R_l\) steps are common. Use the ordinal and remaining numerical map of this installation and the effective cell in the actual array.
\end{itemize}

At this stage all counts required by \S\,\ref{sec:24-2} are available for any first list satisfying the window bounds. We can select \(p\) before selecting the particular list. Having selected \(p\), choose the common clearance bit and the list for the intended family. On an ordinary all-small family use the same bit, all options and the same direct data throughout the band. If a prefix loss requires moving to another family, specify its own common list and options for the same receipt.

\subsubsection*{\texorpdfstring{How many \(p\) can be lost}{How many p can be lost}}

Use just \(K_s\) consecutive visits in the reverse band. Such an interval exists by the maximum cost 100 per step, since \(100K_s\le10\ell_H\). By \S\,\ref{sec:22-4} at most \(K_s/50\) of them are excluded by the physical veto near general changes, counting the uncertainty after a general hit. For the other exclusion put \(w=\lfloor m_0/10\rfloor\) and split the interval into successive pieces of at most \(w\) visits. By \S\,\ref{sec:20-6} each piece loses at most \(w/100\) to nearby witnesses. The local estimate uses at most one shortened step on the relevant interval and counts possible witnesses even at sites where other tests could already fail. Thus at most \[
               (1+K_s/w)w/100\le K_s/50
\] are lost this way. In particular a visit survives both exclusions.

At the chosen visit, Section~\ref{ch:17} supplies the arithmetically available family. The exclusion of witnesses applies uniformly to every resulting genuine list as in \S\S\,\ref{sec:20-1}--\ref{sec:20-2}. By \S\,\ref{sec:20-5} a spare survives the false readings as well. The left data and earlier checks at \(p\) will be those of the true calculation there. This proves availability subject to the agreement verification.

\sourceNote{\emph{Lean references.} Disjoint intervals\firstsource{206}, four clearance trials\firstsource{207}, actual selection\firstsource{208}, receipt data\firstsource{209}, stability under extensions\firstsource{210}, all first ranks\firstsource{211}, delivery and value\firstsource{212}.}

\section{Verification on a high agreement}\label{ch:25}

Two high arms meet. Form the word with the actual left prefix, any intervening whole pads and the given right suffix. Form also the \textbf{reference word} with the prefix retained by the right and that same suffix. The initial states can differ. The question is whether the two evaluations at the true end agree.

By \S\,\ref{sec:17-1} there are two possibilities on the genuine local data.

\begin{itemize}
\tightlist
\item
  The actual instruction is the direct combination of the offered fields, with the required startup and numerical action. The proof of \S\S\,\ref{sec:22-5} and \ref{sec:24-2} applies.
\item
  The angular data agree in the sense specified below. The two high names then carry equal observations of their respective calculations. We prove that the final values agree, even if neither calculation uses the offered instruction.
\end{itemize}

This disjunction must hold for each possible local record. For example an alternative last entry on an all-small family can use the direct identity with \emph{its own} product. In the second case we compare the actual computations. One need not reconstruct a hypothetical earlier prefix on the right, nor verify that a pre-existing request will succeed merely because a common name asserts it.

Let \(p,p'\) be the two high origins and \(j,j'\) the cuts on the two structural lines, in the order reference, actual. Put \(\delta=j'-j\). Until the end of this section a prime denotes the second calculation. We write \(q\) only for the receipt of \S\,\ref{sec:24-2}. The present proof will compare the two continuations from \(p,p'\) without imposing an additional condition at \(q\).

\subsection{Positions visible on an agreement}\label{sec:25-1}

In the second case no mark in the decisive strip has forced the first rule of \S\,\ref{sec:14-2}. Apply the joined spelling of \S\,\ref{sec:12-4} with the ordered stamps of \S\,\ref{sec:12-5}. The sites \(p,p'\) are reached after any incoming payment and before fresh starts there. The two suffixes have the following alignment.

\textbf{Two different comparisons of positions.} The actual holders of the left fields check the phase of \(j-p\) and \(j'-p'\) in the table moduli of Section~\ref{ch:19}. Equality on the agreeing names gives \[
                       p'\equiv p+\delta
\] in each of these moduli. The offsets need not be equal as integers. Pair the two origins, and pair later positions by the rule \[
                 i>p,\qquad i'>p',\qquad i'=i+\delta .
\] We only use this rule for specified positions such as later outputs and visits. There is no asserted translation of the whole interval from each origin to its cut.

Write \(u=N(p)\) and \(u'=N(p')\). The unshifted angular reading uses the scalar relative to the cut. A positive reading uses the shifted scalar relative to the cut, with the prescribed cancellation on the true shift. The double step in the definition of \(N\) itself always uses the unmodified scalar. By \S\S\,\ref{sec:13-4}, \ref{sec:17-1} the two default destinations correspond, \(u'=u+\delta\), including the possible earlier compulsory post. Both are at least \(\Delta+200R\) beyond their cuts. The actual high directives have the same command and amount function, and agree on the availability of their actual first counting list. For a usable directive its actual anchor is also at least \(\Delta+200R\) beyond its cut, with the same displacement. Use the \emph{actual} startup, even when different from the offered startup. For a terminal choice at another shift the directed point is the one of \S\S\,\ref{sec:14-5} and \ref{sec:16-8}. For an unusable directive apply the prescribed default in both calculations.

From \(u,u'\) onward the site sets, the cost differences, the default successors and their order correspond. The first edge into \(u\) is important. A rank search with reference exactly \(u\) must have the full site set from \(u\) itself, including a possible site there. This follows from the common suffix and the preceding \(200R\) of the protected site window. Ordinary block offsets from \(p,p'\) now agree for every later paired visit and also for the corresponding slots described below. A slot between the origin and its successor belongs to the origin's block.

\textbf{Active supports.} A passive central support has no active slot. On a crossing with an active central support, the informed low names agree. A discrepancy of these names would already give the direct rule of \S\S\,\ref{sec:10-6}, \ref{sec:17-2}. By the central check of \S\,\ref{sec:20-2}, the kind, nominal records, terminal trim and output of the first relevant support correspond. Its output is strictly after the origin on each side. Its right endpoint translates exactly. Its left entrance need only have the correct table residues. Thus the two readings of this support supply the same ordinary and weak entries, including its whole immutable post packet, with positions translated in the table moduli. Every later active support is on the common side with both endpoints translated exactly. In the absence of such a central support use the complete subsequent supports, as in \S\,\ref{sec:12-5}. The two correspondences work in either direction.

There is one further question. An unlike pair opened before \(p\) might finish after \(p\). Only the first subsequent active support could be this finish, by disjointness and the bound on mate distance in \S\,\ref{sec:18-3}. For a pair strictly on the later side one needs the earlier member's output and right trim and the later member's input and left trim. These already correspond, even when the earlier member is central. For a pair crossing the origin, use the following extra test at an informed low agreement.

Let \(v\) and \(t\) denote the input position and left trim of the possible central support. For each possible short-age record \(\xi\) of that support give one bit. Set it when there exists a single \(\mathsf U\) before \(p\) with output \(a\le v\), right trim \(e\) and exact right age \(y\), and the proposed \(\xi\) gives an exact left age \(x\), with \[
             0\le x,y\le3d,\qquad
             z\ge a,\quad z\ge v,\quad z+y=a+e,\quad z+t=v+x
\] for some gap \(z\). Ages here are in letters. A missing or inexact record gives a false bit. This is the mate equation written with the meeting gap as an explicit variable.

The left prepares this table for the possible long support at its origin. On the raw word, for origin \(o\), one need only consider a support with left end at most \(o+d\) and right end at least \(o+3d\). Two different such supports would overlap on at least \(2d\) letters. On a genuine informed crossing the left entrance and trim of this support are fixed by the prefix, irrespective of its ultimate right end. Earlier active outputs are also fixed. Thus the table is an admissible supplementary field on the low name. It is evaluated only if the central support has just a \(\mathsf V\). Agreement gives the same table and the same argument \(\xi\). If there is no active central support, the short mate equation and the protection in \S\S\,\ref{sec:12-4} and \ref{sec:18-3} preclude a pair crossing the origin. We have proved in all cases that a pair crossing one origin crosses the other. In particular the first subsequent \(\mathsf V\) is a finish without a new opening in both calculations or in neither.

\textbf{A later common tape.} Choose aligned cuts at complete frame boundaries after the physical cuts as in \S\,\ref{sec:24-2}. From them the remaining tapes agree, with all entries used through the next hard, including any actual assignment at that hard. Such cuts can be taken within cost \(1000\) on each side. In a possibly long initial periodic part, use its far end while charging only the site neighborhoods. Thus the estimate holds in cost units even for a very long part. Take a paired visit \(r,r'\) at or after \(u,u'\), at least another \(1000\) in cost past these boundaries on both sides, and within \(10000\) blocks of \(p,p'\). Existence follows from \S\S\,\ref{sec:13-2} and \ref{sec:18-1} and the available margin. This use of the common tape allows earlier frame \emph{beginnings} to disagree, and uses the actual high directives up to \(r,r'\) as explained next.

For each default visit from \(u\) up to \(r\), the high-service rule sees the same letters and the same directed data by translation. The center and stamp tests are made on the actual joined spelling. The \(\mathscr J\) test uses corresponding endpoints and the same count information. Thus the two calculations have the same product to the next default visit and the same effective directive there, including its cost, rank and signs in their respective coordinates. This assertion also covers a disabled high. At the initial pair \(p,p'\) these conclusions use \S\,\ref{sec:17-2} instead. Beyond \(r,r'\) they follow directly from the common tape and its preceding aperture.

\subsection{What must cross from the past}\label{sec:25-2}

The left observation at \(p\) is finite and independent of the number of letters already read. It is taken from the actual held calculation on the reference word of that arm. There may have been an incoming payment. The current episode begins at some \(b\le p\), possibly with an installation. Through \(p\) no further payment has occurred. Include all five parts below and the position phase of \S\,\ref{sec:25-1} in the label. Normalize comparison coordinates relative to \(p\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Observer.} Give \(X(p)\) after any incoming correction.
\item
  \textbf{Forecast.} For each elapsed block count through the forecast capacity \(10^4\ell_H\), give the operative earlier comparison fields with their types, lifetimes, flags and normalized rows. Include the applicable earlier installation row and forecasts from a supplied history. A provisional \(\mathsf U\) row is retained as prescribed in \S\,\ref{sec:21-5}. Multiplicity of identical tests is immaterial.
\item
  \textbf{Access.} Give the effective table of the most recent \(\ell_{\max}\) ages, after any access restrictions and including the new entry at \(p\). An entry contains only the immutable packet with its comparison positions in the normalized coordinates. Unavailable entries give no usable packet.
\item
  \textbf{Earlier weak partners.} For each permitted block range \(a\) and each normalized target of a weak test, give the conjunction of the required comparisons with all earlier raw partners in that range. Use the true earlier outputs \(i<p\) with \(B(p)\le B(i)+a\). In particular a failed low, and a partner of a different orientation, are used whenever prescribed by \S\,\ref{sec:19-4}. This is a table of answers, so one need not recover the positions from the answers.
\item
  \textbf{Pending requests.} Give a table indexed by a possible list \(\sigma\) of answers about later weak partners, and by a possible description of an earlier request. This is the only place where the result of a test not yet settled at \(p\) can affect the observation. We give its definition next.
\end{enumerate}

For an actual continuation define \(\sigma(a,t)\) to be the conjunction of all required forward comparisons of the normalized weak target \(t\) against raw outputs \(i\ge p\) with \(B(i)\le B(p)+a\). Both this table and the preceding backward table use the bounded ranges of ages and the finite position channels. In particular, to verify the future partners of an earlier low ending at \(c\) with \(B(c)+m_h\ge B(p)\), use \(a=B(c)+m_h-B(p)\), in addition to the actual checks through the outputs before \(p\). When this difference is negative there is no residual question. In the left observation use each \emph{possible} \(\sigma\), without deciding which will be correct. A pending description consists of

\begin{itemize}
\tightlist
\item
  the role, distinguishing an installation, a fresh high and a fresh low,
\item
  the block ages at \(p\) of the beginning, finish and first counting site \(k\), the lifetime and the effective normalized sending row,
\item
  the command with its target format and the applicable option, and a map \(D:M\to V\) on remaining products.
\end{itemize}

For an opening with numerical function \(f\) based at \(k\), the required map is \[
                       D(g)=f\bigl(g[k,p)\,g\bigr).
\] Here \(g[k,p)\) denotes the ordered product from \(k\) to \(p\). This operation preserves the order of multiplication even for a noncommutative monoid.

The description is present at \(\sigma\) if it has a witness in the current episode. Use either an installation at \(b\) or a genuine fresh opening \(i\) with \(b\le i<p\). Its actual first counting site must satisfy \(i\le k\le p\) and the description must have the stated ages, terms, row and map. For an installation take \(i=k=b\) and use the actual incoming ticket. For a fresh launch require the initial ordinary comparisons. For an earlier low require also that its finish \(c\) precede \(p\) by \textbf{more} than \(K\) blocks and that its weak qualification hold with \(\sigma\) answering the outstanding partner questions. For an earlier high reject the description if a qualified earlier low in the episode, also with finish more than \(K\) blocks before \(p\), vetoes that high. Require the applicable forward signs and lifetime from the finish through the positions strictly before \(p\). When the installing visit precedes \(p\), include its fresh starts among the columns tested against the installation. No successful target after \(p\) is postulated by this test.

This representation uses existence of a witness for each row of the table. It does not give an identifier to each occurrence. When an old application is used on one side, we can use \emph{any} witness with those terms on the other, if we show that the still necessary tests use only the displayed data. In particular a pending general order gives a remaining count to its reference. We must prove that any such order capable of paying later has its reference strictly in the future.

\subsection{The short questions across the seam}\label{sec:25-3}

We verify that the data are available on a single arm and that matching observations preserve the remaining tests. All block computations about an episode extend its current steps by the default rule up to the proposed first intervention. There are no hypothetical interruptions by unsuccessful applications.

\textbf{Near the origin.} The physical tests of Section~\ref{ch:20} give the following fact on \emph{each} calculation. Every opportunity with opening \(a\), finish \(c\) and \[
        B(a)\le B(p)+K,\qquad B(p)\le B(c)+K
\] fails \(W_{\rm low}\). This includes a pair with \(p\) between its slots, and applies whether or not the actual instruction of the high succeeds. The protected interval for this use has more than \(d_{\rm term}+2m_h+12000\) further blocks. In particular a nearby terminal cannot be paid.

Thus no such low can win as an ordinary fresh application. None of them can veto an earlier high by the weak rule. Any later low close enough to that earlier high to veto it is near \(p\) as well. The table in \S\,\ref{sec:25-2} therefore includes all necessary weak questions for old applications. A single \(\mathsf U\) whose first counting rank could still be undetermined at \(p\) is necessarily near, by the initial bound of \S\,\ref{sec:21-1}. A single \(\mathsf V\) beginning just after \(p\) might require a nominal left input which is invisible on the right. Its fresh application cannot pay either. We nevertheless keep its raw column and forecast and the packet at its actual post. An installation by ordinal may use that packet even if the original launch failed. It does not repeat the original nominal subtraction.

\textbf{Beyond the near band.} For an earlier low ending more than \(K\) blocks before \(p\), every required pilot position and the following visit closing its last queried step are known by \(p\). Include endpoint equality in this assertion. The left can determine the pilot and initial permissions, the actual first counting option and all raw comparisons ending before \(p\). The other forward weak questions are just those indexed by \(\sigma\). The first counting site of an earlier high is no later than \(p\). Its directive and product to that site have been settled. This proves that the pending table, including the tests for the actual earlier effective rows, is a function of prefix observations.

The two actual values of \(\sigma\) agree. Each later raw output corresponds by \S\,\ref{sec:25-1}, and so do its block distance and weak comparison fields. The difference between the two origins is correct in the comparison moduli, which is all that the normalized target requires. The same reasoning applies backwards. For a later low with opening \(a\) past the near band, the backward questions reaching before \(p\) use exactly item 4 of \S\,\ref{sec:25-2} at range \(m_h-(B(a)-B(p))\), whenever this is nonnegative. Its own pilots, earlier visit positions used by those pilots, single-input lookup of \S\,\ref{sec:18-4} and any startup needed for its application are all on the common side by the large size of \(K\). Thus even for a weak comparison with one partner on either side we obtain the same answer. There is no test of a remote partner's own qualification.

For a high starting at or after \(p\), any low opening earlier than \(p\) that could still veto it is near \(p\). The remaining vetoes are either excluded by the same observation or covered by the later comparisons just proved. Apply the forecast table to the ordinary tests against earlier rows. Indeed, after \(a\) further blocks, a recorded row of age \(d\) is used at age \(a+d\) with the same lifetime and role. The remainder of the ordinary past is exactly the ordered contributions at and after \(p\). This splits all those tests without dropping a row whose application failed. For example, for an earlier anchored high at \(a_i\) and a subsequent single \(\mathsf V\) with position \(h_k\), the table argument \(h_k-a_i\) is the sum of \(h_k-j\), \(j-p\) and \(p-a_i\) in its own modulus. The last term comes from the actual cell. Even a supplied forecast with no corresponding physical earlier offer uses this same arithmetic.

\textbf{Checking the left observation on an extended word.} The protected prefix at \(p\) need only agree in letters, the ordered partial products, the centers and the already exposed active outputs. A passive input symbol near the cut can change. These observations imply the same earlier visits, occupied slots, ordered products to each completed gap, and all settled earlier high answers.

For precision, reconstruct successive earlier payments in the changed prefix. Through any proposed hit up to \(p\) the ordinary candidate, permission and product are the same by \S\,\ref{sec:22-3}. Use the \emph{first} such hit. If the other prefix had a still earlier one, the reverse comparison would give it in the first calculation. At a payment the observed rank history and cache agree, including any old restriction on the usable ages. Repeat with the new start until no payment remains through \(p\). This gives the same current observer, episode start and normalized earlier records, including the pending table for \textbf{every} \(\sigma\). The proof uses observations at complete positions through \(p\). It does not require literal equality of the two tapes of administrative symbols before \(p\).

The extra veto of \S\,\ref{sec:22-4} gives a stronger statement than absence of a chosen general payment. Among applicants in this episode which pass the grant tests, none has a general target in the block range from \(B(p)\) through \(B(p)+\Theta_*\), where \(\Theta_*=M_{\rm hist}+12000\) as in \S\,\ref{sec:22-4}. In fact any such applicant would pass the earlier conservative test, already on the witnessed prefix, including its reference range and the forward comparisons through the settled blocks. The reserve to the reference excludes a newly started general order too close to this window. This reasoning applies to the extended word by the same prefix comparison. It gives the free window on both tapes. In particular no payment can intervene strictly between \(p\) and \(u\). An earlier owner's payment at \(u\) itself is possible.

\subsection{Numerical computation and the right test}\label{sec:25-4}

We prove the following comparison lemma. With the alignments of \S\,\ref{sec:25-1}, equal observations and the preceding margins, the two scalar continuations starting at the paired origins are equal. This comparison includes later changes of the operative history.

\textbf{Products.} Use \(u\) as endpoint in \S\S\,\ref{sec:4-6}--\ref{sec:4-7} and \ref{sec:17-2}. In the \(A_h\) case the genuine local record includes the last monoid entry through \(u\) and its bit. Multiply that entry on the right by \(g[u,t)\) before evaluating the correction at \(t\ge u\), keeping the last bit. Multiplying the earlier entries by the last entry through \(u\) gives \(g[p,u)\). The other cases use the certified exact split products. Thus on the agreement branch the products through \(u,u'\) and the two functions on remaining products agree. In particular we have the same observer just before a possible payment at \(u,u'\). No prefix product has been inverted.

Continue this comparison on the default trajectory without paying any candidate yet. From a paired visit to a paired destination, the two intervening products are equal whenever the destination is a visit before \(r\) or an arbitrary corresponding gap thereafter. Indeed, iterate the one-step equality of \S\,\ref{sec:25-1} up to the destination or \(r\), whichever is earlier. From \(r\) on the remaining words in ordered symbols coincide. Use the first gap convention at ordinary destinations. At the end include \emph{all} trailing operations. This distinction matters for a final stamp or hard output at a gap with no further letter.

\textbf{Transfer of one ordinary candidate.} Fix an application which passes the grant tests and whose target \(t\) is after the point of comparison. We have not assumed it is the first success. For a general target the reference lies strictly after \(p\). Otherwise the cost bound 2000 after the reference allows at most 400 ordinary block increments to its destination, contradicting the free window. Before \(r\) the destination must therefore be a visit.

Take an earlier fresh opening or an installation already present at \(p\). Its lifetime and age fit the table by Section~\ref{ch:21}. By \S\,\ref{sec:25-3}, with the true \(\sigma\) its description is present. The equal table gives a witness on the other side. Its time to the first counting site, elapsed count, both block offsets and command match. We check the remaining conditions explicitly.

\begin{itemize}
\tightlist
\item
  From the first counting site to \(p\) the episode has followed its default steps. Subtract the elapsed count on each side. The first remaining step reaches \(u,u'\) and all later steps correspond. This proves the orbit assertion. For a general instruction the remaining count reaches the reference. From that point the full site order and all cost differences agree, hence so does the ordinal defining the destination. The check against a \(V\) cap uses the number of default steps strictly before the target. It is preserved by the same subtraction and continuation.
\item
  The earlier witness supplied the comparison signs strictly before \(p\). Every further required column through the target corresponds, including that of the high at \(p\) and every low opening in its block. In the final incomplete block of a general order omit precisely its high, as in \S\,\ref{sec:22-1}. Displacements preserve both this rule and the near exceptions measured from the finish. The elapsed lifetime and the maturity requirement on a high are the same.
\item
  Its numerical map \(D\) is evaluated at \(g[p,t)\). We have proved the product equality, so the two amounts agree even when the earlier witnesses differ.
\end{itemize}

For a fresh application from \(p\) onward the actual directive, first counting site and numerical function agree by \S\S\,\ref{sec:25-1}--\ref{sec:25-3}. A later low capable of winning is far enough for the actual nominal choices and product inputs to be on the common side. Its earlier eligibility uses the normalized forecast and weak tables, and then the aligned fresh observations. Its remaining calculations follow the preceding three checks with corresponding first counting sites. After a paired payment, the same argument applies to an installation at the new start, using its own ticket and effective row. Its initial permission is inherited.

\textbf{Access at the proposed target.} Let \(s\) be the current comparison visit, initially \(p\), and set \(d=B(t)-B(s)\) if \(t\) is a default visit, \(d=B(t)+1-B(s)\) if a general target would shorten the last step. Thus \(d\) includes the proposed arrival itself. For an entry of age \(a\) at \(t\) with \(a\ge d\), read age \(a-d\) of the table at \(s\), with the existing restriction on earlier access. For \(a<d\) read the newer entry at the corresponding visit, using \(t\) itself at age zero. Only ages below \(\ell_{\max}\) are required. The counting convention uses the operative trajectory through the proposed target, including the ordinary convention for a general reference.

The formula follows by counting visits strictly after \(s\) through \(t\). At an on-orbit target, every eligible post from the interval between \(s\) and \(t\) corresponds on both lines. Its packet and normalized addresses correspond by the compulsory post rule, even if its opening was unsuccessful. At a general payment the earlier entries are cleared. The two access tables at \(s\) were normalized relative to possibly different origins. Undoing this normalization translates by \(\delta\) in the table moduli by \S\,\ref{sec:25-1}. Consequently all admission tests give identical answers, including the geometric requirement for a high on the orbit. The installation, replacement start and new accessible table correspond as well.

\textbf{First success.} The preceding comparison works for each ordinary grant in either direction and preserves order of destinations. If one side has a first ordinary payment, an earlier ordinary payment on the other would give an earlier one on the first side. Section~\ref{ch:22} gives uniqueness at a fixed destination. A terminal cannot precede any ordinary payment since its target includes the actual closing output. This also handles an ordinary destination with the same letter count as a terminal. Its first gap is strictly earlier in the ordered tape.

For a terminal grant there must be an actual hard and the original post's cap condition must still hold. While the current comparison visit lies within \(m_h+10000\) blocks of \(p\), a terminal cannot come from the original unresolved owners or from an installation at or before this visit. The remaining time exceeds \(d_{\rm term}\).

Thus a terminal in this comparison comes from a fresh low strictly past \(r\). The two readings agree on the ordinary initial permissions, the remaining forward checks against \emph{low} openings through the closing hard and the exact cap count. There is no requirement of a weak test or of the forward test against subsequent highs in this case. The numerical map uses the common ordered tail through the closing output. This gives the same terminal result if there is no earlier ordinary payment. If no grant exists on one side there is none on the other. The product comparison through the last symbol then gives the same value, including the specified operation at a hard.

\textbf{Continuing after an ordinary payment.} The amounts and product up to the first payment agree. We distinguish two cases, measuring blocks from the \emph{original} \(p\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If the destination is within \(m_h+10000\) blocks, it is on the orbit by the free window. Start the comparison again after that payment. The starts, relative row histories and cut-back access tables agree. There are now no earlier applications except the one possible new installation, represented by the same ticket. We still use the original aligned observations of raw earlier partners when a weak query extends before \(p\). The intervening on-orbit payment has not changed the trajectory used to locate them. A new general instruction has the reserve of \S\,\ref{sec:21-4} \textbf{to the reference}, even at a new installation. Thus the exclusion of general grants through \(B(p)+M_{\rm hist}+11999\) persists. These conditions give exactly the comparisons just proved, now with a later comparison visit. The unread tape is strictly shorter.
\item
  Otherwise a full common recent aperture is available. Indeed \(r\) is within \(10000\) blocks of \(p\), hence the destination has more than \(m_h\) blocks of common approach past \(r\). For an on-orbit payment the recent observations and remaining entries are already paired. For a general change we must still show that the two replacements preserve the common aperture.
\end{enumerate}

In the general case the destination lies strictly past the \(M_{\rm hist}\)-th default successor of \(r\), by the free window and \(B(r)-B(p)\le10000\). Use as the left limit for decoding the recent history the later of \(r\) and the start of the current episode. These two limits correspond. If we have moved the limit up to \(r\), any permissible list through the destination already fits on its right. If we use the episode start, we use the entire interval allowed for the change. In either case the proposed ranks give the same positions in the common aperture and pass the same checks. If invalid they leave the same intervening actual steps. In particular both recomputations mark exactly the same changed edges after \(r\) and preserve the actual tape under those marks. The assumptions on \(M_{\rm hist}\) leave the whole weak window behind the destination on the common side. Consequently the equal supplied starts and translated accessed tables give equality of the remaining calculations by the common-suffix argument of \S\,\ref{sec:24-2}.

The proof is now induction on the number of unread ordered symbols. The terminal, no-payment and late cases have just been settled. In the first case of the split at an ordinary payment, apply the induction hypothesis with the new common observer and the same original positions \(p,p'\). This proves equality through the actual end of the segment. No upper bound on the number of on-orbit payments was used.

\subsection{Order of the verification data}\label{sec:25-5}

The preceding comparison is a proof about both words. We summarize how each side supplies its hypotheses independently.

\begin{itemize}
\item
  The left arm takes the observation of \S\,\ref{sec:25-2} from its own calculation. In a factor with an incoming control from a low contact, Section~\ref{ch:27} gives the same observations by evaluation of the finite control. In both cases \S\,\ref{sec:25-3} proves stability through the witnessed prefix. The right retains its own legal reference calculation and checks the corresponding fields at its own origin. It can continue that calculation on the actual suffix. Neither side is asked to evaluate the other side's prefix.
\item
  The full observation type is fixed before the angular widths. The times and comparison moduli are already fixed. The sets of possible rows, immutable packets, block ages, maps \(M\to V\) and truth tables on the first four of these alphabets are finite. The final table of \S\,\ref{sec:25-2} uses one further finite function set. Its entries refer only to effective terms and actions, never to an earlier copy of the table itself. Thus the construction uses a fixed number of finite products, sums and function sets on the early data, as allowed by \S\,\ref{sec:17-4}. It includes no raw period, later low tag or arbitrary post-port control state.
\item
  The table phase of \S\,\ref{sec:25-1} is an additional field in the prescribed moduli. On each family the other earlier observations are fixed at \(p\). The comparison and mask choices are made as in Section~\ref{ch:20}. The local product checks of \S\S\,\ref{sec:4-7}, \ref{sec:11-3}--\ref{sec:11-4} and \ref{sec:15-1} handle the moving bands. On \(A_h\) an alternative tuple can use the direct identity of \S\,\ref{sec:17-3}. We never prescribe the split of a varying monoid product as an invariant field of the family.
\item
  The table for an unlike pair crossing the origin is supplied by the \textbf{later} low auxiliary. Its domain uses the possible short-age records of the already chosen scale. It can therefore include the displacement distinctions required there without enlarging the earlier high observation.
\end{itemize}

On a genuine unmodified placement both occurrences of every required observation come from the same calculation. On a meeting of distinct arms, the direct case gives equality by \S\,\ref{sec:24-2} and the agreement case by \S\,\ref{sec:25-4}. Equality at a hard includes its ordered output, so the continuation argument of Sections~\ref{ch:27}--\ref{ch:29} can start again at the prescribed next segment.

\sourceNote{\emph{Lean references.} Angular alternatives\firstsource{213}, crossing pair\firstsource{214}, finite data\firstsource{215}, pending table\firstsource{216}, prefix invariance\firstsource{217}, comparison hypotheses\firstsource{218}, transfer of grants\firstsource{219}, induction and conclusion\firstsource{220}, physical application\firstsource{221}.}

\section{An alternative service on a small low right}\label{ch:26}

Consider a physical \(\mathsf V\) on \(B\) which can be used in a forced soft application. Its individual top coefficient is at most 202 by the soft count test. In particular it has the protected suffix of \S\,\ref{sec:12-3}. The right verifies its natural end and its output position \(v_B\) by \eqref{eq:12-2}, with the appropriate agreement assertion when applicable.

Two numerical values are needed. The right gives a control state \(\alpha_B\) and observer \(y_B\) at the completed output \(v_B\). On a \(\mathsf D,\mathsf D\) agreement these can come from the actual entering calculation. On a hard action they can be installed immediately. On a \textbf{forced soft} use, however, the earlier control continues past \(v_B\) until the prescribed delayed payment. The packet gives a separate \(Y_B\) for this latter payment. Confusing \(Y_B\) with \(y_B\) would in general change the result.

Write \(\mathcal S\) for the reference calculation starting with \((\alpha_B,y_B)\) at \(v_B\) on this suffix. Represent \(\alpha_B\) by an admissible earlier history, as in Section~\ref{ch:27}. Its pending center satisfies \eqref{eq:13-7}. We shall choose one packet which gives the value of \(\mathcal S\) in every actual forced soft use with the protected suffix. The unknown earlier history in this use can be different. Its pending center must satisfy the same bound, and its actual post at \(B\) is the prospective post \(p_*\) of \eqref{eq:13-8}. Compare coordinates by distance from the respective completed outputs. This convention accounts for the different earlier histories, the possible different templates and all intervening pads.

\subsection{A bound on old posts}\label{sec:26-1}

On the reference chart form \[
                        q_*=N^{\ell_{\max}}(p_*) .                \tag{26.1}\label{eq:26-1}
\] Use \(+\infty\) on failure to reach the indicated position strictly before the stop. In the reference calculation \(p_*\) itself need not be a site. Apply the formula of \eqref{eq:13-4} to that argument without inserting any extra site. The test has the protected suffix through the cap search or through a genuine closing hard. A bare end too early to settle the search gives no such alternative.

The following comparisons use the two earlier \emph{geometric} prefixes. Replacing short histories in the numerical calculation never adds a post.

\begin{itemize}
\tightlist
\item
  An inherited center is at most \(v_B\) if already truncated there. An outstanding center can exceed \(v_B\) by at most \(r_{0,B}-v_B\), and the first subsequent delimiter truncates it by the same rule as in \eqref{eq:13-8}. Thus every earlier post \(p_C\), including one arising from a still pending center, satisfies \(p_C\le p_*\). Every subsequent compulsory post strictly beyond \(p_*\) comes from the common tape. Its position and immutable packet are identical in the two readings, even if on one side the corresponding low used to have a different mate.
\item
  The ordinary step from \(p_*\) and the choices of strictly later compulsory posts are common by \S\S\,\ref{sec:13-4}--\ref{sec:13-5}. The thresholds used for the ordinary step are already past the uncertain initial collar. All subsequent default steps, including the first cap comparison, agree. This assertion allows the two actual visit lists immediately after \(v_B\) to differ.
\item
  On the reference chart the ordinary double step and the first strictly later compulsory post are both nondecreasing. Their minimum is nondecreasing as well. Iterate the comparison from \(p_C\le p_*\), with the stop convention.
\end{itemize}

It follows that if \eqref{eq:26-1} is finite then \[
                N^{\ell_{\max}}(p_C)\le q_*
                \quad\text{whenever }p_C\le p_* .                 \tag{26.2}\label{eq:26-2}
\] An ordinary payment of \(V\) from \(C\) is no later than its own cap. Recovery of its packet at a later installation subtracts the elapsed visits from its original count. No general change strictly after the post can be passed in this argument. Such a change would have cleared its access or discarded the request. A change at the post itself is allowed, since that entry is made after arrival. A terminal from \(C\) is impossible under \eqref{eq:26-2}, as the requisite steps already fit.

Similarly, an actual successful \(H\) on the orbit with target \(z>q_*\) has an accessible geometric witness \(p_C\) satisfying \[
               z=N^\lambda(p_C),\qquad
               R_l\le\lambda<\ell_{\max},\qquad p_C>p_* .         \tag{26.3}\label{eq:26-3}
\] Indeed the first two properties are compulsory and a post at or before \(p_*\) would contradict \eqref{eq:26-2}. This is where we use the geometric witness even if the \(H\) has no permitted further installation.

\subsection{Choice near a closing hard}\label{sec:26-2}

If the next hard prevents reaching \eqref{eq:26-1}, choose a terminal. Use for \(Y_B\) the observer calculated by \(\mathcal S\) \textbf{after} the operation through that hard. This includes all actual earlier payments, any applicable nominal \(\mathsf U\) term and any terminal correction in \(\mathcal S\). The closing hard and its output are fixed by the common remaining tape. A difference in the orientation of an earlier unlike mate does not change the prescribed outgoing control of this hard, by \S\,\ref{sec:23-5}.

For a forced soft application verify all forward comparisons through the closing low column with the rule of \S\,\ref{sec:22-1}. The cutoff from \(p_*\) is exactly the one for the terminal in the forced application. By \S\S\,\ref{sec:22-5} and \ref{sec:23-3} this instruction pays through the output. It gives the chosen \(Y_B\) and the same control as \(\mathcal S\). The check uses the terminal bound with the entry and end margins. When there is no actual hard we do not use this argument.

\subsection{A selection up to the cap}\label{sec:26-3}

Now suppose \(q_*\) is in the open segment. Measure cost in the reference geometry throughout the selection. We will choose a visited site \(q\le q_*\) with \(D_{\rm a}(p_*,q)\ge\ell_{\max}\). Two details matter. A free choice must have the clearance of \S\,\ref{sec:24-1}, and a carried request must have enough elapsed time for its \emph{initial} questions to be over.

Use the three bounds \[
\begin{aligned}
 s_*&=3(K+23),\\
 g_V&=R_l+100000+K+(33+K)+\ell_{\min},\\
 w_V&=2s_*+g_V+1 .
\end{aligned}
\] The scale inequalities in \S\,\ref{sec:19-1} give \[
   100(w_V+1)\le\ell_{\max},\qquad
   100(\ell_{\min}+3)+3000<\ell_{\max}.
\] Write \(P_i\) for the \(i\)-th visit in the genuine reference calculation, beginning at index zero. There is an index \(i>M_{\rm hist}\) such that \[
 D_{\rm a}(p_*,P_i)\ge\ell_{\max},\qquad
 D_{\rm a}(P_{i+w_V},q_*)>\ell_{\max}.
\] Indeed the first step in \eqref{eq:26-1} can start at an argument which is not a site. Even disregarding that step, the remaining \(\ell_{\max}-1\) steps cost at least \(5(\ell_{\max}-1)\ge4\ell_{\max}\). Take the first visit reaching the lower cost threshold. The first visit costs at most \(40\) from the beginning of the line by the waiting bound of \S\,\ref{sec:13-2}. Each further step costs at most \(100\), including any shortened steps. Thus the first crossing is within 100 of the threshold and has index larger than \(M_{\rm hist}\). The upper end of our proposed window still leaves the second displayed margin.

If there is an ordinary payment at a visit from \(P_i\) through \(q_*\), take the last one for \(q\). This includes a payment exactly at \(q_*\). The instant just after it is cleared. If there is a held successful issue, it is an installation at \(q\) paying later than \(q_*\) or at the closing hard.

Otherwise find cleared visits by the four trials of \S\,\ref{sec:24-3} in each of the two index windows \[
 [i,i+s_*],\qquad [i+s_*+g_V+1,\ i+w_V].
\] The second chosen visit is more than \(g_V\) steps after the first. If there is no held successful issue at the first, use that first visit. Otherwise use the second. Since there is no payment in between, the held issue is the same there, and its age since issue is now greater than \(g_V\). This argument includes an issue that will pay through a terminal. In speaking of a held issue here, test whether the \emph{actual first success in the current episode} comes from before the inspection or from an installation at it. A fresh start at the inspection itself is excluded.

In the latter nonfree case the first counting site lies well before \(q\) and all rank, mate and launch tests are settled. For a \(V\) the time since its actual post is at least \(R_l\) visits. If the later target is general, the cost remaining even to \(q_*\) exceeds \(100(\ell_{\min}+1)+3000\). By \eqref{eq:21-3} its reference is still ahead by at least \(\ell_{\min}\) steps. On the orbit a positive count remains. In the earlier case of a payment at \(q\), the actual installation at that payment already had the required reserve. Thus in either case a residual is within the bounds of Section~\ref{ch:21}. The margin in the interior case is measured from the opening or installation, before subtracting the initial search and mate delays.

Every selected \(q\) has a common general name from \(p_*\), and an on-orbit name when it lies on that orbit. For a general name take the reference far enough after the first step, as in \S\,\ref{sec:21-2}. The lower bound on \(D_{\rm a}(p_*,q)\) and the strict upper bound on \(100(\ell_{\min}+3)+3000\) give the required count. The rank test and cost difference from the reference take place wholly on the common side. The cap and, in the orbit case, every step in the count agree by \S\,\ref{sec:26-1}. This verifies the same name for every admissible earlier history of the actual forced soft use with the true post \(p_*\).

\textbf{Observer and next instruction.} Use for \(Y_B\) the value of \(\mathcal S\) at \(q\), after any payment and before the next fresh starts. This is obtained by transporting \(y_B\) through the indicated suffix using the earlier history of \(\alpha_B\). There is no need to recover a numerical input at the beginning of that history.

At a free \(q\) take a general name, the real operative forecast array and recent list, and no installation. This is the free receipt of \S\,\ref{ch:24}, with the same clearance proof. The cost from the port is at least \(\ell_{\max}\), exceeding \(1002+100M_{\rm hist}\). This suffices for the free argument since it uses no post before \(q\).

Suppose instead that a held issue will pay at \(z>q_*\) or through the closing hard. Use its \textbf{single effective forecasting row} made unconditional, at full forecast capacity, and prescribe the residual issue detailed below. The other older rows can be empty. In this case the action of a general payment at \(q\) need not reproduce the preceding short history. One may use the default with no proposed earlier change. To see why, consider the remaining tests of the owner we are installing.

\begin{itemize}
\item
  A carried installation already has permission. A fresh application carried in its interior started so long before \(q\) that every later comparison required of its effective row is an ordinary far comparison. Its finish is at most 22 blocks after opening. The old permission and weak checks are not repeated.
\item
  On the attempted approach from \(q\) to \(z\), the operative steps from \(q\) agree. The high column at each visit is fixed by its effective directive there. The low columns are the actual openings with the same subsequent mate decisions. Those facts use the common tape and the new steps, independently of older comparison histories. Even a dismissed \(\mathsf U\) still prevents its own mate becoming a second opening. The subsequent sign tests therefore pass for the single installed row, including the last-block omission in a general order and the exact low tests at a terminal. Its lifetime is sufficient since the full capacity bounds the original lifetime.
\item
  The absence of other old rows may enable a new initial application. It cannot produce an earlier payment, by the opposition of the installed row in \S\,\ref{sec:22-2}. Establishing the installed grant still requires the actual remaining count and any cache access at \(z\). We verify them in \S\S\,\ref{sec:26-4}--\ref{sec:26-5}.
\end{itemize}

For either type, if the actual correction function is \(f\) on products from its counting point \(k\), install the remaining map \[
                         g\longmapsto f\bigl(g[k,q)\,g\bigr).
\] The counting point exists by \(q\) in the interior case. At an actual installation at \(q\), take its already specified remaining map. Thus the correction and the new observer at \(z\) will agree, even though the preceding short histories on reaching \(q\) may differ.

\subsection{\texorpdfstring{Carrying a \(V\)}{Carrying a V}}\label{sec:26-4}

Let the successful request be a \(V\) from a support \(C\). The packet at its post \(p_C\) is genuine. For a fresh request this is the post of its right incidence. For an installation, follow the ordinal used for the installation to the actual packet. Each allowed reference reads the immutable packet and subtracts the elapsed visits. The source post cannot be moved by such a reference. By \eqref{eq:26-2}, \(p_C>p_*\) since the issue pays beyond the cap or through the subsequent hard.

We also have \(p_C<q\). For an installation this follows from the age inequality at installation. For a fresh application in its interior the post comes within the initial bound, and the \(g_V\) margin puts it well before \(q\). Write \(\lambda\) for its actual age at \(q\). Then \[
                         R_l\le\lambda<\ell_{\max}.
\] The upper bound follows because a further ordinary step or the original terminal cutoff must remain possible. For the lower bound use the installation rule or the margin proved in \S\,\ref{sec:26-3}. If the packet had age \(m\) at the previous installation and \(e\) steps have since been taken, \(\lambda=m+e\). Adjusting its original count by \(\lambda\) gives exactly the same remaining count as subtracting \(e\) from the adjusted count. This also preserves the deadline of a terminal.

From \(p_C\) to \(q\) the reference itinerary follows \(N\). An earlier general change strictly between them would have erased the packet. This applies also at \(q\) if this is an installation, which could only recover this packet on the orbit. Intervening on-orbit payments leave the itinerary unchanged. Since \(p_C\) is later than \(p_*\), the default approach from \(p_*\) passes through this compulsory post. Thus \(q\) itself has an orbit name from \(p_*\). Use that name and the ordinal \(\lambda\) at \(q\). Its age is strictly less than the count from \(p_*\), so the access bound of the paying \(V\) on \(B\) permits the lookup.

The installed row is the one computed from this packet with the true position of its support, normalized at \(q\). Give the remaining numerical map of \S\,\ref{sec:26-3}. The packet supplies its own subsequent command, including any proposed further installation. At an ordinary general destination that command supplies a history, its own preceding aperture is available by the reserve to the reference, and the earlier cache is cleared. At a terminal we have the same hard output. It remains to check an on-orbit payment at \(z\).

All entries strictly later than \(p_C\) up to \(q\) are common, subject to the age cutoff. In fact an access restriction that removed any one of them would also remove \(p_C\), contrary to the lookup. From \(q\) to \(z\) use the corresponding steps and the true packets on the common tape. The permitted window for a paying \(V\) at \(z\) includes only entries strictly later than its own post \(p_C\). It is the same window on both sides. Therefore every attempted installation, including a failed one, has the same outcome. This matters because we cannot modify a clause in an immutable packet. By \(z\) there have been at least \(R_l\ge m_h+250\) full steps of common approach since \(p_C\). The whole weak window and the recent observations around the payment are common. The issued control, forecast and accessible cache subsequently give the same calculation by the suffix argument of \S\,\ref{sec:24-2}.

\subsection{\texorpdfstring{Carrying an \(H\)}{Carrying an H}}\label{sec:26-5}

In this case the \(V\) instruction can supply the complete explicit residual at \(q\). Use the effective high or single-\(\mathsf U\) row, the remaining map and count, the target kind, the general ordinal if any, and the original action at \(z\). This includes its supplied histories and any proposed installation there. A general residual has the reserve of \S\,\ref{sec:26-3}. For an on-orbit \(z\) the aged witness of \eqref{eq:26-3} is compulsory.

Choose the approach of the \textbf{present} application from \(B\) to \(q\) by the following cases.

\begin{itemize}
\tightlist
\item
  If \(z\) is general, use a general name for \(q\). The residual needs no earlier post at \(z\).
\item
  If \(z\) is on the orbit and its witness \(p_C\) is strictly later than \(q\), again use a general name for \(q\). The witness will occur on the new common trajectory.
\item
  If \(p_C\le q\), the witness lies strictly after \(p_*\) by \eqref{eq:26-3}. The approach from \(p_*\) passes through \(p_C\), and from \(p_C\) through \(q\) the reference trajectory follows \(N\) because \(p_C\) is still usable at \(z\). Use an orbit name for \(q\). Keep access to the actual entries strictly after \(p_*\). For \(p_C=q\) enter the witness at this arrival. For \(p_C<q\) the age at \(q\) is strictly smaller than the incoming count from \(p_*\). No aged witness is required at \(q\) merely to install an explicit \(H\) by a \(V\).
\end{itemize}

In the last case the two visit histories at \(q\) may differ over most of the short window. Even a common visit strictly before \(q\) may be missing. The transferred owner nevertheless passes its remaining ordinary comparisons by the single-row argument of \S\,\ref{sec:26-3}. It carries its own initial permission and does not consult the weak test again. The two trajectories from \(q\) through the proposed payment agree. No intervening hard is possible before the ordinary \(z\).

At a general \(z\), the reserve guarantees that the preceding ranks can be decoded on the common tape. Both readings of the proposed recent list give the same history or the same fallback when invalid, as in \S\,\ref{sec:25-4}. Earlier access is erased. At an on-orbit \(z\), \eqref{eq:26-3} gives at least \(R_l\) steps of common history since \(p_C\), with the same witness and all younger accessible entries. The high payment checks the ordinal whether or not it installs a \(V\). Any installed \(V\) has the same access from its post onward. If no \(V\) is installed, earlier access is dispensable. The two observer values at \(z\) are equal by the remaining-map calculation. We have proved agreement of the subsequent continuations without requiring equality of the administrative histories at \(q\).

\subsection{What the right test asserts}\label{sec:26-6}

Take the comparison and prediction requirements of Sections~\ref{ch:19}, \ref{ch:21} and \ref{ch:23}. In addition use a reference history for \(\alpha_B\) with pending center satisfying \eqref{eq:13-7}, the observer \(y_B\) and the genuine suffix at the completed port. Name \(q\) and give \(Y_B\) and the instruction of the appropriate case, including the indicated certified post when needed. The carried data contain no copy of the control state or of the calculation used to choose them.

This prescription is uniform in the unknown incoming history. When the cap search stops at a closing hard, the physical protection gives the entire tape through that hard. In the ordinary case a fixed exposure suffices for the choice even if there are further changes beyond that exposure. First protect the cap, the chosen \(q\) and its name. Allow \(100\ell_{\max}+2\) in cost from the port plus the margin \(100(b_{\rm chk}+1)\) of \S\,\ref{sec:24-1} beyond \(q\), with the other comparison and observation guards of Section~\ref{ch:28}. As usual an earlier actual end of the segment means that the whole segment is fixed. Otherwise there is a common site before the stop beyond the required horizon.

The two reference calculations with the original and extended suffix agree up to \(q\) by prefix determinacy. The observer there is unchanged, including the case when the numerical origin was inside a prior episode. For a free choice the verification in \S\,\ref{sec:24-1} preserves both clearance and freeness. For a carried application its actual first payment lies within one lifetime of \(q\), or at the first hard. The same comparison through that payment keeps the command, the earlier witness, all ages and the price function through \(q\). Its actual later payment and immediate installation give the same test on the extension. This proves that one packet works for all those continuations. There is no need to follow a sequence of future installations in advance.

In the forced soft case the initial claims and comparisons yield the prescribed payment by \S\S\,\ref{sec:22-5} and \ref{sec:23-3}. At its target the service just proved gives the reference value on the current suffix. On a hard activation use the immediate state and observer at \(v_B\). A \(\mathsf D,\mathsf D\) agreement verifies the exact state transfer, independently of whether the alternative packet will ever be used. In particular the right can make the offer before it knows which of these three uses will occur.

\sourceNote{\emph{Lean references.} Comparison from the prospective post\firstsource{222}, choice with two cleared visits\firstsource{223}, common names\firstsource{224}, single forecasting row\firstsource{225}, carried low\firstsource{226}, carried high\firstsource{227}, uniformity\firstsource{228}, alternative service\firstsource{229}, physical supply\firstsource{230}.}

\section{Finite states at a completed port}\label{ch:27}

We prove two finiteness assertions in the order in which they are needed. First, the questions of Sections~\ref{ch:18}--\ref{ch:26} have a finite prefix control \(\alpha\). A question which depends on the remainder of a segment is retained as a function of a finite reading of that remainder. Second, after adjoining the numerical observer, powers of a fixed plain word have an eventual period on the \textbf{whole} control and observer. The latter period will be included in \(W\).

There is a potential circularity. A right incidence can request a control to be installed at the next hard output. If that request were itself a letter to the control under construction, finiteness for each fixed alphabet would not settle the issue. We construct the calculation up to and including a single closing hard. A restart at its output is an external assignment. Likewise, the observer on a particular word is an argument of the numerical calculation. Its value does not select the instructions.

\subsection{\texorpdfstring{An alphabet fixed before \(W\)}{An alphabet fixed before W}}\label{sec:27-1}

Fix the timing and packet parameters, the table channels and pilots, the angular construction and its guards, and the parameters through the delayed tiling and the early displacement bounds, in the order of Sections~\ref{ch:7}--\ref{ch:11}, \ref{ch:17}, \ref{ch:19} and \ref{ch:21}. This includes \(d,g,R,\Delta,S\), the angular tag set, the bound on the initial high displacements and the moduli needed for the terminal calculation. Fix \(Y_0,Z,B_0,W',T_0\) as in \S\S\,\ref{sec:9-2} and \ref{sec:18-2}. In particular, use \(Y_0\ge500R+3d\) and \(Z\ge20\Delta\). Fix \(b_{\rm age}\) as in \S\,\ref{sec:18-2} and a length \[
                L_{\rm in}\ge\max(b_{\rm age},1000\Delta).
\] The final count construction will ensure \(L_{\rm in}\le80P_0\). None of the choices thus far needs the final order \(W\) or the guard length \(G\).

Use the following projected alphabet.

\begin{itemize}
\tightlist
\item
  Each retained letter has its own symbol. A stamp, with its actual monoid value, and an explicit mark have width zero.
\item
  A frame has an input symbol giving the period \(q\), the phased primitive word and the aligned left trim. An output symbol gives the right trim, the status (passive, soft or hard with the indicated incidences), and one record. Both symbols have width zero.
\item
  In the record give the left and right data of any raw incidences, the comparison and pilot information, the claims of Section~\ref{ch:23}, and the immutable packet. In particular the immediate \(y_B\) and the later \(Y_B\) are distinct fields. Supply the opposite spans and exactness bits of \S\,\ref{sec:18-2} and, where needed, the decoded displacement and nominal claim. Their ranges are bounded by earlier parameters. Use defaults for missing data. No state \(\alpha_B\) is included.
\item
  The rest of the record consists of \([n]_{T_0}\) and the following finite table, with \(n\) the actual count. For each integer \(-20\Delta\le t\le20\Delta\) use the argument \(qn+t\). Store (i) for each possible angular scalar, the informed instruction tag or absence given by Section~\ref{ch:10} with the exclusions from that scalar, and (ii) for each angular tag, the bit of the small terminal trigger evaluated at \(\lfloor(qn+t-K_1)/q\rfloor\), where \(K_1=10000P_{\angle}\) is the displacement to the test in \S\,\ref{sec:15-2}. In (i) first use the angular exclusion at the scalar in question. Any further fine list exclusion of \S\,\ref{sec:10-5} and the local selector can be applied when looking up this field. They can only remove the one candidate still present. Equivalently one can include the entire angular report as the index and apply its exclusions when filling the table. The resulting fields have domains fixed by the angular construction. An out-of-range lookup has the empty answer.
\end{itemize}

Here \(t\) is in letters. In using the table one finds the relevant frame by the geometric reading of Sections~\ref{ch:13}--\ref{ch:16} and supplies the offset for that reading. The bounds there put each required lookup in this table. In particular there is no iteration over every possible \emph{low} tag. There are two distinct uses of Section~\ref{ch:10} here. \textbf{Choosing} an intended informed placement must avoid the one possible \(\mathscr J\) group occupied by the preliminary low report at the full \(n\). This is in addition to the at most two groups of the angular report and the color lists. Thus at least five of the eight groups and all but at most eight of the thousand colors in each such group remain. Even allowing a second report the same whole-group exclusions would cost at most five groups in total. The exposure group and shade are chosen separately. \textbf{Evaluating} the table just applies the prescribed calculation at each scalar and offset. It does not require the concrete low name as an argument to the prefix machine.

These are results of tests. We will be able to \textbf{fill} them once the low arithmetic is fixed. We must check now that the same algorithm on this alphabet works for every later choice. The high calculation reads the fixed angular clocks and sites, bounded local words and decorated words, the trial and endpoint data, and the table just specified. Away from the table it uses only fixed early periods and bounds. In particular we never ask for a residue modulo the full count clock as an input to the high procedure. The low calculation reads the incidence fields, geometric tests, products and chronological data on this alphabet. The use of a long raw preview in forming a frame, of the cutoffs involving \(P_0\) in deciding \textbf{which} frame to form, and of the low tags in filling the incidence fields all precede the calculation on the tape. The same is true of the test deciding whether to supply an explicit stamp. None of these is a test performed by the prefix control. One may consequently define the entire rule on arbitrary projected strings now, with fixed failure conventions. On inserting the eventual scale, its rule on those strings is unchanged, even on strings never realized by a raw word.

A hard output is the \textbf{seal} ending a segment. Its record gives what is needed for the last comparisons and for the numerical action. No part of the same segment follows it, even if the next input in the physical word is at the very same letter coordinate. The interior power of a frame consists of plain letters. In particular a hypothetical single gap deep in that power is a derived position. There is no extra command symbol there. The additional presence of \S\,\ref{sec:12-3}, rule 2, is also a derived observation and has no product.

\subsection{Admissible geometric histories}\label{sec:27-2}

Enlarge the possible inputs to a simple syntax. A frame consists, in order, of the input symbol, an optional explicit mark, an optional initial stamp, zero or more complete copies of the given word, an optional terminal stamp and the output symbol. At most one of the two stamps is used. The word is primitive of period \(1\le q\le d\). The trims are multiples of \(q\) in \([0,3d]\). A nonpassive frame has at least \(L_{\rm in}\) letters and has neither mark nor stamp. A passive frame can have empty interior.

A history is a concatenation of letters and complete frames with no seal, possibly empty. A legal complete segment has the same form, allowing a hard frame only as its last piece. Prefixes under consideration may end inside a frame. All syntax tests are regular. In particular only one frame at a time can be open, and its phase, position in a copy and length capped at \(L_{\rm in}\) take finitely many values. No previous virtual word has to certify that a real interval was maximal in the raw spelling, or that the aligned start before an actual input had the asserted phase in that virtual word.

On this syntax the geometry used in the chronological proofs still applies.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A nonpassive frame has its entire required pure interior. The presence rule uses the continuation after its output to give a break within \(10d\), including the actual end as a possible break. An earlier pending presence at an input can affect the ordered entrance, never the deep interior. The delayed sites, their voids and the compulsory posts of Section~\ref{ch:13} therefore satisfy the same bounds. The center of a completed frame is truncated at the next completed output.
\item
  The gaps and positions used in the slot and mate tests still have the bounds of Section~\ref{ch:18}. The marker and product observations and the rightward terminal readings are made on this syntax. Missing preconditions for a particular proposal give its failure answer. We do not claim physical availability of all these proposals on a virtual history.
\item
  A history may still owe an observation of following letters or of the first following output. Supply the actual continuation to decide such an observation. A bare end used for a completed test is not an end symbol already present in a prefix. In particular an earlier rule 2 answer can change on extension. The causality argument below will ensure that no numerical action on the prefix changes.
\end{enumerate}

Start a segment at the ordinary empty genesis or use a history witnessing the current control as in \S\,\ref{sec:27-5}. This includes a hard left-only restart. Its artificial history is exactly the frame in \S\,\ref{sec:23-4} with \(L_{\rm in}+b_{\rm age}+1\) copies and the left claim set to zero. It is legal and contains the full required end collar.

At an ordinary payment, including a high receipt, the chronological calculation changes episode inside this segment. There is no arbitrary geometric restart at a high. In comparing a physical right with the true continuation, we can use its entire reference word with that continuation attached and the same rooted calculation. The receipt data needed from that calculation are proved transferable in Sections~\ref{ch:24}--\ref{ch:26}. This convention avoids postulating a beginning in the middle of a frame, or a presumed cache of unverified visits.

\subsection{Regularity of the marked tests}\label{sec:27-3}

Here regularity means recognition by a finite automaton on the auxiliary alphabet. We use no bound on the generalized star height of such a language. The factors tested at the final application will have bounded length.

There are two steps. We first describe the finite observations for \textbf{one episode}, with its past already specified. We then give a finite summary of all the past that such an episode needs. Section~\ref{sec:27-4} will iterate the episode rule through arbitrarily many payments.

\subsubsection*{Tests with designated positions}

Put the positions of finitely many inquiries on additional tracks. One can mark cuts by separators. At an integer letter coordinate distinguish its first gap from its later ordered zero operations. A cut after \(i\) input symbols and the associated letter coordinate need not have the same index. Comparisons by bounded distances, lengths capped at a constant, residues of lengths, and products on marked intervals are regular. In measuring a letter distance we ignore all zero operations. In computing a product we include every stamp between the designated cuts.

Regular tests are closed under Boolean operations, and under existential marking of positions, by guessing the marks and determinizing. A first or last position can therefore be specified by excluding a better marked competitor. A track of \textbf{all} positions satisfying a regular predicate is checked by excluding a position where its bit is wrong. The same argument applies to a finite-valued reading and works with other designated positions already in place. In particular such tracks can be counted up to any fixed bound. We list the applications which involve more than a bounded letter window.

\begin{itemize}
\tightlist
\item
  Check a complete run of a finite-state scan in either direction by local transitions and its end condition. This gives the delayed tiles, including the last reset-free part, and the tests of presence, phase and apparent repetition. A long terminal reading uses the fixed phase up to its first break. For a shift \(eS\) whose end is near the break, the residue of the span modulo \(S\) and a bounded displacement from the break give the endpoint. Congruences of \(e\) use the corresponding multiples of \(S\). The original position of a shifted trial is obtained with bounded offsets at the starting end. A search around a visible mark works with the specified bounded strip there. Count-clock questions at a trial use the table of \S\,\ref{sec:27-1}. These operations give the high responses, including the trial comparisons.
\item
  On the site track check the cost density of Section~\ref{ch:13}, sum the unit charges with saturation, and thus test all the required cost bounds. A search for the first site beyond a displacement uses its defining inequality and the absence of an earlier eligible site. The min with a compulsory post is a test on marked positions. To check the path of visits one may designate the entire path by a track. Check its first site, each successive pair by the step relation, and the absence of an omitted final step. An imposed visit can preempt an ordinary step only under the stated rule for the next compulsory site. These checks determine the path uniquely. Relative ranks and ages use counts of its flags over marked intervals up to fixed bounds.
\item
  Read the openings, completions and the mate relation from the ordered outputs and bounded spans. For a single left incidence use the representative \eqref{eq:18-2} and the tile test of \S\,\ref{sec:18-4}. For a single right incidence use the recorded displacement and claim on the large branch. On the exact branch mark a site and check the congruences, the order and the absence of a later site in the forbidden interval of \S\,\ref{sec:18-4}. The corresponding product is an interval product. The provision for a missing nominal lookup uses the same tests with an existential mark. A question about a future mate may range over many symbols, but it needs only a bounded gap, the two records and the order test. Likewise the delivered marker in a weak test is the first such marker on a designated interval.
\item
  For chronological comparisons mark the two partners. Relative positions in the signing channels use residues, while near, mature and expiry tests use the indicated bounded differences of ranks. A qualification uses the earlier and later raw partners in a fixed block range. It is checked by excluding any violating partner, including a partner of a provisional opening. The extra veto of a fresh high by a qualified low is tested only for a low opening in this episode. A weak partner can be older. Ordinary comparisons against a supplied row and their age tests inspect the stored fields and the subsequent path.
\item
  To test a request, mark its issue, finish, start of counting and proposed target. A fixed bounded list of marks suffices for all the rank options of its packet, for an interrupted last step and for any needed lookup in the incoming cache. Enforce first choices by excluding an earlier passing alternative. Elapsed visits, newly available posts, continuing predictions and the restriction of old cache access are all read this way. The numerical constants use the claims and actual interval products. No reading compares two unrestricted lengths in different intervals.
\end{itemize}

\subsubsection*{A finite summary at episode entry}

For this paragraph give an earlier string \(w\) its original symbols together with a bit on a letter at each compulsory arrival retained for the operative history of \S\,\ref{sec:21-5}. A bit designates the gap just after that letter. This augmented past will be called the journal. Erasing the bits gives exactly the earlier tape. Attach any further string \(t\) with its bits initially clear. The other entry data are the supplied rows and installation (at most one), and the bounded cache. Positions in these data are represented by the relative residues, ranks and ages of Section~\ref{ch:21}. The origin for the next piece is the end of \(w\).

Form a list of the following inquiries. All their free position marks can be placed at this origin or later. Marks designating older objects are \textbf{internally} quantified in the tests just given.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Test legality after appending a string, the residue of a position, attendance, the announcement of an opening and its closing position, and each obstruction to qualification.
\item
  Test the result of every fresh proposal with the specified origin and target marks, and of every possible installed instruction. Include requests whose targets are at the seal, the new posts at a target, and the default closing amount. Testing a proposed \textbf{general} update includes the evidence for the two reverse ranks of \S\,\ref{sec:21-5} for every possible recent list and the two intermediate cuts.
\item
  Include the pending physical tests at a marked prefix end. These include the earlier rows and authorization for a putative low left, with each possible opening field and supplied history, and the corresponding test for a high against a possible right incidence at a prescribed position residue. The weak comparison tables are indexed by the early channel data. A counterexample uses an earlier partner and its applicable rank and row, so this adds only the marked tests above. All predicates required jointly for finitely many entries can be tabulated.
\end{enumerate}

Each inquiry has finite range. For a question about an unbounded position the inquiry is its test at an additional mark, not an output integer. In 2 we test a single proposed command and its enabling conditions. The prior success or failure of a different, earlier payment in this episode is not a recursive subquestion. We will only apply this rule to the first payment after the origin.

Take a product of right-to-left automata for the marked inquiries. Write \(A(w)\) for the full transformation induced by \(w\) on this product, with no free mark inserted into \(w\). Thus \[
                        A(wu)=A(w)\circ A(u).
\] Here a free mark at the origin can be encoded just to the right of the old journal. Equality of summaries gives the same answers to all the listed questions on every common continuation with marks there. Internally quantified earlier witnesses have already been eliminated. Equality also persists under appending the same augmented string. Keeping the full transformation ensures this last property even when some of the tests themselves use right scans.

Let \(Q\) comprise this finite summary, the entry rows and installation, and the cache. Given \(Q\) and a split \(x\mid y\) of the new piece with \(x\ne\epsilon\), compute the following answer at the split.

\begin{itemize}
\tightlist
\item
  Use the unbroken continuation of the episode to test whether a permitted request pays here. Its success under the rule of \S\,\ref{sec:22-1} is a regular marked test by 1 and 2. On actual episodes uniqueness follows from \S\,\ref{sec:22-2}. One may fix a first successful position in case of an irrelevant ambiguity.
\item
  Record the finite physical answers of 3 and the numerical addition. In the absence of a payment this addition is zero, except at the end of a sealed segment, where the default closing action applies. A payment at the seal supplies its own addition in place of the default.
\item
  A successful nonterminal payment publishes a new entry \(Q'\). Otherwise there is no new entry. The packet, installation and cache fields follow the direct rules of Section~\ref{ch:21}. There is no test here for the eventual success of the installation.
\end{itemize}

We check carefully that publishing the \textbf{summary} part of \(Q'\) is itself finite-state with this very choice of \(A\). For an ordinary continuation of the history, append \(x\) with no new bits. At a general hit split \(x\) at the two intermediate cuts of the valid reconstruction of \S\,\ref{sec:21-5}. Mark the ends of the three resulting pieces as compulsory. In the fallback case only the hit is marked. Repeated cuts have the same effect as a single mark. The evidence for this split is already included in 2 and the cuts, if valid, are unique. In particular no part of \(w\) is edited. For any proposed split the transformation of the marked \(x\) is computed by the fixed automata \(A\) on the new symbols. Guess the split, test its evidence, and take the product of \(A(w)\) with the resulting transformation. This is a regular operation for each value of the old summary. We did not need a prior test on \(w\) asking for the result of computing a new summary on a modified \(w\).

Thus for each of the finitely many entries \(Q\) the answer \[
     D(Q,x,y)=(\text{optional new entry},\ \text{fields},\ \text{addition})
\] is a regular function on the split string. All uses of the earlier journal are justified by the finite summary. Alternatively, for a summary which occurs, choose a representative journal and run the tests with it. They give the same answers on every continuation. Give fixed defaults to other summaries. The state \(Q\) is an episode entry. We next convert it into a prefix control.

\subsection{A deterministic state for the pending questions}\label{sec:27-4}

An arrival is tested once at the first gap at its letter coordinate, before any zero operations at that coordinate. The seal has its own action at its ordered symbol. At a payment, the hit has already been consumed and the fresh starts there remain available for the following episode. No second hit is possible at the empty prefix of that episode. This strict advance is important in what follows.

Consider first a completed segment, scanned one symbol at a time with the rest of the segment available for each test. Maintain the current entry \(Q\) and the piece \(x\) used since that entry. Upon reading a new symbol \(a\) with remaining suffix \(y\), consult \[
                              D(Q,xa,y).
\] Keep \(xa\) as the used piece if there is no new entry. Otherwise take the published entry and clear the used piece. In both cases keep the latest answer. By induction this performs the chronological rule. At the first possible new payment the tests are those in the current episode without any intervening payment. A success effects exactly the update of Sections~\ref{ch:21}--\ref{ch:23}. A failure leaves that episode in force. The first-symbol convention includes the case in which the last gap precedes a succession of coincident outputs.

The scan just described uses an unbounded piece and a future argument. We remove both as follows. From \S\,\ref{sec:27-3} choose a finite right-to-left scan \(C\) for all the split tests, with state set \(F\). Write \([u]\) for the state from the ordinary right boundary on \(u\), and \([u]^*\) for the transformation by \(u\) on \(F\). Include legality in this product. Then \([xa]^*\) and \([y]\) suffice to compute \(D(Q,xa,y)\), by inserting a split separator between them. In particular \([ay]=C_a([y])\) for the single-symbol transition \(C_a\).

After a prefix \(u\) keep a table indexed by \(s\in F\). Its entry for \(s=[y]\) is to be the triple \[
      (\text{current }Q,\ [x]^*,\ \text{latest answer})
\] obtained at the end of \(u\) on the completed string \(uy\). Initially every entry has the initial episode data, the identity transformation and no latest answer. The update on reading \(a\) is the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For the new index \(s\) consult the old entry at \(C_a(s)\).
\item
  Form \([x]^*\circ C_a\) and evaluate the split test with this transformation and \(s\).
\item
  On a new entry replace the first component by that entry and the second by the identity. Otherwise keep the first component and use \([x]^*\circ C_a\) as the second. In either case save the split answer as the third component.
\end{enumerate}

For every realizable index this is exactly the indicated triple, by induction on \(u\). Unused indices may have arbitrary values. This is a deterministic left scan with a fixed finite set of states. No numerical bound on the number of episodes was needed.

The pending answer at \(u\mid y\) consists of the legality of \(uy\) and the most recent answer of the scan. The \textbf{instantaneous} answer is its numerical addition when \(uy\) is legal and \(u\) is nonempty. We claim that this addition does not vary with the legal completion. Indeed compare two completions through their common prefix.

\begin{itemize}
\tightlist
\item
  The occurrence of a site through an arriving letter is fixed by the strict-past tests of Section~\ref{ch:13}. An unresolved presence near the last gap cannot affect these tests. The delayed observations used at a successful site are already covered by its spare windows. A pending compulsory post cannot preempt an already decided arrival.
\item
  A nonempty frame whose closing data have not arrived has no site through the unknown interior after its early point. The only possible earlier changes to its spelling, including an initial stamp in a passive case, are actual symbols of the common prefix if they have been read. The comparison of \S\,\ref{sec:22-3} therefore applies inductively at the common sites in each episode. It gives the same hits and charges through that prefix. In each copy the new entry at a hit is the one for its genuine earlier history, by the summary argument. The entries need only continue to represent the corresponding histories.
\item
  At a zero symbol there is no new ordinary arrival. A terminal or default charge can occur only on a seal, where the legal segment is complete. A bare end contributes no special charge that could be revoked on extension.
\end{itemize}

Thus choose the instantaneous addition on any legal completion, and zero if there is no answer. This is a function of a finite left state. Indeed the table gives the latest answer for each attainable right state, and legality for that state uses \([u]^*\). Enlarge the left state to include that transformation. It is useful to include also the regular singleton tests for the finitely many artificial histories of \S\,\ref{sec:23-4}. Equality of states with the end of one of those histories then implies literal equality to it.

Denote the resulting control by \(\alpha\). Two prefixes in the same state have the same instantaneous output and the same pending answers for every common continuation. Their states remain equal on appending any common string. Thus one can choose \textbf{any} witnessing prefix in reading a pending question. One can also test a condition on every continuation giving a certain kind of reading. For example, in the low-left guard of \S\,\ref{sec:23-1} use every nonempty continuation with a legal answer at the early point and no new episode there. For each available earlier list require the stated earlier-row test on the proposed opening. The table covers those alternatives, and the settled projections used for choosing the signs are the ones in \S\S\,\ref{sec:19-6} and \ref{sec:23-1}. The universal test does not entail a search over additional unknown control states.

Keep the observer \(z\in V\) separately. On a projected symbol \(a\) let \(\alpha'\) be the new control, \(g_a\) the product of the symbol and \(b(\alpha')\) the instantaneous addition. The whole step is \[
                   (\alpha,z)\longmapsto
                  (\alpha',z g_a+b(\alpha')).
\] Only a letter or product stamp has a possibly nonidentity \(g_a\). The step computes the numerical calculation on every legal segment by the preceding proof. It is a total finite map even on the other states and inputs.

\subsection{Port states and the next segment}\label{sec:27-5}

For a right trim of \(i\) letters, call a control \emph{admissible at \(i\)} if there is a history ending in that control with pending center excess at most \(i\), as in \eqref{eq:13-7}. Include the empty history. The condition is a finite table on \(i\) and the control. Indeed history syntax is regular and the excess is bounded by \(3d\), decrements on letters and is truncated at intervening completed outputs. One can test existence by ordinary reachability. Fix a witness for every admitted pair. No reachability condition is imposed on the observer paired with that control.

Appending a physical segment to such a witness gives legal syntax. A history ends outside any open frame. The new frames have their actual trims and interior phases by Section~\ref{ch:12}. An unsettled center is truncated at the next output, and any earlier lookahead uses the new continuation. Even when several frames share a letter coordinate their zero operations have their original order. Section~\ref{sec:27-4} gives the same readings and the same further control steps on all witnesses. Use the \textbf{given} observer at this join. The numerical action on the witnessing prefix is not performed.

At an ordinary completed output the current control is admissible for its actual right trim. In fact the witness followed by the piece just read is a history. At a passive output no previous center still has positive excess, and at a soft one its own excess is at most its trim. At a hard first complete the numerical operation through the seal and then assign a control externally.

\begin{itemize}
\tightlist
\item
  With a right incidence request the control specified by the right field. If it is inadmissible for this trim use the empty control. The current record and its post are not additionally inserted into that witness.
\item
  With \(\mathsf U\) alone request the state of the artificial frame of \S\,\ref{sec:23-4}, using the actual phase, end trim and record. It is admissible, and by the singleton tests its witness is precisely that string.
\end{itemize}

Implement this assignment by a finite extra slot at the output. When there is a right incidence its code loads the requested control. In the other case use the slot for the phased word needed to construct the artificial frame. The status chooses the interpretation, and both sets of codes are finite. This slot is outside the alphabet of \S\,\ref{sec:27-1}. It is read only at the external reset. A soft packet cannot request a new computation through this slot.

The procedure gives an admissible state at every completed port, including a hard paid by a terminal instead of its default action. The new segment uses the witnessed control's own earlier geometric observations. Its new symbols still come from the actual raw scanner. In particular an explicit mark at a new entrance is determined using the actual preceding output offset. There is no additional mark to insert into the earlier history to account for a possible difference between that history and the actual raw past.

\subsection{Period of a whole transition}\label{sec:27-6}

The set of pairs \((\alpha,z)\) is finite. On this set every plain block induces a transformation by the steps of \S\,\ref{sec:27-4}. In a finite transformation monoid, equality of two powers persists after multiplication by any further power. Taking the maximum of the transients and a common multiple of the positive periods gives integers \(c_0\ge0\), \(m_0'>0\) working simultaneously for all the transformations. In particular a power of any phased block has the same action on \textbf{every} pair once the number of copies is at least \(c_0\) and its residue modulo \(m_0'\) is specified.

Choose \[
 C_1\ \ge\ \max(30d+\tau_0,\ c_0+6d),\qquad
 m>C_1,\qquad m_0'\mid m ,
\] taking \(m\) also divisible by the required monoid periods. Increase \(m\) if necessary to dominate \(L_{\rm in}\). Apply \S\,\ref{sec:9-2} with \(W=W'T_0 L\) a sufficiently large multiple of \(m\). Thus \(m\mid P\) and \(m\le P_0\). In forming the low tags include the slot just described, and allow auxiliary data for the entrance, the entering control and observer, and the physical comparison questions in Sections~\ref{ch:20} and \ref{ch:26}. These last questions are finite tables on the fixed earlier names. Taking the control field in a low name does not enlarge the projected alphabet. We have proved finiteness before making any of these choices.

Here is the determination of the \textbf{entire} interval transfer at a low agreement. Use counts in copies on a fixed phased block, and the following information.

\begin{itemize}
\tightlist
\item
  Use the entrance data, including the input trim \(i=(u-\ell)/q\) and the preceding proximity bit for the explicit mark of \S\,\ref{sec:12-3}.
\item
  Use the two end offsets \((r_0-w)/q\) and \((r_0-b_A)/q\) of \S\,\ref{sec:12-1}, the true status and, for an intrinsic right incidence, its prescribed offset capped at \(3d+1\) copies. This cap detects an invalid prescription.
\item
  Use \([n]_m\) and the exact value of \(\rho=[n]_P\) if \(\rho\le C_1\), with a single overflow answer otherwise. These are available by \(m\mid W\) and \S\,\ref{sec:9-8}.
\item
  Supply the record of \S\,\ref{sec:27-1} and the external slot at the output.
\end{itemize}

All the end offsets before capping are bounded by \(3d\) for a genuine preview. We compare two readings with these data equal and \(\Theta(n)\ge200\) on both, as holds at a genuine \(\mathsf D\) agreement.

If \(\rho\le C_1\), then \(n\ge P\). Otherwise \(n=\rho<P_0\) would contradict the top bound. The stage in \eqref{eq:12-1} is determined by \(\rho\), and the attempt, if made, succeeds precisely for \(i\le\rho\). On success \[
                           r_0-E=(\rho-i)q.
\] Consequently the choice of \(b\), the residual threshold, the output trim, the mark and the stamp decisions of \S\,\ref{sec:12-2} are identical in the two readings. The number of retained complete copies is the same. Any deleted positive power has exponent a positive multiple of \(P\), above the monoid transient, so the product stamps are identical in value and location. This deals also with a completely empty retained interior.

In every remaining case both readings have at least \(C_1-6d\) retained copies. Indeed an unshortened power has \(n\ge200P_0\) before trims. If \(\rho>C_1\), even a shortened one retains \(\rho\) before the two trims, each at most \(3d\) copies. Neither the exceptional stamp nor the extra initial mark can then occur. The ordinary output is \(w\) subject to the right-incidence rule, so the trims coincide. The retained counts differ by a multiple of \(m\) since each deletion removes a multiple of \(P\). Both counts have passed the common transient. Hence the plain power has identical action in the two readings, even if only one of the powers underwent a deletion.

In either case the headers and closing records agree, in the latter case by the given record and the equality of the trims. The output action on control and observer, including the seal and external assignment if any, is identical. This proves that one can tabulate the transfer on the information listed above by choosing any realizing sample. In using this result the suffix test begins at the \textbf{actual} output offset. It would not suffice to know just the product of the power or the single-position periods of \S\,\ref{sec:18-2}. An unresolved question in the entering history may be decided for the first time while that power is being read.

\subsection{Linear part on the raw word}\label{sec:27-7}

Start the actual projection of a raw word \(w\) at the empty control and an arbitrary observer \(x\). All intrinsic decisions and all nominal claims in this calculation are functions of the word. The equality of a physical left claim to an actual observer value is used in verifying a contact. The chronological rule itself never tests this equality. Even the subtraction at a hard is the addition of a fixed negative term, with an output value added as in \S\,\ref{sec:23-4}. A reset assigns only a control. Thus for this fixed projection all the additions are independent of \(x\).

Let \(\Phi_x(w)\) denote the final observer. Induction over the projected symbols, with the reset convention, gives \[
                    \Phi_x(w)=xT(w)+\gamma(w),\qquad
                    \gamma(w)=\Phi_0(w).                           \tag{27.1}\label{eq:27-1}
\] Indeed each step acts by its letter or stamp multiplier and a translation, and the ordered product of the multipliers is exactly \(T(w)\) by \S\,\ref{sec:12-2}. A witnessing history is never multiplied into this product. No cancellation or invertibility of an endomorphism is required.

\sourceNote{\emph{Lean references.} See the informed choice\leansource{124} and its exclusion budget\leansource{123}. The early table\firstsource{231} and fixed readings\firstsource{232} are used in the early and late calculations\firstsource{233}. See frame syntax\firstsource{234}, the journal summary\firstsource{235}, publication\firstsource{236}, physical queries\firstsource{237}, the finite scan\firstsource{238} and prefix answers\firstsource{239}. For the second stage see admission\firstsource{240}, the left-only reset\firstsource{241}, the late multiple\firstsource{242}, the short and long cases\firstsource{243}, Match.transition\firstsource{244}, the affine step\firstsource{245} and the calculation on a raw word\firstsource{246}.}

\section{Low contact tests and factor bounds}\label{ch:28}

We now describe the physical tests using \emph{whole-word witnesses}. A witness has a donor word \(D\) of length \(N\), an initial observer, cut positions \(a\le b<N\), and an observation bound \(h\) with \(b\le h\le N\). It certifies the two tests at the indicated cut on this donor. The part of the donor from \(a\) to \(b\) consists of whole pads and may be empty. The left test contributes the prefix through \(a\). For the right test one retains the prefix through \(b\) and renews the suffix from \(b\) onwards. If the resulting word differs from \(D\), demand a common prefix through some \(j\) with \(h\le j<N\). In particular \(h=N\) requires the actual end. The renewed word can end at \(j\).

Take any left and right witnesses, with independent initial observers \(x\) and \(y\). Form the splice by using the left prefix, any string of pads, and a nonempty suffix permitted at the right. Compare its calculation from \(x\) with the \textbf{renewed right donor} from \(y\). Only the suffix beyond the receiving cut is common to these two words. The donor prefixes, past calculations and even the templates of the two witnesses can be different. We prove the required comparison at a low and establish the margins used in the other comparisons.

This use of whole words is a way of proving properties of sets of \emph{bounded} factors. Section~\ref{ch:29} gives the precise passage to those sets.

\subsection{\texorpdfstring{Exact transfer at a \(\mathsf D\) agreement}{Exact transfer at a D agreement}}\label{sec:28-1}

Suppose a left \(\mathsf U\) and a right \(\mathsf V\) meet on one support, with the same long low tag. Every intervening pad on this support has the common phase. There may be no pad. The two relevant readings are the actual support in the splice and the support of the renewed right donor. In each reading the very same right arm is paired with a left of its tag. In general the two left arms \textbf{differ}.

Use as auxiliary data of a long low tag the following entrance information.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Give the left trim in copies and the bit testing the previous endpoint for rule 1 of \S\,\ref{sec:12-3}.
\item
  Give the entering control and observer. Both are taken after the preceding operations and before the new input symbol. If the preceding operation was a hard at this same gap, take its outgoing state. No operation of the present interval has been included yet.
\end{enumerate}

The left part of its donor certifies this information. On the splice all earlier intervals, the preceding endpoint, the new left trim and the prefix up to the header are the same. Indeed the left sees the true beginning and enough of this power to settle any overlapping earlier preview by \S\,\ref{sec:12-2}. An earlier interval which could meet this input has its right end witnessed in the exposed part. The lexical prefix is unchanged and the controls on that prefix are deterministic by Section~\ref{ch:27}. This proves the left assertion even if the previous history has a pending question.

For the right donor the same entrance information is valid on renewal. The observing margin covers the true right end of the support and both previews at that end, or certifies the actual word end. Consequently the support, the entrance and the projected past through this frame are unchanged. In particular the original right donor's own left test still gives these data. The common tag now equates the entrances of the splice and the renewed donor.

We check the remaining arguments of \S\,\ref{sec:27-6}.

\begin{itemize}
\tightlist
\item
  The end of the phased power, the right age and the continuation at the receiving cut are identical up to translation. Each exposed right part is longer than \(2d\), so the phase and least period are determined there. The two offsets to \(w\) and \(b_A\) in \S\,\ref{sec:12-1} agree. This uses the long preview as well as the short one.
\item
  In each reading the count is the sum of the two exposed ages plus a nonnegative multiple of \(P\). Thus \(\Theta(n)\ge200\) in each. With the right arm fixed, the agreement calculation of Section~\ref{ch:9} gives the same \([n]_W\), the intrinsic status and primary readings, and all the small tests through \(C_1\), including \eqref{eq:9-14}. In particular \([n]_m\) is the same. These are assertions about the \textbf{intrinsic} output of the count algorithm, which need not activate the physical low data at all.
\item
  Use \S\S\,\ref{ch:9}--\ref{ch:10} on the bounded offsets of \S\,\ref{sec:27-1}. The same right arm gives the same informed outputs and terminal truth bits. In the trigger, the offset from \(n\) is \(\lfloor(t-K_1)/q\rfloor\) for the fixed displacement \(K_1\) of \S\,\ref{sec:27-1}, hence is fixed before choosing \(W\) and is less than \(W\) in absolute value. The opposite-age readings, prescribed trim if applicable, and external restart field follow from the intrinsic data. When there is no intrinsic right, the phase needed to interpret the external slot is common. Thus the two complete output records agree.
\end{itemize}

The verification just given uses finite data. The auxiliary entrance is fixed before the low tag is selected. The unilateral clock tests at a specific name are those of Sections~\ref{ch:9}--\ref{ch:10}. In particular there is no additional earlier field that enumerates the later concrete tags or records a number of pads.

It follows from \S\,\ref{sec:27-6} that the actual output gaps agree under translation, and that the \textbf{entire} state and observer at these ordered outputs coincide. In this application the two pieces of frame can have different lengths. Even the positive deletion test can have different answers for a long residual. The transfer compares the two real computations using the actual trims, with the saturation and exact small-residual alternatives proved in \S\,\ref{sec:27-6}. It includes a stamp even if the frame retains no letters, and includes the reset on a hard even if a terminal intervenes. It does not include an operation of the following support.

To finish, in both words take the unconsumed structural suffix after this frame. It is identical, including the labels used for exterior resets. Here the previous output is the real translated output just established. Each later support meeting it has its true phase and end by the common raw suffix and the overlap bound of \S\,\ref{sec:8-2}. Its nominal left end, even if it precedes this output, is in view in the long right exposure. Hence the input trim, preceding proximity bit and all subsequent frame choices agree in order. Applying the same deterministic suffix action gives equality of the two final observers.

In particular a large physical offer can encounter an intrinsic \emph{soft} interval after the top reduction. The agreement proof works without supposing a reset at such an interval or a payment there.

\subsection{Unilateral conditions and availability on the diagonal}\label{sec:28-2}

We give the choice on an original low region with \(\Theta(n)\ge200\) and the protection below whenever its arms might be small. First use the intrinsic projection and compute the true state immediately before the frame, the true transfer through the frame, and its resulting state, observer and output displacement. This operation is independent of the choice of physical low arms. Use the entrance data of \S\,\ref{sec:28-1}. Prescribe the resulting observer \(y_A\), control \(\alpha_A\) and displacement on the physical right. This control is admissible at that displacement by \S\,\ref{sec:27-5}. The displacement is between \(w\) and \(r_0\) in the sense that the gap it prescribes lies there.

Two further prescriptions are needed for possible \textbf{unequal} encounters.

\textbf{Left.} From the actual entering state read the hypothetical unmodified opening through \eqref{eq:23-1}. Prescribe its claim, avoidance of the earlier rows and the pilot and comparison fields of \S\S\,\ref{sec:19-6} and \ref{sec:23-1}. To see the uniformity of the choice, use any admissible earlier history for the entering control. After the hypothetical early prefix consider all legal nonempty continuations giving an earlier-row reading there with no new episode at that point. If there are none, that test has no demand. Otherwise choose the earlier list on one such reading. Through the common early prefix the settled rows used by this test agree by \S\S\,\ref{sec:22-3} and \ref{sec:23-1}. For a comparison requiring information about the latest high, its unresolved part is near and is omitted from the ordinary far test. The physical list of possible earlier weak partners can be taken from the prefix. The column and signs can therefore be chosen for all the readings at once. This is the pending inquiry of \S\,\ref{sec:27-4}. The conditional prefix can differ from the true spelling on a passive donor. It has no effect on the transfer of \S\,\ref{sec:28-1}.

\textbf{Right.} From the immediately prescribed control take an admissible earlier history at the actual displacement. With the given observer \(y_A\) read the subsequent segment of the right donor. Choose the prescriptions of \S\,\ref{ch:26} for all protected uses, with the earlier-history interpretation of \S\,\ref{sec:27-5} and the later positions and signs of \S\,\ref{sec:19-6}. In particular the packet's later value \(Y_A\) can differ from \(y_A\). The packet selection and later comparisons do not depend on the field for the immediate observer, so that field can be filled with \(y_A\). The packet is to work for each renewed suffix satisfying the protection, including each possible incoming history of the forced use. This is the uniformity of \S\,\ref{sec:26-6}. A packet which would require a terminal at a bare end too early for the cap search has no such protected use. In particular it is harmless to fill an unused packet on a large arm. An earlier terminal through an opposed hard is excluded at the \textbf{sender}, as in \S\,\ref{sec:23-4}.

These are prescriptions for the two unilateral tests even though we certify their availability in one donor. The fixed entrance, actual output, endpoint-based comparison fields and packet are independent of the numerical split of the count. The prescribed right bottom residue is \([n]_{T_0}\) by \S\,\ref{sec:9-2}. Apply the choice of \S\S\,\ref{sec:9-7}--\ref{sec:9-9} and Section~\ref{ch:10} to these finite data. From top 200 through 999 the original low region has the extra guards for the whole range of possible cuts. From top 1000 onwards choose both individual tops above 490, including in the far mode. The remaining middle copies form a nonnegative number of whole pads. We have therefore obtained a pair with the same tag and both proposed tests. The intended left and right ages can also be used against each other.

If the physical tags on the \textbf{same} support differ, the opposed-use assertion of Section~\ref{ch:9} gives the two actual primaries, with no appeal to the common auxiliary data. Thus the true spellings supply \eqref{eq:23-1} and the physical right prescription supplies the actual output gap by \eqref{eq:12-2}. On different supports the pad argument gives the two single incidences and their mate relation. These contacts have the initial and final data used in \S\,\ref{sec:23-5}. With a single low arm use the corresponding single-incidence proof of Section~\ref{ch:18}.

In each case requiring the alternative on a soft \(\mathsf V\), the individual top is at most 202 by \S\,\ref{sec:9-7}. In fact an individual top at most 490 already implies that the right donor used a nonbulky barrier, by our diagonal choice. Its observation margin below is therefore available. In a forced hard case the true debit cancels by \S\,\ref{sec:23-4}, and the right control, if required, is available without the alternative. A right incidence reached after a hard left-only one uses the reissue of \S\,\ref{sec:23-5}.

In all cases with a low right the comparison is made with continuation from the prescribed control and observer at its actual output. To identify that reference with the renewed \textbf{whole} right word, apply \S\,\ref{sec:28-1} to the receiving donor's own left and right, with its own intervening pads and the renewed suffix. This identifies its ordered output and its remaining computation. The earlier donor used for the splice need have no relation to this one. This proves the asserted independence of the two roots.

\subsection{A uniform inward margin}\label{sec:28-3}

We now specify \(G\). A requirement for a \textbf{single} observation will have a bound in cost and a bound for a few fixed windows of letters. The calculation from the true beginning up to a chosen observation may use an arbitrary number of operations. Its result at that point is the actual state of \S\,\ref{ch:27}. No cost allowance for replaying that prefix inside the observation is needed.

Here are explicit cost allowances. Use \(b'\) of \S\,\ref{sec:19-1}, \(d_{\rm ord}=30\ell_H+1401\), \(d_{\rm term}=\ell_{\max}+23\), and put \[
\begin{aligned}
 b_{\rm chk}&=d_{\rm ord}+d_{\rm term}+23+2m_h+(33+K),\\
 e_{\rm weak}&=100\lfloor m_0/10\rfloor+10000(K+10)+3000 .
\end{aligned}
\]

\begin{itemize}
\tightlist
\item
  At a low right allow \(100\ell_{\max}+2+100(b_{\rm chk}+1)+b'+100\). This covers the approach through the cap, the check in \S\,\ref{sec:26-6} including preservation of a checkpoint, and the radius for signs. In particular verification through a checkpoint includes the test for an earlier paying application, and the two delays for the low tests. It does not follow a succession of payments into the unknown suffix. At the checkpoint one compares the surviving instructions and applies \S\,\ref{sec:24-1} or \S\,\ref{ch:26}.
\item
  For selecting the high and the checkpoint allow \[
   500+110\ell_H+100(s_*+2d_{\rm ord}+d_{\rm term}+5).
  \] This is the reverse band and the scan in \S\,\ref{sec:24-3}, including the four trials and the space left to rule out an intervening terminal. For the observations of the high, the earlier history and the comparison lists allow, in addition to \(b'\), \[
   3000\ell_H+2300+1002202+e_{\rm weak}
     +10000(m_0+10)+100(d_{\rm term}+2m_h+12001).
  \] The weak radius in this expression includes the cost of moving through the whole short list of candidate sites. The much wider term in \(m_0\) covers the two visible lists of Section~\ref{ch:20}. The last term includes terminal verification, delay and the end margins. These allowances use the step bound 100, including a shortened step. The marks and post comparisons at a newly joined seam can additionally use \(3000\ell_H+2100+345\).
\end{itemize}

By \eqref{eq:19-1} the sum of these allowances is less than \(A=10^{10}\ell_H\). The cost convention matters here. For instance an observation through a long pure stretch need not have any fixed bound in letters. Its cost is bounded by the approach to that stretch, the site-free portion and the terminal allowance, as in \S\,\ref{sec:13-2}. A hypothetical observation on the representative of \S\,\ref{sec:18-2} is part of a finite test, with no requirement that this entire representative occur on one side of a cut.

Set \(M_{\rm ext}=4000P_0\). Call a raw interval \textbf{bare} if it contains no \(M_{\rm ext}\) consecutive complete aligned copies of any primitive word of period at most \(d\). Write \(L(g)\) for the descent bound of \S\,\ref{sec:3-1} on the decorated alphabet used for the sites of \S\,\ref{sec:13-1}. Take \[
\begin{aligned}
 L_0&=2L(g)+(M_{\rm ext}d+3d)d+1000\Delta,\\
 L_{\rm strip}(a)&=(\lfloor a\Delta/g\rfloor+2)L_0 .
\end{aligned}
\] Here \(L_{\rm strip}(a)\) is a length in letters for a cost \(a\). Take a fixed \(D_{\rm lit}\) in letters covering the local apertures of Sections~\ref{ch:12}--\ref{ch:17}. Include the exposure of a nonbulky support, the viewed periodic stretch at an extra test on a bare interval, the two previews, the tile and pilot windows, and another \(\Delta+500R+20d\). These are all fixed before \(G\). In particular the viewed stretch, starting within \(d\) letters of the reading point, is bounded by \(5700P_0d\) in a bare interval. Otherwise it would already contain the prohibited copies. The additional angular tests can use their stated finite windows beyond its end. Choose \(G\) so that \[
 G\ge10000P_0d,\qquad
 \lfloor G/2\rfloor\ge D_{\rm lit}+L_{\rm strip}(101)+L_{\rm strip}(A)+2L_0 .                 \tag{28.1}\label{eq:28-1}
\] There is no occurrence of \(G\) in the right side of the second inequality.

\textbf{Cost of a bare strip.} Suppose the retained letters on a strip are the literal letters of a bare interval. No segment of length \(M_{\rm ext}d+3d\) there can have period at most \(d\). Indeed take its least period and remove incomplete copies at the ends. This gives the forbidden complete aligned copies. A short period of the decorated letters would also give one of the literal letters.

Within every such strip of length \(L_0\) there is a site at distance at least \(8\Delta\) from both ends, provided for now that the chart extends through this strip. To see this, start \(20\Delta+L(g)\) from the left end and take all length-\(20g\) keys with starts in the next \((M_{\rm ext}d+3d)d\) letters, including both extreme starts. If every key has period at most \(d=g-1\), the overlaps of \(20g-1\) extend the same periodicity through their union, by \S\,\ref{sec:8-2}. This contradicts the preceding bound. From an eligible key the descent of \S\,\ref{sec:3-1}, including the fixed delay to read a marker, gives a signal \(z\) more than \(10\Delta\) from the ends. By \S\,\ref{sec:13-1} there is a site in \([z+\Delta-2R,z+\Delta+6R]\). This includes the case when the original site is suppressed and its replacement is used.

Consequently a strip of length \(L_{\rm strip}(a)\) has cost strictly greater than \(a\). Use one such site in each of the consecutive disjoint strips of length \(L_0\). Between successive sites the cost is at least \(g/\Delta\) by the spacing and the charge just before the latter site. There are \(\lfloor a\Delta/g\rfloor+1\) such intervals.

\textbf{Uniformity under renewal.} Suppose two structural readings agree through a bare literal strip of length \(\lfloor G/2\rfloor\), starting at or after the point from which the observation is measured. Here agreement includes all earlier structural data of the two readings, with the boundary cut in the ordered tape as in \S\,\ref{ch:12}. One can first put a common admissible history in front of both. Take the current segments through the first hard, if any.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If their common prefix completes a hard, the segments through that hard, including the output, are equal. Any terminal test on this segment sees its actual end.
\item
  Otherwise use the chart temporarily extended through the common prefix, without stopping early at a closing hard. After the first \(L_{\rm strip}(A)\) letters of the strip there is still room for an \(L_0\) strip. Take the site there. Its defining past is common. The site is strictly before the actual stopping point in both readings. In fact the only premature stop is at the approach to the final hard, and the remaining part of that frame through its output has no site, by the void assertion of Section~\ref{ch:13}. Nor can this site be the bare word end. The cost to the site exceeds \(A\) by the preceding estimate, now applied before the actual stop.
\end{enumerate}

This gives exactly the alternative needed for the prefix comparisons of Sections~\ref{ch:22}--\ref{ch:26}. A terminal verification uses the whole segment in the first case. In the second case we have a common live site beyond the prescribed cost, even for a continuation which ends at the limit of what was observed. The assertion compares two readings of the \textbf{same donor}. The additional comparisons at a splice between unrelated histories use the seam arguments below.

\subsection{What is actually in the factor}\label{sec:28-4}

Use the following intervals of the donor, called \textbf{barriers} in \S\,\ref{sec:29-4}. A bulky barrier is a whole support with top at least \(1000\). The other barriers are the hard supports with top from \(200\) through \(999\). Every hard operation has a barrier and every deletion of at least one turn requires a bulky barrier. Moreover an interval disjoint from the interiors of the bulky barriers is bare. Indeed extend any proposed \(4000P_0\) aligned copies to their maximal support. Its count is at least \(4000P_0\), so \eqref{eq:9-1} gives top at least \(1000\), even allowing both incomplete ends.

\subsubsection*{High witnesses}

Take an interval \([s,s+20G)\) whose interior meets no barrier. The structural spelling preserves its letters, and no hard operation interrupts it. Passive and soft frames in this strip still have their internal operations. The cost estimate of \S\,\ref{sec:28-3} applies to each \(G\)-length subinterval. The initial and final gaps of a visit sequence cost at most 200 each, and each intervening step costs at most 100. Thus on the middle portion \([s+9G,s+11G]\) there is room for the scan and reverse band of \S\,\ref{sec:24-3}. Concretely one can wait just past cost \(110\ell_H\) from the beginning of the middle portion, leave the scan length in visits, and keep both the chosen checkpoint and its earlier reverse band in that portion. The cost allowance \(500\) absorbs the endpoints of this choice. Use the checkpoint with the clearance required by \S\,\ref{sec:24-1}, then the selection surviving the exclusions of Sections~\ref{ch:20} and \ref{ch:22}. The remaining strips supply the protected history and the subsequent verification.

All the displacements of the physical cut from the selected origin, including the reserve choices, are at most \(4P_0d\) in letters. Thus we can use \[
                s+8G\le a=b\le s+12G,\qquad h=s+20G.
\] In particular each arm has \(G\) bare letters on its own side of the cut in the donor. This is a property required on the two sides separately. On renewal the receiver still has this entire interval, with the prefix leading up to it. A power whose remote endpoint is lost in the renewal and which reaches into the inner half of the interval would contain \(4000P_0\) aligned copies in the guard. This is impossible by \eqref{eq:28-1}. For powers in view, the natural endpoint witnesses and the two previews suffice by \S\,\ref{ch:12}. The protected prefix through the inner half therefore has the same structural reading under renewal. The \(D_{\rm lit}\) allowance also leaves the windows to settle any adjacent tile and local angular tests. The determination of a tile uses a signal in the remaining margin as in \S\,\ref{sec:13-3}. At the right-hand side the shorter allowance \(L_{\rm strip}(101)+L_0\) already forces the next default site before the stop, by the cost bound 100 for a step and the proof of \S\,\ref{sec:28-3}.

Now use two unrelated witnesses. Their \(G\) strips on the retained sides of the junction are intact as raw words. At an unseen end \textbf{at} the junction the bare test alone gives no such assertion. Sections~\ref{sec:12-3}--\ref{sec:12-6} are needed here. They prove the literal readings through the inner halves, including the possible marks on the last \(k\) letters on the left and at the initial gap on the right, and identify the possible incident supports. On a mixed use there is just the one low incidence. Its full operation can be hard. On a high-high use the straddling active case is covered by the agreement checks. These assertions control the passage to the projected prefix at a sender as in \S\,\ref{sec:25-3}. No test for the absence of an arbitrary partially visible hard is added.

\subsubsection*{A common cut for a high receipt}

We give details of the additional margin for using \S\,\ref{sec:24-2} on unrelated prefixes. The retained right junctions in the two words can have different coordinates. Measure equal offsets from these junctions. By \S\,\ref{sec:13-4} the literal agreement at positive offsets gives a common remaining \textbf{structural tape} after a short initial part. More precisely, reach a boundary of complete frames at the same offset on the two tapes and at cost at most 100 in each.

To see this, take the greater of the distances still to run in the last support starting at or before the junction in each word, using zero for an end already past. By the high right tests this distance is at most \(1502P_0d\). It costs at most 43 on both sides. The positive-offset letters in this stretch exhibit one phased power, so the pure-interior bound of \S\,\ref{sec:13-2} applies after discarding the initial gap. All supports starting strictly after the junction have matching natural intervals. If the next one starts more than \(4d\) beyond our chosen offset, the earlier trim and proximity bit have ceased to affect it, and we can cut at that offset in the free letters. Otherwise pass through a matching support starting by that bound. It lies in the guarded region and has fewer than \(4000P_0\) copies, since \(1502+4000<5700\) and \(5700+4000<10000\), in units of \(P_0d\). Its output and all subsequent choices agree by \S\,\ref{sec:13-4}, even if its input trims differed. Getting there costs at most a further 43 from the same pure-interior estimate, including the short approach. One may also have reached that output already. This proves the bound 100.

For uniformity choose a later boundary \textbf{on the original donor alone}. Cross cost 300 from the junction, taking the first complete letter or frame boundary strictly beyond that cost. Its cost from the junction lies in \((300,343]\). Indeed a frame, however long, has cost at most 43 by the purity of its open interior, and a single letter costs at most \(1/\Delta\). This boundary precedes the live site supplied by the margin, so it persists under renewal, at the same cost. It is after the common cut just proved. The same ordered division can therefore be made on the actual word. After a common cut, replacing the earlier history can change the cost of a given interval by at most 2. Sites more than \(2\Delta\) letters into the shared suffix depend only on that suffix, and the density is directed towards later sites. Thus on the actual full tape the cost of this later cut from its junction is in \((198,445]\).

To pass from full tapes to the current segments we may again prepend an admissible history, and truncate at a first hard. On the remaining span this raises the cost bound by at most 2. A site in the new segment at distance at least \(2\Delta\) into the suffix was also present before truncation. The ordered prefix through it is unchanged there, and no site beyond the early stop in a final hard frame can occur. Hence the upper allowance is now 447. At a single \(\mathsf U\) restart the episode can begin on either side of the junction. Its output is reached at cost at most 98 from there by Section~\ref{ch:18}, so the chosen division lies beyond it. The same estimate applies to the part still to traverse. These comparisons are made before the stop. The approach to the high target gives the required room by \S\,\ref{sec:24-2}, since \[
   447+1002+100M_{\rm hist}+100\ell_{\max}
                \le 5\lfloor(\ell_H+1)/2\rfloor .
\] The right side is supplied already by the long default count in \eqref{eq:21-2} and the minimum cost of a default step. The untranslated part of a hard left-only episode may use its artificial prefix from \S\,\ref{sec:23-4}. The division and everything after it use the actual common suffix. This gives the full remaining margin required for rank decoding in \S\,\ref{sec:24-2}, including the earlier endpoint in the case of an installed packet.

\subsubsection*{Low witnesses}

For a barrier \([l,r)\) use the two ages of \S\,\ref{sec:28-2}. Measured from the first aligned gap, the age on the left gives \(a\) and the remaining whole pads give \(b\). The bounds in copies on each age are \(10P_0\) inclusive to \((Z_0+2000)P_0\) exclusive. Multiplying by the period and including the incomplete ends gives \[
\begin{gathered}
 l+10P_0\le a\le b,\qquad b+10P_0\le r,\\
 a\le l+H_{\rm exp},\qquad r\le b+H_{\rm exp},\qquad
 H_{\rm exp}=(Z_0+2000)P_0d .
\end{gathered}
\]

A nonbulky barrier is used only at distance at least \(10G\) from both word ends and from every bulky barrier. Take \(h=r+3G\). Throughout \([l-3G,r+3G)\) there is no bulky barrier. A different hard can occur. No power can be shortened there. The chosen support and its ends are in view, including the lookahead \(45C\) in copies. On renewal any power continuing in from beyond the observed prefix to within \(G\) of the output would have forbidden copies between. Therefore the frame and prefix through its output are unchanged. Starting at this output the two suffixes agree on an initial projected portion of \(\lfloor G/2\rfloor\) letters with the same structural prefix and bare literal spelling. This follows from the same endpoint argument, leaving the rest of the guard for the final endpoint and the previews. In particular the order of zero-width symbols at the initial output is settled.

Apply \S\,\ref{sec:28-3} to this common portion, after prefixing the very same history chosen at the output by the control of \S\,\ref{sec:27-5}. If a hard closes in the common portion, the equal segments through it suffice. Otherwise both readings have the common site beyond the prescribed cost. Thus the right condition of \S\,\ref{sec:28-2} holds uniformly. The cap search and the subsequent comparison are preserved as in \S\,\ref{sec:26-6}. A possible bare end before a needed cap, without an intervening hard, cannot occur in this protected use. At an actual splice use the equality of remaining tapes after the ordered output, as in \S\,\ref{sec:28-1} or in the single and opposed uses of Sections~\ref{ch:18} and \ref{ch:23}. In a soft use the small individual top guarantees this nonbulky margin. The sender has the entire earlier donor history through the prefix of \S\,\ref{sec:23-1}.

\subsection{Adjacent large low tests}\label{sec:28-5}

On a bulky barrier take \[
                         h=\min(N,r+P_0).
\] The right end, its witnesses and its previews are then seen. If the observation would reach the true end, the receiver requires exactly that end. At a left use the exposed power fixes the beginning and all preceding determinations needed through the input. Neither test needs \(G\) further letters. In an unequal use the large right has a hard activation, giving the immediate observer and control at its real output. In an agreement the actual transition transfers the whole state by \S\,\ref{sec:28-1}, even through a soft. These are the only cases at such a right. In particular there is no demand to verify a prospective soft alternative beyond this observation.

Consider two consecutive placements on a common donor as in Section~\ref{ch:29}. If the earlier one is a bulky low and the next is also a bulky low, their natural intervals can overlap by up to \(2d\). Nevertheless the earlier observation ends before the next sending cut, since \[
         r+P_0\le l_{\rm next}+2d+P_0< l_{\rm next}+10P_0 .
\] For an internal ordinary factor the original donor and root at its two ends are the same. The receiving test uses its prescribed part before the next cut. The sending test uses the calculation from the beginning of this donor up to that next cut. The next splice consequently retains the receiving test's required prefix, including an actual prior port displacement if needed. No attempt to reconstruct a raw count from an arbitrary entering control is involved. The other placements have the clearances of \S\,\ref{sec:28-4} and the ordering proved in \S\,\ref{sec:29-4}.

All intervening operations, even those of supports erased entirely between the two cuts, are performed in order. The fact that each test has its necessary raw witnesses does not require a positive lower bound on the number of retained letters between two ordered low outputs.

\sourceNote{\emph{Lean references.} Low entrance and selection\firstsource{247}, low agreement with independent roots\firstsource{248}, the immediate transfer\firstsource{249}, the conditional packet\leansource{230}, protected uses\firstsource{250}, cost allowances\firstsource{251}, the reserve in letters\firstsource{252}, the strip estimate\firstsource{253}, inward stability\firstsource{254}, the first common cut\firstsource{255}, a uniform later cut\firstsource{256}, renewal at a nonbulky donor\firstsource{257}, the two low cuts\firstsource{258}, the joint comparison\firstsource{259}.}

\section{Removing the annotations}\label{ch:29}

We pass from calculations on words to expressions over the original alphabet. A short factor can have a long witness. At a junction the compatibility proof must work for \emph{independently chosen} witnesses, including witnesses that could never occur on a single intended parse.

\begin{theorem}[affine graphs]\label{thm:29-1}
Let \(T:\Sigma^*\to M\) be a morphism to a finite monoid. Let \(M\) act on the right by endomorphisms of a finite abelian group \(V\). There is a function \(\gamma:\Sigma^*\to V\) and there are finite languages \(U,E_{xy},P_x,Q_y\subseteq\Sigma^*\), for \(x,y\in V\), such that \[
   w\in E_{xy}\cup P_x U^* Q_y
           \quad\Longleftrightarrow\quad y=xT(w)+\gamma(w).
                                                              \tag{29.1}\label{eq:29-1}
\] All these expressions use the same \(U\).
\end{theorem}

If \(\Sigma\) is empty, put \(\gamma(\epsilon)=0\), take \(E_{xx}=\{\epsilon\}\) and set all other languages to the empty set. Henceforth let \(\Sigma\) be nonempty. Positions in a word \(W\) are gaps, from \(0\) to \(|W|\). Write \(W[i,j)\) for the intervening letters, \(W[:j]\) for \(W[0,j)\) and \(W[i:]\) for \(W[i,|W|)\).

\subsection{Start every calculation at a genuine beginning}\label{sec:29-1}

Use the construction of Sections~\ref{ch:7}--\ref{ch:28}. Write \(\Phi_x(W)\) for its final answer with initial observer \(x\) on the entire word \(W\). All choices of a public factorization are external to this calculation. In particular the letters of any pad appear as ordinary input letters. The computation starts with the initial history. By \eqref{eq:27-1} its linear part is \(T(W)\), so that \[
         \Phi_x(W)=xT(W)+\Phi_0(W).
\]

Keep a record \(c\) of a successful low or high choice on a \textbf{whole witness word}. The record includes \[
    (W_c,x_c,a_c,b_c,h_c),\qquad
    0\le a_c\le b_c<|W_c|,\qquad b_c\le h_c\le |W_c|.
\] Here \(x_c\) is the initial observer on \(W_c\), \(a_c\) is the end of the sending part, \(b_c\) is the start of the receiving part and \(h_c\) is the end of the required observation on the right. The two public cuts coincide at a high. For genuine placements \(W_c[a_c,b_c)\) is a concatenation of pads, possibly empty. A particular word and initial observer may admit many records.

Write \(P=Z_0P_0\) for the number of copies in a pad. The finite pad language \(U_{\rm pad}\) consists of the words \(t^P\) for the selected aligned rotations \(t\) of primitive necklaces of period at most \(d\). For a nonempty suffix \(v\), say that \(c\) \textbf{receives} \(v\) if either

\begin{itemize}
\tightlist
\item
  \(v=W_c[b_c:]\), or
\item
  \(v\) begins with \(W_c[b_c:j)\) for some \(b_c<j<|W_c|\) with \(h_c\le j\).
\end{itemize}

In the second case there is no condition on the part of \(v\) following this prefix. In the first case the end of the witness is observed. The value of this receipt on \(v\) is \[
              F_c(v)=\Phi_{x_c}\big(W_c[:b_c]\,v\big).
\] This convention re-evaluates a whole word after replacing a suffix. A previously computed answer or control state from \(W_c\) can be kept fixed across a change of suffix only if its stability has been proved.

These are the two properties of the records used below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Availability.} On any whole word \(W\), in every offered region of \S\,\ref{sec:29-4} and for every \(x\in V\), there is a record on \((W,x)\) meeting the placement and observation bounds of that region.
\item
  \textbf{Joining.} For any two records \(c,e\), any \(z\in U_{\rm pad}^*\) and any \(v\) received by \(e\), \[
      \Phi_{x_c}\big(W_c[:a_c]\,zv\big)
            =\Phi_{x_e}\big(W_e[:b_e]\,v\big).
                                                              \tag{29.2}\label{eq:29-2}
  \] There is no condition relating \(x_c\) to \(x_e\) or \(W_c\) to \(W_e\).
\end{enumerate}

The left side of \eqref{eq:29-2} makes a new word from the prefix of one witness, any intervening pads, and the suffix on which the other record is used. The right side depends only on the receiving record and this suffix. The two histories need not give identical answers on every possible continuation.

\subsection{A test on one ordinary factor}\label{sec:29-2}

Put \[
       H_{\rm exp}=(Z_0+2000)P_0d,\qquad
       B_{\rm raw}=1000G+10H_{\rm exp}.                            \tag{29.3}\label{eq:29-3}
\] Use the following four languages. In every row require \(|u|\le B_{\rm raw}\). In the last three rows require \(u\ne\epsilon\). Every record mentioned in a row is existentially quantified in that row.

\begin{itemize}
\tightlist
\item
  \(u\in E_{xy}\) if \(\Phi_x(u)=y\).
\item
  \(u\in P_x\) if \(u=W_c[:a_c]\) for a record \(c\) with \(x_c=x\).
\item
  \(u\in U_0\) if there are records \(e,c\) with the same whole word \(W\) and the same initial observer, with \[
     b_e<a_c,\qquad h_e\le a_c,\qquad u=W[b_e,a_c).
  \]
\item
  \(u\in Q_y\) if \(u=W_e[b_e:]\) and \(\Phi_{x_e}(W_e)=y\) for a record \(e\).
\end{itemize}

The equality of whole words and initial observers in the third test is a condition \emph{inside one factor}. This restriction lets us use the receiving calculation at the beginning of a factor to justify the sending calculation at its end, even when both have to be re-evaluated. For availability we take consecutive choices on a single genuine word, so we have this common witness.

For example, take \(u\in U_0\) as above. After \(u\) put an arbitrary \(z\in U_{\rm pad}^*\) and a suffix \(v\) received by another record \(r\). Since \(a_c\le b_c<|W|\), the nonterminal alternative of the receiving test for \(e\) applies to \(uzv\). Now \[
 \begin{aligned}
   F_e(uzv)
      &=\Phi_{x_e}\big(W[:b_e]\,W[b_e,a_c)\,zv\big)\\
      &=\Phi_{x_c}\big(W[:a_c]\,zv\big)\\
      &=F_r(v).
 \end{aligned}
\] The second equality uses the common witness inside \(u\). The third is \eqref{eq:29-2} and therefore allows unrelated witnesses across the junction. At the first factor we have \(\Phi_x(uzv)=F_r(v)\) by the same joining rule. At the last factor \(F_e(u)=y\) by the test for \(Q_y\).

The record set can be infinite. Each of the four sets just defined is a subset of the finite set \(\Sigma^{\le B_{\rm raw}}\). In particular an unbounded witness is never concatenated to the word of a language. Its existence defines a membership condition on that bounded word. Section~\ref{ch:30} gives an effective procedure for finding expressions without having to search these witnesses.

\subsection{Replacing one contact}\label{sec:29-3}

We verify the joining property. Put \(X=W_c[:a_c]zv\) and \(Y=W_e[:b_e]v\). The actual raw prefix of \(X\) agrees with \(W_c\) through \(a_c\). On the right either \(Y=W_e\), or \(Y\) agrees with \(W_e\) through the required \(j\ge h_e\). Thus we have exactly the two separate comparisons with genuine words used in the preceding sections. Beyond the contact the two new words have the same literal suffix \(v\). In applying those comparisons we use the initial conditions of \(c\) on \(X\) and of \(e\) on \(Y\).

\subsubsection*{What is settled at a high sender}

Write \(p\) for the high origin and \(c_L\) for the junction on the left in the retained spelling of Section~\ref{ch:12}. The division into projected symbols can change even before the observed cut, for instance when the period of a suffix continues much farther into the new word. Consequently a prefix assertion for fully projected input needs a justification on literal input. We spell out what is needed for the application of \S\,\ref{sec:25-3}.

\begin{itemize}
\tightlist
\item
  Earlier complete intervals give their projected records. Any prior shortening needing a long preview has this preview in view by the exclusion in \S\S\,\ref{sec:12-2}--\ref{sec:12-3}. Ordinary local previews use the short windows there. The remaining uncertainty concerns an end in the final collar, an entrance to a shortening there or an incomplete preview.
\item
  At an unshifted left the key about \(p-\Delta\) excludes a long support ending on the left within \(100d\) of the cut. A missing end witness that affects a header through \(p\) can thus change a suffix beginning only after the key. Sections~\ref{sec:12-4}--\ref{sec:12-5} preserve the spelling through \(p\). The additional stamps in \([c_L-k,c_L]\) lie after \(p\) by \S\,\ref{ch:11}. An intervening passive group reaching the junction has its aligned end at the end of the pad chain or later, up to one incomplete copy. Even allowing the output trim of \(3d\), such a closing is no earlier than \(c_L-10d\) in joined coordinates. A previous active end sufficiently close to change its trim or its break test here would either be an active group at this contact or contain the key. The only possible new active incidence for a high left is on a low right. Its early point and subsequent operations are after \(p\).
\item
  At a shifted left the observed phase and its beginning survive the removal of intervening whole turns. Its spelling through \(p\) is preserved, and its output lies later. The key on the beginning puts even its possible early point after \(p\). The long known initial stretch suffices for short previews of earlier intervals.
\item
  Thus the letters, ordered partial products, centers and active outputs required through \(p\) are fixed. For settled high answers at earlier visits, the break search of \S\,\ref{sec:13-3} sees through \(r+100d\) at its chosen break \(r\). The clearance to the next ordinary visit suffices for this reading. A compulsory post uses the earlier break or the designated terminal collar and its suppression rule. The interrupted final step contributes no unsettled row to the earlier history. A still undecided mate uses the earlier \(\mathsf U\) column.
\end{itemize}

Apply the chronological induction of \S\S\,\ref{sec:22-3} and \ref{sec:25-3}. This gives the correct arrival, observer, operative rows, cache readings, veto and settled parts of the earlier observations at \(p\). Equality of all residual control states at \(p\) would be stronger than what this argument proves. In particular the new directive at \(p\) has its own tests.

\subsubsection*{The four kinds of junction}

In each case the calculations below run on \(X\) and \(Y\) through their true ends. The protected data on the right come from \(W_e\) by the extension statements of Sections~\ref{ch:24}--\ref{ch:28}. This is the point of allowing only the two kinds of receiving suffix in \S\,\ref{sec:29-1}.

\begin{itemize}
\tightlist
\item
  \textbf{High left, high right.} The removal of pad groups in \S\,\ref{sec:12-4} gives one junction in the retained spelling, with the stamp positions of \S\,\ref{sec:12-5}. Sections~\ref{sec:12-6}--\ref{sec:12-7} treat the continuation of a phase through the contact. The ordinary or special angular calculation of Section~\ref{ch:17} applies. In a forced case the veto, comparisons and detectors give the hypotheses of \S\,\ref{sec:22-5} by Sections~\ref{ch:19}--\ref{ch:20} and \S\,\ref{sec:22-4}. The resulting correction gives the high receipt by \S\,\ref{sec:24-2}. This includes the priority rule on an informed angular equality with differing low tags. For an agreement requiring verification, the genuine possibility is among those verified in Section~\ref{ch:25}. Its direct branch gives the same conclusion. Its comparison branch gives equality through the end of the segment, allowing the successive on-orbit installations proved there.
\item
  \textbf{Low left, high right.} Sections~\ref{ch:9} and \ref{ch:12} give the single \(\mathsf U\) with this left datum. The gap of the right reading is \(c_R\) in \eqref{eq:12-5}. Section~\ref{ch:18} supplies the reading and excludes a false mate. The input and earlier comparisons are those of \S\,\ref{sec:23-1}. The ordinary activation in the soft case gives the high receipt. At a hard, the terminal exclusion gives the subtraction on the left support and the new instruction with no input subtraction left, by \S\,\ref{sec:23-4}. Sections~\ref{sec:22-5} and \ref{sec:24-2} then give the same receipt on the actual suffix.
\item
  \textbf{High left, low right.} The right incidence is the single \(\mathsf V\) with \(h=c_L\). Sections~\ref{ch:18} and \ref{ch:23} give its unopposed nominal input and product, including any intervening stamps. In the hard case the opening column on the high left excludes the earlier terminal. Section~\ref{sec:23-4} gives the post-port state and observer. In the soft case the right is small. Sections~\ref{sec:22-5} and \ref{sec:23-3} deliver the prescribed packet action. The alternative of Section~\ref{ch:26} compares the final answer with that of the reference calculation using precisely the advertised state and observer, including the case of a terminal through a later hard.
\item
  \textbf{Low left, low right.} If the arms meet on one support, every intervening pad has its phase. Equal long tags give exact transfer by \S\,\ref{sec:28-1}. Distinct tags give both genuine data by \S\,\ref{sec:28-2}, and we apply \S\S\,\ref{sec:23-1}, \ref{sec:23-3}--\ref{sec:23-4} and \ref{sec:26-6}. If the arms meet on different supports, both single incidences have their mates by \eqref{eq:12-5} and Section~\ref{ch:18}. Section~\ref{sec:23-5} gives the actions for this pair. A hard on the receiving side gives the new state and observer, allowing either the genuine input term carried to that hard or its earlier discharge. For a soft use the comparison of Section~\ref{ch:26} with the same alternatives. Interior pad groups create no further opening between these two incidences. This argument allows the two ordered processing intervals to have no intervening letter.
\end{itemize}

If a comparison reaches a common closing hard before the end of the word, use the ordered output and the same remaining instructions on the two tapes. The post-port control is determined by the last output with its supplied data. Once the observers there agree, carrying out the remaining common computation gives the same final result. If there is no such hard the comparison has already reached the end. This proves \eqref{eq:29-2}. In the cases giving only equality of final answers we use only that equality. The next sending test is carried out on its own witness.

\subsection{A route with bounded factors}\label{sec:29-4}

Fix a whole word \(W\) of length \(N\) and initial observer \(x\). We give the details of the availability argument, since choosing separately bounded factors would do little good if the next choice could invalidate a demand of the previous one.

Call the following original support intervals \([l,r)\) \textbf{barriers}.

\begin{itemize}
\tightlist
\item
  Every support with \(\Theta(n)\ge1000\) is a bulky barrier.
\item
  Every hard support with \(200\le\Theta(n)<1000\) is a nonbulky barrier.
\end{itemize}

Here \(n\) counts aligned copies. Every barrier has length at least \(10P_0\) and a nonbulky barrier has length at most \(G\), by \eqref{eq:9-1}, the allowance for incomplete copies, and \(G\ge10000P_0d\). Distinct barriers occur in strict order of their two endpoints. The earlier right endpoint is at most \(2d\) beyond the later left endpoint. These are the support bounds of Section~\ref{ch:12}. In particular every hard gives a barrier, while passive powers below the bulky threshold can remain in a high band.

The offered regions and their guarantees take the following form. They depend on the layout of \(W\). Every guarantee is for each initial observer separately.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A \textbf{low} at a bulky barrier is always offered. A low at a nonbulky barrier is offered if its interval is separated by at least \(10G\) from both word ends and from all bulky barriers. Choose a record with \[
  \begin{gathered}
        l+10P_0\le a\le b,\qquad b+10P_0\le r,\\
        a\le l+H_{\rm exp},\qquad r\le b+H_{\rm exp}.
  \end{gathered}
  \] The observation ends by \(\min(N,r+P_0)\) for a bulky barrier and by \(r+3G\) otherwise. These are the diagonal choices of \S\S\,\ref{sec:9-7} and \ref{sec:28-2} with the physical margins of Section~\ref{ch:28}. The count remaining between the two selected arms is a nonnegative multiple of \(P\). Alignment gives exactly the required pads. The short-arm protections for a nonbulky barrier are supplied by its offer condition.
\item
  A \textbf{high} at \(t\) is offered if \(t+20G\le N\) and every barrier ends by \(t\) or starts at or after \(t+20G\). Choose a record with \[
         t+8G\le a=b\le t+12G,\qquad h\le t+20G.
  \] Use the true calculation on the whole word in this band. The cost and observation margins of Section~\ref{ch:28} allow the reverse choice of checkpoint and origin of \S\,\ref{sec:24-3}. This includes the clearance condition at a free visit, the losses for recent changes of history and the comparison and detector exclusions. Sections~\ref{ch:17} and \ref{ch:25} verify the resulting high choice. The band avoids all hard operations and all shortenings, since a shortening would require a bulky support. The bound includes the displacement from the chosen origin to the physical cut.
\end{enumerate}

Thus the factors in the availability proof can all refer to the actual \(W,x\). In particular an arm selected at a later stage has no further dependence on the auxiliary choices made to witness a previous record.

\subsubsection*{Selecting regions}

Keep every bulky barrier. Add an inclusion-maximal set of offered nonbulky barriers with separations at least \(10G\) from each other. This is a finite choice. For a gap from the end \(u\) of a selected barrier to the beginning \(v\) of the next, the same conventions applying at \(0,N\), any \(t\) with \[
           u+13G\le t,\qquad t+33G\le v
\] gives an offered high. Indeed any barrier meeting the interior of \([t,t+20G)\) would have to be unselected and hence nonbulky. Since its length is at most \(G\), it would be more than \(10G\) from the ends and from every selected barrier, in contradiction to maximality. A gap with \(u>v\) requires no high.

\subsubsection*{Placing cuts}

Write \(p\) for the beginning of the current ordinary factor and \(q\) for the rightmost demand of the preceding receipt. Initially \(p=q=0\). After placing a record set \(p=b\) and take for \(q\) the stated upper bound for its \(h\). Thus any next sending position \(a\) with \(p<a\) and \(q\le a\) fulfills the requirements of \S\,\ref{sec:29-2}.

Immediately after a selected low, these inequalities hold for any placement of the next selected low. If both barriers are bulky, the possible overlap of at most \(2d\) is absorbed by the margins \(10P_0\) on the two arms and \(P_0\) for observation. Otherwise use the separation \(10G\) and the observation bound \(3G\). They also hold from the true beginning. At the final boundary we only need \(p<N\) or \(p=0\), and \(q\le N\). These inequalities hold after every low by the interior cut and the offer conditions.

In each gap initialize a moving point \(s\) at \(u\). Maintain \[
 s\le p+H_{\rm exp},\qquad p\le s+5G,\qquad q\le s+13G .
\] They hold at initialization by the bounds for the preceding low, or by \(p=q=u=0\). While \(v>s+50G\), take the offered high at \(t=s+13G\). Every possible placement has \[
       s+21G\le a=b\le s+25G.
\] Thus \(p<a\), \(q\le a\) and \(a-p\le H_{\rm exp}+25G\). Set \(s\) to its old value plus \(20G\). The new \(p=b\) lies between \(s+G\) and \(s+5G\) in these updated coordinates, and \(q=s+13G\). This proves the invariant. The next selected low or the true end still has adequate clearance, since \(v\) exceeds the updated \(s\) by more than \(30G\).

At termination \(v\le p+H_{\rm exp}+50G\). The next low has \(a\le v+H_{\rm exp}\), or the word ends at \(v\). The length of the next ordinary factor is therefore at most \(2H_{\rm exp}+50G\), within \eqref{eq:29-3}. This also handles a negative initial gap and a word with no barriers. Each intervening pad has length at most \(Z_0P_0d\), again within \eqref{eq:29-3}. All the required ordinary factors are nonempty, with the sole exception of a possible direct factor on the empty word. This proves availability with the common length bound.

\subsection{Erasure}\label{sec:29-5}

Put \[
        U=U_0\cup U_{\rm pad},\qquad D_{xy}=E_{xy}\cup P_x U^* Q_y.
                                                                    \tag{29.4}\label{eq:29-4}
\]

Suppose first that \(w\in P_x U^* Q_y\). Take a witnessing factorization. For every dictionary factor choose one of its uses, either a pad or a word of \(U_0\). Both uses are possible for some choices of languages, and the proof allows either. Group each consecutive string of pads between the surrounding ordinary factors. A group can be empty. Choose witnesses for all ordinary factors independently.

Starting from the final factor, the receipt on each ordinary factor after the first is defined on the entire suffix beginning there. Indeed this holds at the final factor by its end test and at each intermediate factor by the strict inequality \(a_c<|W_c|\) and the inequality \(h_e\le a_c\) in \S\,\ref{sec:29-2}. The successive equalities of that section, justified by \eqref{eq:29-2}, now give \[
       \Phi_x(w)=F_{e_1}(v_1)=\cdots=F_{e_m}(v_m)=y,
\] where \(e_i\) is the incoming record of the \(i\)-th receiving factor and \(v_i\) is its entire remaining suffix. The same conclusion holds on \(E_{xy}\) by definition.

Conversely fix \(w\) and put \(y=\Phi_x(w)\). If the route in \S\,\ref{sec:29-4} uses no contact, then \(w\) is in \(E_{xy}\). Otherwise take the records in route order, all with witness \((w,x)\). The first prefix is in \(P_x\). Each interval from one receipt to the next send is in \(U_0\) by the common-witness condition and the observation bounds. Each intervening pad is in \(U_{\rm pad}\). At the last receipt the remaining suffix is in \(Q_y\), since the complete witness is precisely \(w\). Thus \(w\in D_{xy}\).

All languages used to build \eqref{eq:29-4} are finite before application of the single star. Taking \(\gamma(w)=\Phi_0(w)\) proves Theorem~\ref{thm:29-1}.\qed

\subsection{Consequence for generalized star height}\label{sec:29-6}

Let a deterministic automaton over \(\Sigma\) have finite state set \(Q\), initial state \(q_0\) and accepting set \(F\). Use its transition morphism \(T\) to the monoid of maps \(Q\to Q\) with multiplication in run order. On the vector space \(V=\mathbb F_2^Q\) take the linear extension of the action \[
                    e_q t=e_{qt}
\] on the standard basis. In particular a map merging states acts by \emph{adding} their coefficients in the common destination. The action need not be invertible.

For the accepted language \(L\), we obtain \[
        L=\bigcup_{\substack{s\in F\\ y\in V}}
                \big(D_{0,y}\cap D_{e_{q_0},\,y+e_s}\big).          \tag{29.5}\label{eq:29-5}
\] Indeed the first test forces \(y=\gamma(w)\). The second then says \[
                e_{q_0T(w)}+\gamma(w)=\gamma(w)+e_s.
\] Cancellation and injectivity of the basis give \(q_0T(w)=s\). Conversely a word ending in \(s\in F\) passes both tests with \(y=\gamma(w)\).

Every finite language has a star-free expression made from its individual words. Use \eqref{eq:29-4} for each graph, and replace \(A\cap B\) by \(\overline{\overline{A}\cup\overline{B}}\) in \eqref{eq:29-5}. All complementation is in \(\Sigma^*\). The resulting expression has height at most one. This proves the upper bound.

\subsection{One intersection suffices}\label{sec:29-7}

There is no need to enumerate candidate final states. A single bit of the output distinguishes acceptance. This gives a stronger conclusion even if the cost measure is the \emph{total number of stars} in an expression tree.

\begin{theorem}\label{thm:29-2}
A language \(L\) over a finite alphabet is regular if and only if there are finite languages \(U,P,E_0,E_1,B_0,B_1\) such that \[
     L=A_0\cap A_1,\qquad A_b=E_b\cup P U^* B_b.                 \tag{29.6}\label{eq:29-6}
\] In the forward direction one can arrange \(A_0\cup A_1=\Sigma^*\). The choices of \(U\) and \(P\) can be held fixed as the set of accepting states varies on a fixed automaton.
\end{theorem}

\begin{proof}
Use the graph languages of \eqref{eq:29-4}. Write \(x_0=0\) and \(x_1=e_{q_0}\). Let \(\ell_F\) add modulo two the coordinates indexed by \(F\), so \(\ell_F(e_s)=[s\in F]\). Put \(u(w)=\ell_F(\gamma(w))\). Formula \eqref{eq:29-4} gives \[
        \ell_F(\Phi_{x_i}(w))=u(w)+i[w\in L]\quad\text{in }\mathbb F_2.
\] The two outputs have equal bits exactly when \(w\notin L\). In particular, \(w\in L\) if and only if \textbf{both} values of the bit occur among these two outputs. It is immaterial which input gave which bit.

Take \[
 \begin{aligned}
   P&=P_{x_0}\cup P_{x_1},&
   B_b&=\bigcup_{\ell_F(y)=b} Q_y,\\
   E_b&=\bigcup_{i=0,1}\ \bigcup_{\ell_F(y)=b} E_{x_i y},&
   A_b&=\bigcup_{i=0,1}\ \bigcup_{\ell_F(y)=b} D_{x_i y}.
 \end{aligned}
\] All words have at least one output. Hence \(A_0,A_1\) cover the free monoid. By the bit calculation their intersection is \(L\). In the factored part of \eqref{eq:29-4} the prefix depends only on \(x_i\) and the suffix only on \(y\). Every combination in the two unions is allowed. Distributivity therefore gives exactly \(P U^* B_b\) for that part. All sets other than \(A_b,D_{x_i y}\) in this display are finite. The reverse implication follows by the regular operations.
\end{proof}

An alternative keeps the initial vector fixed and takes the union over \(\ell_F(y)=1\) only. Call the resulting two languages \(C_0,C_1\). Then \(L=C_0\mathbin{\triangle} C_1\). Each \(C_i\) and its complement has the form of a single side in \eqref{eq:29-6}, with \(P_{x_i}\) in place of \(P\).

\begin{corollary}\label{thm:29-3}
Two occurrences of star and two of complement suffice simultaneously in the original expression grammar. The nesting depth of each operation is at most one.
\end{corollary}

Apply Theorem~\ref{thm:29-2} to the regular language \(\Sigma^*\setminus L\). In the resulting notation \[
           L=\overline{\,E_0\cup P U^* B_0\,}
             \ \cup\ \overline{\,E_1\cup P U^* B_1\,}.           \tag{29.7}\label{eq:29-7}
\] Write each finite language by a union of its words, using empty language and empty word where necessary. Each occurrence of \(U^*\) in \eqref{eq:29-7} then contributes one star. The two outer complements are the only uses of complement, and their languages are disjoint by the covering property. This proves the stated upper bounds in a tree, counting repeated subexpressions separately. Minimality of the star height will follow in Section~\ref{ch:30}.

\sourceNote{\emph{Lean references.} Records and unilateral tests\leansource{050}, joining\leansource{051}, the four cases\firstsource{260}, route\firstsource{261}, bounded factors\firstsource{262}, erasure\firstsource{263}, affine reduction\leansource{006}, automaton recovery\leansource{004} and extraction of finite dictionaries\firstsource{264}. The final instances are the uniform construction\leansource{007} and the unconditional statements\leansource{005}. See also the binary readout\leansource{009} and operation counts\leansource{010}.}

\section{Optimality, decision and synthesis}\label{ch:30}

The height bound gives a short decision procedure. The existence proof in Section~\ref{ch:29} used sets of bounded words defined by quantifying over auxiliary records. To compute an optimal expression we will not need to decide membership in any of those sets.

\subsection{Height zero and the unary lower bound}\label{sec:30-1}

A language is \emph{star-free} if it has an expression of height zero. On a unary alphabet all such languages are finite or cofinite. Indeed, the sets of lengths of that form are closed under union and complement. For concatenation one takes sums of sets. Two finite sets give a finite sumset, and a sumset with an empty summand is empty. If one set is cofinite and the other nonempty, the sumset contains a translate of a cofinite set and is cofinite. The atomic languages all have finite length sets.

The language \((aa)^*\) has exactly the even lengths and so is not star-free. Its height is one. With \eqref{eq:29-5} this proves that the least universal bound is exactly one.

\subsection{A sharper statement about intersections}\label{sec:30-2}

Call \(E\cup P U^* Q\) a \emph{side} when \(E,P,U,Q\) are finite languages. Each side has a complement-free expression of height at most one. Formula \eqref{eq:29-6} expresses every regular language as an intersection of two sides with common \(U\) and \(P\). We can also allow a finite union of such intersections and ask if this reduces the number of sides required in each term.

\begin{theorem}\label{thm:30-1}
Two is the least universal bound on the number of sides needed in each intersection. A finite union of single sides can fail even with a different dictionary for each side.
\end{theorem}

\begin{proof}
Take the two-letter alphabet \(\{a,b\}\) and the regular language \[
                  B=\{w:\ |w|_b\equiv0\pmod 2\}.
\] Consider any expression \(e\) without complement and of height at most one. Let \(\nu(e)\) count its letter leaves, with repetitions. Call a word \(g\)-sparse if each of its factors of length at most \(g\) contains at most one \(b\). We claim that if \[
           w\in L(e),\qquad w\text{ is }\nu(e)\text{-sparse},
           \qquad |w|_b>\nu(e),
\] then some word in \(L(e)\) has exactly \(|w|_b-1\) letters \(b\).

The atomic cases are vacuous. For a union apply induction to a summand containing \(w\). At a concatenation take a witnessing split. On at least one side the number of \(b\)'s exceeds the number of letter leaves there. Apply induction on that side and keep the other factor. In both cases the required sparsity is inherited because the number of letter leaves did not increase. At a star \(e=f^*\), every word of \(L(f)\) has length at most \(\nu(f)=\nu(e)\), by a separate induction on the positive star-free expression \(f\). In any witnessing decomposition of \(w\) at least one piece contains a \(b\). Sparsity implies that it contains just one. Delete this piece. The remaining pieces witness the claim.

A finite union of single sides is itself expressible without complement at height at most one. If it defined \(B\), let \(g\) be its number of letter leaves. Apply the claim to \((ba^g)^{2(g+1)}\). It would give a word of \(B\) with odd \(b\)-count. An empty intersection, if allowed, gives the whole language and cannot be used in a union equal to \(B\). This proves the lower bound.
\end{proof}

In fact \(B\) has ordinary star height two, as is also seen from the upper bound \((a\cup ba^*b)^*\). Every word with an even number of \(b\)'s can be cut at the successive pairs of those letters, leaving the other \(a\)'s as singletons. In generalized expressions one can already replace the inner \(a^*\) by the complement of \(\Sigma^*b\Sigma^*\), with \(\Sigma^*=\overline{\varnothing}\). This small example separates the two conventions.

\subsection{Aperiodicity in arbitrary contexts}\label{sec:30-3}

For a language \(L\) consider the condition \[
  \exists n\ge0\quad\forall x,y,z\in\Sigma^*\quad
    xy^nz\in L\quad\Longleftrightarrow\quad xy^{n+1}z\in L .          \tag{30.1}\label{eq:30-1}
\] When one \(n\) works every larger one works, by absorbing the extra copies into \(z\).

For a regular language, \eqref{eq:30-1} is equivalent to star-freeness by Schützenberger's theorem~\cite{Sch}. We give the proof used here. In the converse direction we follow Kufleitner's proof by local divisors~\cite{Kuf}.

Every singleton \(\{u\}\) satisfies \eqref{eq:30-1} with \(n=|u|+1\), as is immediate from lengths when \(y\ne\epsilon\). The empty set does too. Take the same exponent for a complement and the larger exponent for a union. Suppose now that the two factors of a product have exponents \(r,s\). Take exponent \(r+s+1\). In a witnessing split of \(xy^{r+s+1}z\), either the left factor contains \(xy^r\) as a prefix or the right factor contains \(y^{s+1}z\) as a suffix. In either case insert one copy of \(y\) inside the indicated factor. For the converse use the division between \(xy^{r+1}\) and \(y^{s+1}z\) in \(xy^{r+s+2}z\) and delete a copy in an available factor. This proves \eqref{eq:30-1} for all star-free languages.

Conversely, identify words \(u,v\) if \(xuz\in L\) is equivalent to \(xvz\in L\) for every \(x,z\). This is a monoid congruence. For a language accepted by a finite automaton, words inducing the same state transformation are identified, so the quotient is finite. The quotient recognizes \(L\) and \eqref{eq:30-1} says that its elements satisfy \(s^n=s^{n+1}\). Call a finite monoid \emph{aperiodic} when each of its elements eventually has constant powers.

We show that every fiber of a morphism \(f:A^*\to M\) to a finite aperiodic monoid is star-free. Use lexicographic induction on \((|M|,|A|)\). If every letter maps to \(1\), each fiber is empty or universal. Otherwise take \(c\) with \(s=f(c)\ne1\), and write \(C=A\setminus\{c\}\). Every fiber \(K_m=\{u\in C^*:f(u)=m\}\) is star-free by the alphabet induction. We may use it in \(A^*\) by relativizing complements to \(C^*=\overline{A^*cA^*}\).

Consider the local divisor \[
                  M_s=sM\cap Ms,\qquad (ps)\circ(st)=pst.
\] The result can equally be computed as \((ps)t=p(st)\), so it is well-defined. It lies in \(sM\) by the first description and in \(Ms\) by the second. The operation is associative by the corresponding product calculation in \(M\), with identity \(s\). If \(x=st\in M_s\), its \(j\)-th local power is \(st^j\), also for \(j=0\). Thus \(M_s\) is aperiodic. It misses \(1\), since a one-sided inverse in a finite monoid implies invertibility, and an invertible element with eventually constant powers is \(1\). Hence \(|M_s|<|M|\).

Use the finite set \(M\) as an auxiliary alphabet. The morphism \(g:M^*\to M_s\) sends its letter \(m\) to \(sms\). Its fibers are star-free by the monoid induction. Pull them back by the unique parsing \[
 \pi:(C^*c)^*\longrightarrow M^*,\qquad
             (u_1c)\cdots(u_kc)\longmapsto f(u_1)\cdots f(u_k),
\] where the output is a string of \(k\) letters. In this pullback the preimage of one letter \(m\) is \(K_m c\), that of the empty word is the empty word, and complements are taken relative to \(\{\epsilon\}\cup A^*c\). All these are star-free in \(A^*\). Inverse images commute with concatenation here because every cut of the output string lifts to a cut between parsed blocks. This proves star-freeness of the pullbacks by induction on expressions.

The fiber at \(r\) is precisely \[
 K_r\ \cup\
 \bigcup_{\substack{x,z\in M,\ y\in M_s\\ xyz=r}}
             K_x\, c\,\pi^{-1}(g^{-1}(y))\,K_z .                   \tag{30.2}\label{eq:30-2}
\] To check the second term, split a word at its first and last \(c\). The central substring from the first \(c\) through the last \(c\) has value \(s f(u_1)s\cdots f(u_k)s\). For just one \(c\) this is \(s\), the local identity. Multiplying by \(x\) and \(z\) gives the original product. Formula \eqref{eq:30-2} completes the induction. The language \(L\) is a finite union of fibers of its quotient map, proving the converse of \eqref{eq:30-1}.

\subsection{Decision on a given automaton}\label{sec:30-4}

Let an automaton with state set \(Q\) be given by finite lists of the letters and states, its transition function, initial state \(q_0\) and accepting set \(F\). Put \(m\) equal to the length of the list of states. It may exceed \(|Q|\). Use the following procedure.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Starting with the identity map, form the closure \(S\) of word transformations by prepending one letter. Compare maps by their values on the state list. There are at most \(m^m\) distinct maps. Every generated map comes from a word, and closure includes the map of every word by induction.
\item
  For every triple \(u,v,w\in S\) check \[
       q_0uv^mw\in F \quad\Longleftrightarrow\quad
       q_0uv^{m+1}w\in F.                                       \tag{30.3}\label{eq:30-3}
  \]
\item
  Return zero if all the tests pass, and one otherwise.
\end{enumerate}

If all tests pass, \eqref{eq:30-1} holds at \(m\). Conversely, suppose \eqref{eq:30-1} holds at \(n\). In the orbit of \(q_0u\) under \(v\), two of the first \(m+1\) states agree. Thus from time \(m\) onward the states are periodic, with some positive period \(j\). Choose \(i\) with \(m+ij\ge n\). At exponents \(m+ij\) and \(m+ij+1\) the acceptance values in \eqref{eq:30-3} agree by \eqref{eq:30-1}. By periodicity these are exactly the two values at \(m,m+1\). This proves \eqref{eq:30-3}. The argument handles unreachable states and cycles whose states cannot be distinguished by a continuation. For example, a two-state machine toggling at every letter returns height zero if both states accept.

The procedure therefore recognizes exactly the languages of height zero. By Section~\ref{ch:29} every remaining regular language has height one. This determines the exact minimum, without an a priori bound on expression size.

\subsection{Producing an expression}\label{sec:30-5}

Once the minimum \(h\) is known, enumerate expressions in layers according to the total number of operator occurrences. Count union, concatenation, complement and star. Give the three kinds of leaves cost zero. Each layer is finite. At layer \(k+1\) apply unary operations to layer \(k\) and binary operations to pairs of layers of total cost \(k\). By induction this enumeration is exhaustive.

For candidates of height \(h\), check equality to the target language by a product of deterministic automata. More explicitly, the compilation rules are as follows.

\begin{itemize}
\tightlist
\item
  The empty language, the empty word and a single letter have immediate finite automata. Use a product with disjunction for union and flip final states for complement.
\item
  For a product \(KJ\), run the automaton of \(K\) and a subset of states of the automaton of \(J\). Insert the initial state of \(J\) whenever the prefix so far belongs to \(K\), including at the start if appropriate. Between insertions apply the letter transition to the entire subset. After a word \(w\) the subset consists precisely of the states reached on suffixes \(v\) with \(w=uv\) and \(u\in K\). This invariant follows by separating the split at the current end from all earlier splits.
\item
  For \(K^*\) use the same subset rule, inserting the initial state of the automaton of \(K\) initially and whenever an active run accepts. Include a bit, initially true, indicating whether the current prefix is a complete product. On reading a letter set the bit according to whether the updated runs accept, before any new insertion. Induction gives exactly the possible starts after a complete product. In testing a nonempty word one may drop trailing empty factors, so the bit tests membership even if \(\epsilon\in K\).
\end{itemize}

To compare two compiled machines, start at the pair of initial states and close under joint letter transitions. The reachable pairs are exactly those reached by some common word, by induction on paths and on words. The two languages coincide if and only if every reachable pair agrees in acceptance.

The first candidate passing the test has height \(h\) and minimum operator count among all expressions of that height for the given language. Existence at height \(h\) guarantees termination. In the formal program the existence witness is used in the termination proof, which is erased on execution. The enumeration does not need to extract the word sets of \eqref{eq:29-4}. This is a computability result. Both the transformation monoid and the search through expressions can be large.

The same procedure takes an arbitrary generalized expression as input by first compiling it. Thus one may compute the minimum from a DFA or normalize an expression on the original alphabet.

\sourceNote{\emph{Lean references.} Unary lower bound\firstsource{265}, the sparse-word argument\firstsource{266}, two-letter example\firstsource{267}, sharpness and equivalences\leansource{011}, necessity of aperiodicity\firstsource{268}, local divisor induction\firstsource{269}, syntactic monoid\firstsource{270}, decision\firstsource{271}, minimum\firstsource{272}, compilation\firstsource{273}, equivalence\firstsource{274}, termination\firstsource{275} and executable synthesis\firstsource{276}.}

\section{Order of choices and formal dependencies}\label{ch:31}

The construction has two different orders. Sections~\ref{ch:2}--\ref{ch:29} separate the assertions by subject. In choosing parameters, the size of a field must be known before constructing the arithmetic that is to encode that field. This section records the latter order. It also identifies the formal statements that prevent a dependence on a future choice.

The most important distinction concerns a long interval of period \(q\). There are three objects associated with it.

\begin{itemize}
\tightlist
\item
  The word computation reads a finite list of projected results, such as a status, a bounded age or an answer to a particular offset test.
\item
  A physical certificate may contain much more data, including the states used to justify the assertions at the entrance and exit.
\item
  The count arithmetic has to realize these certificates. It uses a late modulus and its own much larger alphabet of tags.
\end{itemize}

Only the first of these alphabets enters the computation whose period is used to choose the late modulus. Which particular results are read at an interval may depend on that modulus.

\subsection{What is fixed early}\label{sec:31-1}

Fix \(\Sigma,M,V,T\) as in Theorem~\ref{thm:29-1}, with \(\Sigma\) nonempty, and a default letter. Choose the bounds on the number of simultaneous requests, on the histories retained for comparisons, and on the number of sites that can interfere with a given choice. These are bounds on \emph{counts}. For example the ratios \(\Delta/g\) and \(R/g\) in \S\,\ref{sec:11-5} determine bounds on the number of sites in the tested windows before \(g\) is chosen. The spacing need not be known at this stage. See \S\S\,\ref{sec:17-4}, \ref{sec:19-1} and \ref{sec:21-6}. The formal application fixes the integer controlling the near comparisons in the initial bounds\firstsource{277}, then applies the choice of comparison data\firstsource{278}.

With these bounds the primary instructions, the possible projected histories, and the number of trial indices needed in Section~\ref{ch:4} can be fixed. In particular, these fields do not include an arbitrary state of the future reader in Section~\ref{ch:27}. Choose the comparison moduli and trial parameters with the required separation and coprimality conditions. At this stage the finite counting of alternatives in Section~\ref{ch:4} is essential. An estimate in terms of the full number of possible local tuples would not give the choice used there.

Next follow \S\S\,\ref{sec:7-10}, \ref{sec:11-5} and \ref{sec:17-4}. Choose the fine tests, the position data, the cutoff \(Q_0\) for small periods, the ordinary stages, the extra stages and the padding. This determines \(P_{\angle}=DN\) in the unrestricted construction. The ordinary displacement bounds are already fixed when the extra displacements are made large. Choose \(d\), \(g=d+1\), the geometric scales, the grid and the lower count data. In this order a very large \(d\) does not require a new primary symbol for every period up to \(d\). The earlier distinction by individual small periods stops at \(Q_0\). The actual phased words up to \(d\) can be used later.

At the bottom of the count the width required for small ages, the short offsets that have to be tested, and the residues visible to the earlier computation are now fixed. The lower bounds in \S\,\ref{sec:11-5} may freely be increased here. The formal first step\firstsource{279} accepts lower thresholds as arguments. The size choices\firstsource{280} used in Lean impose only the inequalities used by the ensuing formal argument. In particular the cap on the early alphabet and a length covering the prescribed fixed windows are available before choosing \(W\). The summary of these choices is the preparation theorem\firstsource{281}.

\subsection{Making the finite reader before choosing the period}\label{sec:31-2}

Take the alphabet of results in \S\,\ref{sec:27-1}. The important quantifier in \S\S\,\ref{sec:27-2}--\ref{sec:27-4} is over the allowed strings of \textbf{these results}. One need not know which of these strings can actually be produced by the eventual arithmetic. The calculation through a seal, including pending questions, is defined at this level. The initial finite description\leansource{233} provides the regular tests and their common observation bound. As explained in \S\,\ref{sec:27-4}, a finite table of answers for every possible right reading can be updated deterministically.

There is a subtlety in making this step independent of the later raw layout. Some component definitions have a raw layout as a parameter. Extend the current data temporarily by taking base \(10d+1\), one turn, and a geometric bound \(10000(10d+1)d\). Use the same default letter and choice of phase for periodic lines. For this temporary layout the hard predicate may be constantly false. Its role is to define the calculation on the \textbf{projected input alphabet}. No availability or compatibility theorem is invoked for this layout.

Now compare the early computation with the same computation on that alphabet using the final layout.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Reset the free raw sizes to the temporary ones. The alphabet of projected inputs, the grid, the residue data and the bounds on the tests stay fixed. See the reset operation\firstsource{282} and the two layouts\firstsource{283}.
\item
  On the same projected input the observations determining a terminal decision agree. The test of a short period uses the same \(d\), phase and letters. The positional bounds ensure the common observation is long enough. The formal proof compares the selected period and the resulting path\firstsource{284}, then the local decision table\firstsource{285}.
\item
  The requests determined by those observations, the history comparisons and the resulting numerical operations agree. Equality here is functional equality for the same input to the projected calculation. See the comparison data\firstsource{286} and the assembled calculation\firstsource{287}.
\item
  The regularity and observation assertions needed to build the reader transfer as well. The two conclusions are called \emph{unchanged} and \emph{still\_valid} in the proof of independence\firstsource{288}.
\end{enumerate}

These comparisons do not assert that scanning one raw word with the two layouts produces identical strings of results. Such an assertion would in general be false. They show that the table built on a fixed result alphabet is the right table when the final layout supplies its inputs.

Refine the finite tests as needed to distinguish the finitely many special histories used after a left-only hard. This is the singleton separation step\firstsource{289}. It takes place before taking the period of the resulting transformations. In particular the states with a prescribed special history cannot acquire extra histories that would invalidate its use.

\subsection{Late choices}\label{sec:31-3}

Now the following choices can be made in sequence.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use the finite table from \S\,\ref{sec:31-2} to evaluate prefixes. A display includes the control and the running observer. Since the display set is finite, every block acts by a transformation of a finite set. Take a common bound on the transients and a common multiple of the periods. Enlarge the multiple to meet \S\,\ref{sec:27-6} and the requirements on \(M\). This is the use of the eventual period of the reader\firstsource{290}.
\item
  Assign a finite code to each restart state. As in \S\,\ref{sec:27-5} the code is read at the external reset. In particular the list of tests already used to find the reader does not have to grow to accommodate this code.
\item
  Choose the late width \(W\) larger than the fixed observation bounds, divisible both by the required factor of the lower count and by the selected period. The upper divisibility choices use the already fixed \(d\). Compile the count tests with the extra fields for the entrance, the display and the finite verification data. The two enlargements\leansource{242} distinguish adding the restart slot from adding a title to each physical certificate. The latter title can depend on the display. It is never an input letter of the table in \S\,\ref{sec:31-2}.
\item
  Keeping the angular and count requirements fixed, choose the reserve for the observation windows of \S\,\ref{sec:28-3}. In particular a bound involving the full domination distance of the marker rule can be used here. The formal assembly of all late choices\firstsource{291} supplies ten copies where the final application needs strictly more than nine.
\item
  Use the actual raw layout with all these choices. The identities of \S\,\ref{sec:31-2} give the previously chosen calculation on the actual projected inputs. At this point the literal factor bound \eqref{eq:29-3} is fixed.
\end{enumerate}

For clarity, the order in the first three steps concerns \emph{existence}. The finite reader can be named before choosing the radix used to communicate its states, just as a finite automaton can be fixed before a numbering of its states is chosen. The operations performed by a restart must still respect the literal word. It is the proof in \S\S\,\ref{sec:27-5}--\ref{sec:27-7} that establishes this for the external slot and determines the action of an entire interval.

\subsection{From the four joins to the main theorem}\label{sec:31-4}

For the chosen data use the low choices and high choices together\firstsource{292}. In the assembly of the four joins\leansource{260} the two availability assertions are separate. Any sender in either family is compared with every receiver in either family. The high-to-high case uses a condition about rejoining after histories have differed. It is discharged by the high-to-high comparison\leansource{008}, without an assumption about the proposed physical factorization. The completion theorem\leansource{259} and the application to the chosen data\firstsource{293} supply the whole-word assertions of \S\,\ref{sec:29-1}.

This order explains why there is no unresolved premise about the placement of the cuts. The last formal application in the universal theorem\leansource{007} is quantified over finite input data and an action satisfying the stated algebraic laws. Its last conditional premise is supplied in the solution file\leansource{005}.

Finally the bounded factor argument\leansource{006} proves the graph identity, and the pushforward on Boolean vectors gives the prescribed instance for automata. The original proof of height one uses the finite union in \eqref{eq:29-5}. The shorter argument for the shape of the expression in \S\,\ref{sec:29-7} uses the same constructed graphs. Neither proof assumes an algorithm for recovering a whole-word witness from a public factor.

\section{Intersection and quotients of a dictionary star}\label{ch:32}

The use of a \textbf{finite} dictionary in Theorem~\ref{thm:1-2} has consequences for two questions raised by Pin~\cite[slide~12]{Pin15}. His later survey~\cite[\S\,2]{Pin17} discusses the related closure under inverses of length-decreasing morphisms.

\subsection{Intermediate star height}\label{sec:32-1}

Allow union, concatenation, intersection and star, with the same constants as in Section~\ref{ch:1}. This grammar has no complement. Call the minimum height for this grammar the \emph{intermediate star height}.

\begin{corollary}\label{thm:32-1}
A regular language has intermediate star height zero if it is finite and one if it is infinite.
\end{corollary}

At height zero every operation in this grammar preserves finiteness. Conversely a finite language can be written using just the constants, union and concatenation. At height one \eqref{eq:1-1} already gives an expression in this grammar. For the converse implication, each expression denotes a regular language since intersection preserves regularity.

The minimum is easy to decide on a deterministic finite automaton. Retain just the states reachable from the initial state and from which some final state is reachable. A directed cycle in this graph gives accepted words of unbounded length, by following a path to the cycle, going around it an arbitrary number of times and taking a path to a final state. With no cycle, no accepting path visits a state twice. In particular all accepted words have length less than the number of states of the original automaton.

For example, on a nonempty alphabet the full language has intermediate height one and generalized height zero. The distinction between the two conventions already arises on this example. Section~\ref{sec:30-2} also shows that in the intermediate grammar a single intersection suffices universally and that omitting intersection would change the answer.

\subsection{Restricting two quotients of the same language}\label{sec:32-2}

For a word \(s\) and language \(H\) write \(s^{-1}H=\{w:sw\in H\}\) and \(Hs^{-1}=\{w:ws\in H\}\). An injection of alphabets induces a length-preserving morphism on words. The inverse image of a language along such an injection can be regarded as restriction to a subalphabet, followed by renaming.

\begin{theorem}\label{thm:32-2}
On finite alphabets the stars of finite languages generate all regular languages under left and right quotients by letters, inverse images under injections of alphabets, and binary intersection.
\end{theorem}

For the inclusion in the regular languages, a finite dictionary and its star are regular. A left quotient by one letter changes the initial state to its successor on that letter. A right quotient by one letter changes the final set to the states sent to the old final set by the letter. Precompose each transition with a map of letters to compute an inverse image. Finally take the product automaton and require both coordinates to accept for the intersection.

For the other inclusion, take \(L\) regular over \(\Sigma\) and choose the six finite languages in \eqref{eq:1-1}. Extend the alphabet by three different letters \(s,t_0,t_1\) and let \(\iota\) be the inclusion of the old alphabet. In formulas over the larger alphabet we identify words with their images. Put \[
  G= U\ \cup\ sP\ \cup\
          \bigcup_{i=0,1}\big(B_i t_i\ \cup\ s E_i t_i\big).
                                                                  \tag{32.1}\label{eq:32-1}
\] Then, on words \(w\) of the original alphabet, \[
        swt_i\in G^*\quad\Longleftrightarrow\quad
        w\in E_i\cup PU^*B_i.                                    \tag{32.2}\label{eq:32-2}
\] Indeed, ignore empty factors. If the two new letters belong to the same factor, it must be \(s e t_i\) for \(e\in E_i\). Otherwise the first factor has the form \(sp\) with \(p\in P\), the last has the form \(bt_i\) with \(b\in B_i\), and all intervening factors are in \(U\). These are exactly the two possibilities on the right of \eqref{eq:32-2}, and both give factorizations. This includes the case \(w=\epsilon\).

It follows that \[
       L=\iota^{-1}\left(
           \big(s^{-1}G^*t_0^{-1}\big)
           \cap
           \big(s^{-1}G^*t_1^{-1}\big)
           \right).                                                \tag{32.3}\label{eq:32-3}
\] This proves the theorem. The two tests use the same dictionary star and the same left quotient. Only the right quotient varies.

In particular the length-preserving variety generated by the stars of finite languages is all regular languages. The same holds for the length-decreasing variety, in which a letter may also be sent to the empty word. Both of these closure systems allow all the operations in Theorem~\ref{thm:32-2}. For the reverse inclusion in the length-decreasing case one can implement an erased letter by a self-loop at every state. No Boolean complement or union in the closure operations was needed. The distinction between the morphisms allowed here and unrestricted morphisms matters. The 1978 theorem of Pin~\cite{Pin78} states that every finite monoid divides the syntactic monoid of some \(G^*\).

\subsection{Using one new letter}\label{sec:32-3}

Suppose \(\Sigma\) is nonempty, choose \(a\in\Sigma\) and add one fresh letter \(c\). In \eqref{eq:32-1} replace \(s,t_0,t_1\) by \(ca,c^2,c^3\), respectively. The replacements are words. We check \eqref{eq:32-2} again since a noninjective coding could change the possible factorizations.

In the target word \(caw c^{2+i}\) the only \(c\) followed by a letter of \(\Sigma\) is the very first one. The first nonempty factor must therefore start with the indicated \(ca\). It cannot start with two copies of \(c\). The remaining copies of \(c\) form the terminal run. Each factor using any of these copies must use either two or three at its end. The run has length two or three, so exactly one factor uses the run and it is the final factor. The two alternatives from \S\,\ref{sec:32-2} now apply unchanged. In particular the shorter right marker cannot leave a stray \(c\) to be used in another factor.

When \(\Sigma\) is empty, use the same two terminal words and take \(c^2\) for the initial word. Choose \(G=\{c\}\) if \(L\) contains the empty word and \(G=\varnothing\) otherwise. This gives \eqref{eq:32-3} also in this case.

The surrounding letters in this section are used only for the quotient statement. The expressions in Theorems~\ref{thm:1-1} and~\ref{thm:1-2} use the original alphabet throughout.

\subsection{Why two quotient tests are needed}\label{sec:32-4}

\begin{proposition}\label{thm:32-3}
On a finite alphabet \(\Sigma\), the languages defined by a single test \[
                    s f(w)t\in G^*
\] are exactly the sides \(E\cup P U^* Q\) of \S\,\ref{sec:30-2}. Here \(s,t\) are arbitrary fixed words, \(G\) is finite, and \(f\) sends each input letter to one letter. The map may identify letters. Neither the lengths of the contexts nor the size of the output alphabet are bounded.
\end{proposition}

\begin{proof}
Choose \(n\) bounding the lengths in \(G\) and put \[
\begin{aligned}
 U&=\{u:f(u)\in G\},\\
 P&=\{p:|p|\le n,\ s f(p)\in G^*\},\\
 Q&=\{q:|q|\le n,\ f(q)t\in G^*\},\\
 E&=\{w:|w|\le 2n,\ s f(w)t\in G^*\}.
\end{aligned}
\] All four sets are finite since \(f\) preserves length. Concatenating factorizations proves inclusion of the side in the test.

Conversely suppose the test succeeds and \(|w|>2n\). In a witnessing factorization there is a cut among the first \(n\) letters of \(f(w)\), allowing the initial gap. Indeed the next cut at or after the start of \(f(w)\) is at distance at most \(n\). For the same reason there is a cut among its last \(n\) letters, allowing the final gap. The cuts occur in order, and every cut between them pulls back to the same position in \(w\). Thus the intervening factors give a word in \(U^*\) and the two outer pieces belong to \(P,Q\). The same dictionary \(U\) works for every choice of the two contexts.

For the other direction a single fresh letter \(c\) suffices. Use the inclusion for \(f\) and put \[
           G=U\cup c^2P\cup Qc^3\cup c^2 E c^3 .
\] Then \(c^2 w c^3\in G^*\) exactly for \(w\in E\cup P U^* Q\). For nonempty \(w\) the initial run of two markers and the final run of three must each be used intact. They occur either in one direct factor or in distinct first and last factors. For empty \(w\), five markers can also split as three followed by two. This still requires \(\epsilon\in P\cap Q\). The proof covers the empty alphabet.

Consequently every single test is equivalent to one with the fixed contexts \(c^2,c^3\) and an inclusion of alphabets.
\end{proof}

Now omit intersection from Theorem~\ref{thm:32-2} and allow finite union, arbitrary word quotients and inverse images by arbitrary letter maps instead. This generates precisely the finite unions of sides. Indeed both kinds of quotient and the inverse images distribute over union. On a test as above a left quotient by \(u\) replaces \(s\) by \(s f(u)\), a right quotient by \(v\) replaces \(t\) by \(f(v)t\), and an inverse image composes the two letter maps. Each term therefore remains a single test. By \S\,\ref{sec:30-2} this family omits the language of words with an even number of \(b\)'s.

\sourceNote{\emph{Lean references.} The inductive comparison\firstsource{294} includes the intermediate-height statements. The quotient construction\firstsource{295} proves \eqref{eq:32-2}, \eqref{eq:32-3} and Theorem~\ref{thm:32-2}. The variant with one additional letter\firstsource{296} includes the empty alphabet. Residual\firstsource{297} proves the single-test characterization, the one-marker converse, the finite-union closure statement and the parity obstruction.}

\section{Two stars and two complements are optimal}\label{ch:33}

Height counts the most stars on a single path in the expression tree. We now count all occurrences, including both copies of a repeated subexpression. This question depends on the choice of primitives. We use precisely the grammar of Section~\ref{ch:1}. In particular an intersection must be written out using union and complement.

\begin{theorem}\label{thm:33-1}
Every regular language over a finite alphabet has an expression of height at most one with at most two stars and at most two complements. Each bound is optimal, and the two lower bounds hold for the same binary language.
\end{theorem}

The upper bound is \eqref{eq:1-2}. For the lower bounds write \(a=0,b=1\) when using letters as bits, and work modulo two. Let \(p(w)\) be the parity of the number of \(b\)'s. Let \(f(w),l(w)\) be the first and last bits, both zero for the empty word. Define \[
       C(w)=p(w)+f(w)l(w),\qquad
       L_i=\{w:C(w)=i\}\quad(i=0,1).                             \tag{33.1}\label{eq:33-1}
\] In \(L_0\) a word beginning and ending in \(b\) must have an odd number of \(b\)'s. All other words must have an even number. For example \(\epsilon,b,abab\) belong to \(L_0\), while \(ab,bb,bab\) do not. Both languages are regular, since a finite automaton can keep the two ends, an empty-input flag and the parity bit.

We will show that each \(L_i\) requires at least two stars, with arbitrary use of complement. At height at most one it also requires at least two complements, with no limit on the number of stars. The two lower bounds use different families of words. The first uses a long uninterrupted block of \(b\)'s. The second uses \(b\)'s separated by long gaps.

\subsection{Removing a star-free factor}\label{sec:33-1}

Write \(D_n=\{a,b\}^*b^{n+1}\{a,b\}^*\) for \(n\ge0\). Say that \(K\) agrees with \(i\) on \(D_n\) if \(K\cap D_n=L_i\cap D_n\). Every pair of endpoints and either parity can be realized in \(D_n\), by varying the length of a long block of \(b\)'s between the endpoints. Extension at either end preserves membership in \(D_n\).

\begin{lemma}\label{thm:33-2}
If \(KR\) agrees with \(i\) on \(D_n\) and \(R\) is star-free, then \(R=\{\epsilon\}\). The assertion holds for \(RK\) as well.
\end{lemma}

\begin{proof}
Fix \(k\ge1\) so that \[
                  ub^kv\in R\quad\Longleftrightarrow\quad
                  ub^{k+1}v\in R                                \tag{33.2}\label{eq:33-2}
\] for all \(u,v\). This is the necessary part of the aperiodicity criterion in Section~\ref{ch:30}.

For each \(f=0,1\) choose a word \(u\) of \(D_n\) with first bit \(f\) and last bit \(1\), so that \(ub^k\) has color \(i\). Take a split \(ub^k=xt\), with \(x\in K\) and \(t\in R\). If \(x\) ended at or before the end of \(u\), the same split with one more \(b\) in \(t\) would work on \(ub^{k+1}\) by \eqref{eq:33-2}. The color changes and the word stays in \(D_n\). Thus \(x\) extends \(u\) and has the same two endpoints.

For each of the two prefixes \(x\) we obtained, \(xr\) has color \(i\) for every \(r\in R\). With first bit zero this says that all \(r\in R\) have the same parity. With first bit one it follows that all \(xr\) have the same last bit. The original split ends in \(b\), so \textbf{every nonempty word of \(R\) ends in \(b\)}.

Now take a word in \(D_n\) of color \(i\) starting in \(b\) and ending in \(a\). Its only possible suffix from \(R\) is \(\epsilon\). In particular \(\epsilon\in R\) and the word itself belongs to \(K\). Appending any nonempty \(r\in R\) would preserve parity and change the last bit to one. This changes the color even though the word still lies in \(KR\cap D_n\). Hence \(R=\{\epsilon\}\). Reversal preserves \(C\) and \(D_n\) and takes star-free languages to star-free languages, giving the other assertion.
\end{proof}

\subsection{Why one star cannot work}\label{sec:33-2}

Suppose an expression with at most one occurrence of star agrees with \(i\) on \(D_n\). At any binary node at least one operand is star-free. Lemma~\ref{thm:33-2} removes such an operand from a concatenation. For \(K\cup R\) with \(R\) star-free, use \eqref{eq:33-2} again. No word of \(R\) can lie in \(D_{n+k}\). Any such word contains \(b^{n+1}b^k\), and one more \(b\) preserves the test on \(R\) while changing the color without changing the endpoints. Thus \(K\) agrees with \(i\) on \(D_{n+k}\). At a complement the color is simply exchanged.

These reductions cannot end in a star-free expression, by the same insertion. A starred language is closed under concatenation. Neither color can agree with such a language on any \(D_m\). For color zero take two words in \(D_m\) with endpoints \((b,a)\) and \((a,b)\) respectively, both with even \(b\)-count. Their product has color one. For color one concatenate a word with endpoints \((a,a)\) and odd \(b\)-count with itself. The product has color zero. In each case the product remains in \(D_m\).

This exhausts the syntax by induction. In particular even agreement with either language on \(D_0\) requires at least two stars.

\sourceNote{\emph{Lean references.} BinaryStar\firstsource{298} proves these claims. The key steps are the removal of a factor and induction on all expressions agreeing with the color on one of the domains.}

\subsection{The form of a single complement}\label{sec:33-3}

Let \(\mathcal O\) be the class of languages given by ordinary expressions of star height at most one. They use only union, concatenation and star, and may contain many stars.

\begin{lemma}\label{thm:33-3}
An expression of height at most one with at most one complement defines precisely a language of the form \[
                       F\cup P\overline H Q,
                \qquad F,P,H,Q\in\mathcal O.                     \tag{33.3}\label{eq:33-3}
\]
\end{lemma}

\begin{proof}
Such a form gives the required expression. Conversely, if the complement is outside all stars, follow the path from it to the root. Union adds an ordinary language to \(F\). At a concatenation, distribute the other operand over the two summands and absorb it at the corresponding end. The construction starts at \(\overline H\) with \(F=\varnothing\) and \(P=Q=\{\epsilon\}\). In the absence of complement just take \(P=\varnothing\).

If a star encloses the complement, its operand \(J\) has height zero. Applying the same argument gives \(J=F\cup P\overline H Q\) with all four languages \textbf{finite}. Define \[
          W=\{z:\ pzq\in J^*\text{ for every }p\in P,\ q\in Q\}.
\] This contains \(\overline H\) and is therefore cofinite. Every cofinite language belongs to \(\mathcal O\), since sufficiently long words have a description \(\Sigma^m\Sigma^*\) and the rest is finite. We claim \[
                      J^*=F^*\cup F^*P W QF^*.
\] The inclusion from right to left follows from the definition of \(W\). In a factorization on the left, keep the first use of \(P\) and the last use of \(Q\) from the second summand of \(J\), if that summand occurs. The intervening word belongs to \(W\), since these two outside choices can be changed independently. This also works if both uses are in the same factor. If there is no such use, the word lies in \(F^*\). Thus the entire starred language belongs to \(\mathcal O\), and only ordinary unions and concatenations remain above it.
\end{proof}

\subsection{Deletion preserving the ends}\label{sec:33-4}

Call a word \(g\)-sparse if every factor of length at most \(g\) has at most one \(b\). We need a refinement of \S\,\ref{sec:30-2}.

\begin{lemma}\label{thm:33-4}
For \(J\in\mathcal O\) and \(g\ge0\) there exists \(N\) with the following property. If \(w\in J\) is \(N\)-sparse and has more than \(N\) occurrences of \(b\), then a factor containing exactly one \(b\) can be deleted to give a \(g\)-sparse word of \(J\) with the original first and last letters.
\end{lemma}

\begin{proof}
First find a threshold \(n\) so that under the hypotheses with \(n\) in place of \(N\) one can delete a factor of length at most \(n\), leaving at least one \(b\) on each side of the deletion. For constants and letters the hypotheses can be made vacuous. Use the sum of the two thresholds at a union or concatenation. In the latter case apply the induction inside a factor with more \(b\)'s than its own threshold. At a star the operand is finite. If its words have length at most \(m\), take \(n=m+2\). In a decomposition delete the piece containing the second \(b\). There are at least three \(b\)'s, and each piece contains at most one.

Now take \(N=n+g\). Any factor of length at most \(g\) crossing the new join corresponds, on putting back the deleted piece, to a factor of length at most \(N\). This proves the sparsity assertion.
\end{proof}

Two consequences will be used. First, if \(J\in\mathcal O\) lies in \(L_i\), no sufficiently sparse word with sufficiently many \(b\)'s can belong to \(J\), since the deletion would change the color. Second, for any two specified endpoints and either color, we can take such words with arbitrarily large gaps and arbitrarily many \(b\)'s. Insert a long sequence of isolated \(b\)'s between the specified letters, choosing its parity last.

\subsection{Why one complement cannot work}\label{sec:33-5}

Suppose \(L_i=F\cup P\overline H Q\) as in \eqref{eq:33-3}. Choose the four endpoint pairs in turn, each time taking a word of color \(i\) with enough isolated \(b\)'s for Lemma~\ref{thm:33-4} to apply to \(F,P,Q\). None lies in \(F\). Take splits \[
          w=u z v,\qquad u\in P,\quad z\notin H,\quad v\in Q .
\] In each split \(zv\) is nonempty. Otherwise \(P\subseteq L_i\) and \(w\in P\), contrary to the lemma. Similarly \(uz\) is nonempty.

We show that \(P=\{\epsilon\}\). Fix any nonempty \(x\in P\) and write \(f\) for its first bit. Take a split for first bit \(1-f\) and last bit \(l\). Both \(uzv\) and \(xzv\) have color \(i\). Since \(zv\) is nonempty, the comparison gives \[
                            p(x)+p(u)=l.                          \tag{33.4}\label{eq:33-4}
\] Choose \(l=1-p(x)\). Now \(p(u)=1\), so \(u\) is nonempty and itself begins with \(1-f\). Keep \(x,u\) and replace \(zv\) by the last two parts of a split with the opposite last letter. Both products must still have color \(i\), forcing the same left side of \eqref{eq:33-4} to equal \(1-l\). This contradiction proves the assertion about \(P\). By reversal \(Q=\{\epsilon\}\) as well.

It follows that \(L_i=F\cup\overline H\), so every word of the other color belongs to \(H\). Choose \(g\) large enough to exclude from \(F\) every \(g\)-sparse word with more than \(g\) occurrences of \(b\). In \(H\) take a word of the other color with enough isolated \(b\)'s for Lemma~\ref{thm:33-4} and at least \(g+2\) of them. Deletion yields a word still in \(H\), now of color \(i\) and still excluded from \(F\). This contradicts the formula for \(L_i\). Together with \S\,\ref{sec:33-2} and \eqref{eq:1-2} this proves Theorem~\ref{thm:33-1}.

\sourceNote{\emph{Lean references.} Complements\firstsource{299} proves the characterization \eqref{eq:33-3} and treats a second example asking for equal endpoints and even parity. SharpCounts\firstsource{300} proves Lemma~\ref{thm:33-4}, the endpoint comparison and the simultaneous lower and upper bounds in the original grammar. The complement lower bound has the hypothesis on star height. With no such hypothesis the ordinary regular expressions already suffice.}

\subsection{A commutative example for the star count}\label{sec:33-6}

The dependence on both ends in \eqref{eq:33-1} made it possible to work with two letters. Even a language whose membership is invariant under all permutations of the letters of a word may need two stars. Here is a three-letter example with that property.

Write \(\pi(w)=(|w|_b,|w|_c,|w|_a)\) modulo two for words over \(\{a,b,c\}\). In \(G=\mathbb F_2^3\) let \(\bar g\) denote the projection to the first two coordinates, and put \[
                 F_i=\{(x,y,z):z=xy+i\}.
\] Each \(\pi^{-1}(F_i)\) is regular by a parity calculation. Adding \(\pi(a)\) interchanges the two colors. If \(\bar d,\bar e\) are nonzero and distinct, some \(g\in F_i\) has \(g+d,g+e\notin F_i\). Indeed changing the color by adding \((u,v,t)\) requires \[
                         vx+uy=1+t+uv .
\] The two equations are independent. Solve for \(x,y\), then choose \(z\) to get the desired initial color.

Call a word a right tail if it has nonzero projection and none of its nonempty suffixes has sum zero. Here and below the sum of a word is its image under \(\pi\). A left tail is the reversal of a right tail. Use the domains \[
 \mathcal D_n=\{l a^n w a^n r:\ l\text{ a left tail},\
                         r\text{ a right tail},\ w\text{ arbitrary}\}.
\] They decrease with \(n\), are closed under concatenation, are invariant under reversal and realize every sum. Write \(\mathcal P_n\) for the corresponding set of prefixes \(l a^n w a^n\). It realizes every sum and permits any number of further \(a\)'s to be appended.

It suffices to justify the right concatenation step of the same induction. Suppose \(KR\) agrees with \(F_i\) on \(\mathcal D_n\) and \(R\) is star-free. Use \eqref{eq:33-2} with \(a\) in place of \(b\) and put \(\beta=a^k\). On a word \(p\beta v\) with \(p\in\mathcal P_n\) and right tail \(v\), a split for \(KR\) cannot use a suffix containing the whole indicated \(\beta\). An additional \(a\) there would change the color while preserving that split and membership in \(\mathcal D_n\).

Suppose \(R\) contains a right tail \(r\) and write \(d=\pi(r)\). Take \(j=b\) or \(c\) with \(\overline{\pi(j)}\ne\bar d\). Choose \(t_0\in a^*j\cap R\) if possible, and otherwise take \(t_0=j\). Put \(\tau=\pi(t_0)\). The projections of \(d\) and \(d+\tau\) are distinct and nonzero. Choose \(g\in F_i\) with \(g+d,g+d+\tau\notin F_i\). Choose \(p\in\mathcal P_n\) making \(p\beta j\) have sum \(g\). Consider a split for \(KR\).

\begin{itemize}
\tightlist
\item
  If the suffix is empty then \(p\beta j\in K\). Appending \(r\) gives a word of \(KR\) with sum \(g+d\). The suffix \(jr\) is a right tail, so the result lies in \(\mathcal D_n\), a contradiction.
\item
  Otherwise the suffix belongs to \(a^*j\cap R\) and the prefix belongs to \(\mathcal P_n\cap K\). Replacing the suffix by \(t_0\) keeps the word in \(\mathcal D_n\) and in \(KR\). Thus the original suffix has sum \(\tau\), since the only other sum with this projection gives the opposite color. Replacing it by \(r\) gives the forbidden sum \(g+d+\tau\) in \(\mathcal D_n\).
\end{itemize}

This excludes right tails from \(R\). Now choose \(p\in\mathcal P_n\) so that \(p\beta b\) has sum in \(F_i\). Every nonempty suffix of \(\beta b\) is a right tail, so the split forces \(\epsilon\in R\) and \(p\beta b\in K\). If \(r\in R\) is nonempty, has zero projection and has no nonempty suffix of sum zero, then \(\pi(r)=\pi(a)\). In that case \(br\) is a right tail. Appending \(r\) to \(p\beta b\) changes the color, again a contradiction.

Consequently no nonempty suffix of \(\beta v\) can belong to \(R\) for any right tail \(v\). Indeed all those suffixes have no nonempty suffix of sum zero. Thus \(K\) agrees with \(F_i\) on \(\mathcal D_{n+k}\). Reversal gives the other concatenation step. The union step follows by inserting \(a\) in the final distinguished block on \(\mathcal D_{n+k}\), which gives the same obstruction to a star-free expression as in \S\,\ref{sec:33-2}. Complement exchanges the colors. Finally \(F_1\) is not closed under addition since adding a point to itself gives zero. For \(F_0\) take \(\pi(b),\pi(c)\). As each domain realizes every sum and is closed under concatenation, neither color can agree there with a starred language. This proves the lower bound.

\sourceNote{\emph{Lean references.} OneStar\firstsource{301} gives the ternary construction, the stronger claim on each domain and the sharp star count.}

\section{A polynomial modulus for cyclic separation}\label{ch:34}

This section gives a second proof of \eqref{eq:2-1}. It replaces the three rounds of \S\,\ref{sec:2-2} by a family of maps to four colors and one calculation on six digits. The bound concerns only the cyclic coordinate for different labels. Later stages may make new requests depending on all the data already constructed.

\begin{theorem}\label{thm:34-1}
Let \(C\) have at most \(2^n\) elements and let \(\delta\) be a nonnegative integer. There are a modulus \(m\) and sets \(L_a,R_a\subseteq\mathbb Z/m\) for \(a\in C\) satisfying \[
\begin{aligned}
 L_a+R_a&=\mathbb Z/m,\\
 \operatorname{dist}_m(L_a+R_b,L_c+R_d)&>2\delta
\end{aligned}                                                     \tag{34.1}\label{eq:34-1}
\] in the second line whenever \(a\ne b,\ c\ne d\) and \((a,b)\ne(c,d)\). One can take \[
               m=(2\delta+1)19^{6k},\qquad k\le256(4n+9).
                                                                   \tag{34.2}\label{eq:34-2}
\]
\end{theorem}

In particular the order can be taken at most \[
                   (2\delta+1)2^{59904}(2|C|+1)^{26624}.
\] Indeed choose \(n\) least with \(|C|\le2^n\). Then \(2^n\le2|C|+1\) and \(19^6\le2^{26}\). The exponents are convenient bounds from the proof. We make no optimality assertion about them.

\subsection{The list of maps}\label{sec:34-1}

Choose maps \(g_1,\ldots,g_k:C\to\{0,1,2,3\}\) such that every prescription of colors on at most four labels is realized by at least one of the maps. Repeated occurrences of a label have the same prescribed color. For nonempty \(C\) there are at most \(4^4|C|^4\) prescriptions when listed on ordered quadruples with repetitions. Each is met by an independent uniform map with probability at least \(1/256\). Since \((1-1/256)^{256}<1/2\), the union bound with \(k=256(4n+9)\) gives total failure probability less than one. If \(C\) is empty the theorem is immediate.

Represent a residue starting with a least significant digit of radix \(2\delta+1\), followed by \(k\) blocks of six digits each, all of radix 19. At \(\delta=0\) the initial digit has just one possible value. Each label \(a\) allows a relation on two residues \((x,y)\), with \(x\) the left and \(y\) the right. Require the initial digit of \(x\) to be zero. The initial digit of \(y\) is unrestricted. In block \(i\) use the rule for color \(g_i(a)\). Take \(L_a\) and \(R_a\) to be the two projections of this relation.

The projections are essential. In checking distinct ordered pairs we must allow a left residue and a right residue to have arisen in entirely different legal choices, even if one label occurs twice.

\subsection{Six base-19 digits}\label{sec:34-2}

Two sets of digits used throughout the block are \[
          U=\{2,3,4,5,6,11\},\qquad V=\{8,13,14,15,16,17\}.
\] Their sum as ordinary integers is the full interval \([10,28]\). Their difference \(U-V\) consists of integers in \([-15,-2]\cup\{3\}\) and therefore avoids \([-1,2]\) modulo 19. Both \(U\) and \(V\) separately avoid \([-1,1]\) modulo 19.

For color 1 use \(U\) on the left and \(V\) on the right in every digit. For color 2 fix the left digit to zero and allow an arbitrary right digit throughout. For color 3 do the reverse.

Color 0 links the first digit to the other five. Enumerate the two-element subsets of \(\{1,2,3,4,5\}\) in lexicographic order as \(J_0,\ldots,J_9\). Choose an index \(j\) from 0 to 9. In the first digit of the block let the right digit be \(j\) and the left digit be either \(j\) or \(j+1\). At position \(t\) among the next five digits, use the rule for color 2 if \(t\in J_j\), and the rule for color 3 otherwise.

For example, \(J_0=\{1,2\}\) and \(J_5=\{2,4\}\). A left choice with index 0 has a zero in position 1. A right choice with index 5 also has a zero there. Exchanging the two indices gives two zeros in position 4.

Every required sum residue can be realized in the relation for any one label. Choose the digits from least to most significant, subtracting the incoming carry from the required digit. For color 0 the first sums \(2j,2j+1\) cover all residues, and the other five choices are still unrestricted on one side each. For color 1 use \(U+V=[10,28]\). The other cases are immediate. Discard the final carry. This proves the first line of \eqref{eq:34-1}.

\subsection{The carry bound}\label{sec:34-3}

Suppose \(x\in L_a,\ y\in R_b,\ z\in L_c,\ t\in R_d\) and the two sums are at cyclic distance at most \(2\delta\). Add an integer error of magnitude at most \(2\delta\) to \(x+y-z-t\) to make the result zero modulo \(m\).

At the first digit both left digits vanish. The initial difference including the error is divisible by \(2\delta+1\) and has magnitude at most \(4\delta\). Its quotient has magnitude at most one. At each subsequent digit the raw difference lies in \([-36,36]\). With the carry included it is divisible by 19 and lies in \([-37,37]\), so the next carry also has magnitude at most one. In particular \textbf{each} base-19 digit satisfies \[
                   x'+y'-z'-t'\in[-1,1]\pmod {19},                \tag{34.3}\label{eq:34-3}
\] where primes denote the four digits in that position.

\subsection{Selecting one block}\label{sec:34-4}

Suppose first \(a=c\). The three labels \(a,b,d\) are distinct. Select a block where their colors are \(2,1,3\) respectively. In that block \eqref{eq:34-3} requires an element of \(V\) to be within one of zero. If \(b=d\), prescribe \(3,1,2\) on \(b,a,c\) to obtain the same contradiction with \(U\).

Otherwise \(\{a,d\}\) is disjoint from \(\{b,c\}\). Prescribe color 0 on the first set and 1 on the second. Equation \eqref{eq:34-3} requires \(x'-t'\) and \(z'-y'\) to be within one of each other cyclically, with \(z'-y'\in U-V\).

Take separate witnesses for the projections of \(x\) and \(t\) and let their color-0 indices in this block be \(j\) and \(h\). If \(j=h\), the first difference \(x'-t'\) is 0 or 1. If \(j\ne h\), choose a position in \(J_j\setminus J_h\). It exists since the sets are distinct and have equal size. In that position \(x'=t'=0\). In either case \(U-V\) would meet \([-1,2]\) modulo 19. This proves \eqref{eq:34-1} and finishes the theorem.

\sourceNote{\emph{Lean references.} Polynomial\firstsource{302} proves the map bound by counting finite lists, the six-digit separation, \eqref{eq:34-2} and the displayed polynomial estimate. Its output has the exact type of the cyclic separation data used in Cyclic\leansource{015}. This alternative does not change the dependencies of the main theorem.}

\Needspace{14\baselineskip}
\section*{Index of Lean sources}\label{index-lean}
Paths are relative to the Lean project root. Each number links to the first use of the file.
\begin{multicols}{2}
\footnotesize\raggedright
\fileitem{001}{GSH/Examples/TwoParses.lean}
\fileitem{002}{GSH/Language.lean}
\fileitem{003}{GSH/Observer.lean}
\fileitem{004}{GSH/Reduction.lean}
\fileitem{005}{GSH/Solution.lean}
\fileitem{006}{GSH/Whole/Reduction.lean}
\fileitem{007}{GSH/Founding/Finish.lean}
\fileitem{008}{GSH/Mixed/HHComplete.lean}
\fileitem{009}{GSH/PositiveForm/Bits.lean}
\fileitem{010}{GSH/PositiveForm/Occurrences.lean}
\fileitem{011}{GSH/PositiveForm/Optimal.lean}
\fileitem{012}{MainCheck.lean}
\fileitem{013}{Replay.lean}
\fileitem{014}{Excluded.lean}
\fileitem{015}{GSH/Cyclic.lean}
\fileitem{016}{GSH/Layer.lean}
\fileitem{017}{GSH/Codes.lean}
\fileitem{018}{GSH/OneStage.lean}
\fileitem{019}{GSH/Mix/Passive.lean}
\fileitem{020}{GSH/Stages/Assembly.lean}
\fileitem{021}{GSH/Ordinary/SectorTransport.lean}
\fileitem{022}{GSH/Mix/Period.lean}
\fileitem{023}{GSH/Mix/Keys.lean}
\fileitem{024}{GSH/Mix/Markers.lean}
\fileitem{025}{GSH/Late/Assembly.lean}
\fileitem{026}{GSH/Trials.lean}
\fileitem{027}{GSH/LocalChoice.lean}
\fileitem{028}{GSH/WideRows/Bound.lean}
\fileitem{029}{GSH/Physical/LateProof.lean}
\fileitem{030}{GSH/Pulse/Arms.lean}
\fileitem{031}{GSH/Pulse/Family.lean}
\fileitem{032}{GSH/Pulse/Seal.lean}
\fileitem{033}{GSH/High/Scalar.lean}
\fileitem{034}{GSH/Mix/GridAngle.lean}
\fileitem{035}{GSH/Mix/Reset.lean}
\fileitem{036}{GSH/Mix/Causal.lean}
\fileitem{037}{GSH/High/Thin.lean}
\fileitem{038}{GSH/High/Clock.lean}
\fileitem{039}{GSH/Avoider/Find.lean}
\fileitem{040}{GSH/Avoider/Prefix.lean}
\fileitem{041}{GSH/Avoider/Receiver.lean}
\fileitem{042}{GSH/Avoider/Graph.lean}
\fileitem{043}{GSH/Avoidance.lean}
\fileitem{044}{GSH/FineSignal/Agreement.lean}
\fileitem{045}{GSH/FineSignal/Decision.lean}
\fileitem{046}{GSH/Coarse/Mismatch.lean}
\fileitem{047}{GSH/Pinning/Active.lean}
\fileitem{048}{GSH/Mix/Bands.lean}
\fileitem{049}{GSH/Pinning/Separation.lean}
\fileitem{050}{GSH/Mixed/Geom/Trial.lean}
\fileitem{051}{GSH/Whole/Menu.lean}
\fileitem{052}{GSH/Whole/Choices.lean}
\fileitem{053}{GSH/Mixed/Geom/Run.lean}
\fileitem{054}{GSH/Mixed/Geom/Ages.lean}
\fileitem{055}{GSH/Mixed/Engine.lean}
\fileitem{056}{GSH/Counter/Scale.lean}
\fileitem{057}{GSH/Counter/Obtain.lean}
\fileitem{058}{GSH/Counter/Tiny.lean}
\fileitem{059}{GSH/Compare/Read.lean}
\fileitem{060}{GSH/Counter/Turns.lean}
\fileitem{061}{GSH/CountClock/Offer.lean}
\fileitem{062}{GSH/CountSupply/LowNames.lean}
\fileitem{063}{GSH/CountSupply/Available.lean}
\fileitem{064}{GSH/LowPulse/Panels.lean}
\fileitem{065}{GSH/LowPulse/Extremes.lean}
\fileitem{066}{GSH/Ledger/Base.lean}
\fileitem{067}{GSH/Reservoir/Observation.lean}
\fileitem{068}{GSH/Ledger/Forecast.lean}
\fileitem{069}{GSH/Ledger/Impose.lean}
\fileitem{070}{GSH/CountSignal/Priority.lean}
\fileitem{071}{GSH/Setup/Before.lean}
\fileitem{072}{GSH/Orbit/Demand.lean}
\fileitem{073}{GSH/Orbit/Orientation.lean}
\fileitem{074}{GSH/Orbit/Restrictions.lean}
\fileitem{075}{GSH/Orbit/Bands.lean}
\fileitem{076}{GSH/Lookout/Barriers.lean}
\fileitem{077}{GSH/Mixed/Geom/EarlyGrid.lean}
\fileitem{078}{GSH/PortScale/Early.lean}
\fileitem{079}{GSH/Mixed/Geom/Projection.lean}
\fileitem{080}{GSH/Mixed/Geom/Plan.lean}
\fileitem{081}{GSH/Mixed/Geom/Presence.lean}
\fileitem{082}{GSH/Mixed/Geom/TrialSeams.lean}
\fileitem{083}{GSH/Mixed/Geom/ChainTrace.lean}
\fileitem{084}{GSH/Mixed/Geom/Across.lean}
\fileitem{085}{GSH/Mixed/Geom/Enclose.lean}
\fileitem{086}{GSH/Mixed/Core/Window.lean}
\fileitem{087}{GSH/Mixed/Geom/Slots.lean}
\fileitem{088}{GSH/Mixed/Core/Cost.lean}
\fileitem{089}{GSH/Mixed/Core/AngularTime.lean}
\fileitem{090}{GSH/Survey/Hold.lean}
\fileitem{091}{GSH/Mixed/Geom/TwinShield.lean}
\fileitem{092}{GSH/Mixed/Geom/LowTail.lean}
\fileitem{093}{GSH/Intervals/Identify.lean}
\fileitem{094}{GSH/Pulse/Priority.lean}
\fileitem{095}{GSH/Strip/Physical.lean}
\fileitem{096}{GSH/Mix/Terminal.lean}
\fileitem{097}{GSH/Pinning/Difference.lean}
\fileitem{098}{GSH/Terminal/Display.lean}
\fileitem{099}{GSH/Forecast/Broad.lean}
\fileitem{100}{GSH/Mix/Addresses.lean}
\fileitem{101}{GSH/Correspond/Rebase.lean}
\fileitem{102}{GSH/Correspond/Replay.lean}
\fileitem{103}{GSH/Periods/Criterion.lean}
\fileitem{104}{GSH/Rejoin/Declare.lean}
\fileitem{105}{GSH/Startup/Status.lean}
\fileitem{106}{GSH/Mix/Gates.lean}
\fileitem{107}{GSH/CountGate/Test.lean}
\fileitem{108}{GSH/Lookout/Tests.lean}
\fileitem{109}{GSH/CountGate/Loss.lean}
\fileitem{110}{GSH/CountGate/Acceptance.lean}
\fileitem{111}{GSH/Shelter/Reserve.lean}
\fileitem{112}{GSH/GuardBook/Keys.lean}
\fileitem{113}{GSH/Addresses/Book.lean}
\fileitem{114}{GSH/GuardScale/Faithful.lean}
\fileitem{115}{GSH/GuardScale/Reserve.lean}
\fileitem{116}{GSH/Terminal/Tiny.lean}
\fileitem{117}{GSH/Forecast/Arbitrate.lean}
\fileitem{118}{GSH/GuardScale/Known.lean}
\fileitem{119}{GSH/Correspond/Narrow.lean}
\fileitem{120}{GSH/Pulse/Primary.lean}
\fileitem{121}{GSH/Pulse/Choose.lean}
\fileitem{122}{GSH/Dispatch/Settlement.lean}
\fileitem{123}{GSH/CountSignal/Lists.lean}
\fileitem{124}{GSH/Wiring/Dispatch.lean}
\fileitem{125}{GSH/Assimilation/Agreement.lean}
\fileitem{126}{GSH/Rejoin/First.lean}
\fileitem{127}{GSH/Inscription/Issue.lean}
\fileitem{128}{GSH/Founding/Station.lean}
\fileitem{129}{GSH/Incidence/Age.lean}
\fileitem{130}{GSH/Mixed/PortRef.lean}
\fileitem{131}{GSH/Mixed/Pace.lean}
\fileitem{132}{GSH/Mixed/Geom/Ownership.lean}
\fileitem{133}{GSH/Service/Representative.lean}
\fileitem{134}{GSH/Activity/Future.lean}
\fileitem{135}{GSH/Service/Designation.lean}
\fileitem{136}{GSH/Service/Incoming.lean}
\fileitem{137}{GSH/Mixed/Geom/Handoff.lean}
\fileitem{138}{GSH/Mixed/Geom/RegisteredV.lean}
\fileitem{139}{GSH/Mixed/Combined.lean}
\fileitem{140}{GSH/Mixed/Geom/LedgerChoice.lean}
\fileitem{141}{GSH/PortPack/Windows.lean}
\fileitem{142}{GSH/Beacon/Shift.lean}
\fileitem{143}{GSH/Mixed/Core/SignedTable.lean}
\fileitem{144}{GSH/Mixed/Batch.lean}
\fileitem{145}{GSH/Beacon/Weak.lean}
\fileitem{146}{GSH/Mixed/Qualified.lean}
\fileitem{147}{GSH/Beacon/Book.lean}
\fileitem{148}{GSH/Beacon/Names.lean}
\fileitem{149}{GSH/Activity/Pilots.lean}
\fileitem{150}{GSH/Activity/Arrival.lean}
\fileitem{151}{GSH/Beacon/Calibrate.lean}
\fileitem{152}{GSH/Relocation/Inventory.lean}
\fileitem{153}{GSH/PortPack/Readings.lean}
\fileitem{154}{GSH/Bidding/Axis.lean}
\fileitem{155}{GSH/Mixed/Geom/FixedScreen.lean}
\fileitem{156}{GSH/Mixed/Geom/Nominal.lean}
\fileitem{157}{GSH/Mixed/Geom/OriginPair.lean}
\fileitem{158}{GSH/Bidding/Seam.lean}
\fileitem{159}{GSH/Bridging/Collision.lean}
\fileitem{160}{GSH/Vetting/Page.lean}
\fileitem{161}{GSH/Vetting/Partners.lean}
\fileitem{162}{GSH/Vetting/Questions.lean}
\fileitem{163}{GSH/Relocation/Rejects.lean}
\fileitem{164}{GSH/Beacon/Estimate.lean}
\fileitem{165}{GSH/Beacon/Budget.lean}
\fileitem{166}{GSH/Beacon/Witness.lean}
\fileitem{167}{GSH/Mixed/Core/Opportunity.lean}
\fileitem{168}{GSH/Mixed/HighSource.lean}
\fileitem{169}{GSH/Mixed/USource.lean}
\fileitem{170}{GSH/Mixed/VSource.lean}
\fileitem{171}{GSH/Mixed/PacketNames.lean}
\fileitem{172}{GSH/Mixed/Core/FiniteChart.lean}
\fileitem{173}{GSH/Mixed/Travel.lean}
\fileitem{174}{GSH/Mixed/PacketSpec.lean}
\fileitem{175}{GSH/Mixed/Core/Receipt.lean}
\fileitem{176}{GSH/Mixed/Command.lean}
\fileitem{177}{GSH/Mixed/Designated.lean}
\fileitem{178}{GSH/Mixed/Supplied.lean}
\fileitem{179}{GSH/Mixed/TraceRank.lean}
\fileitem{180}{GSH/Mixed/Revised.lean}
\fileitem{181}{GSH/Mixed/Core/Orders.lean}
\fileitem{182}{GSH/Mixed/Booklet.lean}
\fileitem{183}{GSH/Mixed/Chart.lean}
\fileitem{184}{GSH/Mixed/Additional.lean}
\fileitem{185}{GSH/Mixed/Polling.lean}
\fileitem{186}{GSH/Mixed/Undisputed.lean}
\fileitem{187}{GSH/Mixed/BookletShared.lean}
\fileitem{188}{GSH/Mixed/AtTime.lean}
\fileitem{189}{GSH/Mixed/Hazard.lean}
\fileitem{190}{GSH/Mixed/Damage.lean}
\fileitem{191}{GSH/Mixed/Diameter.lean}
\fileitem{192}{GSH/Mixed/ThinRun.lean}
\fileitem{193}{GSH/Mixed/WatchFree.lean}
\fileitem{194}{GSH/Incidence/Record.lean}
\fileitem{195}{GSH/PortFront/Run.lean}
\fileitem{196}{GSH/PortFront/Install.lean}
\fileitem{197}{GSH/Mixed/Debit.lean}
\fileitem{198}{GSH/PortBasis/Basis.lean}
\fileitem{199}{GSH/PortBasis/Send.lean}
\fileitem{200}{GSH/Mixed/Fallback.lean}
\fileitem{201}{GSH/PortStop/Blocked.lean}
\fileitem{202}{GSH/PortStop/Receipt.lean}
\fileitem{203}{GSH/Cinder/Script.lean}
\fileitem{204}{GSH/Cove/Reissue.lean}
\fileitem{205}{GSH/PortFront/Restart.lean}
\fileitem{206}{GSH/Mixed/Windows.lean}
\fileitem{207}{GSH/Mixed/Flagged.lean}
\fileitem{208}{GSH/Mixed/RealChoice.lean}
\fileitem{209}{GSH/Mixed/OfferedSeat.lean}
\fileitem{210}{GSH/Mixed/Extended.lean}
\fileitem{211}{GSH/Dispatch/Address.lean}
\fileitem{212}{GSH/Mixed/Taken.lean}
\fileitem{213}{GSH/Meetings/Judge.lean}
\fileitem{214}{GSH/Bridging/Question.lean}
\fileitem{215}{GSH/Mixed/Ink.lean}
\fileitem{216}{GSH/Mixed/Queue.lean}
\fileitem{217}{GSH/Mixed/Geom/SmoothRecords.lean}
\fileitem{218}{GSH/Mixed/HHInput.lean}
\fileitem{219}{GSH/Mixed/HHAccount.lean}
\fileitem{220}{GSH/Mixed/HHResumed.lean}
\fileitem{221}{GSH/HighJoins/Joins.lean}
\fileitem{222}{GSH/Mixed/Geom/LowParallel.lean}
\fileitem{223}{GSH/Mixed/Geom/RangeElect.lean}
\fileitem{224}{GSH/Mixed/Geom/RangeNames.lean}
\fileitem{225}{GSH/Mixed/VRelay.lean}
\fileitem{226}{GSH/Mixed/VSenderV.lean}
\fileitem{227}{GSH/Mixed/VSenderH.lean}
\fileitem{228}{GSH/Mixed/VRevised.lean}
\fileitem{229}{GSH/Mixed/VComplete.lean}
\fileitem{230}{GSH/PortRight/Offer.lean}
\fileitem{231}{GSH/Intervals/Table.lean}
\fileitem{232}{GSH/Founding/Readings.lean}
\fileitem{233}{GSH/Founding/Forms.lean}
\fileitem{234}{GSH/Mixed/Geom/Frames.lean}
\fileitem{235}{GSH/Mixed/Copy.lean}
\fileitem{236}{GSH/Mixed/PayState.lean}
\fileitem{237}{GSH/Founding/Bulletins.lean}
\fileitem{238}{GSH/Mixed/Compact.lean}
\fileitem{239}{GSH/Mixed/Inquiry.lean}
\fileitem{240}{GSH/Mixed/Handoff.lean}
\fileitem{241}{GSH/Cinder/Germ.lean}
\fileitem{242}{GSH/Calibration/Phase.lean}
\fileitem{243}{GSH/Mixed/Compare.lean}
\fileitem{244}{GSH/Mixed/Actual.lean}
\fileitem{245}{GSH/Mixed/Move.lean}
\fileitem{246}{GSH/PortRoot/Real.lean}
\fileitem{247}{GSH/PortBridge/Selection.lean}
\fileitem{248}{GSH/PortRoot/Distinct.lean}
\fileitem{249}{GSH/Tether/Measure.lean}
\fileitem{250}{GSH/PortBridge/Manifest.lean}
\fileitem{251}{GSH/Mixed/Geom/EarlyCosts.lean}
\fileitem{252}{GSH/Mixed/Geom/EarlyReserve.lean}
\fileitem{253}{GSH/Mixed/Geom/CostStrip.lean}
\fileitem{254}{GSH/Mixed/Geom/Inward.lean}
\fileitem{255}{GSH/Joining/Early.lean}
\fileitem{256}{GSH/Mixed/Geom/ReceiveView.lean}
\fileitem{257}{GSH/Mixed/Geom/LowReceipt.lean}
\fileitem{258}{GSH/Mixed/Geom/TrialLow.lean}
\fileitem{259}{GSH/PortWorld/Complete.lean}
\fileitem{260}{GSH/PortJoins/Assembly.lean}
\fileitem{261}{GSH/Mixed/Cover.lean}
\fileitem{262}{GSH/Mixed/Geom/TrialSupply.lean}
\fileitem{263}{GSH/Factors.lean}
\fileitem{264}{GSH/PositiveForm/Normal.lean}
\fileitem{265}{GSH/Unary.lean}
\fileitem{266}{GSH/PositiveForm/Sparse.lean}
\fileitem{267}{GSH/PositiveForm/Width.lean}
\fileitem{268}{GSH/Aperiodic/Necessity.lean}
\fileitem{269}{GSH/Aperiodic/SFLocal.lean}
\fileitem{270}{GSH/Aperiodic/SFStarFree.lean}
\fileitem{271}{GSH/Decision/Verify.lean}
\fileitem{272}{GSH/Decision/Minimum.lean}
\fileitem{273}{GSH/Synthesis/Compiler.lean}
\fileitem{274}{GSH/Synthesis/Equivalent.lean}
\fileitem{275}{GSH/Synthesis/Search.lean}
\fileitem{276}{GSH/Synthesis/Minimum.lean}
\fileitem{277}{GSH/Mixed/Geom/LedgerBasis.lean}
\fileitem{278}{GSH/Dispatch/Plans.lean}
\fileitem{279}{GSH/Fixture/Bottom.lean}
\fileitem{280}{GSH/PortScale/Sizes.lean}
\fileitem{281}{GSH/Founding/Staged.lean}
\fileitem{282}{GSH/Founding/Neutral.lean}
\fileitem{283}{GSH/Founding/Place.lean}
\fileitem{284}{GSH/Founding/Choose.lean}
\fileitem{285}{GSH/Founding/Board.lean}
\fileitem{286}{GSH/Founding/Proofs.lean}
\fileitem{287}{GSH/Founding/Ledger.lean}
\fileitem{288}{GSH/Founding/Delay.lean}
\fileitem{289}{GSH/Cinder/Refinement.lean}
\fileitem{290}{GSH/Mixed/EarlyBound.lean}
\fileitem{291}{GSH/Founding/Launch.lean}
\fileitem{292}{GSH/PortRun/Bilateral.lean}
\fileitem{293}{GSH/Founding/Evaluate.lean}
\fileitem{294}{Crosscheck.lean}
\fileitem{295}{Quotients.lean}
\fileitem{296}{OneMarker.lean}
\fileitem{297}{Residual.lean}
\fileitem{298}{BinaryStar.lean}
\fileitem{299}{Complements.lean}
\fileitem{300}{SharpCounts.lean}
\fileitem{301}{OneStar.lean}
\fileitem{302}{Polynomial.lean}
\end{multicols}

\Needspace{24\baselineskip}

\end{document}